%% file: near-critical.tex
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{bm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{titletoc}
\usepackage{microtype}
\usepackage{etoolbox}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  bookmarksnumbered=true]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\definecolor{linkblue}{RGB}{31,73,125}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\titleformat{\part}[block]{\normalfont\Large\bfseries}{Part \thepart.}{0.6em}{}
\titlespacing*{\part}{0pt}{3.2ex plus 1ex minus .3ex}{1.8ex plus .3ex}
\titleformat{\section}{\normalfont\Large\bfseries}{\thesection}{0.9em}{}
\titleformat{\subsection}{\normalfont\large\bfseries}{\thesubsection}{0.8em}{}
\titlespacing*{\section}{0pt}{3.2ex plus 1ex minus .3ex}{1.6ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2.6ex plus .8ex minus .2ex}{1.1ex plus .2ex}
\titleformat{\paragraph}[runin]{\normalfont\bfseries}{}{0pt}{}[.]
\titlespacing*{\paragraph}{0pt}{1.9ex plus .6ex minus .2ex}{0.8em}

\titlecontents{part}[0em]{\addvspace{1.1ex}\bfseries}{Part \thecontentslabel.\enspace}{}{\hfill\thecontentspage}
\titlecontents{section}[2.3em]{\addvspace{0.1ex}}{\contentslabel{2.3em}}{\hspace*{-2.3em}}{\titlerule*[0.8em]{.}\contentspage}

\setlist{topsep=0.4ex plus .2ex,itemsep=0.25ex plus .1ex,parsep=0pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AtBeginEnvironment{proposition}{\crefalias{theorem}{proposition}}
\AtBeginEnvironment{lemma}{\crefalias{theorem}{lemma}}
\AtBeginEnvironment{corollary}{\crefalias{theorem}{corollary}}
\AtBeginEnvironment{definition}{\crefalias{theorem}{definition}}
\AtBeginEnvironment{remark}{\crefalias{theorem}{remark}}
\crefname{equation}{}{}
\crefname{enumi}{}{}
\crefname{part}{Part}{Parts}

\newcounter{pfstep}
\newcounter{pfstepanchor}

\AtBeginEnvironment{proof}{\setcounter{pfstep}{0}}
\newcommand{\step}[1]{\par\smallskip\stepcounter{pfstepanchor}\refstepcounter{pfstep}%
  \noindent\textit{Step \thepfstep. #1.}\ }
\crefname{pfstep}{Step}{Steps}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\arctanh}{arctanh}
\DeclareMathOperator{\capa}{cap}
\DeclareMathOperator{\Ent}{D}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\indic}[1]{\mathbf{1}_{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\coloneqq}{\mathrel{\mathop:}=}
\newcommand{\eqqcolon}{=\mathrel{\mathop:}}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\sr}[1]{\sigma|_{#1}}
\newcommand{\bigav}[1]{\bigl\langle #1\bigr\rangle}

\newcommand{\pip}{\pi^{+}}
\newcommand{\pim}{\pi^{-}}
\newcommand{\free}{0}
\newcommand{\wired}{1}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\nleftrightarrow}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}

\newcommand{\cN}{\mathcal{N}}

\newcommand{\cS}{\mathcal{S}}

\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\eps}{\varepsilon}

\hypersetup{
  pdftitle={Near-critical behaviour of the three-dimensional Ising model},
  pdfauthor={Zhenhao Cai},
  pdfsubject={Probability, Ising model, random-cluster model},
}

\begin{document}

\input{sections/00-title}
\input{sections/01-introduction}
\input{sections/02-ideas}
\input{sections/03-tools}

\input{sections/04-twopoint}
\input{sections/05-onearm}
\input{sections/06-tests}
\input{sections/07-deletion}
\input{sections/08-decay}
\input{sections/09-freebox}
\input{sections/10-mixing}
\input{sections/11-proofs}

\input{sections/99-references}
\end{document}

%% file: sections/00-title.tex
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Near-critical behaviour of the\\[0.25em] three-dimensional Ising model\par}
  \vspace{1.4em}
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  {\large Zhenhao Cai\footnote{Weizmann Institute of Science}\par}
\end{center}
\vspace{0.8em}

\begin{center}
\begin{minipage}{0.87\textwidth}
\small
\begin{center}\textbf{Abstract}\end{center}
\vspace{0.1em}
\noindent
We study the Ising model on the cubic lattice and its random-cluster representation at inverse temperatures $\beta$ slightly larger than the critical value. We define a length $R(\beta)$ in terms of the two-point function and show, uniformly in $\beta$, that it separates two regimes. Up to the scale $R(\beta)$ the model behaves like a critical one: the spins in separated sets are independent up to constant factors, even in the presence of arbitrary magnetic fields. On larger scales the random-cluster model behaves like a supercritical one: the influence of arbitrary boundary conditions, measured as a relative error, decays exponentially in the distance divided by $R(\beta)$. We deduce that the correlation length is of order $R(\beta)$ and the surface tension of order $R(\beta)^{-2}$. These estimates are used in a companion paper, which proves the roughening transition for the three-dimensional Ising model.
\par\vspace{0.6em}
\par\vspace{0.3em}
\end{minipage}
\end{center}
\vspace{0.4em}

{\small\setcounter{tocdepth}{2}\tableofcontents}
\bigskip

%% file: sections/01-introduction.tex
\section{Introduction}
\label{sec:introduction}

Consider the Ising model on the cubic lattice at an inverse temperature $\beta$ that is slightly larger than the critical value $\beta_c$. The spontaneous magnetisation is continuous at $\beta_c$ \cite{ADCS}. So in a bounded region the plus state looks like the critical state if $\beta$ is close enough to $\beta_c$. On the other hand, for every fixed $\beta>\beta_c$ the truncated correlations decay exponentially \cite{DGR}, and the random-cluster representation is well understood on large scales: with high probability, and for all boundary conditions, a large box contains exactly one large cluster, and the density of this cluster is close to the magnetisation \cite{Pisztora,BodineauSlab}. These theorems do not say how the constants depend on $\beta$ or how large the box has to be. This leads to the following question. Up to which scale does the model behave like a critical one, and from which scale on does it behave like a supercritical one?

One expects that the two scales agree up to a constant factor, and that both are comparable with the correlation length. In two dimensions this is known. It was proved by Kesten \cite{Kesten} for Bernoulli percolation, and by Duminil-Copin and Manolescu \cite{DCM} for the random-cluster model with cluster weight between one and four; for the planar FK--Ising model see also \cite{DCGP}. The proofs use planar duality and estimates for the crossings of rectangles. These tools are not available in three dimensions.

In this paper we study the question for the three-dimensional Ising model. We define a length $R(\beta)$ in terms of the two-point function, see \eqref{eq:Rintro}, and prove estimates of two kinds. Up to the scale $R(\beta)$ the model has the properties that one expects at the critical point (\cref{thm:below}). On scales $LR(\beta)$ with $L\ge1$ it has the properties of the supercritical phase, with error terms $Ce^{-cL}$ whose constants do not depend on $\beta$ (\cref{thm:mainmixing,thm:longpaths}). So the two scales agree up to a constant factor, and in this sense there is no intermediate regime; see \cref{fig:length}. A further result concerns correlations in graphs that are thin compared with $R(\beta)$ (\cref{thm:thin}). As applications we determine the order of magnitude of the correlation length, of the susceptibility and of the surface tension in terms of $R(\beta)$ and the magnetisation, and we locate the critical point of the Ising model in a slab.

These estimates are the main input for the companion paper \cite{Roughening}, where we prove that the interface between the two phases is rough if $\beta$ is slightly larger than $\beta_c$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-length}
\caption{The length $R=R(\beta)$. \textup{(a)} Up to the scale $R$ the joint law of the spins in two separated sets $P$ and $Q$ differs from the product of the two marginal laws at most by constant factors, for arbitrary spin configurations on $P$ and $Q$. \textup{(b)} On scales much larger than $R$ it is true with high probability that any two long open paths in a box are joined by an open path in a slightly larger box, whatever the boundary conditions are.}
\label{fig:length}
\end{figure}

\subsection{The model and the results}
\label{sec:model}

\paragraph{Boxes}
We write $\abs\cdot$ for the maximum norm on $\Z^3$; distances $\dist$ and diameters $\diam$ are taken in this norm. Two points are neighbours if their Euclidean distance is one. The unit vectors are $e_1,e_2,e_3$. A \emph{box} with the side lengths $l_1,l_2,l_3\in\N$ is a translate of $\{0,\dots,l_1-1\}\times\{0,\dots,l_2-1\}\times\{0,\dots,l_3-1\}$. The \emph{inner boundary} $\partial D$ of a box $D$ consists of all points of $D$ that have a neighbour in $\Z^3\setminus D$. For $v\in\Z^3$ and a real number $s\ge0$ let
\[
  B(v,s)=\{w\in\Z^3:\abs{w-v}\le s\},\quad\partial B(v,s)=\{w\in\Z^3:\abs{w-v}=\floor s\},\quad B(s)=B(0,s).
\]
This definition of $\partial B(v,s)$ agrees with the general one.

\paragraph{The Ising model}
For a finite set $V\subset\Z^3$ the Ising model on $V$ with free boundary conditions is the probability measure on $\{-1,1\}^V$ with weights proportional to $\exp(\beta\sum\sigma_v\sigma_w)$, where the sum extends over all pairs of neighbours in $V$. We write $\av\cdot_V$ for the expectation. For a spin configuration $\sigma$ and a set $P$ of vertices let $\sr P=(\sigma_x)_{x\in P}$ be the restriction of $\sigma$ to $P$. Let $\pip$ be the limit of the Ising models in the boxes $B(n)$ with plus spins on $\partial B(n)$, as $n\to\infty$, and let
\begin{equation}\label{eq:GTintro}
  M=M(\beta)=\pip(\sigma_0),\qquad G(x)=\pip(\sigma_0\sigma_x),\qquad T(x)=G(x)-M^2 .
\end{equation}
Here and below we write $\mu(f)$ for the expectation of $f$ under $\mu$. By Griffiths' inequality $T\ge0$. The critical point is $\beta_c=\inf\{\beta:M(\beta)>0\}$.

\paragraph{The random-cluster model}
Let $p=1-e^{-2\beta}$. For a box $D$ and a partition $\xi$ of $\partial D$ let $\phi_D^\xi$ be the probability measure on configurations $\omega$ of open and closed edges of $D$ with
\begin{equation}\label{eq:fkintro}
  \phi_D^\xi(\omega)\;\propto\;p^{\,\#\{\text{open edges}\}}(1-p)^{\#\{\text{closed edges}\}}\,2^{k^\xi(\omega)},
\end{equation}
where $k^\xi(\omega)$ is the number of connected components after the vertices in each class of $\xi$ have been identified. We say that the vertices in a class are \emph{wired}. If all classes are singletons, the boundary condition is free, and we write $\phi_D^{\free}$. If there is only one class, we write $\phi_D^{\wired}$. For $\beta>\beta_c$ the measures $\phi_{B(n)}^{\free}$ and $\phi_{B(n)}^{\wired}$ converge to the same measure $\phi$ as $n\to\infty$; this follows from \cite{Raoufi}, see \cref{lem:fkinfinite}. We write $U\conn V$ if an open path joins a vertex of $U$ to a vertex of $V$. It is important that wired vertices do not count as joined: a path cannot jump between two vertices of the same class of $\xi$.

\paragraph{The length $R(\beta)$}
Let $\beta>\beta_c$. For real numbers $s\ge1$ let
\begin{equation}\label{eq:asintro}
  a_s=\floor s^{-3}\sum_{\abs x\le s}G(x),
\end{equation}
and let $a_s=1$ for $0\le s<1$. Up to a constant factor $a_s$ is the average of the two-point function over the box of radius $s$. Since $T\ge0$ and $T$ is summable \cite{DGR}, we have
\begin{equation}\label{eq:alimitintro}
  a_s\ge8M^2\quad(s\ge1),\qquad\lim_{s\to\infty}a_s=8M^2 .
\end{equation}
The length at which $a_s$ begins to feel the magnetisation is
\begin{equation}\label{eq:Rintro}
  R=R(\beta)=\min\{s\in\N:\ s\ge1,\ a_s\le1000\,M^2\};
\end{equation}
see \cref{fig:regimes}(a). The number $1000$ has no particular meaning. It follows from \cref{thm:below,thm:longpaths} that every other number larger than $8$ leads to a length of the same order, if $\beta$ is close enough to $\beta_c$.

\paragraph{Constants}
The letters $c,C$ denote positive finite constants, small and large respectively, which may change from line to line. Unless we say otherwise, they do not depend on $\beta$. We write $a\asymp b$ if $ca\le b\le Ca$. The number $\beta_0$ is larger than $\beta_c$, and we may decrease it finitely many times.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-regimes}
\caption{Two sketches. \textup{(a)} The definition of $R(\beta)$. Up to the scale $R(\beta)$ the numbers $a_s$ decrease like a power whose exponent is strictly between $1$ and $\frac32$, in the sense of \eqref{eq:powers}; then they converge to $8M^2$. \textup{(b)} The slab $S_n$ is ordered if $n\ge c_1^{-1}R(\beta)$, and it is disordered if $n\le C_1^{-1}R(\beta)$. So the critical points $\beta_c(n)$ of the slabs lie between the two thin curves; see \cref{cor:slabs}. The curves are schematic: $R(\beta)$ is an integer, so it is neither continuous nor strictly monotone in $\beta$. Up to a constant factor it is nonincreasing; see \cref{cor:length}\ref{le:mono}.}
\label{fig:regimes}
\end{figure}

\paragraph{Up to the scale $R$}
The first theorem collects the estimates for the critical regime.

\begin{theorem}[Up to the scale $R$]\label{thm:below}
There are constants $\eps\in(0,\frac12)$ and $\beta_0>\beta_c$ such that the following is true for $\beta_c<\beta\le\beta_0$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{be:two} \textup{(Two-point function)} We have $G(x)\asymp a_{\abs x}$ for $x\in\Z^3$, $a_R\asymp M^2$ and
  \begin{equation}\label{eq:powers}
    c\Bigl(\frac ts\Bigr)^{1+\eps}\le\frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{3/2-\eps}\qquad(1\le s\le t\le R).
  \end{equation}
  Moreover $R(\beta)\to\infty$ as $\beta\downarrow\beta_c$.
\item\label{be:arm} \textup{(One arm)} $\phi_{B(s)}^{\wired}(0\conn\partial B(s))\asymp\sqrt{a_s}$ for $1\le s\le R$, and this probability is $\asymp M$ for $s\ge R$.
\item\label{be:sets} \textup{(Separated sets)} For every $\kappa\in(0,1)$ there is a constant $C_\kappa$ with the following property. Consider the Ising model on a finite set $V\subset\Z^3$ with an arbitrary coupling in $[0,\beta]$ for each pair of neighbours and with an arbitrary real magnetic field; some of the spins may be fixed. Let $\pi$ be its law. Let $P,Q\subset V$ be disjoint sets of vertices whose spins are not fixed, and suppose that $\diam P\le L/\kappa$ and $\dist(P,Q)\ge\kappa L$ for some $L\in[1,R/\kappa]$. Then
  \begin{equation}\label{eq:separatedintro}
    e^{-C_\kappa}\le\frac{\pi(\sr{P}=\eta,\ \sr{Q}=\zeta)}{\pi(\sr{P}=\eta)\,\pi(\sr{Q}=\zeta)}\le e^{C_\kappa}\qquad\text{for all }\eta\in\{-1,1\}^P,\ \zeta\in\{-1,1\}^Q .
  \end{equation}
\item\label{be:free} \textup{(Free boxes)} There are constants $C_*\ge1$ and $c_*\in(0,1)$ such that
  \begin{equation}\label{eq:freebox}
    \av{\sigma_x\sigma_y}_V\asymp a_{\abs{x-y}}\qquad(x,y\in B(v,u))
  \end{equation}
  for $1\le u\le c_*R$ and every finite set $V\subset\Z^3$ that contains $B(v,C_*u)$.
\end{enumerate}
\end{theorem}

So up to the scale $R$ the two-point function decreases at least like $\abs x^{-1-\eps}$ and at most like $\abs x^{-3/2+\eps}$. In \ref{be:sets} there is no exception for configurations with a very small probability, and the fields and the fixed spins are arbitrary. This is essential for the applications to interfaces. If we let $\beta\downarrow\beta_c$, we obtain the corresponding statements for the critical model on all scales; the details are given in \cref{sec:proofbelow}, after the proof of the theorems. If the usual critical exponent $\eta$ exists, that is, if $G(x)=\abs x^{-1-\eta+o(1)}$ for $\beta=\beta_c$ as $\abs x\to\infty$, it follows that $\eps\le\eta\le\frac12-\eps$. For the critical model many of these statements have been proved before; see \cref{sec:related}.

\paragraph{Mixing beyond the scale $R$}
The next theorem is the main result of the paper. For a set $Q\subset\Z^3$ let $E(Q)$ be the set of all edges with both endpoints in $Q$.

\begin{theorem}[Mixing]\label{thm:mainmixing}
There are $\beta_0>\beta_c$ and $c,C>0$ such that the following is true for $\beta_c<\beta\le\beta_0$ and $L\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{mi:box} Let $D=B(6LR)$ and $Q=B(2LR)$. For every nonempty event $\cF$ that depends only on the edges in $E(Q)$ and all partitions $\xi,\xi'$ of $\partial D$
  \begin{equation}\label{eq:mainmixing}
    \Bigl|\log\frac{\phi_D^\xi(\cF)}{\phi_D^{\xi'}(\cF)}\Bigr|\le C\,e^{-cL}.
  \end{equation}
\item\label{mi:thin} Let $Q$ be a box with side lengths $l_1,l_2,l_3$, let $m=\ceil{LR}$, and let $D$ be the box of all points with distance at most $m$ from $Q$. For all $\cF$, $\xi$ and $\xi'$ as in \ref{mi:box} the left side of \eqref{eq:mainmixing} is at most
  \[
    C\,e^{-cL}\sum_{i<j}\Bigl(1+\frac{l_i}m\Bigr)\Bigl(1+\frac{l_j}m\Bigr).
  \]
\end{enumerate}
\end{theorem}

In \ref{mi:box} the error is small compared with the probability of $\cF$ if $L$ is large, however small this probability may be. In \ref{mi:thin} the box $Q$ may be much larger than its distance from the boundary of $D$. Then the bound is of the order of $e^{-cL}$ times the surface area of $D$, measured in units of $m^2$, and the error is small compared with the probability of $\cF$ if this product is small. By the Markov property \cref{thm:mainmixing} can also be used for the measure $\phi$. For example, if $\cE$ depends only on the edges in $E(B(2LR))$ and $\cF$ only on the edges that do not belong to $E(B(6LR))$, then $\abs{\phi(\cE\cap\cF)-\phi(\cE)\phi(\cF)}\le Ce^{-cL}\phi(\cE)\phi(\cF)$.

\begin{theorem}[Long paths and decay]\label{thm:longpaths}
Let $0<a<b\le1$ and $\alpha,\eta\in(0,1)$. There are $c,C>0$ such that the following is true for $\beta_c<\beta\le\beta_0$ and $L\ge1$. Let $s=LR$ and $v\in\Z^3$. For every partition $\xi$ of the boundary of $B(v,(1+\eta)s)$ each of the following two events has probability at least $1-Ce^{-cL}$ under $\phi^\xi_{B(v,(1+\eta)s)}$:
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{ml:cross} there is an open path in $B(v,bs)$ from $B(v,as)$ to $\partial B(v,bs)$;
\item\label{ml:unique} any two open paths in $B(v,s)$ with diameter at least $\alpha s$ are joined by an open path in $B(v,(1+\eta)s)$.
\end{enumerate}
Moreover
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*),resume]
\item\label{ml:T} $0\le T(x)\le CM^2e^{-c\abs x/R}$ for $\abs x\ge R$;
\item\label{ml:finite} $\phi(\text{a finite cluster meets }B(R)\text{ and }\partial B(LR))\le Ce^{-cL}$.
\end{enumerate}
\end{theorem}

Connections through the wiring $\xi$ do not count in \ref{ml:cross} and \ref{ml:unique}. The event in \ref{ml:cross} is increasing, so for this part free boundary conditions are the worst case. That a large box with free boundary conditions contains a large cluster with high probability is not obvious even for fixed $\beta>\beta_c$; this is the content of Bodineau's theorem \cite{BodineauSlab}. The event in \ref{ml:unique} is not monotone: a further open edge can join two long paths, but it can also complete a long path that is not joined to another one. So a bound for one boundary condition does not imply the same bound for the others by monotonicity. The proof treats all partitions $\xi$ at the same time.

\paragraph{Thin graphs}
A \emph{coordinate plane} is a set of the form $\{x\in\Z^3:x_i=a\}$ with $i\in\{1,2,3\}$ and $a\in\Z$. For disjoint sets $P,Q$ of vertices of a finite set $V\subset\Z^3$ let $G_V[P,Q]$ be the correlation of the two vertices that arise if $P$ and $Q$ are identified to one vertex each; if one of the sets is empty, we put $G_V[P,Q]=0$. In particular $G_V[\{x\},\{y\}]=\av{\sigma_x\sigma_y}_V$, and $G_V[\{x\},Q]$ is the magnetisation at $x$ if all spins in $Q$ are fixed to be plus.

\begin{theorem}[Thin graphs]\label{thm:thin}
For every integer $b\ge1$ there are constants $c_0,\delta_0\in(0,1)$ and $c,C>0$ with the following property. Let $\beta_c<\beta\le\beta_0$ and $1\le w\le\delta_0R$. Let $V\subset\Z^3$ be finite, and suppose that for every $v\in V$ all points of $V\cap B(v,c_0R)$ have distance at most $w$ from the union of $b$ coordinate planes, which may depend on $v$. Then for all disjoint sets $P,Q\subset V$
\begin{equation}\label{eq:thinintro}
  G_V[P,Q]\le C\,n_w(P)\,\exp\Bigl(-c\,\frac{\dist(P,Q)}w\Bigr),
\end{equation}
where $n_w(P)$ is the smallest number of sets of diameter at most $w$ whose union is $P$.
\end{theorem}

The theorem says that a graph which is thin compared with $R$ in this sense is strongly disordered, although $\beta$ is larger than the critical value of the lattice, and that the correlation length of such a graph is at most of the order of its thickness.

\paragraph{The correlation length}
We now state some consequences of these theorems. The truncated correlation length is usually defined by the exponential rate of decay of $T$ at infinity. It is comparable with $R$.

\begin{corollary}[Correlation length and susceptibility]\label{cor:length}
Let $\eps$ be the number in \cref{thm:below}. There is $\beta_0>\beta_c$ such that for $\beta_c<\beta\le\beta_0$:
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{le:length} the limit $\ell(\beta)^{-1}=-\lim_{k\to\infty}k^{-1}\log T(ke_1)$ exists, and $\ell(\beta)\asymp R(\beta)$;
\item\label{le:chi} $\displaystyle\sum_{x\in\Z^3}T(x)\asymp M(\beta)^2R(\beta)^3$;
\item\label{le:power} $(\beta-\beta_c)\,M(\beta)^2R(\beta)^3\ge c$; moreover $c(\beta-\beta_c)^{-1/(2-\eps)}\le R(\beta)\le C(\beta-\beta_c)^{-1/(1+\eps)}$ and $M(\beta)\le C(\beta-\beta_c)^{(1+\eps)/(4-2\eps)}$;
\item\label{le:mono} $R(\beta')\le C\,R(\beta)$ for $\beta\le\beta'\le\beta_0$.
\end{enumerate}
\end{corollary}

So all quantities in \ref{le:length} and \ref{le:chi} are bounded from above and from below by powers of $\beta-\beta_c$. By \ref{le:chi} and the first inequality in \ref{le:power} the susceptibility $\sum_xT(x)$ is at least $c(\beta-\beta_c)^{-1}$. By \eqref{eq:alimitintro} and \eqref{eq:powers} with $s=1$ and $t=R$ we have $8M^2\le a_R\le CR^{-1-\eps}$. So by \ref{le:chi} the susceptibility is at most $CR^{2-\eps}$, and by the upper bound for $R$ in \ref{le:power} it is at most $C(\beta-\beta_c)^{-(2-\eps)/(1+\eps)}$. We do not expect that the exponents in \ref{le:power} are optimal; for the critical exponents see \cite{GoelMag,GoelScaling}.

\paragraph{Slabs}
For $n\in\N$ let $S_n=\Z^2\times\{-n,\dots,n\}$. Let $M_n(\beta)$ be the magnetisation at the origin of the Ising model on $S_n$ with plus boundary conditions: this is the limit, as $N\to\infty$, of the magnetisation at the origin for the boxes $[-N,N]^2\times[-n,n]$, if the spins on the lateral sides are fixed to be plus and there is no condition at the top and at the bottom. Let
\[
  \beta_c(n)=\sup\{\beta:M_n(\beta)=0\},\qquad\ell_n(\beta)^{-1}=-\lim_{k\to\infty}\tfrac1k\log\av{\sigma_0\sigma_{ke_1}}_{S_n},
\]
where $\av\cdot_{S_n}$ is the limit of the models in these boxes with free boundary conditions. The limit as $k\to\infty$ exists; see \cref{lem:spectral}. In the following corollary we put $R(\beta_c)=\infty$.

\begin{corollary}[Slabs]\label{cor:slabs}
Let $\eps$ be the number in \cref{thm:below}. There are constants $c_1\in(0,1)$, $c,C,C_1\in(0,\infty)$, $n_0\in\N$ and $\beta_0>\beta_c$ such that the following is true for $n\ge n_0$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{sl:dis} If $\beta_c\le\beta\le\beta_0$ and $R(\beta)\ge C_1n$, then $M_n(\beta)=0$ and $cn\le\ell_n(\beta)\le Cn$.
\item\label{sl:ord} If $\beta_c<\beta\le\beta_0$ and $R(\beta)\le c_1n$, then $M_n(\beta)>0$.
\item\label{sl:crit} $c_1n\le R(\beta_c(n))\le C_1n$. In particular $cn^{-2+\eps}\le\beta_c(n)-\beta_c\le Cn^{-1-\eps}$.
\end{enumerate}
\end{corollary}

So a slab of thickness $n$ becomes ordered when the correlation length of the infinite lattice is of order $n$; see \cref{fig:regimes}(b). This agrees with the prediction of finite-size scaling \cite{FisherBarber}. In particular, if $R(\beta)=(\beta-\beta_c)^{-\nu+o(1)}$ as $\beta\downarrow\beta_c$, then $\beta_c(n)-\beta_c=n^{-1/\nu+o(1)}$. At the critical point of the infinite lattice the slab is disordered, and its correlation length is of order $n$. The convergence $\beta_c(n)\to\beta_c$ is a theorem of Bodineau \cite{BodineauSlab}.

\paragraph{Surface tension}
Let $Z_N^{+}$ be the partition function of the Ising model in $B(N)$ with plus spins on the whole boundary, and $Z_N^{\pm}$ the one with plus spins on the lower half $\{x\in\partial B(N):x_3\le0\}$ and minus spins on the upper half $\{x\in\partial B(N):x_3\ge1\}$ of the boundary. Let $\tau_N(\beta)=-(2N+1)^{-2}\log(Z_N^\pm/Z_N^+)$.

\begin{corollary}[Surface tension]\label{cor:tension}
There are $\beta_0>\beta_c$ and $c,C>0$ such that for $\beta_c<\beta\le\beta_0$ and all $N\ge1$
\begin{equation}\label{eq:tension}
  c\,\Bigl(\frac1{R(\beta)^2}+\frac1N\Bigr)\le\tau_N(\beta)\le C\,\Bigl(\frac1{R(\beta)^2}+\frac1N\Bigr).
\end{equation}
In particular the lower and the upper limit of $\tau_N(\beta)$ as $N\to\infty$ lie between $c\,R(\beta)^{-2}$ and $C\,R(\beta)^{-2}$.
\end{corollary}

The term $1/N$ comes from the boundary of the cube. For $Z_N^\pm$ the two spins at $(x,0)$ and $(x,1)$ are opposite for each of the $8N$ points $x$ on the boundary of the square $\{-N,\dots,N\}^2$, and this alone implies $\tau_N(\beta)\ge16\beta N/(2N+1)^2$; see \cref{sec:tensionproof}. This term is the larger one as long as $N$ is smaller than $R(\beta)^2$. So $\tau_N(\beta)$ is of order $R(\beta)^{-2}$ only if $N$ is at least of order $R(\beta)^2$, and not already if $N$ is of the order of the correlation length.

By \cref{cor:length} one can replace $R(\beta)$ by the correlation length in \eqref{eq:tension}. Suppose that the critical exponents $\hat\beta$, $\gamma'$, $\nu'$ and $\mu$ of the magnetisation, the susceptibility $\sum_xT(x)$, the correlation length and the surface tension for $\beta\downarrow\beta_c$ exist, where the surface tension may be the lower or the upper limit of $\tau_N(\beta)$ as $N\to\infty$. Then \cref{cor:length,cor:tension} imply the relations $\gamma'+2\hat\beta=3\nu'$ and $\mu=2\nu'$. The second one was predicted by Widom \cite{Widom}. Moreover \cref{cor:length} and the bounds for the susceptibility after it imply $1\le\gamma'<2$, $\frac12<\nu'<1$ and $\hat\beta>\frac14$, and the mean-field bound $M(\beta)^2\ge c(\beta-\beta_c)$ \cite{ABF,DCT} implies $\hat\beta\le\frac12$.

\subsection{Relation to other work}
\label{sec:related}

\paragraph{Fixed temperature}
For fixed $\beta>\beta_c$ there is a well developed theory. Pisztora \cite{Pisztora} proved that large boxes contain a unique giant cluster with high probability, if $\beta$ is larger than the limit of the critical points of slabs, and Bodineau \cite{BodineauSlab} identified this limit with $\beta_c$. Duminil-Copin, Goswami and Raoufi \cite{DGR} proved that the truncated correlations decay exponentially. Alexander \cite{Alexander} showed under general conditions that weak mixing implies an estimate with a relative error, which is called ratio weak mixing. \Cref{thm:mainmixing,thm:longpaths} can be regarded as versions of these results that are uniform in $\beta$, if lengths are measured in units of $R(\beta)$. Our proof of the relative error in \cref{thm:mainmixing} does not use \cite{Alexander}. It is based on two copies of the model.

\paragraph{The critical model}
For the critical model in three dimensions there has been much progress recently. In the preprints \cite{HuangCFT,CLMX,GoelThermal} the decay of the two-point function, the probability of an arm and the influence of pinned boxes are estimated, and scaling limits are constructed. Li, Mei and Xia \cite{LiMeiXia} bound the one-arm probabilities of the random-cluster model. They show that, if the exponent $\eta$ of the two-point function exists, then the one-arm exponents for free and for wired boundary conditions exist and are both equal to $(1+\eta)/2$, and the exponent $\delta$ of the critical isotherm exists and is equal to $(5-\eta)/(1+\eta)$. We use ideas from \cite{HuangCFT,CLMX,GoelThermal,LiMeiXia} in the proof of \cref{thm:below}. The inequality of Ding, Song and Sun \cite{DSS} makes it possible to add arbitrary fields and fixed spins in \cref{thm:below}\ref{be:sets}.

\paragraph{Recent work near the critical point}
Several recent preprints concern the near-critical model in three dimensions. They overlap with the present paper, and we describe the relation in some detail.

Goel \cite[Theorem~2.5]{GoelMag} proves estimates of the type of \cref{thm:below} for all $\beta>\beta_c$ close to $\beta_c$, on scales up to a small multiple of a length that is defined by comparing the two-point functions (without truncation) at $\beta$ and at $\beta_c$. This length is the first integer $n$ such that, at some point at distance $n$ from the origin, their difference is at least a fixed small multiple of the average of the critical two-point function over the cube of radius $n$. The estimates are used there to determine the critical exponent of the magnetisation for $\beta\downarrow\beta_c$. By \cite[Theorem~1.2]{GoelQFT} the truncated two-point function decays exponentially on the scale of another length, for all $\beta>\beta_c$ close to $\beta_c$ and with constants that do not depend on $\beta$. This length is defined by the response of the energy: it is the largest integer $r$ such that in the critical model the conditional mean of the (centred) energy of an edge at the origin, given the spins outside a ball of radius $r$, has an $L^2$-norm of at most $(\beta-\beta_c)^{-1}r^{-3}$. It is shown there that this length is comparable with the one in \cite{GoelMag} and with the correlation length, and that the susceptibility is comparable with the square of the magnetisation times the cube of this length. In \cite{GoelScaling} the exponents of the correlation length, the susceptibility and the surface tension for $\beta\downarrow\beta_c$ are determined.

Xu \cite{XuLength} considers the first scale $n=n(\beta)$ at which $(\beta-\beta_c)\mathsf T_n$ reaches a fixed value, where $\mathsf T_n$ is a quantity that is defined in the critical model. By \cite[Theorem~1.1]{XuLength} this scale is comparable with the correlation length for $\beta>\beta_c$ close to $\beta_c$. The next theorem there concerns arbitrary boundary partitions of the random-cluster model: their influence on a cube of side length $Bn(\beta)$ is at most $Ce^{-cB}$ in total variation, if the distance from the boundary is at least $20Bn(\beta)$. This corresponds to \cref{thm:mainmixing}\ref{mi:box}, with $n(\beta)$ in place of $R(\beta)$, with boxes of other proportions, and with the total variation distance in place of the relative error. Estimates for the crossing of blocks of side length $Kn(\beta)$ and for the uniqueness of the crossing cluster, uniformly in the boundary partition, are contained in \cite{XuBlock,XuWeak}; they say that the probability of failure can be made arbitrarily small. In \cref{thm:longpaths} we give an exponential rate. The order of the surface tension is determined in \cite[Theorem~9.1]{XuWeak}. The theorems of these papers are stated under the assumption that the results of several other preprints, in particular of Goel, are correct.

So \cref{thm:longpaths}\ref{ml:cross}--\ref{ml:T}, \cref{cor:length}\ref{le:length} and~\ref{le:chi}, and the last statement of \cref{cor:tension} have counterparts in these preprints, where the unit of length is defined in a different way.

For slabs Demin \cite{Demin} proves that $\beta_c(n)-\beta_c$ is at most of order $n^{-1/6192}$, and that the correlation length and the length on which the random-cluster model mixes are bounded by powers of $(\beta-\beta_c)^{-1}$. The bound $\beta_c(n)-\beta_c\le Cn^{-1/2}$ is proved in \cite{XuSlabs} for a large class of ferromagnetic interactions. In \cite{XuFilms} there are sufficient conditions for upper and lower bounds of the order that is predicted by finite-size scaling.

\paragraph{What is different here}
We do not use the results of these preprints. Apart from published results our proofs are complete. The main results of this kind are listed in the next paragraph; other standard facts are quoted where they are used. We do not use the existence of a scaling limit; limits along subsequences are sufficient. The estimates in our theorems are expressed in terms of the two-point function at the same temperature. There are also the following differences between the statements. The estimate in \cref{thm:mainmixing} has a relative error, and there is also a version for boxes with a thin margin. This is important for interfaces, because there one has to condition on events whose probabilities are exponentially small. \Cref{thm:thin} concerns arbitrary graphs in thin neighbourhoods of coordinate planes. We do not know of an earlier result of this kind, and the location of the critical point of a slab on the scale of the correlation length (\cref{cor:slabs}\ref{sl:crit}) also seems to be new.

\paragraph{Results that we build on}
Our main tools are the classical correlation inequalities of Griffiths, Kelly and Sherman, of Fortuin, Kasteleyn and Ginibre, and of Griffiths, Hurst and Sherman, the inequality of Ding, Song and Sun \cite{DSS}, the random current representation \cite{GHS,AizenmanPhi4}, and the standard properties of the random-cluster model \cite{GrimmettRC}. We also use four theorems about the infinite lattice: the magnetisation vanishes at the critical point \cite{ADCS}; truncated correlations decay exponentially for every $\beta>\beta_c$ \cite{DGR}; every translation-invariant Gibbs state is a mixture of the plus state and the minus state \cite{Raoufi}; and the infinite cluster of the random-cluster model is unique \cite{BurtonKeane}. These four theorems are qualitative. In \cref{cor:length} we also use the mean-field bound for the magnetisation \cite{ABF,DCT}. For the quantitative estimates on the scale $R(\beta)$ we use ideas from \cite{AD,LiMeiXia,CLMX,HuangCFT,GoelThermal,GoelMag,GoelScaling,GoelQFT}. Most of these papers are recent preprints. We do not rely on their statements. The places where their ideas enter are indicated in the text, and we include complete proofs, because we need the estimates in a form that is uniform in $\beta$ and in the geometry of the domain.

\paragraph{The companion paper}
In \cite{Roughening} the estimates are applied to the Ising model in the cube $B(N)$ with the boundary conditions of \cref{cor:tension}. It is shown that the height of the interface above the centre of the cube has a variance of order $\log N$ if $\beta$ is larger than $\beta_c$, but close to it. There one has to condition on spins near the interface. This is the reason why \cref{thm:below}\ref{be:sets}, \cref{thm:mainmixing} and \cref{thm:thin} are formulated for arbitrary configurations, for relative errors and for general graphs. Some of our statements are a little more general than necessary for the theorems above, because they are needed in this form in \cite{Roughening}.

\paragraph{Organisation}
\Cref{sec:ideas} explains the ideas of the proof; a flow chart is given in \cref{fig:structure}. \Cref{sec:tools} contains the notation and the general tools. The sections after it are divided into two groups. \Crefrange{sec:twopoint}{sec:capacity} concern the Ising model on the whole lattice and local estimates: the two-point function (\cref{sec:twopoint}), the probability of a long arm, separated sets, thin graphs and a strict lower bound for the exponent of the two-point function (\cref{sec:onearm}), and the decay of the truncated correlations beyond the scale $R$ (\crefrange{sec:propagation}{sec:capacity}). \Cref{sec:freebox,sec:mixing} concern the random-cluster model in finite boxes with arbitrary boundary conditions. In \cref{sec:proofs} we put the results together and deduce the corollaries.

%% file: sections/02-ideas.tex
\section{Ideas of the proof}
\label{sec:ideas}

In this section we explain the main steps of the proof without technical details. The later sections do not depend on it. References show where the precise statements can be found.

\paragraph{The average spin in a box}
Let $S_s=\abs{B(s)}^{-1}\sum_{x\in B(s)}\sigma_x$ be the average spin in a box of radius $s$. In the plus state its mean is $M$ for every $s$. The two-point function $G(x)$ does not increase if one of the numbers $\abs{x_i}$ is increased (\cref{lem:monotone}). It follows easily that
\begin{equation}\label{eq:ideasecond}
  \pip(S_s^2)=\frac1{\abs{B(s)}^2}\sum_{x,y\in B(s)}G(x-y)\asymp a_s .
\end{equation}
So there are two extreme cases; see \cref{fig:signal}. If $a_s$ is much larger than $M^2$, then $\abs{S_s}$ is much larger than $M$ with a probability that is bounded from below, because $\pip(S_s^4)\le3\,\pip(S_s^2)^2$ by \eqref{eq:fourpoint} and \ref{O-raoufi}. In the minus state the mean of $S_s$ is $-M$, and the laws of $S_s$ in the two phases are almost the same; by \cref{prop:separated}\ref{sep:one} this is even true for the laws of all spins in the box. So an observer who sees only this box can hardly find out to which phase it belongs. If, on the other hand, the variance of $S_s$ is small compared with $M^2$, then the sign of $S_s$ shows the phase with high probability. In the language of statistics, the mean is a signal and the fluctuations are the noise. Since $T$ is summable, the second case occurs if $s$ is large. The length $R$ is the first scale at which the signal is not hidden in the noise any more.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-signal}
\caption{The law of the average spin $S_s$ in a box of radius $s$, in the plus state (blue) and in the minus state (orange); a sketch. The unit on the horizontal axis is $M$, and the vertical scales are different. \textup{(a)} For $s\ll R$ the root mean square of $S_s$ is of order $\sqrt{a_s}\gg M$, and the two laws can hardly be distinguished. \textup{(b)} For $s$ of order $R$ signal and noise are comparable. \textup{(c)} For $s\gg R$ the sign of the average spin shows the phase with high probability.}
\label{fig:signal}
\end{figure}

\paragraph{What has to be shown}
The definition of $R$ concerns only an average of the two-point function. We have to show two things.

First, up to the scale $R$ the whole model behaves like a critical one, and not only this average. This is the content of \cref{thm:below}.

Secondly, the critical regime does not continue beyond $R$ in a hidden form. For $s\ge R$ we have $a_s\asymp M^2$. But this does not say how fast the truncated function $T(x)=G(x)-M^2$ decreases beyond the distance $R$. The infrared bound only gives
\begin{equation}\label{eq:ideainfrared}
  T(x)\le CM^2\,\frac R{\abs x}\qquad(\abs x\ge R),
\end{equation}
see \eqref{eq:Tinfrared}. So it is conceivable that $T$ decays like a power over a long range of scales, and that the exponential decay, which is known for every fixed $\beta>\beta_c$, begins much later. Then there would be a second length, much larger than $R$. To exclude this is the main task of the paper. \Cref{tab:regimes} shows what we obtain at the end.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.345\textwidth}>{\raggedright\arraybackslash}p{0.335\textwidth}@{}}
\toprule
 & scales $s\le R$ & scales $s=LR$ with $L\ge1$\\
\midrule
average $a_s$ of the two-point function & decreases like a power with an exponent in $(1,\frac32)$ & of order $M^2$\\ \addlinespace[0.7ex]
truncated function $T(x)$ & of the same order as $G(x)$ for $1\le\abs x\le\kappa R$, with a small constant $\kappa$ & at most $CM^2e^{-cL}$ for $\abs x=LR$\\ \addlinespace[0.7ex]
arm from $0$ to $\partial B(s)$ in the wired box $B(s)$ & probability of order $\sqrt{a_s}$ & probability of order $M$\\ \addlinespace[0.7ex]
two regions at a distance of order $s$ & Ising model on a finite subset of $\Z^3$: joint law of the spins comparable with the product law, for all configurations and fields & random-cluster model $\phi$ on $\Z^3$: joint law of the edges equal to the product law up to a factor $1+O(e^{-cL})$\\ \addlinespace[0.7ex]
crossings of a shell of size $s$ in a larger box with arbitrary boundary conditions & the probability that there is no crossing is bounded from below, and the number of crossing clusters has an exponential tail & there is a crossing, and any two crossings are joined in the larger box, except with probability $Ce^{-cL}$\\ \addlinespace[0.7ex]
Ising model on a slab of this thickness & disordered, if the thickness is at most $cR$ & ordered, if $L$ is larger than a constant\\
\bottomrule
\end{tabular}
\caption{The two regimes. The first entry is meant in the sense of \eqref{eq:powers}. For the second line see \eqref{eq:Tlower} and \cref{thm:longpaths}\ref{ml:T}. In the fourth line the diameter of one of the two regions is at most of order $s$, and on the right side this region lies in a box whose distance from the other region is of order $s$; see \cref{thm:below}\ref{be:sets}, \cref{thm:mainmixing}\ref{mi:box} and the text after \cref{thm:mainmixing}. For regions that are much larger than their distance the logarithm of the factor on the right side is bounded by the expression in \cref{thm:mainmixing}\ref{mi:thin}. In the fifth line the inner radius of the shell, its thickness and its distance from the boundary of the box are of order $s$; one may think of the shell between $\partial B(s)$ and $\partial B(2s)$ in the box $B(3s)$. Crossings are open paths, and connections through the boundary condition do not count; see \cref{lem:countcrossings,thm:longpaths}. For the last line see \cref{thm:thin,cor:slabs}.}
\label{tab:regimes}
\end{table}

\subsection{Up to the scale \texorpdfstring{$R$}{R}}
\label{sec:ideasexponents}

\paragraph{Clusters of currents}
The main tool for the model without magnetic field is the random current representation (\cref{sec:currents}). Two independent currents, the first one with two sources $a$ and $b$ and the second one without sources, define a random graph on the lattice. A current assigns a nonnegative integer to every edge, its sources are the vertices at which the sum of these integers over the incident edges is odd, and the graph consists of the edges on which the sum of the two currents is positive. For the moment the other details are not important. What matters is the following. The correlation $G(a,b)=G(b-a)$ is the total mass of a measure on such graphs, for which $a$ and $b$ always belong to the same cluster $\cC$, and for which
\begin{equation}\label{eq:ideavisit}
  \text{the mass of }\{x\in\cC\}\ \text{ is }\ G(a,x)\,G(x,b)\qquad\text{for every point }x .
\end{equation}
This is made precise in \eqref{eq:visit1} for finite graphs, for example for large boxes, whose two-point functions converge to $G$. Let $1\le s\le R$, and let $a,b$ and $x$ be points whose mutual distances are of order $s$. We divide by the total mass and see that $x$ belongs to $\cC$ with a probability of order $a_s$. So the expected number of points of $\cC$ in a box of radius $s$ around $a$ is of order $s^3a_s$. (A lower bound of this order that holds with high probability needs a further argument. We prove such a bound for the number of points in an annulus, if the two sources are not fixed, but averaged in a suitable way; see \cref{lem:volume}.) If $a_s$ decreases like $s^{-\theta}$, we can think of $3-\theta$ as the dimension of the cluster. For two independent clusters of this kind, whose four sources have mutual distances of order $s$, the expected number of common points in this box is of order $s^3a_s^2$, that is $s^{3-2\theta}$. So the exponent $\frac32$ is a borderline. For $\theta<\frac32$ two clusters may meet on every scale, for $\theta>\frac32$ they typically miss each other. Here we only count the points in a box of radius $s$. If the clusters are defined in the box $B(n)$ with free boundary conditions, the expected number of all common points tends to infinity as $n\to\infty$, because the two-point functions converge to $G\ge M^2$.

\paragraph{The upper bound for the exponent}
Let $a,b,c,d$ be four points. Consider two currents, one with the sources $a,b$ and one with the sources $c,d$, and the event that all four points lie in the same cluster of their sum. By \eqref{eq:fourpoint} the value of the four-point function for a Gaussian field with the covariance $G$ exceeds the true value by twice the mass of this event. This mass is at most the mass of the event that two independent clusters as in \eqref{eq:ideavisit}, one with the sources $a,b$ and one with the sources $c,d$, have a common point; this follows from \eqref{eq:lossJ} and \cref{lem:inducedZ}, see the text after \eqref{eq:avoid}. So the four-point function is almost Gaussian if two clusters rarely meet. In general the two masses are different, because in the second event each of the two clusters is built from two currents.

Now suppose that the sum $\sum_{\abs x\le s}G(x)^2$ is much larger than $s^3a_s^2$ on a sequence of scales $s$ that are small compared with $R$, and let the mutual distances of the four points be of order $s$. If a given point $x$ belongs to both clusters, then every point $y$ with $\abs{y-x}\le s$ belongs to each of them with a conditional probability of at least $c\,G(x,y)$. This follows from \eqref{eq:visit2}: by \eqref{eq:lossJ} the integral there is at most $G(x,y)$ times each of the two products in the bracket, and $G(a',y)\ge c\,G(a',x)$ for the source $a'$ that is farther away from $x$. Since the two clusters are independent, the expected number of further common points in the neighbourhood of $x$ is at least of the order of this sum. So one expects that the number of common points of two clusters that meet is much larger than $s^3a_s^2$. On the other hand, for every fixed $L$ the expected number of common points in a box of radius $Ls$ around the sources is only of order $s^3a_s^2$, and if $L$ is large, the clusters leave this box only with a small probability (compare \cref{cor:qJ}). So two clusters should meet only with a very small probability; see \cref{fig:meeting}(a). In \cref{lem:gaussian} we show that on average over the four points the mass in \eqref{eq:fourpoint} is indeed very small compared with the total mass. Hence the field is almost Gaussian on these scales. But the interaction of the spins is local. So the covariance of the limiting Gaussian field has a local inverse, and it must be a multiple of the Newtonian potential $1/\norm x_2$. For this function $s^3a_s^2$ is proportional to $s$. So if the quotient of the sum and of $s^3a_s^2$ is large at the scale $s$, then it is even larger at the scale $s/2$, and by iteration it is large at the scale one. But there it is bounded, which is a contradiction. It follows that
\begin{equation}\label{eq:ideabubble}
  \sum_{\abs x\le s}G(x)^2\le C\,s^3a_s^2
\end{equation}
with a constant that depends neither on $s$ nor on $\beta$ (\cref{prop:twopoint}). If $a_s$ decreased like $s^{-3/2}$ or faster, then all scales would contribute equally to the sum, or mainly the smallest ones. So \eqref{eq:ideabubble} implies that the exponent is smaller than $\frac32$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-meeting}
\caption{Two independent clusters as in \eqref{eq:ideavisit}, whose sources have mutual distances of order $s$; a sketch. \textup{(a)} If the sum $\sum_{\abs x\le s}G(x)^2$ is much larger than $s^3a_s^2$, one expects that the number of common points of two clusters that meet is much larger than $s^3a_s^2$ (small picture). Since for every fixed $L$ the expected number of common points in a box of radius $Ls$ around the sources is only of order $s^3a_s^2$, the clusters should typically miss each other, and then the field is almost Gaussian. \textup{(b)} If \eqref{eq:ideabubble} holds, two clusters meet with a probability that is bounded from below. By \cref{lem:fourcurrents} the mass in \eqref{eq:fourpoint}, for which two currents have to join all four sources, is on average of the same order, although it is smaller in general. So the field is not Gaussian, and it follows that the exponent is larger than one.}
\label{fig:meeting}
\end{figure}

\paragraph{The lower bound for the exponent}
By reflection positivity $a_s/a_t\ge ct/s$ for $s\le t\le R$. Suppose that the exponent one is attained on a sequence of scales. Then the limit of the two-point function is again the Newtonian potential, which is a harmonic function outside the origin. By reflection positivity the limit of the four-point function is harmonic in each of its arguments, too, as long as the four points are different. This forces the limit to be Gaussian. On the other hand, let the mutual distances of the four points be of the same order. Then \eqref{eq:ideabubble} and a second-moment argument show that two independent clusters as in \eqref{eq:ideavisit} meet with a probability that is bounded from below; see \cref{fig:meeting}(b). This alone is not sufficient, because the mass in \eqref{eq:fourpoint}, in which only two currents occur, may be smaller. But \cref{lem:fourcurrents} gives a lower bound of the same order for the average of this mass over the four points. So the limit is not Gaussian, a contradiction. Hence the exponent is larger than one (\cref{prop:strict}).

Arguments of this kind were found for the critical model in \cite{GoelThermal,CLMX,HuangCFT}. Here $\beta>\beta_c$, and the constants must not depend on $\beta$. So we consider sequences of temperatures and scales.

\paragraph{One arm}
By the coupling of the spins and the edges, the probability in \cref{thm:below}\ref{be:arm} is the mean $m_s^+$ of $\sigma_0$ if all spins on $\partial B(s)$ are plus. The lower bound is easy. If two points at distance $2s+1$ are joined, then each of them has an arm of length $s$, and the two arms lie in disjoint boxes; so $ca_s\le(m^+_s)^2$.

For the upper bound let $m=m^+_{5L}$, and suppose that $m$ is much larger than $\sqrt{a_L}$. We may assume that $m_L^+$ is at most a constant multiple of $m$; otherwise the quotient of $m_s^+$ and $\sqrt{a_s}$ is smaller for $s=5L$ than for $s=L$, and we can use the bound for $L$. Let $s<L$ be the scale with $a_s\approx m^2$. If all spins on $\partial B(4L)$ are plus, then the average spin in $B(L)$ is at least of order $m$ with high probability. Without this condition such an event is very unlikely. We divide $B(L)$ into about $(L/s)^3$ boxes of radius $s$. In each of them the average spin is typically of order $\sqrt{a_s}\approx m$, and the event says that these numbers hardly cancel each other. Its probability is at most $\exp(-c(L/s)^3)$ (\cref{lem:deviation}). On the other hand, an entropy inequality shows that the condition can increase the probability of an event in $B(L)$ at most by the factor $\exp(C(L/s)^2)$: one pays a constant for every piece of diameter $s$ of a surface between $B(L)$ and $\partial B(4L)$ (\cref{lem:entropy,lem:twoshells}). So volume competes with surface, and $L/s$ is bounded. Then $m^2\approx a_s$ is at most of order $a_L$, a contradiction.

\paragraph{Arbitrary configurations}
Let $P$ and $Q$ be two separated sets. We want to compare the joint law of the spins in $P$ and $Q$ with the product of the marginal laws, for all configurations and in the presence of arbitrary fields. Two inequalities reduce this to a question about the model without field. By the lattice condition of Fortuin, Kasteleyn and Ginibre the logarithm of the quotient in \eqref{eq:separatedintro} is bounded, in absolute value, by the logarithm of the cross ratio of the four probabilities with constant configurations on $P$ and on $Q$; see \eqref{eq:effcoupling} and \eqref{eq:Gammabound}. The quotient itself need not be extremal for constant configurations. In the cross ratio we can identify $P$ and $Q$ to one vertex each, and there is only one number left, the \emph{effective coupling} of these two vertices; the logarithm of the cross ratio is four times this number. By the inequality of Ding, Song and Sun \cite{DSS} the effective coupling is not larger than in the model without field. Now we divide $P$ into a bounded number of pieces whose diameters are small compared with the distance of $P$ and $Q$, and we apply the two inequalities to one piece after the other; the spins in the previous pieces are then fixed, and they act like an additional field. By the monotonicity of the correlations we may pass to the whole lattice and replace the piece by a box that contains it, and $Q$ by the exterior of a much larger box with the same centre. For these two sets the correlation can be bounded with the help of the one-arm estimate (\cref{prop:separated}).

\paragraph{Thin graphs}
The simplest example of a thin graph is a horizontal layer $V$ with thickness $w\ll R$. Let $P$ and $Q$ be two parts of $V$ whose diameter and distance are of order $Kw$ with a large constant $K$. We place $m$ disjoint translates of $V$ on top of each other, without edges between them, as in \cref{fig:translates}; here $m$ can be chosen of order $K$, because the whole stack should have a height of order $Kw$. Now identify the $m$ copies of $P$ to one vertex and the $m$ copies of $Q$ to another one. Given the spins of these two vertices, the spins in different translates are independent. So the effective couplings add up:
\begin{equation}\label{eq:ideatranslates}
  m\cdot(\text{effective coupling of }P\text{ and }Q\text{ in }V)=\text{effective coupling in the stack}\le C .
\end{equation}
The last inequality follows from \cref{thm:below}\ref{be:sets}, because the union of the copies of $P$ and the union of the copies of $Q$ are two separated sets in the lattice. Hence the effective coupling in $V$ is at most $C/m$, which is small if $K$ is large. A small correlation at the distance $Kw$ implies exponential decay on this scale, by a standard iteration.

The same argument works for a bounded number of parallel layers. But a general thin graph need not have disjoint translates at a small distance: if $V=B(l)\cap(\{x_1=0\}\cup\{x_2=0\})$ is the union of two perpendicular plates, then the point $(0,v_2,0)$ belongs to $V$ and to $V+v$ for every $v\in\Z^3$ with $\abs v\le l$. In the general case we first delete, inside an annulus, all points that are far from the places where planes of different directions meet. Near such a point the graph looks like a union of parallel layers, and so the deletion changes the correlation across the annulus only a little. Every remaining point of the annulus is close to two planes of different directions. Since two pairs of coordinate directions in three dimensions have a direction in common, suitable translates of this part in the direction $(1,1,1)$ are disjoint; see \cref{sec:thin}.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-translates}
\caption{Correlations in a thin layer (vertical sections). \textup{(a)} A layer $V$ of thickness $w$ with two sets $P$ and $Q$. \textup{(b)} A stack of $m$ disjoint translates of $V$ in the lattice. The copies of $P$ are identified to one vertex, and the copies of $Q$ to another one. By \cref{thm:below}\textup{(iii)} the influence of these two vertices on each other is bounded. Each of the $m$ translates contributes the same amount, so the contribution of a single one is at most $C/m$.}
\label{fig:translates}
\end{figure}

\subsection{Beyond the scale \texorpdfstring{$R$}{R}}
\label{sec:ideasdecay}

\paragraph{Tests}
In the plus phase the truncated correlation of two vertices $a$ and $b$ can be estimated by clusters of a \emph{single} current with sources $a$ and $b$. The estimate holds for finite graphs with a nonnegative field. We apply it to a large box with plus boundary conditions, which act like a field at the boundary; the plus phase is the limit of such models. The current is defined on the box without the field. Let $\cC$ be the cluster that contains $a$ and $b$, and let $\cW_{ab}$ be the corresponding measure; its total mass is the correlation of $a$ and $b$ without field. We may choose for every possible cluster $\cC$ a function $\lambda_\cC\ge0$ which is supported in $\cC$. Then by \cref{prop:clustertest}
\begin{equation}\label{eq:ideatests}
  \Cov(\sigma_a,\sigma_b)\le\int\Bigl\langle\exp\Bigl(-\sum_z\lambda_\cC(z)\sigma_z\Bigr)\Bigr\rangle\,d\cW_{ab}(\cC),
\end{equation}
where the covariance and the expectation on the right side refer to the plus boundary conditions, and the expectation is taken for a fixed $\cC$. For $\lambda_\cC=0$ this is the well-known fact that the covariance is at most the correlation without field. If $\lambda_\cC\ne0$, the exponent has a negative mean. We want to choose $\lambda_\cC$ such that the integrand is very small. For this we need a bound for an exponential moment. It is not enough that the sum $\sum_z\lambda_\cC(z)\sigma_z$ has a large mean and is positive with a high probability, because the rare configurations for which the sum is negative can have a large weight.

For this purpose we look for many places $x_1,\dots,x_n$ on the way from $a$ to $b$, whose mutual distances are at least of order $R$, and we test at each of them whether we are in the plus phase; see \cref{fig:places}(a). The test uses a probability $\gamma_i$ on the part of $\cC$ near $x_i$. Let
\begin{equation}\label{eq:ideaX}
  X=\sum_{i=1}^n\frac1M\sum_z\gamma_i(z)\,\sigma_z .
\end{equation}
Every term of the sum over $i$ has the mean one in the plus phase, so $\pip(X)=n$. For $\lambda_\cC=\frac uM\sum_i\gamma_i$ with a number $u>0$ the integrand in \eqref{eq:ideatests} is the expectation of $e^{-uX}$ in the large box with plus boundary conditions. Since $e^{-uX}$ is a decreasing function of the spins, this expectation is at most $\pip(e^{-uX})$ by the inequality of Fortuin, Kasteleyn and Ginibre. If the terms were independent of each other under $\pip$ and had uniformly bounded exponential moments, then $\pip(e^{-uX})$ would be at most $e^{-cn}$ for a suitable constant $u$. \Cref{prop:sparsetests} gives almost the same bound in our situation: there is a constant $u_*>0$ with $\log\pip(e^{-uX})\le-\frac34un$ for $0\le u\le u_*/\log^5(2+n)$. Here it is assumed that every cube of side length $tR$, $t\ge1$, contains at most $Ct$ of the places, and that the energies of the $\gamma_i$, which are defined below, are at most $CM^2$. So for the largest admissible $u$ the integrand in \eqref{eq:ideatests} is at most $\exp(-cn/\log^5(2+n))$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-places}
\caption{Tests on the cluster of a current. \textup{(a)} The cluster $\cC$ of a current with two distant sources $a$ and $b$. In the boxes we test with the spins on $\cC$ whether we are in the plus phase. \textup{(b)} A piece of a cluster that is thick enough for a test: a probability $\gamma$ on its points can have an energy of order $M^2$. \textup{(c)} A straight line is too thin. The spins at neighbouring points are strongly correlated, and the noise is much larger than the signal.}
\label{fig:places}
\end{figure}

\paragraph{Thick clusters}
In the plus phase the variance of a single test is $M^{-2}G(\gamma_i,\gamma_i)-1$, where $G(\gamma,\gamma)=\sum_{z,z'}\gamma(z)\gamma(z')G(z-z')$ is called the \emph{energy} of $\gamma$. So the test is useful only if the energy is at most a multiple of $M^2$. For the uniform distribution on a box of radius $cR$ this is the case. For the uniform distribution on a straight line of length $s=cR$ the energy is of order $s^{-1}\sum_{t\le s}a_t$. This is much larger than $M^2$, because $a_t$ decreases with an exponent larger than one (\cref{prop:strict}); see \cref{fig:places}(b) and~(c). So the cluster has to be thick near the places $x_i$. In the language of potential theory, the part of $\cC$ near $x_i$ must have a capacity of order at least $1/M^2$; otherwise $\cC$ is too thin there. The capacity of a set is the inverse of the smallest energy of a probability on it.

Consider first a cluster of two currents as in \eqref{eq:ideavisit}. If it passes through a box of radius $s=cR$, one expects that it has about $s^3a_s$ points there, and that they are well distributed: for every $x$ in the box the sum of $G(x,y)$ over these points $y$ should be at most of order $s^3a_s^2$. In \eqref{eq:volumetest} these two conditions are formulated for the points in an annulus. If they are satisfied, then the energy of the uniform distribution on these points is of order $a_s\asymp M^2$, and so their capacity is at least of order $1/M^2$.

But it is not enough to know this for a typical cluster. If a cluster is too thin on most of its way from $a$ to $b$, then on a path of small cubes there are $k$ separated places near which the cluster is too thin, and $k$ is at least a fixed proportion of the number of these cubes. The path and the places depend on the cluster, and there are up to $C^k$ possibilities for them, with a numerical constant $C$. Therefore we need that the clusters which visit $k$ given separated places, but violate \eqref{eq:volumetest} near at least half of them, have together a mass of at most $e^{-Pk}$. By \cref{prop:visits} this is true for every given constant $P$, if the parameters in \eqref{eq:volumetest} are chosen depending on $P$. To prove it we explore the clusters step by step. After each step the remaining part of the currents lives on a graph from which a complicated set of vertices has been deleted. So we need lower bounds for the volume of clusters in graphs with deleted vertices. Of course they cannot be true for all sets of deleted vertices. We introduce a number, the \emph{loss index}, which measures how much the two-point function in an annulus is changed by the deletion, and show that in a typical exploration it stays bounded near most of the places. This is done in \cref{sec:deletion,sec:capacity}, and it is the most technical part of the paper.

Then we pass to the cluster of a single current. Suppose that it visits $k$ given separated places and has a small capacity near each of them. We add a second current without sources. Given the first cluster, the enlarged cluster is unlikely to satisfy \eqref{eq:volumetest} near any given one of these places. So with conditional probability at least $\frac34$ it violates \eqref{eq:volumetest} near at least half of them, and we can use the bound for two currents (\cref{prop:singlecap}). Hence, apart from a part of the mass that is exponentially small in $\abs{a-b}/R$, the cluster of a single current is thick near many separated places on its way from $a$ to $b$ (\cref{lem:manytests}).

The result is that $T(x)$ decreases almost exponentially in $\abs x/R$, and that the probability that a finite cluster of the random-cluster model meets $B(R)$ and $\partial B(tR)$ decreases almost exponentially in $t$ (\cref{thm:decay}). The logarithms in the exponents are removed at the end, with the help of the mixing property.

\paragraph{Free boundary conditions}
So far we know that the influence of distant spins is small in the plus phase. This does not say anything about a box of side length $LR$ with free boundary conditions. (Here, and in the paragraph about weak mixing below, the number $L$ is large, and $\beta$ is close to $\beta_c$, depending on $L$; see the end of this section. We write $o(1)$ for a quantity that tends to zero as $L\to\infty$.) A priori the free boundary could destroy the order inside the box, as happens for thin graphs. We want to show that the two-point function $g^{\free}(x,y)$ with free boundary conditions is almost $M^2$ for two distant points in the inner part of the box. Since the density of all large clusters together is at most about $M$, it then follows by a second-moment argument that with high probability a single cluster has a density of at least $(1-o(1))M$ in the inner part of the box (\cref{thm:giant}). For wired boundary conditions the corresponding function $g^{\wired}$, in which connections through the boundary are counted, is at least $M^2$. So we have to compare $g^{\free}$ with $g^{\wired}$.

\paragraph{The cost of closing edges}
It is difficult to compare the two functions directly. We compare the probabilities of closing many edges instead. Consider a cube whose side length is of order $LR$. Let $\mathsf p^{\free}$ and $\mathsf p^{\wired}$ be the probabilities that all edges in this cube are closed, for free and for wired boundary conditions at a distance of order $LR$ from the cube. By monotonicity $\mathsf p^{\free}\ge\mathsf p^{\wired}$. We show that for every $\delta>0$
\begin{equation}\label{eq:ideacost}
  0\le\log\mathsf p^{\free}-\log\mathsf p^{\wired}\le C_\delta\,L^{1+\delta} ,
\end{equation}
see \cref{prop:closing}. We regard the negative logarithm of such a probability as the cost of closing the edges. The surface of the cube has an area of order $L^2$ in units of $R^2$, and a bound of this order would be simple. But it is not sufficient for the next step. To get rid of the contribution of the faces of the cube we consider near each face a slab with a thickness of order $L^\delta R$, in which we add a very weak magnetic field. We show that the field is sufficient to produce a magnetisation of almost $M$ in the middle of the slab, and that then the boundary conditions at the top and at the bottom have almost no influence there (\cref{prop:slab}). But the field is so weak that it does not change the probabilities in \eqref{eq:ideacost} very much. What remains are the lateral sides of the slab, and they have an area of order $L^{1+\delta}$. The idea of using a weak magnetic field is taken from the work of Bodineau \cite{BodineauSlab} on fixed temperatures.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-cubes}
\caption{The comparison of free and wired boundary conditions; a horizontal layer, seen from above. In both boxes the edges in the same small cubes (black) are closed. The cubes are placed at random, and their number is much larger than $L^{1+\delta}$. By \eqref{eq:ideacost} the total costs of closing them in the two boxes differ at most by $C_\delta L^{1+\delta}$. So on average over the density of the cubes and over the position it costs almost the same in both boxes to close one more cube (red). Where this is true, and where no other small cube is close, the two-point functions of the two models almost agree.}
\label{fig:cubes}
\end{figure}

\paragraph{One more cube}
Now we close the edges in many small cubes that are placed at random in the large one, as in \cref{fig:cubes}. The small cubes have to lie in one horizontal layer, or in several layers with a large distance from each other, because we want to control the magnetisation outside of the layers. In one layer there are only of order $L^2$ possible positions. We use every position with the same small probability $t$, independently of the others. Let $\Phi$ be the difference in \eqref{eq:ideacost} for the event that the edges in all these small cubes are closed. It does not decrease if further edges are closed, and so it is at most $C_\delta L^{1+\delta}$. The derivative of the mean of $\Phi$ with respect to $t$ is the sum over all positions of the mean increase of $\Phi$ if the cube at this position is closed in addition to the other ones. We integrate over $t$. Since the typical number of cubes is much larger than $L^{1+\delta}$, this increase is small on average over the density $t$ and over the position. So on average the cost of closing one more cube is almost the same for free and for wired boundary conditions. (We could not conclude this for a fixed number of cubes, because the whole difference could be due to the last one.)

If the two costs are almost the same at some position, and if no other small cube is close to it, then the two-point functions of the two models almost agree near this position (\cref{lem:oneclosure}). Moreover the other small cubes then change the magnetisation for wired boundary conditions only a little there (\cref{lem:accessible}), and $g^{\wired}$ is still at least $(1-o(1))M^2$. Both conditions are satisfied for most of the positions, because the difference of the two costs is small on average and the small cubes are sparse. In this way we find places at which $g^{\free}$ is at least $(1-o(1))M^2$, even though the edges in the other small cubes are closed. The closed edges can only decrease $g^{\free}$, and $g^{\free}$ does not decrease if the box becomes larger. So the lower bound is also true without closed edges, for all pairs of points at distance at most $c\,(\log L)^{6/5}R$ in the inner part of a larger box (\cref{prop:freelocal}). An inequality for the quotient of two magnetisations extends it to larger distances; here the costs have to be summed along a path of cubes (\cref{sec:ratio}).

\paragraph{Weak mixing}
Now consider two boxes, one with free and one with wired boundary conditions. By \cref{thm:giant} each of them contains with high probability a giant cluster whose density in the inner part of the box is at least $(1-o(1))M$. With tests as above we show the following: given that the giant cluster of the free box has the sign plus, the joint law of the spins and the edges in the inner part of this box is almost the same as for plus boundary conditions. The sign of the giant cluster is independent of the edges. So the laws of the edges in the inner parts of the two boxes are close to each other in total variation (\cref{prop:weakmixing}). The distance tends to zero as $L\to\infty$, but we do not obtain an exponential rate in this way. Moreover, this says nothing about events whose probability is smaller than the error.

\paragraph{Two copies}
To improve this we consider two independent Ising models $X$ and $Y$ in the box $D=B(6LR)$, where $X$ has plus and $Y$ has free boundary conditions. Let $U=\frac12(X+Y)$ and $V=\frac12(X-Y)$. At every vertex exactly one of the two numbers is different from zero: $U$ where the two configurations agree, and $V$ where they are opposite. Given the set $\{U\ne0\}$, the signs of $U$ and of $V$ are two independent Ising models, and there is no field inside the box (\cref{lem:halfsums}). Each of them has its own random-cluster representation. We call the clusters the $U$-clusters and the $V$-clusters. The clusters that do not touch the boundary have independent fair signs.

Let $Q=B(2LR)$ be the inner box. Suppose that no $V$-cluster joins $Q$ to $\partial D$. Then we can change the signs of all $V$-clusters that meet $Q$, and this does not change the law of $(X,Y)$. Since $X=U+V$ and $Y=U-V$, the effect is that $X$ and $Y$ are exchanged in $Q$; see \cref{fig:exchange}. If no $U$-cluster joins $Q$ to $\partial D$, we change the signs of all $U$-clusters that meet $Q$. Then $X$ is replaced by $-Y$ and $Y$ by $-X$ in $Q$. For the law of the edges the global sign does not matter. So in both cases the two boundary conditions contribute equally to the probability of a nonempty event $\cF$ that depends only on the edges in $E(Q)$. What remains is the event $\cD$ that there is a crossing $U$-cluster and also a crossing $V$-cluster, and we get
\begin{equation}\label{eq:ideatwocopies}
  \abs{\phi_D^{\wired}(\cF)-\phi_D^{\free}(\cF)}\le\PP(\cD\mid\cF_X)\,\phi_D^{\wired}(\cF)+\PP(\cD\mid\cF_Y)\,\phi_D^{\free}(\cF),
\end{equation}
where $\cF_X$ and $\cF_Y$ denote the event $\cF$ for the first and for the second copy. It is important that $\cD$ has a small \emph{conditional} probability given $\cF_X$ or $\cF_Y$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-exchange}
\caption{Two independent copies $X$ and $Y$ with plus and with free boundary conditions. \textup{(a)} The clusters on which $X$ and $Y$ agree ($U$, grey) and on which they are opposite ($V$, green). In this example no $V$-cluster that meets $Q$ reaches the boundary. \textup{(b)} The signs of these $V$-clusters are changed. As a result the configurations of $X$ and $Y$ in $Q$ are exchanged, while nothing changes at the boundary. The law of the pair $(X,Y)$ remains the same.}
\label{fig:exchange}
\end{figure}

\paragraph{Propagation}
In the shell between $Q$ and $\partial D$ we consider boxes of side length $KR$ with a large constant $K$. By the weak form of mixing, such a box is typically \emph{regular}: each of the two copies contains one dominating cluster near this box, and the signs of the two dominating clusters determine whether a long $U$-path or a long $V$-path can pass through the box. If the signs agree, only a $U$-path can pass, and if they are opposite, only a $V$-path. Two neighbouring regular boxes have the same dominating clusters. So the relation of the two signs propagates along connected sets of regular boxes. Hence, if $\cD$ occurs, the shell contains a connected set of irregular boxes whose diameter is at least of order $LR$, and this has probability at most $Ce^{-cL}$. Here we use that the probability of an irregular box is small uniformly in the states of the edges outside a box that is larger by a constant factor. For this reason the estimate remains true if we condition on $\cF_X$ or on $\cF_Y$. This proves \cref{thm:mainmixing}\ref{mi:box} for free and wired boundary conditions.

For a general partition $\xi$ the density of the law of the edges in $E(Q)$ with respect to their law for free boundary conditions is a nondecreasing function of the configuration (\cref{lem:densitymonotone}); so it is smallest if all edges in $E(Q)$ are closed, and largest if all of them are open. For these two events we can compare $\xi$ with the free and the wired boundary conditions by monotonicity, and a bound for the density gives the relative error for all events (\cref{sec:twocopies}). For part \ref{mi:thin} of the theorem we pin a surface around $Q$ piece by piece and use part \ref{mi:box} for every piece (\cref{sec:expdecayproof}).

\paragraph{Structure of the proof}
\Cref{fig:structure} shows how the main results depend on each other. Each section begins with an overview of its contents, and in most of the sections the main statements follow directly after it. The reader who is mainly interested in the results beyond the scale $R$ can read only the statements at the beginning of \cref{sec:twopoint,sec:onearm} and \cref{prop:strict} at first, and then begin with \cref{sec:propagation}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-structure}
\caption{The structure of the proof. The coloured boxes contain the main results. An arrow means that results of the first box are used in the second one; several arrows that follow from others are omitted. The proofs of the corollaries use \cref{thm:below,thm:longpaths,thm:thin}.}
\label{fig:structure}
\end{figure}

The constants are chosen in the following order. The constants in \cref{sec:twopoint,sec:onearm,sec:influence,sec:cylinder} depend only on the parameters that occur in the statements. In \cref{sec:tests} we fix a number $\varrho_0$, which is small compared with finitely many of them and with two constants of \cref{sec:deletion,sec:capacity}, and measure lengths in units of $r=\floor{\varrho_0R}$. The number $\beta_0$ is decreased finitely many times. In \cref{sec:freebox} and in the first part of \cref{sec:mixing} there is an additional parameter $L$, and the estimates are true for $\beta_c<\beta\le\beta_1(L)$, where $\beta_1(L)$ may tend to $\beta_c$ as $L\to\infty$. Before the last step, in \cref{sec:twocopies}, we fix one large value of this parameter. From there on all estimates are uniform in $\beta\in(\beta_c,\beta_0]$.

%% file: sections/03-tools.tex
\section{Notation and tools}
\label{sec:tools}

This section fixes the notation and collects the general tools of the paper. A part of the notation has already been introduced in \cref{sec:model}; here it is repeated in greater generality. The tools are the correlation
inequalities for the Ising model, the random-cluster representation, random currents, an
inequality that bounds the effect of deleting vertices, and two facts about reflections. Most
of them are standard; \cref{lem:prediction} is derived from the inequality of Ding, Song and Sun
\cite{DSS}. We include the proofs of the facts about currents, because we need them in a slightly
unusual form.

\subsection{Graphs and the Ising model}
\label{sec:geometry}

\paragraph{Geometry}
Points of $\Z^3$ are written $v=(x,z)$ with horizontal position $x\in\Z^2$ and height $z\in\Z$,
or simply $x=(x_1,x_2,x_3)$ if the vertical direction plays no special role. The unit vectors
are $e_1,e_2,e_3$. We write $\abs{\cdot}$ for the maximum norm on $\Z^d$ and $\R^d$, and
$\norm{\cdot}_1,\norm{\cdot}_2$ for the other usual norms. Distances $\dist$ and diameters
$\diam$ are taken in the maximum norm. For $v\in\Z^3$ and a real number $r\ge 0$ let
\[
  B(v,r)=\{w\in\Z^3:\abs{w-v}\le r\},\quad
  \partial B(v,r)=\{w\in\Z^3:\abs{w-v}=\floor{r}\},\quad B(r)=B(0,r).
\]
We call $r$ the radius of the box $B(v,r)$. For $r<0$ we put $B(v,r)=\emptyset$. Two vertices of $\Z^d$ are \emph{neighbours} if
their Euclidean distance is one, and \emph{$\star$-neighbours} if they are different and their
maximum-norm distance is one. Unless another graph is mentioned, connectedness of a set of
vertices refers to the nearest-neighbour graph; a set is \emph{$\star$-connected} if it is
connected with respect to $\star$-neighbours. A \emph{coordinate plane} is a set of the form
$\{x\in\Z^3:x_i=a\}$ with $i\in\{1,2,3\}$ and $a\in\Z$.

\paragraph{Graphs}
All finite graphs $D$ come with couplings $J_e\ge 0$ on their edges $e$. We write $V(D)$ and
$E(D)$ for the sets of vertices and edges. Parallel edges are allowed, and an edge with
coupling zero may be added or removed. If $S$ is a set of vertices, $D-S$ is the graph that
remains when the vertices of $S$ and all edges with an endpoint in $S$ are deleted. We use two
further operations. \emph{Identifying} a set $S$ means to replace it by a single vertex; edges
inside $S$ disappear, and edges with the same endpoints are kept as parallel edges.
\emph{Restricting} $D$ to a set $V'$ of vertices means to delete $V(D)\setminus V'$. For
$V\subseteq\Z^3$ the letter $V$ also denotes the graph with vertex set $V$ whose edges are all
pairs of neighbours in $V$, each with coupling $\beta$. In particular $B(v,r)$ denotes a box and
the corresponding graph.

\begin{definition}[Homogeneous boxes]\label{def:homogeneous}
A finite graph $D$ is \emph{homogeneous in the box} $B(v,r)$, where $r\ge 1$ is an integer, if
$B(v,r)\subseteq V(D)$, and if the edges of $D$ that have at least one endpoint in $B(v,r-1)$
are precisely the nearest-neighbour edges of $\Z^3$ with this property, each of them with
coupling $\beta$. For a real number $r\ge1$ the graph is homogeneous in $B(v,r)$ if it is homogeneous in
$B(v,\floor r)$, and for $0\le r<1$ we only require that $v$ is a vertex of $D$.
\end{definition}

So a homogeneous box looks like a box of the lattice. What happens outside is arbitrary: there
may be other vertices, other couplings, or identifications of vertices outside $B(v,r-1)$. We also
use the definition for subgraphs of periodic lattices. If all periods are larger than $2r+1$, we
identify a box of radius $r$ in the periodic lattice with a box in $\Z^3$.

\paragraph{Constants}
The letters $c,C$ denote positive finite constants, small and large respectively, which may
change from line to line. We write $a\asymp b$ if $ca\le b\le Ca$ for such constants. Unless we
say otherwise, the inverse temperature $\beta$ satisfies $\beta_c<\beta\le\beta_0$, and \emph{constants do
not depend on $\beta$}. Here $\beta_0$ is a number larger than the critical value $\beta_c$ which will
be decreased finitely many times. A constant that is needed
later carries an index. A statement ``for $s$ large'' means for all $s$ larger than such a
constant.

\paragraph{The Ising model}
\label{sec:isingtools}Let $D$ be a finite graph with couplings $J=(J_e)$, and let $h\in\R^{V(D)}$. The Ising model on
$D$ with external field $h$ is the probability measure on $\{-1,1\}^{V(D)}$ with
\begin{equation}\label{eq:gibbs}
  \pi_{D,h}(\sigma)=\frac1{Z_{D}(h)}\,2^{-\abs{V(D)}}
  \exp\Bigl(\sum_{e=\{x,y\}\in E(D)}J_e\sigma_x\sigma_y+\sum_{x\in V(D)}h_x\sigma_x\Bigr).
\end{equation}
The factor $2^{-\abs{V(D)}}$ means that the partition function $Z_D(h)$ is an expectation with
respect to independent fair signs. We write $\av{\cdot}_{D,h}$ for the expectation and
$\Cov_{D,h}$ for the covariance, and we omit $h$ if it is zero. For a set $A$ of vertices let $\sigma_A=\prod_{x\in
A}\sigma_x$ be the product of the spins in $A$, and let $\sr A=(\sigma_x)_{x\in A}$ be the restriction of $\sigma$ to $A$; restrictions of other functions are denoted in the same way. So a conditional probability given $\sr A$ is a conditional probability given all spins in $A$, and not only given their product. In zero field we write
\[
  G_D(x,y)=\av{\sigma_x\sigma_y}_D ,
\]
and $G_D(f,g)=\sum_{x,y}f(x)g(y)G_D(x,y)$ for functions $f,g$ with finite support. In such
formulas a vertex $x$ stands for the function $\indic{\{x\}}$. If $S$ is deleted, we put
$G_{D-S}(x,y)=0$ whenever $x\in S$ or $y\in S$.

\paragraph{Pins and identified vertices}
For a set $P$ of vertices let
\[
  P^+=\{\sigma_x=1\text{ for all }x\in P\},\qquad P^-=\{\sigma_x=-1\text{ for all }x\in P\}.
\]
Conditioning on $P^+$ is called \emph{pinning} $P$ plus. It is the limit of the models in which
the field on $P$ tends to $+\infty$; so inequalities for all fields also hold for pinned
spins. Likewise, identifying a set $P$ has the same effect on the other spins as conditioning on
the event that $\sigma$ is constant on $P$, and it is the limit of models in which the couplings
between the vertices of $P$ tend to $+\infty$. By the symmetry $\sigma\mapsto-\sigma$, if $D$
has no field and $D'$ arises from $D$ by identifying $P$ to one vertex $p$, then
\begin{equation}\label{eq:pinident}
  G_{D'}(p,x)=\av{\sigma_x\mid P^+}_D ,\qquad x\notin P .
\end{equation}
Finally, given the spins in a set $S$ of vertices, the spins outside $S$ form an Ising model on
$D-S$ whose field at $x$ is $h_x+\sum_{e=\{x,y\},y\in S}J_e\sigma_y$. This is the \emph{Markov
property}.

\paragraph{Inequalities}
We shall use the following inequalities. In \ref{I-GKS} and \ref{I-GHS} all fields are
nonnegative, and some of them may be equal to $+\infty$.
\begin{enumerate}[label=(I\arabic*),ref=(I\arabic*),leftmargin=3.2em]
\item\label{I-GKS} \emph{Griffiths \cite{Griffiths,KellySherman}.} If $h\ge 0$, then
  $\av{\sigma_A}_{D,h}\ge 0$, and $\av{\sigma_A}_{D,h}$ is a nondecreasing function of all
  couplings and fields.
\item\label{I-FKG} \emph{FKG \cite{FKG}.} For every real field, $\pi=\pi_{D,h}$ satisfies the
  lattice condition $\pi(\sigma)\pi(\sigma')\le\pi(\sigma\wedge\sigma')\pi(\sigma\vee\sigma')$,
  and the marginal law on every set of vertices satisfies it, too. So increasing functions are
  positively correlated, and $\pi_{D,h}$ is stochastically increasing in $h$.
\item\label{I-GHS} \emph{Griffiths, Hurst and Sherman \cite{GHS}.} If $h\ge 0$, then
  $\Cov_{D,h}(\sigma_x,\sigma_y)$ is a nonincreasing function of $h$.
\item\label{I-DSS} \emph{Ding, Song and Sun \cite[Corollary~1.3]{DSS}.} We have $\Cov_{D,h}(\sigma_x,\sigma_y)\le G_D(x,y)$ for
  every real field $h$.
\end{enumerate}
By \ref{I-GHS} the increments of a mean do not increase if a nonnegative field is added: for $h,h',h''\ge0$
\begin{equation}\label{eq:increment}
\begin{aligned}
  \av{\sigma_x}_{D,h+h'+h''}-\av{\sigma_x}_{D,h+h'}
  &=\int_0^1\sum_yh''_y\Cov_{D,h+h'+th''}(\sigma_x,\sigma_y)\,dt\\
  &\le\int_0^1\sum_yh''_y\Cov_{D,h+th''}(\sigma_x,\sigma_y)\,dt\\
  &=\av{\sigma_x}_{D,h+h''}-\av{\sigma_x}_{D,h} .
\end{aligned}
\end{equation}
In particular $h\mapsto\av{\sigma_x}_{D,h}$ is concave along every line in $[0,\infty)^{V(D)}$ with nonnegative direction.
Since the mean vanishes without field, \eqref{eq:increment} with $h=0$ says that it is subadditive:
\begin{equation}\label{eq:subadd}
  \av{\sigma_x}_{D,h'+h''}\le\av{\sigma_x}_{D,h'}+\av{\sigma_x}_{D,h''}\qquad(h',h''\ge 0).
\end{equation}
Both inequalities remain true if some of the fields $h',h''$ are infinite, by monotone limits.
Also, for $h\ge 0$ and any set $P$, the probability $\pi_{D,h}(P^+)$ is a nondecreasing function
of all couplings and fields. Indeed
$\indic{P^+}=\prod_{x\in P}\frac12(1+\sigma_x)$ is a combination of the functions $\sigma_A$ with
nonnegative coefficients, and we can apply \ref{I-GKS}.

The next lemma concerns the dependence between two events of this kind. For $h\ge 0$ and sets
$U,V$ of vertices put
\begin{equation}\label{eq:interaction}
  I_{D,h}(U,V)=\log\frac{\pi_{D,h}(U^+\cap V^+)}{\pi_{D,h}(U^+)\,\pi_{D,h}(V^+)} .
\end{equation}

\begin{lemma}[Interaction of positive pins]\label{lem:pins}
Let $h\ge 0$; some of the fields may be infinite. Then
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{pins:mon} $0\le I_{D,h}(U,V)\le I_{D,h}(U',V')$ if $U\subseteq U'$ and $V\subseteq V'$;
\item\label{pins:field} $I_{D,h+h'}(U,V)\le I_{D,h}(U,V)$ for $h'\ge 0$; in particular, $I_{D,h}$ does not increase if
  further vertices are pinned plus;
\item\label{pins:sub} $I_{D,h}(U_1\cup U_2,V)\le I_{D,h}(U_1,V)+I_{D,h}(U_2,V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\pi=\pi_{D,h}$. By \ref{I-FKG} the events $U^+$ and $V^+$ are positively correlated, so
$I(U,V)\ge 0$. If $U'=U\cup W$, then
\[
  I(U',V)-I(U,V)=\log\frac{\pi(W^+\mid U^+\cap V^+)}{\pi(W^+\mid U^+)}\ge 0 ,
\]
because $\pi(\,\cdot\mid U^+)$ also satisfies \ref{I-FKG}. This proves \ref{pins:mon}.

For \ref{pins:field} we may assume by continuity that $h$ and $h'$ are finite. As $l\to\infty$,
\[
  \log\frac{Z_D(h+l\indic{U})}{Z_D(h)}-l\abs U\longrightarrow\log\pi_{D,h}(U^+) ,
\]
and the same holds for $V$; moreover $\log Z_D(h+l\indic U+l\indic V)-\log Z_D(h)-l\abs U-l\abs
V\to\log\pi_{D,h}(U^+\cap V^+)$. Hence
\begin{equation}\label{eq:Iintegral}
  I_{D,h}(U,V)=\int_0^\infty\!\!\int_0^\infty\sum_{x\in U,\,y\in V}
  \Cov_{D,h+s\indic U+t\indic V}(\sigma_x,\sigma_y)\,ds\,dt .
\end{equation}
By \ref{I-GHS} the integrand does not increase if $h$ is replaced by $h+h'$.

Finally,
\[
  I(U_1\cup U_2,V)=\log\frac{\pi(V^+\mid U_1^+)}{\pi(V^+)}
   +\log\frac{\pi(V^+\mid U_1^+\cap U_2^+)}{\pi(V^+\mid U_1^+)} .
\]
The first term is $I(U_1,V)$. The second one is the interaction of $U_2$ and $V$ under
$\pi(\,\cdot\mid U_1^+)$, and by \ref{pins:field} it is at most $I(U_2,V)$.
\end{proof}

For a set $A$ of vertices of $D$ let $D[A]$ be the graph $D$ restricted to $A$.

\begin{lemma}[Partition functions of induced graphs]\label{lem:inducedZ}
Let $h\ge0$. The function $A\mapsto Z_{D[A]}(h)$ on the sets of vertices satisfies
\[
  Z_{D[A]}(h)\,Z_{D[B]}(h)\le Z_{D[A\cup B]}(h)\,Z_{D[A\cap B]}(h).
\]
\end{lemma}

\begin{proof}
It suffices to show that $Z_{D[A\cup\{v\}]}(h)/Z_{D[A]}(h)$ is a nondecreasing function of $A\not\ni v$. Multiply the couplings of all edges at $v$ by $s\in[0,1]$. For $s=0$ the quotient is $\cosh h_v$. The derivative of its logarithm with respect to $s$ is the sum of $J_{\{v,y\}}\av{\sigma_v\sigma_y}$ over the neighbours $y\in A$ of $v$, where the expectation refers to the graph $D[A\cup\{v\}]$ with these couplings. By
\ref{I-GKS} it does not decrease if $A$ is enlarged.
\end{proof}

\subsection{The random-cluster model and random currents}
\label{sec:fk}

Let $D$ be a finite graph, and let $p_e=1-e^{-2J_e}$. A configuration $\omega\in\{0,1\}^{E(D)}$
is identified with the set of its \emph{open} edges $\{e:\omega_e=1\}$; the other edges are closed.
Let $\xi$ be a partition of a set of vertices of $D$. The random-cluster model with boundary
condition $\xi$ is
\begin{equation}\label{eq:fk}
  \phi_D^\xi(\omega)\;\propto\;\prod_{e\in E(D)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\;
  2^{k^\xi(\omega)} ,
\end{equation}
where $k^\xi(\omega)$ is the number of connected components of the graph with edge set $\omega$,
including isolated vertices, after the vertices in each class of $\xi$ have been identified. We
say that the vertices in a class of $\xi$ are \emph{wired}. If all classes are singletons, we
write $\phi_D$ or $\phi^{\free}_D$ (free boundary conditions). If $D\subset\Z^3$ is a finite set
of vertices, its \emph{inner boundary} is $\partial D=\{v\in D:v\text{ has a neighbour in
}\Z^3\setminus D\}$, and $\phi_D^{\wired}$ denotes the model in which $\partial D$ is one class (wired
boundary conditions). When we speak of boundary conditions on $D\subset\Z^3$, we mean partitions
of $\partial D$.

A \emph{path} is a sequence of vertices in which successive vertices are joined by an edge of
the graph. An \emph{open path} uses open edges only; a single vertex is an open path of length
zero. We write $U\conn V$ if an open path joins a vertex of $U$ to a vertex of $V$, and
``$U\conn V$ in $W$'' if there is such a path all of whose vertices lie in $W$. It is important
that \emph{wired vertices do not count as joined}: a path cannot jump between two vertices of the
same class of $\xi$. The \emph{cluster} of a vertex is the set of all
vertices that are joined to it by open paths.

We use the following standard facts; see \cite{GrimmettRC}.
\begin{enumerate}[label=(F\arabic*),ref=(F\arabic*),leftmargin=3.2em]
\item\label{F-FKG} Increasing functions of $\omega$ are positively correlated under $\phi_D^\xi$.
\item\label{F-mon} If $\xi'$ is coarser than $\xi$, or if some of the couplings are increased, then
  $\phi_D^\xi$ becomes stochastically larger.
\item\label{F-markov} Given the states of the edges outside a set $E'$ of edges, the edges in
  $E'$ have the law of the random-cluster model on the graph $(V(D),E')$, in which two vertices
  are wired if they are connected by open edges outside $E'$ and by $\xi$. In
  particular, the conditional probability that $e=\{x,y\}$ is open, given all other edges, is
  $p_e$ if $x$ and $y$ are connected in this sense by the other edges, and $p_e/(2-p_e)$ otherwise.
\item\label{F-ES} \emph{Edwards--Sokal coupling \cite{ES}.} Let $\sigma$ have the law $\pi_D$, and given
  $\sigma$ let every edge $e=\{x,y\}$ with $\sigma_x=\sigma_y$ be open with probability $p_e$,
  independently, and let all other edges be closed. Then $\omega$ has the law $\phi_D$.
  Conversely, given $\omega$, the spins are constant on clusters, and the signs of different
  clusters are independent and fair. The same is true for $\phi_D^\xi$ if the classes of $\xi$
  are identified. Hence
  \begin{equation}\label{eq:ES}
    G_D(x,y)=\phi_D(x\conn y),\qquad \av{\sigma_x\mid(\partial D)^+}_D=\phi_D^{\wired}(x\conn\partial D).
  \end{equation}
\end{enumerate}

Let $D$ be a finite graph, $P$ and $Q$ disjoint sets of vertices, and let $\phi_D^{P\cup
Q}$ be the random-cluster model in which all vertices of $P\cup Q$ are wired. Then
\begin{equation}\label{eq:signratio}
  \frac{\pi_D(P^+\mid Q^-)}{\pi_D(P^+\mid Q^+)}=\phi_D^{P\cup Q}(P\nconn Q).
\end{equation}
Indeed $\pi_D(Q^+)=\pi_D(Q^-)$ by symmetry, so the left side is $\pi_D(P^+\cap
Q^-)/\pi_D(P^+\cap Q^+)$. By \ref{F-ES} both probabilities are sums over $\omega$ of
$\prod_ep_e^{\omega_e}(1-p_e)^{1-\omega_e}2^{k'(\omega)}$, where $k'(\omega)$ is the number of
clusters that do not meet $P\cup Q$, up to a common factor; in the numerator only those $\omega$ with
$P\nconn Q$ occur. If $P\cup Q$ is wired, the number of components is $k'(\omega)+1$ for every $\omega$.

\paragraph{Random currents}
\label{sec:currents}Random currents were introduced by Griffiths, Hurst and Sherman \cite{GHS} and developed by
Aizenman \cite{AizenmanPhi4}; see \cite{ADCS,AD} for more recent applications. We need some identities for the cluster
that contains the sources.

Let $D$ be a finite graph with couplings $J_e$ and without field. A \emph{current} is a family
$n=(n_e)_{e\in E(D)}$ of integers $n_e\ge 0$. Its weight is $w(n)=\prod_eJ_e^{n_e}/n_e!$. We
regard $n$ as a multigraph with $n_e$ copies of every edge $e$. The set $\partial n$ of its
\emph{sources} consists of the vertices of odd degree in this multigraph. Let $Z_D(A)=\sum_{\partial
n=A}w(n)$ and $Z_D=Z_D(\emptyset)$. Expanding the exponential in \eqref{eq:gibbs} we obtain
\begin{equation}\label{eq:currentexp}
  \av{\sigma_A}_D=\frac{Z_D(A)}{Z_D},\qquad Z_D=Z_D(h=0).
\end{equation}
If $a_1,\dots,a_k$ are vertices, not necessarily different, we say that $n$ has the sources
$a_1\cdots a_k$ if $\partial n$ is the set of vertices that occur an odd number of times in this
list.

\paragraph{Switching}
Consider several currents at the same time. We call the currents \emph{colours}. Given their sum
$m$, label the $m_e$ copies of every edge. Since
$\prod_i w(n^{(i)})=\prod_e\frac{J_e^{m_e}}{m_e!}\cdot\prod_e\frac{m_e!}{\prod_in^{(i)}_e!}$, a sum
over the currents with given sources and given sum $m$ equals $\prod_eJ_e^{m_e}/m_e!$ times the
number of ways to colour the labelled copies such that the colours have the required sources. All
identities below arise from bijections between such colourings. The basic one is
\emph{switching}. Let $a$ and $b$ be two vertices that are joined in the union of two colours. We choose a
\emph{simple} path $\gamma$ from $a$ to $b$ in this multigraph, that is, a path that visits no vertex twice,
together with the copies of the edges that it uses; if $a=b$, this is the path without edges. The choice follows
a fixed rule which depends only on $a$, $b$ and the union of the two colours with its labels, and not on the colours
themselves. Exchange the two colours on the copies that belong to $\gamma$. Since the union does not change, this is an
involution. At an interior vertex of $\gamma$ exactly two copies are changed, and at an endpoint exactly one, if $a\ne b$.
So the parity of the degree of both colours changes exactly at $a$ and at $b$ if $a\ne b$, and nowhere if $a=b$. When we say
in the following that we switch two colours along a path, we always mean a simple path that is chosen in this way.

For two independent currents let $W_{ab}=W_{ab}^D$ be the measure that gives a pair $(n_1,n_2)$
with sources $ab$ and $\emptyset$ the mass $w(n_1)w(n_2)/Z_D^2$. Its total mass is $G_D(a,b)$.
Let $\cC$ be the connected component of $a$ in the multigraph $n_1+n_2$; it contains $b$. An
isolated vertex is a component. We write
$\int F(\cC)\,dW_{ab}$ for the integral of a function of the vertex set $\cC$. In the same way let
$\cJ_D(a,b,c,d)$ be the total mass of the pairs $(n_1,n_2)$ with sources $ab$ and $cd$ for which
$a,b,c,d$ all lie in the same component of $n_1+n_2$. Let
\[
  d_{\cC}(x,y)=G_D(x,y)-G_{D-\cC}(x,y).
\]
By \ref{I-GKS} we have $0\le d_{\cC}(x,y)\le G_D(x,y)$.

\begin{lemma}[The cluster of the sources]\label{lem:switching}
For all vertices $a,b,x,y$ of $D$
\begin{align}
  W_{ab}(x\in\cC)&=G_D(a,x)\,G_D(x,b), \label{eq:visit1}\\
  2\cJ_D(a,b,x,y)&=G_D(a,b)G_D(x,y)+G_D(a,x)G_D(b,y)+G_D(a,y)G_D(b,x)\notag\\
  &\qquad-\av{\sigma_a\sigma_b\sigma_x\sigma_y}_D, \label{eq:fourpoint}\\
  \int d_{\cC}(x,y)\,dW_{ab}&=\cJ_D(a,b,x,y), \label{eq:lossJ}\\
  W_{ab}(x,y\in\cC)&=G_D(x,y)\bigl[G_D(a,x)G_D(y,b)+G_D(a,y)G_D(x,b)\bigr]-\int d_{\cC}(x,y)^2\,dW_{ab}.
  \label{eq:visit2}
\end{align}
In particular $\cJ_D$ is symmetric in its four arguments, $\cJ_D\ge 0$, and
$\cJ_D(a,b,x,y)\le G_D(a,b)G_D(x,y)$.
\end{lemma}

\begin{proof}
\step{Proof of \eqref{eq:visit1}} On the event $x\in\cC$ there is a path from $b$ to $x$ in $n_1+n_2$.
Switching along such a path turns the sources $ab,\emptyset$ into $ax,bx$. Conversely, if the
sources are $ax$ and $bx$, then $x$ and $b$ are joined automatically, and we can switch back. So the mass is
$G_D(a,x)G_D(b,x)$.

\step{Proof of \eqref{eq:fourpoint}} Consider the pairs with sources $abxy$ and $\emptyset$; their total mass
is $\av{\sigma_a\sigma_b\sigma_x\sigma_y}_D$. Every component of $n_1+n_2$ contains an even
number of the four marks. Fix the labelled sum. If all four marks are in one component,
switching shows that each of the three families of colourings with sources $ab,xy$, or $ax,by$, or
$ay,bx$, has the same number of elements as the one with sources $abxy,\emptyset$. If the marks
are in two components with two marks each, this is true for exactly one of the three families, and the other two are empty. Hence the
sum of the three products of two-point functions equals $\av{\sigma_a\sigma_b\sigma_x\sigma_y}_D$
plus twice the mass for which all four marks are in one component, and this mass is the same for all four choices of the
sources. For the sources $ab,xy$ it is $\cJ_D(a,b,x,y)$.

\step{Proof of \eqref{eq:lossJ}} Consider pairs with sources $ab$ and $xy$. Their mass is
$G_D(a,b)G_D(x,y)$. If $x$ and $y$ do not belong to the component $\cC$ of $a$ and $b$, then no copy of an edge leaves
$\cC$, and outside $\cC$ we see two currents on $D-\cC$ with sources $\emptyset$ and $xy$. For the
measure $W_{ab}$ the second current has no sources. So, given $\cC$ and the currents inside
$\cC$, the two masses differ by the factor $G_{D-\cC}(x,y)$, and
\[
  G_D(a,b)G_D(x,y)-\cJ_D(a,b,x,y)=\int G_{D-\cC}(x,y)\,dW_{ab}.
\]
Since $W_{ab}$ has total mass $G_D(a,b)$, this is \eqref{eq:lossJ}.

\step{Proof of \eqref{eq:visit2}} Let $N$ be the $W_{ab}$-mass of the event that $x$ and $y$ are
in the same component of $n_1+n_2$. Switching along a path from $x$ to $y$ gives the sources
$abxy$ and $xy$, and then $x$ and $y$ are joined automatically. So
$N=G_D(x,y)\av{\sigma_a\sigma_b\sigma_x\sigma_y}_D$. If $x$ and $y$ are in the same component but not in
$\cC$, then, given $\cC$, they are joined by two sourceless currents on $D-\cC$, and by
\eqref{eq:visit1} for $D-\cC$, with both sources at $x$, the conditional probability
is $G_{D-\cC}(x,y)^2$. Hence
\[
  W_{ab}(x,y\in\cC)=G_D(x,y)\av{\sigma_a\sigma_b\sigma_x\sigma_y}_D
  -\int\bigl(G_D(x,y)-d_{\cC}(x,y)\bigr)^2dW_{ab}.
\]
We expand the square and use \eqref{eq:lossJ}. Then \eqref{eq:fourpoint} gives \eqref{eq:visit2}.
\end{proof}

Since the definitions are linear in the sources, we extend $W_{ab}$ and $\cJ_D$ to weights: for
functions $f,g\ge 0$ we write $W_{fg}=\sum_{a,b}f(a)g(b)W_{ab}$, and similarly for $\cJ_D$. For a
function $\lambda\ge 0$ and a set $\cC$ let $\lambda(\cC)=\sum_{x\in\cC}\lambda(x)$. By
\cref{lem:switching}
\begin{equation}\label{eq:moments}
\begin{aligned}
  \int\lambda(\cC)\,dW_{fg}&=\sum_x\lambda(x)G_D(f,x)G_D(x,g),\\
  \int\lambda(\cC)^2\,dW_{fg}&\le 2\sum_{x,y}\lambda(x)\lambda(y)G_D(f,x)G_D(x,y)G_D(y,g).
\end{aligned}
\end{equation}

We also need a formula for two sourceless currents on possibly different graphs. Let $D_1$ and $D_2$ be subgraphs of $D$, let $n_1$ and $n_2$ be independent sourceless currents on $D_1$ and $D_2$, which have the probabilities $w(n_1)/Z_{D_1}$ and $w(n_2)/Z_{D_2}$, and let
$\cC_v$ be the component of $v$ in $n_1+n_2$. Let $C$ be a set of vertices that contains $v$, and suppose that all edges of $D$ with both endpoints in $C$ belong to $D_1$ and to $D_2$. Decomposing the currents into the parts inside and outside $C$ we get
\begin{equation}\label{eq:avoid}
  \PP(\cC_v=C)=w_v(C)\,\frac{Z_{D_1-C}}{Z_{D_1}}\,\frac{Z_{D_2-C}}{Z_{D_2}},
\end{equation}
where $w_v(C)$ is the total weight of the pairs of sourceless currents on the edges inside $C$ whose sum connects
$C$. So $w_v(C)$ does not depend on $D_1$ and $D_2$. Given $\cC_v=C$, the currents outside $C$ are independent sourceless currents on $D_1-C$
and $D_2-C$.

The same decomposition for currents with sources shows how $\cJ_D$ is related to the event that two independent clusters meet. Let $\cC$ and $\cC'$ be the components of the sources for two independent pairs of currents with the measures $W_{ab}$ and $W_{cd}$. For disjoint sets $C$ and $C'$ of vertices we have $Z_{D-C'}/Z_D\le Z_{D-C-C'}/Z_{D-C}$ by \cref{lem:inducedZ}. So for every $C$ the $W_{cd}$-mass of the event $\cC'\cap C=\emptyset$ is at most $G_{D-C}(c,d)$, and by \eqref{eq:lossJ} the mass of the event $\cC\cap\cC'\ne\emptyset$ is at least $\cJ_D(a,b,c,d)$. In general it is larger, because each of the two clusters is built from two currents: if $D$ is a path $a,b,c,d$ whose three edges have the coupling $J>0$, and $t=\tanh J$, then the two masses are $(2t^2-t^4)\,G_D(a,b)G_D(c,d)$ and $t^2\,G_D(a,b)G_D(c,d)$. This comparison is not used in the proofs.

\paragraph{Currents and the random-cluster model}
The support of a sourceless current is stochastically smaller than a random-cluster configuration. This is due to Lupu and Werner \cite{LupuWerner}.

\begin{lemma}\label{lem:lupuwerner}
Let $n$ be a sourceless current on $D$ with probability $w(n)/Z_D$. Independently of $n$ let every edge $e$ be marked with probability $1-e^{-J_e}$, independently of the others. Then the set of all edges $e$ with $n_e>0$ or with a mark has the law $\phi_D$.
\end{lemma}

\begin{proof}
Let $O$ be the set of edges for which $n_e$ is odd. All vertices have even degree in $O$, and the weight of $O$ is $\prod_{e\in O}\sinh J_e\prod_{e\notin O}\cosh J_e$. Given $O$, an edge $e\notin O$ has $n_e=0$ and no mark with probability $e^{-J_e}/\cosh J_e=1-\tanh J_e$. So the weight of $O$ together with the set $\omega\supseteq O$ is
\[
  \prod_e\cosh J_e\;\prod_{e\in\omega}\tanh J_e\prod_{e\notin\omega}(1-\tanh J_e).
\]
The number of sets $O\subseteq\omega$ with even degrees is $2^{\abs\omega-\abs{V(D)}+k(\omega)}$, where $k(\omega)$ is the number of components. Hence the weight of $\omega$ is proportional to $2^{k(\omega)}\prod_{e\in\omega}2\tanh J_e\prod_{e\notin\omega}(1-\tanh J_e)$. Since $2\tanh J_e/(1-\tanh J_e)=e^{2J_e}-1=p_e/(1-p_e)$, this is \eqref{eq:fk}.
\end{proof}

\paragraph{Two copies}
The following observation will be used several times.

\begin{lemma}[Half-sums and half-differences]\label{lem:halfsums}
Let $X$ and $Y$ be independent Ising models on $D$ with the same couplings $J$ and with fields $h$ and $h'$. Let $U=\frac12(X+Y)$, $V=\frac12(X-Y)$ and $A=\{x:U_x\ne0\}$; so $V_x\neq0$ if and only if $x\notin A$. Given $A$, the signs $(U_x)_{x\in A}$ and $(V_x)_{x\notin A}$ are independent Ising models with the couplings $2J$ on $D[A]$ and on $D[V(D)\setminus A]$, and with the fields $h+h'$ and $h-h'$, respectively.
If $h+h'\ge0$ and $h-h'\ge0$, then the law of $A$ satisfies the FKG lattice condition.
\end{lemma}

\begin{proof}
For an edge $\{x,y\}$ we have $X_xX_y+Y_xY_y=2U_xU_y+2V_xV_y$, and for a vertex $h_xX_x+h'_xY_x=(h_x+h_x')U_x+(h_x-h'_x)V_x$. For given $A$ each of the two products $U_xU_y$ and $V_xV_y$ vanishes unless both endpoints are on the corresponding side. This gives the first statement. The probability of $A$ is proportional to the product of the two partition functions. By \cref{lem:inducedZ}, applied to
$A$ and to the complement of $A$, both factors satisfy the lattice condition.
\end{proof}

Now let $X,X'$ be independent with law $\pi_D$ (without field), and let $\Sigma=X+X'$.

\begin{lemma}\label{lem:replica}
For every function $F$ of $\Sigma$ and all vertices $u,a$
\begin{equation}\label{eq:replica}
  \E\bigl[(X_u-X'_u)(X_a-X'_a)F(\Sigma)\bigr]=2\int\E_{D-\cC}[F(\Sigma)]\,dW_{ua}(\cC) ,
\end{equation}
where under $\E_{D-\cC}$ the field $\Sigma$ is the sum of two independent copies with law $\pi_{D-\cC}$ on
$D-\cC$, and $\Sigma=0$ on $\cC$.
\end{lemma}

\begin{proof}
Let $A$ be the set of vertices with $X\ne X'$. Only configurations with $u,a\in A$ contribute, and then
$(X_u-X'_u)(X_a-X'_a)=4X_uX_a$. For an edge $\{x,y\}$ the sum $X_xX_y+X'_xX'_y$ equals $2X_xX_y$
if both endpoints are in $A$, or both are outside $A$, and it vanishes if exactly one endpoint is in $A$. So for
given $A$ the exponential weight splits into two Ising weights with couplings $2J$, one on $A$ and one on the
complement. Under fair signs every set $A$ has the probability $2^{-\abs{V(D)}}$. We expand the
factor of $A$ in currents. They have the sources $ua$ and the weights $\prod_e(2J_e)^{n_e}/n_e!$.
Let $\cC$ be the component of $u$; it contains $a$. Now fix $\cC$ and the current on $\cC$, and sum over the currents on $A\setminus \cC$, over $A\setminus\cC$, and over the spins
outside $A$. By the same computation for $D-\cC$ this restores two independent copies on $D-\cC$. It gives the factor
$Z_{D-\cC}^2\,\E_{D-\cC}[F(\Sigma)]\,2^{\abs{V(D)}-\abs{\cC}}$. If $N$ is the number of copies of edges in the current on
$\cC$, then its contribution to the left side of \eqref{eq:replica} is therefore
\[
  4\cdot2^{N-\abs{\cC}}\prod_e\frac{J_e^{n_e}}{n_e!}\cdot\frac{Z_{D-\cC}^2}{Z_D^2}\,\E_{D-\cC}[F(\Sigma)].
\]
On the right side we have to count, for the same labelled multigraph on $\cC$, the colourings
with two colours for which the first colour has the sources $ua$ and the second one is sourceless. Two such colourings differ by
an even subgraph of a connected graph with $N$ edges and $\abs{\cC}$ vertices. So there are $2^{N-\abs{\cC}+1}$ of them,
and the quotient of the left side of \eqref{eq:replica} and of the integral on the right side is $4\cdot2^{N-\abs{\cC}}/2^{N-\abs{\cC}+1}=2$.
\end{proof}

\begin{lemma}[Monotonicity of $\cJ$]\label{lem:Jmon}
$\cJ_D(a,b,c,d)$ is a nondecreasing function of every coupling of $D$. In particular
$\cJ_{D-S}\le\cJ_D$ for every set $S$, if we put $\cJ_{D-S}=0$ when one of the arguments is in $S$.
\end{lemma}

\begin{proof}
For $h\in\R^{V(D)}$ let $\Phi_D(h)=\av{e^{h\cdot\sigma}}_D$ and
$m_D(v;h)=\partial_{h_v}\log\Phi_D(h)$. The function $m_D(v;\cdot)$ is odd. Its first derivatives at $0$ are
$G_D(v,x)$, and by \eqref{eq:fourpoint} its third derivatives at $0$ are
$-2\cJ_D(v,x,y,z)$. Let $e=\{x,y\}$ be an edge. Since $\partial_{J_e}\log\sum_\sigma(\cdots)$ is the expectation of
$\sigma_x\sigma_y$, we have
\[
  -2\,\partial_{J_e}\cJ_D(a,b,c,d)=\partial_{h_a}\partial_{h_b}\partial_{h_c}\partial_{h_d}
  \av{\sigma_x\sigma_y}_{D,h}\Big|_{h=0}.
\]
For two independent copies in the field $h$,
\begin{gather*}
  \partial_{h_a}\av{\sigma_x\sigma_y}_{D,h}=\tfrac12\E_h\bigl[(X_xX_y-X'_xX'_y)(X_a-X'_a)\bigr],\\
  X_xX_y-X'_xX'_y=\tfrac12\sum_{(u,v)\in\{(x,y),(y,x)\}}(X_u-X'_u)\Sigma_v .
\end{gather*}
The law of the two copies in the field $h$ has the density $e^{h\cdot\Sigma}/\Phi_D(h)^2$ with respect to
the law without field. So \cref{lem:replica} with $F(\Sigma)=\Sigma_ve^{h\cdot\Sigma}$ gives
\[
  \partial_{h_a}\av{\sigma_x\sigma_y}_{D,h}=\sum_{(u,v)}\int m_{D-\cC}(v;h)\,
  \Bigl(\frac{\Phi_{D-\cC}(h)}{\Phi_D(h)}\Bigr)^2dW_{ua} ,
\]
where $m_{D-\cC}(v;h)=0$ if $v\in\cC$. The square of the quotient is an even function of $h$. It equals one at $h=0$, and its second
derivatives there are $2(G_{D-\cC}-G_D)(y',z')$. We differentiate the integrand with respect to $h_b,h_c,h_d$ at $h=0$ and multiply by
$-\frac12$. The result is
\[
  \cJ_{D-\cC}(v,b,c,d)+G_{D-\cC}(v,b)\,d_{\cC}(c,d)+G_{D-\cC}(v,c)\,d_{\cC}(b,d)+G_{D-\cC}(v,d)\,d_{\cC}(b,c)\ge 0 .
\]
So $\partial_{J_e}\cJ_D\ge 0$. For the last statement let the couplings of all edges at $S$ tend to zero.
\end{proof}

\paragraph{An inequality for deleted vertices}
How much does the two-point function change if a set $S$ of vertices is deleted? If $S$
separates $x$ from $y$, this is a question about $G_D(x,y)$ itself. The following lemma bounds the change by
the best linear prediction of a spin in terms of the spins in $S$, where only nonnegative
coefficients are allowed.

For a set $S$ of vertices of $D$ and a function $u\ge 0$ put
\begin{equation}\label{eq:predictor}
  P_S^D(u)=\sup\bigl\{G_D(u,\lambda):\lambda\ge 0,\ \supp\lambda\subseteq S,\ G_D(\lambda,\lambda)=1\bigr\},
\end{equation}
and $P^D_\emptyset(u)=0$. For a vertex $x$ we write $P_S^D(x)$.

\begin{lemma}[Prediction inequality]\label{lem:prediction}
Let $D$ be a finite graph without field, $S$ a set of vertices, and $u,v\ge 0$. Then
\begin{equation}\label{eq:prediction}
  0\le (G_D-G_{D-S})(u,u)\le P_S^D(u)^2 ,\qquad
  0\le (G_D-G_{D-S})(u,v)\le 2P_S^D(u)P_S^D(v).
\end{equation}
Moreover $P^D_{S_1\cup\dots\cup S_k}(u)^2\le\sum_{j}P^D_{S_j}(u)^2$.
\end{lemma}

If $S$ separates the supports of $u$ and $v$, then $G_{D-S}(u,v)=0$, and \eqref{eq:prediction} gives
\begin{equation}\label{eq:separation}
  G_D(u,v)\le 2P_S^D(u)\,P_S^D(v).
\end{equation}

\begin{proof}
The lower bounds follow from \ref{I-GKS}. Let $J'$ be the vector of the couplings of $D$. We consider all
vectors $J$ with $0\le J\le J'$ and write $\av{\cdot}_J$ for the corresponding expectation. We may assume that $u$ is supported on $V(D)$.

\step{A minimisation problem} For $\lambda\ge 0$ with $\supp\lambda\subseteq S$ let $W_\lambda=\sum_x(u(x)-\lambda(x))\sigma_x$, and let
\[
  \Theta(J)=\min_{\lambda}\,\av{W_\lambda^2}_J .
\]
Every spin configuration has positive probability, so the matrix $(\av{\sigma_x\sigma_y}_J)$ is strictly positive
definite, uniformly for $0\le J\le J'$. Hence there is exactly one minimiser $\lambda=\lambda_J$, and it depends continuously on
$J$. Put $W=W_{\lambda_J}$ and $\eta_x=\av{W\sigma_x}_J$. Since $\lambda_J$ is a minimiser, $\eta_x\le 0$ for $x\in S$, and $\eta_x=0$ if
$\lambda_J(x)>0$. Hence
\begin{equation}\label{eq:VJ}
  \Theta(J)=\av{W^2}_J=\sum_x(u(x)-\lambda_J(x))\eta_x=\sum_xu(x)\eta_x .
\end{equation}

\step{The derivative} If we use the minimiser for $J$ as a competitor for a nearby vector of couplings, and conversely, we see that
$\Theta$ is continuously differentiable with
\[
  \partial_{J_{xy}}\Theta(J)=\Cov_J(W^2,\sigma_x\sigma_y).
\]
We claim that this is at most $2\eta_x\eta_y$. Let $c(t)$ be the covariance of $\sigma_x$ and $\sigma_y$ in the model with couplings $J$ and
field $t(u-\lambda_J)$. Since $\av{W}_J=0$, an expansion at $t=0$ gives
$c''(0)=\Cov_J(W^2,\sigma_x\sigma_y)-2\eta_x\eta_y$. By \ref{I-DSS} the function $c$ has a maximum at $t=0$. So $c''(0)\le 0$.

\step{A perturbed maximum} Let $\delta>0$ and let $J$ be a maximiser of $\Theta(J)-\delta\sum_eJ_e$ in the compact set $\{0\le J\le J'\}$. If
$J_{xy}>0$, then $J_{xy}$ can be decreased. So $2\eta_x\eta_y\ge\partial_{J_{xy}}\Theta(J)\ge\delta>0$. Consider the connected components of the graph that is formed by the edges with
$J_e>0$. On every component with at least two vertices $\eta$ has a constant strict sign. If a component meets $S$, then $\eta\le 0$ on it, and its contribution to
$\sum_xu(x)\eta_x$ is at most zero. Let $U$ be the union of the components that do not meet $S$. On $U$ we have $\lambda_J=0$, and spins in different
components are independent. So the contribution of $U$ to \eqref{eq:VJ} is $\av{(\sum_{x\in U}u(x)\sigma_x)^2}_J$. By \ref{I-GKS} this is at most
$G_{D-S}(u,u)$. Hence $\Theta(J)\le G_{D-S}(u,u)$ at the maximiser, and
\[
  \Theta(J')-\delta\sum_eJ'_e\le G_{D-S}(u,u).
\]
Let $\delta\downarrow0$. We obtain $\Theta(J')\le G_{D-S}(u,u)$.

\step{Conclusion} For $\lambda=s\lambda_0$ with $G_D(\lambda_0,\lambda_0)=1$ and $s\ge 0$ we have
$\av{W_\lambda^2}=G_D(u,u)-2sG_D(u,\lambda_0)+s^2$. The minimum over $s$ is $G_D(u,u)-G_D(u,\lambda_0)^2$. So $\Theta(J')=G_D(u,u)-P_S^D(u)^2$, and the first
inequality is proved. Write $\Delta=G_D-G_{D-S}$. We apply the first inequality to
$tu+t^{-1}v$, $t>0$. Since $P_S^D(tu+t^{-1}v)\le tP_S^D(u)+t^{-1}P_S^D(v)$ and $\Delta\ge 0$,
\[
  2\Delta(u,v)\le\bigl(tP_S^D(u)+t^{-1}P_S^D(v)\bigr)^2 .
\]
If both numbers $P_S^D(u)$, $P_S^D(v)$ are positive we choose $t^2=P_S^D(v)/P_S^D(u)$. Otherwise we let $t\to\infty$ or $t\to0$. This is the
second inequality.

For the last statement let $\lambda$ be admissible in the definition of $P^D_{\cup S_j}(u)$. Write $\lambda=\sum_j\lambda_j$, where the functions
$\lambda_j\ge 0$ have disjoint supports and $\supp\lambda_j\subseteq S_j$. Since $G_D\ge 0$, we have
$\sum_jG_D(\lambda_j,\lambda_j)\le G_D(\lambda,\lambda)=1$. By the Cauchy--Schwarz inequality
\[
  G_D(u,\lambda)\le\sum_jP_{S_j}^D(u)\,G_D(\lambda_j,\lambda_j)^{1/2}\le\Bigl(\sum_jP^D_{S_j}(u)^2\Bigr)^{1/2}.\qedhere
\]
\end{proof}

\begin{remark}\label{rem:exhaust}
We shall use \cref{lem:prediction} also for the infinite lattice with its two-point function $G$, which is defined in \eqref{eq:GT} below. Let $D_n\uparrow\Z^3$
be finite boxes. For a finite set $S$ the matrices $(G_{D_n}(x,y))_{x,y\in S}$ converge to $(G(x,y))_{x,y\in S}$, and since $G\ge 0$ and $G(x,x)=1$, all admissible
$\lambda$ satisfy $\norm\lambda_2\le 1$. So the suprema in \eqref{eq:predictor} converge, and \eqref{eq:prediction} passes to the limit. The lemma also holds if some vertices of $D$ are
identified.
\end{remark}

\subsection{Reflections and the model on the lattice}
\label{sec:reflections}

\paragraph{Monotonicity}
The following lemma goes back to Messager and Miracle-Sol\'e \cite{MMS}. We include the proof, because we need a version in which only a part of the graph is
symmetric. Since $D$ may have parallel edges, we formulate it in terms of the total couplings: for two different vertices $u,v$ let $J_D(u,v)$ be the sum of the couplings of all edges with the endpoints $u$ and $v$; it is zero if there is no such edge.

\begin{lemma}[Reflection inequality]\label{lem:mms}
Let $D$ be a finite graph without field whose vertex set is the disjoint union of $V_{\rm near}$, $V_{\rm far}$ and $V_0$. Let
$\theta:V_{\rm far}\to V_{\rm near}$ be injective, and put $\theta v=v$ for $v\in V_0$. Suppose that $J_D(y,v)=0$ for all $y\in V_{\rm far}$ and $v\in V_{\rm near}\setminus\{\theta y\}$, and that
\[
  J_D(\theta y,\theta y')\ge J_D(y,y')\qquad\text{for all different }y\in V_{\rm far},\ y'\in V_{\rm far}\cup V_0 .
\]
Then
\[
  G_D(x,\theta y)\ge G_D(x,y)\qquad(x\in V_{\rm near}\cup V_0,\ y\in V_{\rm far}).
\]
\end{lemma}

\begin{proof}
For $y\in V_{\rm far}$ let $s_y=\frac12(\sigma_{\theta y}+\sigma_y)$ and $t_y=\frac12(\sigma_{\theta y}-\sigma_y)$. Exactly one of the two variables is zero, and the other one is a sign. We say that $y$ has
type $s$ or $t$ according to which variable does not vanish. Consider the exponent of the Gibbs weight; it is the sum of $J_D(u,v)\sigma_u\sigma_v$ over all pairs $\{u,v\}$. For a pair $\{y,y'\}$ in $V_{\rm far}$ we combine the term of this pair with a part of the term of $\{\theta y,\theta y'\}$ that has the same coefficient $J_D(y,y')$. Since $\theta$ is injective, no pair is used twice. We have
$\sigma_y\sigma_{y'}+\sigma_{\theta y}\sigma_{\theta y'}=2(s_ys_{y'}+t_yt_{y'})$. For a pair $\{y,v\}$ with $v\in V_0$ and its image $\{\theta y,v\}$ we get $2s_y\sigma_v$ in the same way. A pair $\{y,\theta y\}$
contributes a multiple of $\sigma_y\sigma_{\theta y}=s_y^2-t_y^2$, which depends only on the type of $y$. In all remaining terms, whose coefficients are nonnegative, only vertices of $V_{\rm near}\cup V_0$ occur, and there
$\sigma_{\theta y}=s_y+t_y$. So, given the types of all $y\in V_{\rm far}$, the nonzero variables among $s_y,t_y$, the spins on $V_0$, and the spins on $V_{\rm near}\setminus\theta V_{\rm far}$ form an Ising model
with nonnegative couplings and without field. By \ref{I-GKS} the conditional expectation of $\sigma_x(\sigma_{\theta y}-\sigma_y)=2\sigma_xt_y$ is nonnegative, because $\sigma_x$ is a sum of variables of
this model with coefficients $0$ or $1$.
\end{proof}

\paragraph{A moment problem}
The second fact will be used to translate reflection positivity into information on Fourier transforms.

\begin{lemma}\label{lem:hankel}
Let $(u_n)_{n\ge 0}$ be a bounded sequence of real numbers such that
$\sum_{i,j}\zeta_i\bar\zeta_ju_{i+j}\ge 0$ and $\sum_{i,j}\zeta_i\bar\zeta_ju_{i+j+1}\ge 0$ for every complex sequence $(\zeta_i)_{i\ge 0}$ with finitely many nonzero terms. Then there is a finite
measure $\nu$ on $[0,1]$ with $u_n=\int\lambda^n\,\nu(d\lambda)$ for all $n\ge 0$.
\end{lemma}

\begin{proof}
On the space of polynomials with complex coefficients consider the form $(p,q)=\sum_{i,j}p_i\bar q_ju_{i+j}$. By assumption it is positive semidefinite. Multiplication $\mathsf X$ by the variable is symmetric for this form, and
$(\mathsf Xp,p)\ge 0$ by the second assumption. For a polynomial $p$ let $a_j=(\mathsf X^jp,\mathsf X^jp)$. By the Cauchy--Schwarz inequality $a_j^2=(\mathsf X^{j-1}p,\mathsf X^{j+1}p)^2\le a_{j-1}a_{j+1}$. So $(a_j)$ is log-convex. It is also bounded,
because $(u_n)$ is bounded. Hence $a_1\le a_0$. So $\mathsf X$ induces a self-adjoint operator with $0\le\mathsf X\le 1$ on the Hilbert space that arises by dividing out the null
space and completing. Let $\nu$ be the spectral measure of $\mathsf X$ at the constant polynomial $1$. Then $u_n=(\mathsf X^n1,1)=\int\lambda^nd\nu$.
\end{proof}

\paragraph{The lattice above the critical point}
Let $\beta>0$. The plus state $\pip=\pip_\beta$ is the weak limit, as $n\to\infty$, of the Ising models on $B(n)$ with coupling $\beta$ and with $\partial B(n)$ pinned plus. The limit exists
by \ref{I-FKG}, it is invariant under all symmetries of $\Z^3$, and it can be computed along any increasing sequence of finite sets that exhausts $\Z^3$. The minus state $\pim$ is its image under
$\sigma\mapsto-\sigma$. We write $\pip(f)$ for the expectation of $f$. Let
\begin{equation}\label{eq:GT}
  M=M(\beta)=\pip(\sigma_0),\qquad G(x)=\pip(\sigma_0\sigma_x),\qquad T(x)=G(x)-M^2 ,
\end{equation}
and $G(x,y)=G(y-x)$. By \ref{I-FKG} we have $T\ge 0$. The critical value is $\beta_c=\inf\{\beta:M(\beta)>0\}$; one has $0<\beta_c<\infty$.

We use three qualitative results about the ordered phase.
\begin{enumerate}[label=(O\arabic*),ref=(O\arabic*),leftmargin=3.2em]
\item\label{O-raoufi} \emph{Raoufi \cite{Raoufi}.} For $\beta>\beta_c$ every translation-invariant Gibbs state is a mixture of $\pip$ and $\pim$. Consequently, for the free boxes $B(n)$ and every finite set $A$ with an even number
  of elements, $\av{\sigma_A}_{B(n)}\to\pip(\sigma_A)$ as $n\to\infty$.
\item\label{O-cont} \emph{Aizenman, Duminil-Copin and Sidoravicius \cite{ADCS}.} $M(\beta)\downarrow0$ as $\beta\downarrow\beta_c$.
\item\label{O-exp} \emph{Duminil-Copin, Goswami and Raoufi \cite{DGR}.} For $\beta>\beta_c$ the function $T$ decays exponentially. In particular $\sum_xT(x)<\infty$.
\end{enumerate}
For the second statement in \ref{O-raoufi} note that the free state is invariant under translations and under $\sigma\mapsto-\sigma$; so it is $\frac12(\pip+\pim)$. We denote this state by $\pi$. The decay in \ref{O-exp}
is not uniform in $\beta$, and the theorem does not say at which distance it starts. To find out on which scale this happens is one of the main tasks of this paper.

By \cref{lem:mms} the two-point function is monotone in the following sense. Put $g(s)=G(se_1)$ for integers $s\ge 0$.

\begin{lemma}\label{lem:monotone}
In every free box $B(n)$ the correlation $G_{B(n)}(0,x)$ is a nonincreasing function of each of the numbers $\abs{x_1},\abs{x_2},\abs{x_3}$. Moreover
\begin{equation}\label{eq:monotone}
  g(\norm x_1)\le G(x)\le g(\abs x),\qquad g(s+1)\le g(s).
\end{equation}
\end{lemma}

\begin{proof}
Let $0\le a<b\le n$ and apply \cref{lem:mms} to $D=B(n)$ and the plane $\{x_1=(a+b)/2\}$. Let $V_{\rm far}$ consist of the vertices of $D$ with $x_1>(a+b)/2$, let $V_{\rm near}$ consist of those with $x_1<(a+b)/2$, and let $\theta$ be
the reflection in the plane. Since $(a+b)/2\ge 0$, the map $\theta$ maps $V_{\rm far}$ into $B(n)$. The origin is not on the far side. So $G_D(0,x)$ does not increase if the first coordinate of $x$ is raised from $a$ to $b$. The same is true
for the other coordinates, and the symmetry of the box takes care of negative values.

Letting $n\to\infty$ and using \ref{O-raoufi} we obtain that $G(x)$ is a nonincreasing function of each $\abs{x_i}$. This gives $G(x)\le g(\abs x)$ and the last inequality. For the first inequality let $x_1,x_2\ge 0$ and consider the
reflection in the diagonal plane $\{y_1-y_2=x_1\}$, which maps $(y_1,y_2,y_3)$ to $(y_2+x_1,y_1-x_1,y_3)$. If $y\in B(n)$ and $y_1-y_2>x_1$, then $-n\le y_2+x_1<y_1\le n$ and $-n\le y_2<y_1-x_1\le n$. So the far side is again mapped into $B(n)$. No edge joins the two
sides of the plane, and the origin is not on the far side. The points $(x_1+x_2,0,x_3)$ and $(x_1,x_2,x_3)$ are mirror images of each other. Hence $G(x_1+x_2,0,x_3)\le G(x)$. Repeating this with the coordinates $1$ and $3$ we get $g(\norm x_1)\le G(x)$.
\end{proof}

%% file: sections/04-twopoint.tex
\section{The two-point function and the length \texorpdfstring{$R(\beta)$}{R(beta)}}
\label{sec:twopoint}

In this section we study the two-point function for $\beta$ slightly larger than $\beta_c$. We recall the definition of the length $R=R(\beta)$, which will be the unit of length in most of the paper, and we prove the first estimates up to this length. Together with \cref{prop:strict} they contain \cref{thm:below}\ref{be:two}.

Recall the functions $G$ and $T=G-M^2$ from \eqref{eq:GT}. For integers $s\ge 1$ let
\begin{equation}\label{eq:chia}
  \chi_s=\sum_{\abs x\le s}G(x),\qquad \chi^T_s=\sum_{\abs x\le s}T(x),\qquad a_s=\frac{\chi_s}{s^3}.
\end{equation}
For real $s\ge1$ we replace $s$ by $\floor s$ in these definitions, that is, $\chi_s=\chi_{\floor s}$, $\chi^T_s=\chi^T_{\floor s}$ and $a_s=a_{\floor s}$, and we put $a_s=1$ for $0\le s<1$. So for real $s\ge1$ the exact formulas are $\chi_s=\floor s^3a_s$ and $\abs{B(s)}=(2\floor s+1)^3$. Since $\floor s\le s<2\floor s$, estimates of the form $\chi_t\le C(t/s)^p\chi_s$ for integers imply the same estimates for real numbers with another constant; so in proofs we may assume that such parameters are integers. The number $a_s$ is, up to a constant factor, the average of the two-point function over a box of radius $s$. Since $M\neq0$, the numbers $a_s$ do not
tend to zero as $s\to\infty$. We have
\begin{equation}\label{eq:alimit}
  a_s\ge 8M^2\quad(s\ge 1),\qquad \lim_{s\to\infty}a_s=8M^2 ,
\end{equation}
because $T\ge 0$ is summable by \ref{O-exp} and $\abs{B(s)}=(2s+1)^3$ for integers $s$. The length at which $a_s$ begins to feel the magnetisation is
\begin{equation}\label{eq:R}
  R=R(\beta)=\min\{s\in\N:\ s\ge 1,\ a_s\le 1000\,M^2\}.
\end{equation}

\begin{proposition}\label{prop:twopoint}
There are constants $\eps\in(0,\frac12)$ and $\beta_0>\beta_c$ such that, uniformly for $\beta_c<\beta\le\beta_0$,
\begin{align}
  &G(x)\asymp a_{\abs x}\quad(x\in\Z^3),\qquad \sum_{\abs x\le s}G(x)^2\asymp s^3a_s^2\quad(s\ge 1), \label{eq:Ga}\\
  &\frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{3/2-\eps},\qquad a_t\le C\,\frac st\,a_s+CM^2\qquad(1\le s\le t), \label{eq:apower}\\
  &T(x)\le C\,\frac{s}{\abs x}\,a_s\qquad(\abs x\ge s\ge 1). \label{eq:Tinfrared}
\end{align}
Moreover $R(\beta)\to\infty$ as $\beta\downarrow\beta_c$, $a_R\asymp M^2$, and for every $A\ge 1$ there is $c_A>0$ with
\begin{equation}\label{eq:alower}
  \frac{a_s}{a_t}\ge c_A\,\frac ts\qquad(1\le s\le t\le AR).
\end{equation}
\end{proposition}

So up to the scale $R$ the two-point function $G(x)$ decays at least like $\abs x^{-1}$ and at most like $\abs x^{-3/2+\eps}$, in the sense that two scales are compared. The upper bound $\frac32-\eps$ for the exponent is important. It says
that the \emph{bubble} $\sum_{\abs x\le s}G(x)^2$ is dominated by the largest scale. If the critical exponent $\eta$ exists, it follows that $\eta<\frac12$. The lower bound $1$ for the exponent is the infrared bound. It will be improved in \cref{sec:strict}.

For the critical model estimates of this kind are due to Goel \cite{GoelThermal} and to the authors of \cite{HuangCFT}. Our proof uses their methods, and the methods of \cite{CLMX}. We give all details, since we need the estimates above $\beta_c$ and uniformly in $\beta$.

\paragraph{Strategy}
The proof has three parts. In \cref{sec:infrared} we compare the sums $\chi^T_s$ for different $s$ with the help of reflection positivity. This gives the exponent $1$ in \eqref{eq:alower}, and \eqref{eq:Tinfrared}. An argument with sums over planes then gives a first bound in the other
direction, with an exponent strictly smaller than $2$. To improve it to $\frac32-\eps$ we show that the bubble is at most of order $s^3a_s^2$. Suppose that it is much larger on a sequence of scales for which $M^2/a_s$ tends to zero. Consider two independent clusters of random currents whose four sources have mutual distances of order $s$. If they meet, one expects that the number of their common points is at least of the order of the bubble; compare \cite{AD}. But for every fixed $L$ the mean number of common points in a box of radius $Ls$ around the sources is at most of order $s^3a_s^2$. So the clusters should meet in this box only with a small probability, and what happens outside should have little influence if $L$ is large. In \cref{sec:bubble} we use this idea to show that the four-point function becomes Gaussian. In this
situation the covariance of the limiting Gaussian field must have a local inverse; so it is the Newtonian potential $c/\norm x_2$ (\cref{sec:scaling}). For this potential $s^3a_s^2$ is doubled if $s$ is doubled. This leads to a recursion for the quotient of the bubble and $s^3a_s^2$, which shows that the quotient is bounded as long as $M^2/a_s$ is small; on the other scales it can be estimated directly.

\subsection{Comparison of scales}
\label{sec:infrared}

Let $F(k)=\sum_{x\in\Z^3}T(x)e^{ik\cdot x}$ for $k\in\R^3$. By \ref{O-exp} this is a continuous function. It is $2\pi$-periodic in every coordinate, real, and invariant under permutations and sign changes of the coordinates, because $T$ has these symmetries. Let
$F_*(u)=F(u,0,0)$.

\begin{lemma}\label{lem:fourier}
We have $F\ge 0$. For fixed $k_2,k_3$ the function $u\mapsto F(u,k_2,k_3)$ is nonincreasing on $[0,\pi]$, and $u\mapsto u^2F(u,k_2,k_3)$ is nondecreasing on $[0,\pi]$. Moreover
\begin{equation}\label{eq:Fcompare}
  F(k)\le F_*(\abs k)\quad(k\in[-\pi,\pi]^3),\qquad F(k)\ge\tfrac14F_*(\norm k_1)\quad(\norm k_1\le\pi/2).
\end{equation}
\end{lemma}

\begin{proof}
\step{Reflection positivity} Let $\theta$ be one of the four maps
\[
  x\mapsto(-x_1,x_2,x_3),\quad x\mapsto(1-x_1,x_2,x_3),\quad x\mapsto(x_2,x_1,x_3),\quad x\mapsto(x_2+1,x_1-1,x_3),
\]
and let $H_\theta$ be $\{x_1\ge 0\}$, $\{x_1\ge 1\}$, $\{x_1\ge x_2\}$ and $\{x_1\ge x_2+1\}$, respectively. We claim that
\begin{equation}\label{eq:RP}
  \sum_{x,y}f(x)\overline{f(y)}\,T(x-\theta y)\ge 0
\end{equation}
for every $f:\Z^3\to\C$ with finite support in $H_\theta$. To see this consider the Ising model on a large finite set $V$ with $\theta V=V$ and with plus boundary conditions, and let $\Psi=\sum_xf(x)(\sigma_x-M)$ and $\Psi_\theta=\sum_x\overline{f(x)}(\sigma_{\theta x}-M)$. In the
first, third and fourth case $\theta$ fixes the points of a plane $E_\theta=\partial H_\theta$, and no edge joins the two open sides of this plane. Given the spins on $E_\theta$, the spins on the two sides are independent, and $\theta$ exchanges their conditional laws. Hence the expectation of $\Psi\Psi_\theta$ equals the expectation of
$\abs{\E[\Psi\mid\sr{E_\theta}]}^2$, and it is nonnegative. In the second case the only edges between the two halves are the pairs $\{y,\theta y\}$ with $y_1=1$, and $e^{\beta\sigma_y\sigma_{\theta y}}=\cosh\beta+\sigma_y\sigma_{\theta y}\sinh\beta$. If we expand the product of these factors, the expectation of $\Psi\Psi_\theta$ becomes a
sum with nonnegative coefficients of terms $\abs{\,\cdot\,}^2$. So it is nonnegative again. Now let $V\uparrow\Z^3$. The expectation converges to the left side of \eqref{eq:RP}.

\step{Spectral representation} For $n\in\Z$ and $\xi\in\R^2$ let $A_n(\xi)=\sum_{y\in\Z^2}T(n,y)e^{i\xi\cdot y}$. Let $\zeta_0,\dots,\zeta_J\in\C$. We apply \eqref{eq:RP} with the first reflection to $f(j,y)=\zeta_je^{i\xi\cdot y}\ind{\abs y\le m}$, divide by $(2m+1)^2$ and let
$m\to\infty$. Since $(j,y)-\theta(l,y')=(j+l,y-y')$ and $T$ is summable, we get $\sum_{j,l}\zeta_j\bar\zeta_lA_{j+l}(\xi)\ge 0$. In the same way the second reflection, applied to the layers $j\ge 1$, gives $\sum_{j,l}\zeta_j\bar\zeta_lA_{j+l+1}(\xi)\ge 0$. By \cref{lem:hankel} there is a measure
$\nu_\xi$ on $[0,1]$ with $A_n(\xi)=\int\lambda^{\abs n}\nu_\xi(d\lambda)$ for all $n\in\Z$. Since $\sum_nA_n(\xi)$ converges, $\nu_\xi(\{1\})=0$, and
\begin{equation}\label{eq:spectral}
  F(u,\xi)=\sum_{n\in\Z}A_n(\xi)e^{iun}=\int_{[0,1)}\frac{1-\lambda^2}{(1-\lambda)^2+2\lambda(1-\cos u)}\,\nu_\xi(d\lambda).
\end{equation}
The integrand is nonnegative and nonincreasing in $u\in[0,\pi]$. Its product with $u^2$ is nondecreasing, because $(1-\cos u)/u^2$ is nonincreasing on $(0,\pi]$. This proves the statements about $u\mapsto F(u,k_2,k_3)$. By symmetry $F$ is nonincreasing in each of the variables $\abs{k_i}\in[0,\pi]$. This implies the first part of \eqref{eq:Fcompare}.

\step{Diagonal planes} For $n\in\Z$ and $\xi=(\xi_1,\xi_2)$ let $A'_n(\xi)=\sum_{(y,z)\in\Z^2}T(y+n,y-n,z)e^{i(\xi_1y+\xi_2z)}$. We use the points $(y+j,y-j,z)$. If $\theta$ is the third reflection, then
\[
  (y+j,y-j,z)-\theta(y'+l,y'-l,z')=\bigl(y-y'+(j+l),\,y-y'-(j+l),\,z-z'\bigr),
\]
and for the fourth reflection, which we apply for $j,l\ge 1$, the number $j+l$ is replaced by $j+l-1$. As in the previous step we obtain $A_n'(\xi)=\int\lambda^{\abs n}\nu'_\xi(d\lambda)$. Hence
\[
  F'(u)=\sum_{n\in\Z}A'_n(\xi)e^{iun}
\]
is nonincreasing in $u\in[0,\pi]$. The sum extends over all $T(x)e^{i(\cdots)}$ with $x_1+x_2$ even, and $y=(x_1+x_2)/2$, $n=(x_1-x_2)/2$. So
\[
  F'(u)=\tfrac12\Bigl[F\bigl(\tfrac{\xi_1+u}2,\tfrac{\xi_1-u}2,\xi_2\bigr)+F\bigl(\tfrac{\xi_1+u}2+\pi,\tfrac{\xi_1-u}2+\pi,\xi_2\bigr)\Bigr].
\]
Let $p\ge q\ge 0$ with $p+q\le\pi/2$, and let $\xi_1=p+q$. Then $F'(p+q)\ge\frac12F(p+q,0,\xi_2)$, since $F\ge 0$. On the other hand
\[
  F'(p-q)=\tfrac12\bigl[F(p,q,\xi_2)+F(\pi-p,\pi-q,\xi_2)\bigr]\le F(p,q,\xi_2),
\]
because $F$ is even and periodic, and because $p\le\pi-p$ and $q\le\pi-q$. Since $F'(p+q)\le F'(p-q)$, we get $F(p+q,0,\xi_2)\le 2F(p,q,\xi_2)$. Applying this twice we obtain the second part of \eqref{eq:Fcompare}.
\end{proof}

\begin{lemma}\label{lem:infrared}
For $1\le s\le t$
\begin{equation}\label{eq:chiT}
  \chi^T_t\le C\Bigl(\frac ts\Bigr)^2\chi^T_s ,
\end{equation}
and $T(x)\le C\chi^T_{\abs x}\abs x^{-3}$ for $x\neq0$. In particular the second inequality in \eqref{eq:apower} and \eqref{eq:Tinfrared} hold, and
\begin{equation}\label{eq:doubling}
  \chi_{2s}\le C\chi_s,\qquad a_{s}\asymp a_{2s}\qquad(s\ge 1).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $s$ and $t$ are integers. For an integer $m\ge 0$ let $U_m=\abs{B(m)}^{-1}\sum_{x,y\in B(m)}T(x-y)$. We have
\begin{equation}\label{eq:UU}
  U_{\floor{s/2}}\le\chi^T_s\le 8U_s .
\end{equation}
The first inequality holds because $x-y\in B(s)$ for $x,y\in B(\floor{s/2})$. The second one holds because for $\abs z\le s$ there are at least $(s+1)^3\ge\abs{B(s)}/8$ pairs $x,y\in B(s)$ with $x-y=z$. By Fourier inversion
\[
  U_m=\int_{[-\pi,\pi]^3}F(k)\,\rho_m(k)\,dk,\qquad \rho_m(k)=\frac1{(2\pi)^3\abs{B(m)}}\Bigl|\sum_{x\in B(m)}e^{ik\cdot x}\Bigr|^2 .
\]
For $m=s$ we use the inequalities
\[
  \rho_s(k)\le Cs^3\prod_i\min\bigl(1,(s\abs{k_i})^{-2}\bigr),\qquad F(k)\le F_*(\abs k)\le F_*(1/s)\max\bigl(1,(s\abs k)^{-2}\bigr);
\]
the second one follows from \cref{lem:fourier}. Since $\abs k^{-2}$ is integrable near the origin of $\R^3$, this gives $U_s\le CF_*(1/s)$. For $m=\floor{s/2}$
we have $\rho_m(k)\ge cs^3$ for $\norm k_1\le c'/s$ with a small constant $c'\le 1$, and there $F(k)\ge\frac14F_*(\norm k_1)\ge\frac14F_*(1/s)$. So $U_{\floor{s/2}}\ge cF_*(1/s)$. Together with \eqref{eq:UU} this yields
\begin{equation}\label{eq:chiF}
  \chi^T_s\asymp F_*(1/s)\qquad(s\ge 1).
\end{equation}
Since $u^2F_*(u)$ is nondecreasing, $F_*(1/t)\le(t/s)^2F_*(1/s)$ for $s\le t$. This is \eqref{eq:chiT}.

Let $x\ne0$ and $t=\abs x$. By \cref{lem:monotone} we have $T(x)\le g(t)-M^2\le T(y)$ for all $y$ with $\norm y_1\le t$. Summation over $y\in B(\floor{t/3})$ gives $T(x)\le C\chi^T_t/t^3$. If $t\ge s$, then \eqref{eq:chiT} gives
$T(x)\le C(t/s)^2\chi^T_s/t^3\le C(s/t)a_s$, and this is \eqref{eq:Tinfrared}. Next,
\[
  \chi_t=\chi^T_t+M^2\abs{B(t)}\le C\Bigl(\frac ts\Bigr)^2\chi_s+27M^2t^3 .
\]
Dividing by $t^3$ we get the second inequality in \eqref{eq:apower}. For $t=2s$ we use $M^2\abs{B(2s)}\le 8M^2\abs{B(s)}\le 8\chi_s$. This gives \eqref{eq:doubling}.
\end{proof}

\paragraph{Sums over planes}
The next lemma contains a first bound in the other direction.

\begin{lemma}\label{lem:firstpower}
There is $\eta\in(0,1)$ such that
\begin{equation}\label{eq:firstpower}
  G(x)\asymp a_{\abs x}\quad(x\in\Z^3),\qquad \frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{2-\eta}\quad(1\le s\le t).
\end{equation}
Moreover, for every function $\lambda\ge 0$ with support in $B(s)$, $s\ge 1$,
\begin{equation}\label{eq:massbound}
  G(\lambda,\lambda)\ge c\,a_s\norm\lambda_1^2 .
\end{equation}
\end{lemma}

\begin{proof}
\step{Sums over a plane} For $s=2^k$, $k\ge 0$, let $H_s=1+\sum_{l}\chi_l/l$, where $l$ runs through the powers of two with $1\le l\le s$. Let $E$ be a coordinate plane through the origin. We claim that
\begin{equation}\label{eq:planesum}
  \sum_{x\in E\cap B(s)}G(x)\asymp H_s .
\end{equation}
By \cref{lem:monotone} we have $g(j)\le G(y)$ for $\norm y_1\le j$. So $G(x)\le g(\abs x)\le C\chi_{\abs x}\abs x^{-3}$ for $x\neq0$. There are at most $Cl^2$ points $x\in E$ with $l/2<\abs x\le l$, and for each of them $G(x)\le C\chi_l/l^3$. This proves the upper bound. For the lower bound we write
\[
  H_s\le 1+\sum_{\abs x\le s}G(x)\sum_{l\ge\max(1,\abs x)}\frac1l\le C\sum_{j=0}^s(1+j)^2\,\frac{g(j)}{1+j}=C\sum_{j=0}^s(1+j)g(j).
\]
On the other hand there are at least $1+i$ points $x\in E$ with $\abs x=i$, and they satisfy $\norm x_1\le 2i$, so that $G(x)\ge g(2i)$. Hence the left side of \eqref{eq:planesum} is at least
$\sum_{i\le s}(1+i)g(2i)\ge c\sum_{j\le s}(1+j)g(j)$, because $g(2i+1)\le g(2i)$.

\step{Lower bounds for quadratic forms} By \eqref{eq:doubling}, $H_{2s}\le CH_s$. Let $\lambda\ge 0$ be supported in $E\cap B(s)$, and let $\rho$ be the indicator function of $E\cap B(2s)$. Then $G(\lambda,\rho)\ge\norm\lambda_1\sum_{E\cap B(s)}G\ge c\norm\lambda_1H_s$ and
$G(\rho,\rho)\le Cs^2H_{4s}\le Cs^2H_s$. The matrix $G$ is positive semidefinite. So the Cauchy--Schwarz inequality yields
\begin{equation}\label{eq:planemass}
  G(\lambda,\lambda)\ge\frac{G(\lambda,\rho)^2}{G(\rho,\rho)}\ge c\,\frac{H_s}{s^2}\norm\lambda_1^2 .
\end{equation}
The same inequality holds for $\lambda\ge 0$ with support in the boundary $\partial B(s)$ of a box: write $\lambda$ as a sum of six functions, each of them supported in one face, and use $G\ge 0$. If $\lambda$ is supported in the full box $B(s)$, we take for $\rho$ the
indicator function of $B(2s)$. Then $G(\lambda,\rho)\ge\norm\lambda_1\chi_s$ and $G(\rho,\rho)\le Cs^3\chi_{4s}\le Cs^3\chi_s$, and we get \eqref{eq:massbound}.

\step{Prediction by a surface} Let $s$ be a power of two, $S=\partial B(s)$, and $\abs y>s$. Since $S$ separates $0$ from $y$, \eqref{eq:separation} gives $G(y)\le 2P_S(0)P_S(y)$, where $P_S$ refers to $G$; see \cref{rem:exhaust}. By \eqref{eq:planemass} an admissible $\lambda$ in \eqref{eq:predictor} has
$\norm\lambda_1\le CsH_s^{-1/2}$. Hence $P_S(0)\le CsH_s^{-1/2}g(s)$ and
\[
  G(y)\le C\,\frac{s^2}{H_s}\,g(s)\max_{w\in S}G(y-w).
\]
For fixed $s$ and $\beta$ we let $\abs y\to\infty$. Then $G(y)$ and all $G(y-w)$ converge to $M^2>0$. So
\begin{equation}\label{eq:gH}
  g(s)\ge c\,\frac{H_s}{s^2}.
\end{equation}
Since $G\ge g(s)$ on $B(\floor{s/3})$, we have $\chi_s\ge cs^3g(s)$, and therefore $H_s\le C\chi_s/s$.

\step{Conclusion} For a power of two $s\ge 2$ we have $H_s-H_{s/2}=\chi_s/s\ge cH_s$. So $H_{s/2}\le(1-c)H_s$, and $H_s\le C(s/t)^\eta H_t$ for powers of two $s\le t$, with some $\eta\in(0,1)$. Since $\chi_s/s\le H_s$ and $\chi_t/t\ge cH_t$,
\[
  \frac{a_s}{a_t}=\frac{\chi_s/s}{\chi_t/t}\Bigl(\frac ts\Bigr)^2\le C\Bigl(\frac ts\Bigr)^{2-\eta}.
\]
By \eqref{eq:doubling} this holds for all $1\le s\le t$. The upper bound $G(x)\le Ca_{\abs x}$ was shown in Step~1. For the lower bound let $x\neq0$ and let $s$ be a power of two with $3\abs x\le s<6\abs x$. By \cref{lem:monotone} and \eqref{eq:gH}, $G(x)\ge g(3\abs x)\ge g(s)\ge
cH_s/s^2\ge c\chi_s/s^3=ca_s\ge c'a_{\abs x}$. For $x=0$ both sides are equal to one.
\end{proof}

The following consequence will be used several times. For $r\ge 1$ let $U_r$ be the uniform probability on $B(r)$. Then
\begin{equation}\label{eq:boxtest}
  G(U_r,v)\asymp a_{\max(r,\abs v)}\qquad(v\in\Z^3).
\end{equation}
For $\abs v\le 2r$ both bounds follow from $ca_{3r}\le G(u,v)$ for $u\in B(r)$ and $\sum_{u\in B(r)}G(u,v)\le\chi_{3r}$ and doubling. For $\abs v>2r$ they follow from the first part of \eqref{eq:firstpower}.

\subsection{The normalised bubble and clusters of currents}
\label{sec:bubble}

Let
\[
  \cB_r=\sum_{\abs x\le r}G(x)^2,\qquad b_r=\frac{\cB_r}{r^3a_r^2}\qquad(r\ge 1).
\]
We call $b_r$ the \emph{normalised bubble}. By \eqref{eq:firstpower}, $\cB_r\ge cr^3a_r^2$. We want to show that $b_r$ is bounded. We first prove that the four-point function is almost Gaussian on the scale $r$ if $b_r$ is very large and $M^2$ is much smaller than $a_r$. Let $\cJ$ denote the limit of $\cJ_{B(n)}$ as $n\to\infty$. It exists by
\ref{O-raoufi} and \eqref{eq:fourpoint}.

\begin{lemma}\label{lem:gaussian}
Let $(\beta_i,r_i)$ be a sequence with $\beta_i\in(\beta_c,\beta_0]$ and positive integers $r_i$, such that $b_{r_i}\to\infty$ and $M(\beta_i)^2/a_{r_i}\to0$. Then for every integer $A\ge 1$, with $Y=\indic{B(Ar_i)}$,
\[
  \delta_i(A)=\frac{\cJ(Y,Y,Y,Y)}{(r_i^3\chi_{r_i})^2}\longrightarrow0\qquad(i\to\infty).
\]
\end{lemma}

\begin{proof}
We omit the index $i$. Let $D$ be a large box $B(n)$ with free boundary conditions; it will tend to $\Z^3$ while all other parameters are fixed. Let $U=U_r$ and $h(v)=G(U,v)$, so that $h(v)\asymp a_{\max(r,\abs v)}$ by \eqref{eq:boxtest}. For a vertex $v$ and a set $S$ let
$q_D(v,S)$ be the probability that the component $\cC_v$ of $v$ in the sum of two independent sourceless currents on $D$ meets $S$. By \eqref{eq:visit1} we have $q_D(v,\{x\})=G_D(v,x)^2$.

\step{Deleting a set that is hit rarely} Let $L\ge 4$ be an integer and $S\subseteq B(Lr)$. We claim that for $D$ large enough, depending on $L,r,\beta$,
\begin{equation}\label{eq:hitloss}
  P_S^D(U)^2\le\frac{C}{\cB_r}\sum_{v\in B((L+1)r)}h(v)^2\,q_D(v,S).
\end{equation}
Let $\lambda\ge 0$ be supported in $S$ with $G_D(\lambda,\lambda)=1$, and for $v\in B((L+1)r)$ let $Z_v=\lambda(\cC_v\cap B(v,r))$. In $B((L+2)r)$ the numbers $G_D(x,y)$ and $G(x,y)$ differ by a factor at most $2$ if $D$ is large. Also $h(v)\asymp h(x)$ if $\abs{v-x}\le r$. Hence
\begin{align*}
  \sum_vh(v)\E Z_v&=\sum_x\lambda(x)\sum_{v\in B(x,r)}h(v)G_D(v,x)^2\ge c\,\cB_r\,G_D(U,\lambda),\\
  \sum_v\E Z_v^2&\le 2\sum_{x,y}\lambda(x)\lambda(y)G_D(x,y)\sum_{v\in B(x,r)\cap B(y,r)}G_D(v,x)G_D(v,y)\le C\cB_r ,
\end{align*}
where the second line follows from \eqref{eq:visit2} with both sources at $v$, and from the Cauchy--Schwarz inequality in the sum over $v$. Since $Z_v=0$ if $\cC_v\cap S=\emptyset$, a further application of the Cauchy--Schwarz inequality gives
\[
  c\,\cB_rG_D(U,\lambda)\le\Bigl(\sum_vh(v)^2q_D(v,S)\Bigr)^{1/2}\Bigl(\sum_v\E Z_v^2\Bigr)^{1/2}.
\]
This is \eqref{eq:hitloss}.

\step{A random set} Choose two vertices $x$ and $y$ at random; the probability of the pair $(x,y)$ is $U(x)U(y)G_D(x,y)/G_D(U,U)$. Given $x$ and $y$, let $n$ be a single current with sources $xy$, chosen with probability $w(n)/Z_D(xy)$, and let $S$ be the component of $x$ in $n$. It contains $y$. We claim that
\begin{align}
  \E\bigl[G_D(U,U)-G_{D-S}(U,U)\bigr]&\ge\frac{2\,\cJ_D(U,U,U,U)}{3\,G_D(U,U)}, \label{eq:randomset1}\\
  \E\,q_D(v,S)&\le\frac{2\,G_D(U,v)^2}{G_D(U,U)}. \label{eq:randomset2}
\end{align}

For \eqref{eq:randomset1} let $a_1,\dots,a_4$ be four vertices. For $j\in\{2,3,4\}$ let $\{k,l\}$ be the other two indices. Consider a single current with sources $a_1a_j$, and let $S$ be the component of $a_1$. The rest of the current is a sourceless current on $D-S$. Replacing it by a current with sources $a_ka_l$ changes the total
weight by the factor $G_{D-S}(a_k,a_l)$. So
\[
  \frac1{Z_D}\sum_{\partial n=a_1a_j}w(n)\,G_{D-S(n)}(a_k,a_l)
\]
is the normalised weight of the currents with sources $a_1a_2a_3a_4$ in which the component of $a_1$ contains the mark $a_j$, but not the marks $a_k$ and $a_l$. For $j=2,3,4$ these sets of currents are disjoint. So the sum over $j$ is at most $\av{\sigma_{a_1}\sigma_{a_2}\sigma_{a_3}\sigma_{a_4}}_D$. We subtract this from $\sum_jG_D(a_1,a_j)G_D(a_k,a_l)$, use \eqref{eq:fourpoint}, and average over $a_1,\dots,a_4$ with the weight $U(a_1)\cdots U(a_4)$. The three values of
$j$ contribute equally, and we get $3\,G_D(U,U)\,\E[G_D(U,U)-G_{D-S}(U,U)]\ge 2\cJ_D(U,U,U,U)$.

For \eqref{eq:randomset2} fix a set $S$ and a vertex $v\notin S$. Let $D_0=D-S$ and $D_1=D$, and let $b_{ij}$ be the probability that the component of $v$ in the sum of independent sourceless currents on $D_i$ and $D_j$ does not meet $S$. By \eqref{eq:avoid}
\[
  b_{ij}=\sum_{C\ni v,\,C\cap S=\emptyset}w_v(C)\,\frac{Z_{D_i-C}}{Z_{D_i}}\,\frac{Z_{D_j-C}}{Z_{D_j}} .
\]
Hence $b_{01}^2\le b_{00}b_{11}\le b_{11}$ and
\begin{equation}\label{eq:q01}
  q_D(v,S)=1-b_{11}\le 1-b_{01}^2\le 2(1-b_{01}).
\end{equation}
If $v\in S$ we put $b_{01}=0$, and \eqref{eq:q01} is still true. Now let $S$ be the random set above. Given $S$, the current $n$ outside $S$ is a sourceless current on $D_0$. Add an independent sourceless current $n'$ on $D$. Then $1-b_{01}$ is the conditional probability that $v$ belongs to the component of $x$ in
$n+n'$. By \eqref{eq:visit1} the expectation of $1-b_{01}$ is $\sum_{x,y}U(x)U(y)G_D(x,v)G_D(v,y)/G_D(U,U)$. This proves \eqref{eq:randomset2}.

\step{Combination} Let $S$ be any set of vertices, and $S'=(S\cap B(Lr))\cup\partial B(Lr)$. Since $U$ is supported inside $B(Lr)$, we have $G_{D-S}(U,U)\ge G_{D-S'}(U,U)$. So by \cref{lem:prediction}
\[
  (G_D-G_{D-S})(U,U)\le P^D_{S\cap B(Lr)}(U)^2+P^D_{\partial B(Lr)}(U)^2 .
\]
For the second term let $\lambda$ be admissible. By \eqref{eq:massbound}, for $D$ large, $\norm\lambda_1\le Ca_{Lr}^{-1/2}$. Since $h\le Ca_{Lr}$ on $\partial B(Lr)$, the second term is at most $Ca_{Lr}$. We insert the random set $S$ and take expectations. By \eqref{eq:hitloss}, \eqref{eq:randomset1} and \eqref{eq:randomset2},
\[
  \cJ_D(U,U,U,U)\le\frac C{\cB_r}\sum_{v\in B((L+1)r)}h(v)^4+C\,a_r\,a_{Lr},
\]
because $G_D(U,U)\asymp a_r$. Let $D\uparrow\Z^3$. By the second inequality in \eqref{eq:apower}, which has been proved in \cref{lem:infrared}, $h(v)\le C(2^{-j}a_r+M^2)$ for $2^{j-1}r\le\abs v\le 2^jr$, $j\ge 1$. Hence
\[
  \frac{\cJ(U,U,U,U)}{a_r^2}\le\frac C{b_r}\Bigl(1+L^3\Bigl(\frac{M^2}{a_r}\Bigr)^4\Bigr)+C\Bigl(\frac1L+\frac{M^2}{a_r}\Bigr).
\]
Along our sequence the upper limit of the right side is at most $C/L$. Since $L$ is arbitrary, the left side tends to zero. So we have shown that $b_r\to\infty$ and $M^2/a_r\to0$ imply $\cJ(U_r,U_r,U_r,U_r)/a_r^2\to0$.

Finally let $A\ge 1$. Since $a_{Ar}\asymp_Aa_r$ and $\cB_{Ar}\ge\cB_r$, we have $b_{Ar}\ge c_Ab_r$, and the previous result applies to the sequence $Ar$ as well. As $Y=\abs{B(Ar)}\,U_{Ar}$ and $(r^3\chi_r)^2=r^{12}a_r^2$, the lemma follows.
\end{proof}

\paragraph{Clusters of currents in graphs with deleted vertices}
In the next step we have to estimate the probability that a component of two sourceless currents is large, and this after an arbitrary set of vertices has been deleted. As in the proof of \cref{lem:gaussian} let $\cC_v$ be the component of $v$ in the sum of two independent sourceless currents on a finite graph $H$, and let $q_H(v,S)$ be the probability that it meets the set $S$. The following bound is uniform in the deleted set. Its proof is a reflection argument for currents.

\begin{lemma}\label{lem:planehit}
Let $H$ be a finite subgraph of $\Z^3$ with couplings at most $\beta$. Let $E$ be a coordinate plane, let $v$ be a vertex of $H$ at distance $s\ge 1$ from $E$, and let $v'$ be its mirror image. Then
\begin{equation}\label{eq:planehit}
  q_H(v,E)\le 2\,G(v,v')\le Ca_s .
\end{equation}
Consequently the probability that $\cC_v$ contains a vertex outside $B(v,s-1)$ is at most $Ca_s$.
\end{lemma}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-fold}
\caption{The graphs in the proof of \cref{lem:planehit}. (a) The graph $F$ consists of the part $D$ of $H$ on the side of $v$, its mirror image $\theta D$, and the extra edges (dotted), which connect vertices of $E$ or lie on the other side. Corresponding edges of $D$ and $\theta D$ have the same coupling, and the total coupling between two neighbours is at most $\beta$. (b) After folding there are three families of copies over $D$: the current $X$ on $D$, and the parts
$Y$ and $Z$ of the current on $F$ that lie on $D$ and on $\theta D$.}
\label{fig:fold}
\end{figure}

\begin{proof}
\step{Making the graph symmetric} Let $D$ consist of the edges of $H$ that have at least one endpoint in the open half-space that contains $v$, together with their endpoints, some of which may lie in $E$. Let $\theta$ be the reflection in $E$. We choose a finite set $V$ of vertices with $\theta V=V$ which contains all vertices of $H$, and a graph $F$ on
$V$ with the following properties: on every pair of neighbours in $V$ the total coupling is at most $\beta$; $F$ contains $D$ and its mirror image $\theta D$; and $F$ contains all other edges of $H$. To achieve this we may use parallel edges: if the coupling of an edge of $D$ is smaller than the coupling of its mirror image in $H$, the difference is added on the other side as an additional parallel edge; if
it is larger, the coupling of the mirror image is increased. The edges of $F$ which do not belong to $D$ or to the copy $\theta D$ are called \emph{extra edges}. They connect vertices of $E$ or lie on the other side; see \cref{fig:fold}(a).

If $\cC_v$ does not meet $E$, it stays on the side of $v$. By \eqref{eq:avoid},
\[
  1-q_H(v,E)=\sum_Cw_v(C)\Bigl(\frac{Z_{H-C}}{Z_H}\Bigr)^2 ,
\]
where $C$ runs through sets on the side of $v$. If we pass from $H$ to $F$, the weights $w_v(C)$ do not change, and the quotients do not increase: the derivative of $\log(Z_{H-C}/Z_H)$ with respect to the coupling of an edge $\{x,y\}$ on the other side or in $E$ is $G_{H-C}(x,y)-G_H(x,y)\le 0$. So $q_H(v,E)\le q_F(v,E)$.

Let $b_{01}$ be the probability that the component of $v$ in the sum of independent sourceless currents on $D$ and on $F$ does not meet $E$. As in \eqref{eq:q01} we have $q_F(v,E)\le 2(1-b_{01})$, where now $D_0=D$. Therefore it is enough to show
\begin{equation}\label{eq:b01claim}
  1-b_{01}\le G_F(v,v').
\end{equation}
Indeed $G_F(v,v')\le G(v,v')$ by \ref{I-GKS}, and $G(v,v')=g(2s)\le Ca_s$ by \eqref{eq:firstpower} and \eqref{eq:doubling}.

\step{Three colours} Let $X$ be the sourceless current on $D$. We split the current on $F$ into its part $Y$ on $D$, its part on $\theta D$, and its values on the extra edges. Let $Z$ be the image of the second part under $\theta$. So $X$, $Y$ and $Z$ are currents on $D$ with the same couplings. We fix the values on the extra edges and the labelled sum
$m$ of $X,Y,Z$, and we count colourings of the copies of $m$ by the three colours $X,Y,Z$. For a vertex off $E$ on the side of $v$, the degree of the current on $F$ at this vertex is the degree of $Y$, and its degree at the mirror image is the degree of $Z$ plus a number that is determined by the extra edges. At a vertex of $E$ it is the degree of $Y+Z$ plus a number of this
kind. The degree of $m$ is fixed. So if there is at least one colouring for which both currents are sourceless, then the colourings with this property are characterised by
\begin{equation}\label{eq:parity}
  X\text{ has even degree everywhere, and } Y\text{ has even degree at all vertices off }E .
\end{equation}
In the same way, the colourings for which the current on $D$ has no sources and the current on $F$ has the sources $vv'$ are characterised by the following conditions: $X$ has even degree everywhere; among the vertices off $E$ the vertex $v$ is the only one at which $Y$ has odd degree; and the degree of $Z$ at $v$ has the other parity than in \eqref{eq:parity}. The total weight of these colourings, divided
by that of all colourings with \eqref{eq:parity}, is $G_F(v,v')$ after summation over $m$ and the values on the extra edges. So \eqref{eq:b01claim} follows if we find an injective map from
\[
  \mathcal A=\{\text{colourings with \eqref{eq:parity} for which a path in }X\cup Y\text{ joins }v\text{ to }E\}
\]
to the set $\mathcal A'$ of colourings of the second kind.

\step{The map} We fix an order of the vertices of $E$ and, for every labelled multigraph, a rule to choose simple paths in it. Let a colouring in $\mathcal A$ be given.
\begin{enumerate}[label=(\arabic*)]
\item Let $p$ be the first vertex of $E$ that is joined to $v$ in $X\cup Y$. Switch $X$ and $Y$ along the chosen path from $v$ to $p$ in $X\cup Y$. Now $X$ has the sources $v$ and $p$. In particular $X$ alone joins $v$ to $p$. Among the vertices off $E$ only $v$ has odd degree in $Y$.
\item Let $A$ be the union of those components of $X\cup Y$ that contain a vertex of $E$ preceding $p$. So $v\notin A$, and all copies that leave $A$ have the colour $Z$. Freeze all copies of colour $X$ and all copies with an endpoint in $A$. Among the remaining copies consider those of colour $Y$. Since no copy of colour $Y$ leaves $A$, their degree is
still odd at $v$ and even at all other vertices off $E$ that do not belong to $A$. Every component of a graph contains an even number of vertices of odd degree. So these copies of colour $Y$ join $v$ to $E$. Hence the set of all copies that are not frozen, regardless of their colours $Y$ or $Z$, contains a path from $v$ to $E$. Choose such a path according to our rule, stopped at its first vertex in $E$, and exchange
$Y$ and $Z$ on it. Afterwards $Y$ has even degree at all vertices off $E$, and the parity of the degree of $Z$ has changed at $v$, and at no other vertex off $E$.
\item The set $A$ is still the union of the components of $X\cup Y$ that contain a vertex of $E$ preceding $p$, because no copy at $A$ has been changed. Also $X$ still joins $v$ to $p$. So $p$ is still the first vertex of $E$ that is joined to $v$ in $X\cup Y$. Switch $X$ and $Y$ along the chosen path from $v$ to $p$ in the present union $X\cup Y$. Now $X$ has even
degree everywhere, and $v$ is the only vertex off $E$ where $Y$ has odd degree.
\end{enumerate}
The result belongs to $\mathcal A'$.

\step{Injectivity} From the image we know the final union $X\cup Y$. It is the same as before (3). So we know $p$ and the path in (3), and we can undo (3). Then we know $X$ and $A$, hence the set of frozen copies, and the set of the other copies without their colours. So we know the path in (2), and we can undo (2). The result is the situation after
(1). Since $X\cup Y$ did not change in (1), we know the path in (1), and we can undo (1). So the map is injective, and \eqref{eq:b01claim} is proved.

\step{The last statement} If $\cC_v$ contains a vertex outside $B(v,s-1)$, it meets one of the six coordinate planes at distance $s$ from $v$.
\end{proof}

\subsection{The scaling limit}
\label{sec:scaling}

\paragraph{Predictions with coefficients of both signs}
\Cref{lem:prediction} bounds the effect of a deletion from above. For the scaling limit we also need a bound from below, by predictions whose coefficients may have both signs. Such a bound is not true in general. \Cref{lem:signed} shows that it is true up to an error that is small if the four-point function is nearly Gaussian.

\begin{lemma}\label{lem:loss2}
Let $H$ be a finite graph without field, let $l$ be a vertex, let $\cC_l$ be the component of $l$ in the sum of two independent sourceless currents on $H$, and $\Delta=G_H-G_{H-\cC_l}$. Then, for all functions $u$ and all $Y\ge 0$,
\begin{equation}\label{eq:loss2}
  \E\,\Delta(u,u)=G_H(l,u)^2,\qquad \E\bigl[\Delta(Y,Y)^2\bigr]\le G_H(l,Y)\,\cJ_H(l,Y,Y,Y).
\end{equation}
\end{lemma}

\begin{proof}
Let $x,y$ be vertices. Given $\cC_l$ the currents on $H-\cC_l$ are independent and sourceless. So $\E\,G_{H-\cC_l}(x,y)$ is the mass of the pairs with sources $xy$ and $\emptyset$ for which the component $\cC$ of $x$ does not contain $l$, that is,
\[
  \E\,G_{H-\cC_l}(x,y)=W_{xy}(l\notin\cC)=G_H(x,y)-G_H(x,l)G_H(l,y)
\]
by \eqref{eq:visit1}. This is $\E\Delta(x,y)=G_H(x,l)G_H(l,y)$, and the first statement follows by linearity. For a third vertex $i$ we obtain in the same way, using \eqref{eq:visit1} on $H-\cC_l$,
\[
  \E\bigl[G_{H-\cC_l}(x,i)G_{H-\cC_l}(i,y)\bigr]=W_{xy}(i\in\cC,\ l\notin\cC)=W_{xy}(i\in\cC)-W_{xy}(i,l\in\cC).
\]
We write $G_{H-\cC_l}=G_H-\Delta$ on the left side, expand the product, and insert $\E\Delta(x,i)=G_H(x,l)G_H(l,i)$ and $\E\Delta(i,y)=G_H(i,l)G_H(l,y)$. On the right side we insert \eqref{eq:visit1} and \eqref{eq:visit2}. All products of two-point functions cancel, and we get
\[
  \E\bigl[\Delta(i,x)\Delta(i,y)\bigr]=\int d_{\cC}(i,l)^2\,dW_{xy}\le G_H(i,l)\,\cJ_H(x,y,i,l),
\]
where the last step uses $0\le d_{\cC}(i,l)\le G_H(i,l)$ and \eqref{eq:lossJ}. Multiply by $Y(x)Y(y)$ and sum: $\E[\Delta(i,Y)^2]\le G_H(i,l)\cJ_H(Y,Y,i,l)$. By the triangle inequality in $L^2$ and the Cauchy--Schwarz inequality,
\[
  \E\bigl[\Delta(Y,Y)^2\bigr]^{1/2}\le\sum_iY(i)\bigl(G_H(i,l)\cJ_H(Y,Y,i,l)\bigr)^{1/2}\le\bigl(G_H(Y,l)\,\cJ_H(Y,Y,Y,l)\bigr)^{1/2}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:signed}
Let $L\ge 1$ and $r\ge s\ge 1$ be integers, let $S\subseteq B(Lr)$, and put $\delta_r=\cJ(Y,Y,Y,Y)/(r^3\chi_r)^2$ with $Y=\indic{B((L+1)r)}$. Let $f,b:\Z^3\to\R$ with $0\le f\le\indic{B(Lr)}$ and $\abs b\le\indic{B(Lr)}$, and suppose that $B(l,s)\subseteq S$ for all $l\in\supp b$. Then
\begin{equation}\label{eq:signed}
  G_{\Z^3-S}(f,f)\le G(f-b,f-b)+C_L\,\chi_r\,\norm b_1\Bigl(\delta_r\,\frac{a_s}{a_r}\Bigr)^{1/4},
\end{equation}
where $G_{\Z^3-S}$ is the limit of the two-point functions $G_{B(n)-S}$ as $n\to\infty$.
\end{lemma}

\begin{proof}
Let $D=B(n)$ be a large free box. For $0\le t\le 1$ let
\[
  \Upsilon(t)=\min_{A\subseteq S}G_{D-A}(f-tb,f-tb).
\]
This is a minimum of finitely many quadratic polynomials in $t$. So $\Upsilon$ is continuous, and for all but finitely many $t$ its derivative is $-2G_H(b,u)$, where $H=D-A$ is a graph that attains the minimum, and $u=f-tb$. We estimate $G_H(l,u)$ for $l\in\supp b$. If $l$ has been deleted, this number is zero. Otherwise let $\cC_l$ and $\Delta$ be as in \cref{lem:loss2}. If
$\cC_l\subseteq S$, then $H-\cC_l=D-(A\cup\cC_l)$ is also a competitor in the minimum, and $\Delta(u,u)=G_H(u,u)-G_{H-\cC_l}(u,u)\le 0$. If $\cC_l\not\subseteq S$, we use that $\Delta\ge 0$ entrywise and $\abs u\le 2\,\indic{B(Lr)}=:2Y_0$; so $\Delta(u,u)\le 4\Delta(Y_0,Y_0)$. By \cref{lem:loss2} and the Cauchy--Schwarz inequality
\[
  G_H(l,u)^2=\E\Delta(u,u)\le 4\,\E\bigl[\Delta(Y_0,Y_0)^2\bigr]^{1/2}\PP(\cC_l\not\subseteq S)^{1/2}.
\]
Since $B(l,s)\subseteq S$, \cref{lem:planehit} gives $\PP(\cC_l\not\subseteq S)\le Ca_{s}$. Next, $G_H(l,Y_0)\le G(l,Y_0)\le C_L\chi_r$ by \ref{I-GKS} and doubling. By \cref{lem:Jmon} and translation invariance $\cJ_H(l,Y_0,Y_0,Y_0)\le\cJ(l,Y_0,Y_0,Y_0)\le\cJ(l+w,Y,Y,Y)$ for all $w\in B(r)$. The points $l+w$ are different from each other and lie in $B((L+1)r)$. So
\[
  r^3\,\cJ_H(l,Y_0,Y_0,Y_0)\le\cJ(Y,Y,Y,Y)=\delta_r\,(r^3\chi_r)^2 .
\]
Using $r^3=\chi_r/a_r$ we get
\[
  G_H(l,u)^4\le 16\cdot C_L\chi_r\cdot\delta_r\,r^3\chi_r^2\cdot Ca_s=C'_L\,\chi_r^4\,\delta_r\,\frac{a_s}{a_r}.
\]
Hence $\abs{\Upsilon'(t)}\le 2\norm b_1C_L\chi_r(\delta_ra_s/a_r)^{1/4}$. Now integrate over $t\in[0,1]$. Since $f\ge 0$, we have $\Upsilon(0)=G_{D-S}(f,f)$ by \ref{I-GKS}, and $\Upsilon(1)\le G_D(f-b,f-b)$. Let $D\uparrow\Z^3$.
\end{proof}

By scaling, \cref{lem:signed} also holds if $0\le f\le K\indic{B(Lr)}$ and $\abs b\le K\indic{B(Lr)}$ for a fixed number $K$; then the constant depends on $K$, too.

\paragraph{The limit of the two-point function}
We now consider a sequence that satisfies the two assumptions of \cref{lem:gaussian}: the normalised bubble $b_{r_i}$ tends to infinity, and $M(\beta_i)^2/a_{r_i}$ tends to zero. We identify the scaling limit of the two-point function along this sequence. In the proof of \cref{prop:twopoint} below this will lead to a contradiction, and we shall conclude that there is no such sequence.

\begin{lemma}\label{lem:newton}
Let $(\beta_i,r_i)$ be as in \cref{lem:gaussian}. Then a subsequence has the following property. The measures
\[
  K_r=\frac1{\chi_r}\sum_{z\in\Z^3}G(z)\,\delta_{z/r},\qquad r=r_i,
\]
converge vaguely to a measure with density $c/\norm x_2$, where $c>0$ is determined by the condition that the cube $[-1,1]^3$ has mass one.
\end{lemma}

Here \emph{vague} convergence means that the integrals of all continuous functions with compact support converge. Since the limit gives no mass to the boundary of a cube, the masses of all cubes converge as well.

\begin{proof}
We omit the index $i$. Since $G(0)=1$ and $G\le1$, we have $a_r\ge r^{-3}$ and $\cB_r\le\chi_r=r^3a_r$. Hence $b_r\le a_r^{-1}\le r^3$, and so $r\to\infty$.

\step{Compactness} For $z\neq0$ we have $G(z)/\chi_r\asymp r^{-3}a_{\abs z}/a_r$ by \eqref{eq:firstpower}. By \eqref{eq:firstpower} and \eqref{eq:apower} (second part) $a_{\abs z}/a_r$ is at most $C(r/\abs z)^{2-\eta}$ for $\abs z\le r$, and at most $Cr/\abs z+CM^2/a_r$ for $\abs z\ge r$. For bounds from below note that $\chi^T_r/\chi_r\to1$, because $M^2/a_r\to0$. So \eqref{eq:chiT} gives $a_{\abs z}\ge cr\abs z^{-1}a_r$
for $\abs z\le r$ and $r$ large, and \eqref{eq:firstpower} gives $a_{\abs z}\ge c(r/\abs z)^{2-\eta}a_r$ for $\abs z\ge r$. The mass of $K_r$ on the cube $[-v,v]^3$, $v\le 1$, is at most $C(v+r^{-1})^{1+\eta}$. Hence along a subsequence $K_r$ converges vaguely to a measure with a density $K(x)$ that satisfies
\begin{equation}\label{eq:Kbounds}
  \begin{aligned}
  c\abs x^{-1}&\le K(x)\le C\abs x^{-2+\eta} &&(0<\abs x\le 1),\\
  c\abs x^{-2+\eta}&\le K(x)\le C\abs x^{-1} &&(\abs x\ge 1).
  \end{aligned}
\end{equation}
For a real function $f\in C_c^\infty(\R^3)$ let $f_r(z)=f(z/r)$, $z\in\Z^3$. Since $f$ is uniformly continuous,
\begin{equation}\label{eq:Kform}
  \frac{G(f_r,g_r)}{r^3\chi_r}\longrightarrow(f,g)_K=\iint f(x)K(x-y)g(y)\,dx\,dy .
\end{equation}
The form $(\cdot,\cdot)_K$ is positive semidefinite. Let $\cH$ be the real Hilbert space that arises from $C_c^\infty(\R^3)$ by dividing out the functions of norm zero and completing. It is separable.

\step{Deleting a shell} Fix $x_0\in\R^3$ and $v>0$. For $0<t<v/2$ let $S_t=\{x\in\R^3:\bigl|\abs{x-x_0}-v\bigr|<t\}$; this is the region between two cubes. Let $\cH_t\subseteq\cH$ be the closed span of the functions in $C_c^\infty(S_t)$ and $\Pi_t$ the orthogonal projection onto $\cH_t$. For every $f$ the function $t\mapsto\norm{\Pi_tf}_K$ is nondecreasing. So for all $t$ outside a countable set it is
right-continuous at $t$, simultaneously for all $f$ in a countable dense subset of $\cH$ and hence for all $f\in\cH$. Fix such a $t$. Let $S^{(r)}=\{z\in\Z^3:z/r\in S_t\}$. We claim that for all $f\in C_c^\infty(\R^3)$ with $f\ge 0$
\begin{equation}\label{eq:shelllimit}
  \lim_{r}\frac{(G-G_{\Z^3-S^{(r)}})(f_r,f_r)}{r^3\chi_r}=\norm{\Pi_tf}_K^2 .
\end{equation}

\emph{Lower bound.} Let $b\in C_c^\infty(S_t)$ be real. The distance of $\supp b$ to the complement of $S_t$ is positive. So we can apply \cref{lem:signed} to $f_r$ and $b_r$ with $s=\floor{cr}$ for a small $c>0$, and with a fixed large $L$. We have $\norm{b_r}_1\le Cr^3$, the quotient $a_s/a_r$ is bounded, and $\delta_r\to0$ by \cref{lem:gaussian}. Hence the lower limit of the left side of
\eqref{eq:shelllimit} is at least $(f,f)_K-(f-b,f-b)_K=2(f,b)_K-(b,b)_K$. The supremum over $b$ is $\norm{\Pi_tf}_K^2$.

\emph{Upper bound.} We may pass to a subsequence along which the left side of \eqref{eq:shelllimit} converges to its upper limit. By \cref{lem:prediction} there are functions $\lambda_r\ge 0$ with support in $S^{(r)}$ and $G(\lambda_r,\lambda_r)=r^3\chi_r$ such that the left side of \eqref{eq:shelllimit} is at most $\bigl(G(f_r,\lambda_r)/(r^3\chi_r)\bigr)^2$. (If $S^{(r)}$ is finite, as it is here, the supremum in \eqref{eq:predictor} is a maximum.) The numbers $G(x,y)$ with $x,y\in S^{(r)}$ are at least $c\,a_r$, with $c$ depending on $x_0$ and
$v$. So $\norm{\lambda_r}_1\le Cr^3$. Let $0<\eps<\min(t,v/2-t)$, let $\kappa\ge 0$ be a smooth function with support in $\{\abs x\le\eps/2\}$ and $\kappa(0)>0$, and let $b_r=p_r*\lambda_r$ be the convolution of $\lambda_r$ with the probability weights $p_r(z)=\kappa(z/r)/\sum_w\kappa(w/r)$. By translation invariance and the triangle inequality $G(b_r,b_r)\le G(\lambda_r,\lambda_r)$. Moving the convolution to $f_r$ and using that $f$ is
Lipschitz continuous with compact support, we get
\[
  \abs{G(f_r,\lambda_r)-G(f_r,b_r)}\le C_f\,\eps\,\chi_r\norm{\lambda_r}_1\le C_f\,\eps\,r^3\chi_r .
\]
For fixed $\eps$ the functions $b_r$, regarded as functions of $z/r$, are restrictions of smooth functions with support in a fixed compact subset of $S_{t+\eps}$, and all their derivatives are bounded uniformly in $r$, because $\norm{\lambda_r}_1\le Cr^3$ and the weights $p_r$ are at most of order $r^{-3}$. So along a further subsequence they converge uniformly to a function $b\in C_c^\infty(S_{t+\eps})$ with $\norm b_K\le 1$. Hence the upper limit of $G(f_r,\lambda_r)/(r^3\chi_r)$ is at most $(f,b)_K+C_f\eps\le\norm{\Pi_{t+\eps}f}_K+C_f\eps$.
Let $\eps\downarrow0$ and use the choice of $t$.

\step{Inside and outside are orthogonal} Let $f,g\ge 0$ be test functions with supports inside and outside the shell $S_t$, respectively. For large $r$ the set $S^{(r)}$ separates the supports of $f_r$ and $g_r$. So $G_{\Z^3-S^{(r)}}(f_r,g_r)=0$. Applying \eqref{eq:shelllimit} to $f$, $g$ and $f+g$ we get $(f,g)_K=(\Pi_tf,\Pi_tg)_K$, that is,
\[
  \bigl((1-\Pi_t)f,(1-\Pi_t)g\bigr)_K=0 .
\]
This extends to all test functions with such supports, since each of them is a difference of two nonnegative ones. Let $\mathcal I$ and $\mathcal O$ be the closed spans of the functions $(1-\Pi_t)f$ and $(1-\Pi_t)g$. We have
\begin{equation}\label{eq:decomposition}
  \cH=\cH_t\oplus\mathcal I\oplus\mathcal O .
\end{equation}
To see that the sum is dense, take a test function and cut it off smoothly near the two boundary surfaces of $S_t$. The change has small norm, because $K$ is locally integrable.

\step{Fourier transform} Let $\hat f(\xi)=\int f(x)e^{-i\xi\cdot x}dx$. If we replace $G$ by $T$ in the definition of $K_r$, the integral of a Schwartz function $f$ changes by at most $C_fM^2/a_r\to0$. So the Fourier transform of $K$, in the sense of tempered distributions, is the limit of the nonnegative functions $\rho_r(\xi)=F(\xi/r)/\chi_r$. By \cref{lem:fourier} and \eqref{eq:chiF},
\[
  c\min(1,\abs\xi^{-2})\le\rho_r(\xi)\le C\max(1,\abs\xi^{-2})\qquad(0<\norm\xi_1\le\tfrac12\pi r)
\]
if $r$ is large enough. Indeed $F(\xi/r)$ lies between $\frac14F_*(\norm\xi_1/r)$ and $F_*(\abs\xi/r)$, and we can compare $F_*(u/r)$ with $F_*(1/r)\asymp\chi^T_r$, because $F_*(u)$ is nonincreasing and $u^2F_*(u)$ is nondecreasing. These bounds also hold for $\xi$ close to the origin. So on every compact subset of $\R^3$ the functions $\rho_r$ are bounded by one integrable function, and their limit has no atom at the
origin. Hence $\hat K$ is a function $\rho$ that satisfies the same bounds almost everywhere. In particular $1/\rho(\xi)\le C(1+\abs\xi^2)$, and $(f,g)_K=(2\pi)^{-3}\int\overline{\hat f}\,\hat g\,\rho\,d\xi$.

Recall that $\cH$ is a real Hilbert space, which arises from real test functions. Let $L^2_*$ be the real space of all $g\in L^2(\rho\,d\xi)$ with $g(-\xi)=\overline{g(\xi)}$. For real $u\in C_c^\infty(\R^3)$ the function $\hat u/\rho$ belongs to $L^2_*$, because $\rho$ is even. The Fourier transforms of real functions in $C_c^\infty(\R^3)$ are dense in $L^2_*$. Indeed, the Schwartz functions are dense in $L^2(\rho\,d\xi)$, and so are the Fourier transforms of complex-valued functions in $C_c^\infty(\R^3)$. If $\hat f_n\to g\in L^2_*$ for such functions $f_n$, then the Fourier transforms of the real functions $\operatorname{Re}f_n$, which are equal to $\frac12\bigl(\hat f_n(\xi)+\overline{\hat f_n(-\xi)}\bigr)$, converge to $g$ as well. Hence there is $\ell_u\in\cH$ with
\[
  (\ell_u,f)_K=\int uf\,dx\qquad(f\in C_c^\infty(\R^3)\text{ real}).
\]

\step{Locality} Let $u$ and $v$ be real test functions whose supports lie in two cubes at positive distance from each other. Choose a shell $S_t$, with $t$ outside the exceptional set, such that the support of $u$ lies inside and the support of $v$ outside the shell. Then $\ell_u$ is orthogonal to $\cH_t$ and to all test functions with support outside the shell. So it is orthogonal to
$\cH_t\oplus\mathcal O$. In the same way $\ell_v$ is orthogonal to $\cH_t\oplus\mathcal I$. By \eqref{eq:decomposition}
\[
  0=(\ell_u,\ell_v)_K=(2\pi)^{-3}\int\overline{\hat u(\xi)}\,\hat v(\xi)\,\frac{d\xi}{\rho(\xi)} .
\]
By a partition of unity this holds whenever $u$ and $v$ have disjoint compact supports. We let $u$ run through an approximation of the unit mass at the origin, and let $v$ be supported away from the origin. Since $1/\rho$ is bounded by a polynomial, the limit gives $\int\hat v/\rho\,d\xi=0$. So the inverse Fourier transform of $1/\rho$ is a distribution that is supported at the origin. Such a distribution is a finite combination of derivatives of the
unit mass. Hence $1/\rho$ is a polynomial. It is invariant under permutations and sign changes of the coordinates, it grows at most quadratically, and it is nonnegative. So $1/\rho(\xi)=c_0+c_1\norm\xi_2^2$ with $c_0,c_1\ge 0$.

If $c_0>0$, then $\rho$ is bounded. This would imply that $\int e^{-\norm x_2^2/A^2}K(x)\,dx$ stays bounded as $A\to\infty$, because the Fourier transform of $e^{-\norm x_2^2/A^2}$ has a bounded $L^1$-norm. But this integral is at least $cA^{1+\eta}$ by \eqref{eq:Kbounds}. So $c_0=0$ and $c_1>0$. Therefore $\rho(\xi)=c_1^{-1}\norm\xi_2^{-2}$, and $K$ is a multiple of $\norm x_2^{-1}$. By the definition of $K_r$ the cube $[-1,1]^3$ has mass one.
\end{proof}

\begin{proof}[Proof of \cref{prop:twopoint}]
\step{A recursion for the normalised bubble} We claim that there is a constant $H<\infty$ such that for all $\beta\in(\beta_c,\beta_0]$ and all powers of two $r\ge 2$
\begin{equation}\label{eq:halving}
  b_r>H\ \text{ and }\ \frac{M^2}{a_r}<\frac1H\quad\Longrightarrow\quad \frac{(r/2)^3a_{r/2}^2}{r^3a_r^2}\le\frac34 .
\end{equation}
Otherwise there is a sequence $(\beta_i,r_i)$ with $b_{r_i}\to\infty$ and $M^2/a_{r_i}\to0$ for which the quotient is larger than $\frac34$. These are the assumptions of \cref{lem:newton}. So we have, along a subsequence, $\chi_{r/2}/\chi_r\to\int_{[-1/2,1/2]^3}\frac c{\norm x_2}dx=\frac14$. Since $r^3a_r^2=\chi_r^2/r^3$, the quotient in \eqref{eq:halving} converges to $8\cdot\frac1{16}=\frac12$, a contradiction.

By \eqref{eq:firstpower} the sum of $G(x)^2$ over $r/2<\abs x\le r$ is at most $Cr^3a_r^2$. So
\[
  b_r\le C+b_{r/2}\,\frac{(r/2)^3a_{r/2}^2}{r^3a_r^2},
\]
and \eqref{eq:halving} implies
\begin{equation}\label{eq:brec}
  b_r\le C_0+\tfrac34b_{r/2}\qquad\text{if } a_r\ge HM^2\text{ and }r\ge 2\text{ is a power of two},
\end{equation}
where $C_0$ also takes care of the case $b_r\le H$, and $H$ has been increased slightly.

\step{The normalised bubble is bounded} By the second inequality in \eqref{eq:apower}, $a_r\le C(a_s+M^2)$ for $s\le r$. So there is $H'\ge H$ such that $a_r\ge H'M^2$ implies $a_s\ge HM^2$ for all $s\le r$. If $r$ is a power of two with $a_r\ge H'M^2$, we iterate \eqref{eq:brec} and obtain $b_r\le 4C_0+b_1\le C$.

Now let $a_r<H'M^2$. Let $s$ be the largest power of two with $s\le r$ and $a_s\ge H'M^2$, if there is one. Then $s<r$ and $a_s\le 8a_{2s}\le 8H'M^2$. So $\cB_s=b_ss^3a_s^2\le Cs^3M^4$. For the powers of two $l$ with $s<l\le r$ we have $a_l<H'M^2$, and the sum of $G^2$ over $l/2<\abs x\le l$ is at most $Cl^3M^4$. Altogether $\cB_r\le Cr^3M^4\le Cr^3a_r^2$ by \eqref{eq:alimit}. If there is no such
$s$, then $1\le a_1<H'M^2$, and the sum of $G^2$ over $B(1)$ is at most $27\le CM^4$. So we get the same conclusion. Hence $b_r\le C$ for all powers of two, and by doubling for all real $r\ge 1$. This is the second part of \eqref{eq:Ga}; the first part is \eqref{eq:firstpower}.

\step{The exponent} For a power of two $r\ge 2$ we have $\cB_r-\cB_{r/2}\ge cr^3a_r^2\ge c'\cB_r$. Hence $\cB_{r/2}\le(1-c')\cB_r$, and $\cB_s\le C(s/t)^\gamma\cB_t$ for $s\le t$ with some $\gamma>0$. Since $\cB_s\asymp s^3a_s^2$, we get
\[
  \frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{(3-\gamma)/2}.
\]
This is the first part of \eqref{eq:apower}, with $\eps=\gamma/2$; we may assume that $\eps<\frac12$. The remaining part of \eqref{eq:apower} and \eqref{eq:Tinfrared} were proved in \cref{lem:infrared}.

\step{The length $R$} By \eqref{eq:alimit} the set in \eqref{eq:R} is not empty. Since $a_R\ge R^{-3}$, we have $R^{-3}\le 1000M^2$, and $R\to\infty$ as $\beta\downarrow\beta_c$ by \ref{O-cont}. We may assume $R\ge 2$. By the definition of $R$ and since $\chi_s$ is nondecreasing in $s$,
\begin{equation}\label{eq:aR}
  a_R=\frac{\chi_R}{R^3}\ge\frac{\chi_{R-1}}{R^3}>\Bigl(\frac{R-1}R\Bigr)^3\cdot1000M^2\ge125\,M^2 ,
\end{equation}
and $a_s>1000M^2$ for $s<R$. So for $s\le R$ we have $M^2\abs{B(s)}\le 27M^2s^3\le\frac12\chi_s$, that is, $\chi^T_s\ge\frac12\chi_s$. For $s\le t\le R$ it follows from \eqref{eq:chiT} that $\chi_t\le 2\chi^T_t\le C(t/s)^2\chi_s$, and this is \eqref{eq:alower} for $t\le R$. If $R<t\le AR$, then $8M^2\le a_t\le C_AM^2$ by \eqref{eq:alimit} and doubling, and \eqref{eq:alower} follows from the
case $t=R$.
\end{proof}

%% file: sections/05-onearm.tex
\section{One arm, separated sets and the exponent}
\label{sec:onearm}

In this section we prove the estimates for local events on scales up to $R$. They say that the model behaves on these scales as one expects for a critical model: the probability of a long arm is of the order of the square root of the two-point function, a box cannot influence distant spins too much,
and the joint law of the spins in two separated sets is comparable with the product of the two marginal laws. The last statement is true for arbitrary configurations, even if their probabilities are extremely small. This is important for the applications in \cite{Roughening}. The results contain \cref{thm:thin} and the parts \ref{be:sets} and \ref{be:free} of \cref{thm:below}, and also part \ref{be:arm}, apart from a simple lower bound that is given in \cref{sec:proofbelow}. In \cref{sec:strict} we improve the lower bound for the exponent of the two-point function.

Let $b_+=\frac32-\eps$ with the constant $\eps$ of \cref{prop:twopoint}. We shall use the following consequence of \cref{prop:twopoint} without further mention: for every $A\ge 1$
\begin{equation}\label{eq:apowers}
  c_A\,\frac ts\le\frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{b_+}\quad(1\le s\le t\le AR),\quad b_+<\tfrac32,\quad a_1\asymp1,\quad \sum_{\abs x\le s}G(x)^2\le Cs^3a_s^2 .
\end{equation}

\paragraph{One arm}
For $s\ge 1$ let $m^+_s$ be the magnetisation at the centre of a box with plus boundary conditions,
\[
  m^+_s=\av{\sigma_0\mid\partial B(s)^+}_{B(s)}=\phi^{\wired}_{B(s)}(0\conn\partial B(s)).
\]
By \ref{I-FKG} it is nonincreasing in $s$ and converges to $M$.

\begin{proposition}[One arm]\label{prop:onearm}
We have $m^+_s\le C\sqrt{a_s}$ for $1\le s\le R$, and $m_R^+\asymp M$.
\end{proposition}

\paragraph{Local comparison}
The second statement concerns graphs that look like the lattice in a box, whereas outside this box they are arbitrary.

\begin{proposition}[Local comparison]\label{prop:local}
There are constants $C_*\ge 1$ and $c_*\in(0,1)$ with the following properties. Let $1\le u\le c_*R$, let $D$ be a finite graph without field that is homogeneous in $B(x,C_*u)$, and let $g$ be a vertex of $D$ outside $B(x,C_*u-1)$. Then for all $w,z\in B(x,u)$
\begin{align}
  &G_D(w,z)\asymp a_{\abs{w-z}}, \label{eq:localG}\\
  &G_D(g,w)\le C\,G_D(g,z), \label{eq:harnack}\\
  &\phi_D(g\conn B(x,u))\le C\,\frac{G_D(g,z)}{\sqrt{a_u}} . \label{eq:hitbox}
\end{align}
\end{proposition}

Inequality \eqref{eq:harnack} is a Harnack inequality: seen from $g$, all points of the box are equivalent, up to constants. Inequality \eqref{eq:hitbox} has the following meaning. If the cluster of $g$ meets the box $B(x,u)$, then it contains a given point of this box with a conditional probability of order at least $\sqrt{a_u}$.

\paragraph{Separated sets}
For a set $P$ of vertices and $\eta\in\{-1,1\}^P$ we write $\{\sr{P}=\eta\}$ for the event that $\sigma_x=\eta_x$ for all $x\in P$.

\begin{proposition}[Spins in separated sets]\label{prop:separated}
Let $D$ be a finite subgraph of $\Z^3$ with couplings in $[0,\beta]$, with an arbitrary real field, and possibly with some of the spins fixed, and let $\pi$ be the corresponding law. Let $P$ and $Q$ be disjoint sets of vertices whose spins are not fixed.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{sep:one} If $P\subseteq B(x,u)$ and $Q\cap B(x,L-1)=\emptyset$ with $1\le u$ and $C_*u\le L\le c_*R$, then for all $\eta\in\{-1,1\}^P$ and $\zeta\in\{-1,1\}^Q$
  \begin{equation}\label{eq:separated}
    \biggl|\log\frac{\pi(\sr{P}=\eta,\ \sr{Q}=\zeta)}{\pi(\sr{P}=\eta)\,\pi(\sr{Q}=\zeta)}\biggr|\le C\sqrt{\frac{a_L}{a_u}} .
  \end{equation}
\item\label{sep:two} If moreover $Q\subseteq B(y,v)$ with $1\le v$ and $C_*v\le L$, then the left side of \eqref{eq:separated} is at most $Ca_L/\sqrt{a_ua_v}$.
\item\label{sep:prop} Let $\kappa\in(0,1)$. If $\diam P\le L/\kappa$ and $\dist(P,Q)\ge\kappa L$ with $1\le L\le c_*R$, then the left side of \eqref{eq:separated} is at most a constant that depends only on $\kappa$.
\end{enumerate}
\end{proposition}

Vertices whose spins are fixed can be omitted from $P$ and $Q$. This does not increase the diameters and does not decrease the distances, and if $\eta$ and $\zeta$ agree with the fixed spins, the events $\{\sr{P}=\eta\}$ and $\{\sr{Q}=\zeta\}$ do not change. So we can apply the proposition also if some of the spins in $P$ and $Q$ are fixed.

We shall mostly use the following version on the scale $R$. For positive integers $N_1,N_2,N_3$ let $\Z^3/\!\!\sim$ be the periodic lattice in which $x$ and $x+N_ie_i$ are identified for some of the directions $i$; the number $N_i$ is called the period in this direction.

\begin{corollary}[Comparison at distance of order $R$]\label{cor:K1}
Let $A\ge 1$ and $\rho\in(0,1]$. There is $C_{A,\rho}<\infty$ with the following property. Let $D$ be a subgraph of $\Z^3$, or of a periodic lattice whose periods are at least $\rho R$, with couplings in $[0,\beta]$, with an arbitrary field, and possibly with some of the spins fixed, and let $\pi$ be the corresponding law. Let
$P$ and $Q$ be disjoint sets of vertices with $\diam P\le AR$ and $\dist(P,Q)\ge\rho R$. Then
\begin{equation}\label{eq:K1}
  e^{-C_{A,\rho}}\,\pi(\cE)\,\pi(\cF)\le\pi(\cE\cap\cF)\le e^{C_{A,\rho}}\,\pi(\cE)\,\pi(\cF)
\end{equation}
for all events $\cE$ that depend only on $\sr{P}$ and all events $\cF$ that depend only on $\sr{Q}$.
\end{corollary}

Here $D$ may be infinite; then $\pi$ is a Gibbs measure. This version will follow from the finite one, because only a finite neighbourhood of $P$ enters the proof.

\paragraph{Thin graphs}
The last result says that correlations decay exponentially in a graph that is thin compared with $R$. For disjoint sets $P,Q$ of vertices of a finite graph $D$ without field let $G_D[P,Q]$ be the correlation of the two vertices that arise when $P$ and $Q$ are identified to one vertex each; if one of the sets is empty,
we put $G_D[P,Q]=0$. Equivalently, by the symmetry $\sigma\mapsto-\sigma$,
\begin{equation}\label{eq:twoend}
  \frac14\log\frac{\pi_D(P^+\cap Q^+)\,\pi_D(P^-\cap Q^-)}{\pi_D(P^+\cap Q^-)\,\pi_D(P^-\cap Q^+)}=\arctanh G_D[P,Q].
\end{equation}

\begin{proposition}[Thin graphs]\label{prop:thin}
For every integer $b\ge 1$ there are constants $c_0,\delta_0\in(0,1)$ and $c,C>0$ with the following property. Let $1\le w\le\delta_0R$. Let $D$ be a finite subgraph of $\Z^3$, or of a periodic lattice with periods at least $4c_0R$, with couplings in $[0,\beta]$ and without field, and suppose that for every vertex $v$ of $D$ the
vertices of $D$ in $B(v,c_0R)$ have distance at most $w$ from the union of $b$ coordinate planes, which may depend on $v$. Then for all disjoint sets $P,Q$ of vertices of $D$
\begin{equation}\label{eq:thin}
  G_D[P,Q]\le C\,n_w(P)\,\exp\Bigl(-c\,\frac{\dist(P,Q)}w\Bigr),
\end{equation}
where $n_w(P)$ is the smallest number of sets of diameter at most $w$ whose union is $P$.
\end{proposition}

For a graph near a single plane, or near several parallel planes, the reason is simple. One can place many disjoint translates of it next to each other in the lattice. By \cref{prop:separated} the effective coupling between the two ends of the union of all these graphs, that is, the number in \eqref{eq:twoend}, is bounded, and each of them contributes the same amount to it; so the coupling that is due to one of them is small. If planes with different directions occur, there need not be such translates: the union of two perpendicular planes meets each of its translates. Then we consider an annulus around $P$ and first delete in it the vertices that are not close to two planes with different directions; near them the graph looks like a union of parallel layers, and the error is small. What remains in the annulus has disjoint translates in the direction $(1,1,1)$, because two pairs of directions in three dimensions have a direction in common; see \cref{sec:thin}.

\paragraph{Plan}
\Cref{sec:fourcurrents} contains the proof of \cref{prop:onearm}. It begins with an inequality for the four-point function, which implies that in the free state the average spin in a box is small with a very high probability. On the other hand, pinning a distant surface increases the probability of an event in the box at most by a factor that can be estimated
by an entropy argument. In \cref{sec:pinnedbox} we study boxes in which all spins are pinned, and we prove \cref{prop:local,prop:separated} and \cref{cor:K1}. \Cref{sec:thin} is devoted to thin graphs, and \cref{sec:strict} to the exponent. Parts of the argument follow \cite{LiMeiXia}, \cite{HuangCFT}, \cite{CLMX} and \cite{GoelThermal}. Bounds of the same type as in \cref{prop:onearm,prop:separated} are contained in \cite[Theorem~2.5]{GoelMag}, for $\beta>\beta_c$ close to $\beta_c$ and up to a small multiple of a length that is defined in a different way; for the critical model see also \cite[Section~14]{HuangCFT}.

\subsection{The probability of a long arm}
\label{sec:fourcurrents}

We begin with an inequality for four currents.

\begin{lemma}\label{lem:fourcurrents}
Let $H$ be a finite graph without field, $f\ge 0$, $q(z)=G_H(f,z)$, and let $Q$ be a set of vertices. Then
\begin{equation}\label{eq:fourcurrents}
  \Bigl(\sum_{z\in Q}q(z)^2\Bigr)^2\le 8\,\cJ_H(f,f,f,f)\sum_{z,w\in Q}G_H(z,w)^2 .
\end{equation}
\end{lemma}

Let for instance $H$ be a large box of the lattice, let $f$ be the uniform probability on a smaller box with radius $r$ in its centre, and let $Q$ be this smaller box. Then the lemma says that the four-point function cannot be nearly Gaussian, that is, $\cJ_H$ cannot be much smaller than its largest possible value, unless the normalised bubble $b_r$ of \cref{sec:bubble} is large. This complements \cref{lem:gaussian}.

\begin{proof}
\step{Numbers of colourings} Let $a_1,\dots,a_4$ be four marks, that is, vertices that need not be different, and let $m$ be a labelled multigraph. We consider colourings of the copies of $m$ by four colours $1,2,3,4$. Let $\tau$ be one of the three pairings $ij|kl$ of the marks. Let $N_\tau$ be the number of colourings for which the
colours have the sources $a_ia_j$, $a_ka_l$, $\emptyset$, $\emptyset$, in this order. Let $N_0$ be the number of those among them for which all four marks lie in one component of the union of the colours $1$ and $2$. Let $N'$ be the number of colourings with sources $a_1a_2a_3a_4,\emptyset,\emptyset,\emptyset$. If we fix the colours $3$ and $4$ and switch the
colours $1$ and $2$, as in the proof of \eqref{eq:fourpoint}, we see that $N_0$ does not depend on $\tau$, and that
\begin{equation}\label{eq:N0}
  N'=\sum_\tau N_\tau-2N_0 .
\end{equation}
We claim that for two different pairings $\tau,\rho$
\begin{equation}\label{eq:NN}
  N_\tau N_\rho\le N_0\,(N_\tau+N_\rho).
\end{equation}

\step{A spin representation} We may assume that at every vertex the degree of $m$ plus the number of marks is even; otherwise all numbers vanish. At every vertex $v$ take four independent fair signs $\sigma_1(v),\dots,\sigma_4(v)$. To a copy of the edge $\{v,w\}$ we assign the factor $\sum_{i=1}^4\sigma_i(v)\sigma_i(w)$, and to a mark at $v$ with
colour $i$ the factor $\sigma_i(v)$. If we expand the product of all factors, its expectation is the number of colourings of the copies for which the colour $i$ has the marks of colour $i$ as sources. So the expectation is $N'$ if all marks have the same colour, $N_\tau$ if they have two different colours and are paired according to $\tau$, and zero if some colour occurs an odd
number of times.

Now let $O=(\frac12-\ind{i=j})_{1\le i,j\le 4}$. This is a symmetric orthogonal matrix. Let $Y_i=\sum_jO_{ij}\sigma_j$. The edge factors do not change, that is, $\sum_iY_i(v)Y_i(w)=\sum_i\sigma_i(v)\sigma_i(w)$. We give the mark $a_i$ the colour $d_i$ and assign the factor $Y_{d_i}(a_i)$ to it. Expanding this in the variables $\sigma_j$ we get the expectation
\begin{equation}\label{eq:markexp}
  N'\sum_j\prod_{i=1}^4O_{d_ij}+\sum_{\tau=ij|kl}N_\tau\sum_{s\ne t}O_{d_is}O_{d_js}O_{d_kt}O_{d_lt}.
\end{equation}
The rows of $O$ are orthonormal, and every entry has modulus $\frac12$. If $d_1=\dots=d_4$, the coefficients of $N'$ and of each $N_\tau$ are $\frac14$ and $\frac34$. If the marks have two different colours and are paired according to $\tau$, the coefficients are $\frac14$ for $N'$, $\frac34$ for $N_\tau$, and $0-\frac14=-\frac14$ for the two other pairings. If
all four colours are different, they are $-\frac14$ for $N'$ and $0+\frac14=\frac14$ for every pairing. With \eqref{eq:N0} the expectations are therefore
\begin{equation}\label{eq:threecases}
  \mathcal N\coloneqq\sum_\tau N_\tau-\tfrac12N_0,\qquad N_\tau-\tfrac12N_0,\qquad \tfrac12N_0
\end{equation}
in the three cases.

\step{The law of $Y$} Let $\sigma\in\{-1,1\}^4$ and $s=\sum_j\sigma_j$, so that $Y_i=\frac s2-\sigma_i$. If $s\in\{0,4,-4\}$, then $Y$ is a vector of signs with product one, and all eight vectors of this kind arise exactly once. If $s=\pm2$, then $Y=\pm2\mathbf e_i$, where $\mathbf e_1,\dots,\mathbf e_4$ are the unit vectors, and again all eight possibilities
arise exactly once. We identify the four colours with the elements of the group $\F_2^2$. Consider a vertex with even degree $d\ge 2$, where marks are included in the degree. Let $c_1,\dots,c_d\in\F_2^2$ be the colours of the copies and marks at this vertex. Then
\begin{equation}\label{eq:localmoment}
  \E\prod_{l=1}^dY_{c_l}=\tfrac12\,\ind{c_1+\dots+c_d=0}+\tfrac12\,2^{d-2}\,\ind{c_1=\dots=c_d}.
\end{equation}
Indeed, for a uniform sign vector with product one the expectation is one if the numbers of occurrences of the four colours have the same parity, and zero otherwise; since $d$ is even, this condition is equivalent to $c_1+\dots+c_d=0$. For $Y=\pm2\mathbf e_i$ the product vanishes unless all $c_l$ are equal to $i$; this has probability $\frac14$, and then the product is $2^d$.

\step{Positive association} Omit isolated vertices without marks. We expand the product of the local moments \eqref{eq:localmoment} over the set $A$ of vertices where the second term is chosen. For given $A$ and given colours of the marks we have to count the colourings of the copies for which at every vertex outside $A$ the sum of the colours is zero, and at every vertex of
$A$ all colours are equal. If all marks have the colour $0$, these conditions are linear; let $V_A$ be the space of solutions and $d(A)$ its dimension over $\F_2$. Equality of an even number of colours implies that their sum is zero. Hence $V_{A\cup B}=V_A\cap V_B$ and $V_{A\cap B}\supseteq V_A+V_B$, and so
\[
  d(A)+d(B)\le d(A\cup B)+d(A\cap B).
\]
For other colours of the marks the set of solutions is empty or an affine space with $2^{d(A)}$ elements. Let $\mu(A)=\mathcal N^{-1}2^{d(A)}\prod_{v\notin A}\frac12\prod_{v\in A}\frac12\,2^{d_v-2}$, where $d_v$ is the degree of $v$. By the first case in \eqref{eq:threecases} this is a probability, and it satisfies the FKG lattice condition. (If $\mathcal N=0$, then all numbers vanish, since $N_\tau\ge N_0$.)

Let $\cE_\tau$ be the set of all $A$ for which there is a solution with two different colours of the marks, paired according to $\tau$, and let $\cE_*$ be the corresponding set for four different colours. Affine bijections of $\F_2^2$ preserve solutions, and every permutation of the four elements of $\F_2^2$ is affine. So it does not matter which colours are
used, and by \eqref{eq:threecases}
\[
  \mu(\cE_\tau)=\frac{N_\tau-\frac12N_0}{\mathcal N},\qquad \mu(\cE_*)=\frac{N_0}{2\mathcal N}.
\]
The sets $\cE_\tau$ and $\cE_*$ are decreasing in $A$. We have $\cE_\tau\cap\cE_\rho=\cE_*$ for $\tau\neq\rho$. To see this, compose a solution with four different colours with a linear functional $\F_2^2\to\F_2$ that separates the two classes of $\tau$; this gives a solution for $\tau$ with the colours $0$ and $(1,0)$, say. Conversely, from solutions for $\tau$ and for $\rho$ we
obtain in this way solutions with values in $\F_2$ that separate the classes of $\tau$ and of $\rho$; taken as the two coordinates, they give a solution in $\F_2^2$ with four different colours.

Let $\omega$ be the third pairing. By positive association $\mu(\cE_\tau)\,\mu(\cE_\rho\cup\cE_\omega)\le\mu(\cE_\tau\cap(\cE_\rho\cup\cE_\omega))=\mu(\cE_*)$, that is,
\[
  \bigl(N_\tau-\tfrac12N_0\bigr)\bigl(N_\rho+N_\omega-\tfrac32N_0\bigr)\le\tfrac12N_0\bigl(N_\tau+N_\rho+N_\omega-\tfrac12N_0\bigr).
\]
Hence $N_\tau N_\rho+N_\tau N_\omega\le 2N_\tau N_0+N_0N_\rho+N_0N_\omega-N_0^2$. Since $(N_\tau-N_0)(N_\omega-N_0)\ge 0$, we may subtract $N_\tau N_\omega\ge N_0N_\tau+N_0N_\omega-N_0^2$. This gives \eqref{eq:NN}.

\step{Common points of two clusters} We now sum over $m$ and over the marks. For a function $N$ of $m$ and $a_1,\dots,a_4$ let
\[
  [N]=Z_H^{-4}\sum_{a_1,\dots,a_4}f(a_1)\cdots f(a_4)\sum_m\prod_e\frac{J_e^{m_e}}{m_e!}\,N .
\]
By definition $[N_0]=\cJ_H(f,f,f,f)$. Consider a colouring that is counted in $N_\tau$, $\tau=ij|kl$. Let $C_1$ be the component of $a_i,a_j$ in the union of the colours $1$ and $3$, let $C_2$ be the component of $a_k,a_l$ in the union of the colours $2$ and $4$, and let
\[
  \Xi=\sum_{z\in Q\cap C_1\cap C_2,\ q(z)>0}q(z)^{-2}.
\]
Let $S$ be the sum of $\Xi$ over the colourings that are counted in $N_\tau$, and $S^{(2)}_\tau$ the sum of $\Xi^2$. For fixed $z$ the colourings with $z\in C_1\cap C_2$ are mapped by two switchings, from $a_j$ to $z$ in the colours $1,3$ and from $a_l$ to $z$ in the colours $2,4$, to the colourings in which the colours $1,2,3,4$ have the sources $a_iz,a_kz,a_jz,a_lz$, in this order, and this is a bijection. The number of these colourings does not change if the colours are permuted. So $S$ does not depend on $\tau$, and
\[
  [S]=\sum_{z\in Q,\,q(z)>0}q(z)^{-2}q(z)^4=\sum_{z\in Q}q(z)^2 .
\]
By the Cauchy--Schwarz inequality $S^2\le N_\tau S_\tau^{(2)}$ for every $\tau$. So \eqref{eq:NN} implies $S^2\le N_0(S_\tau^{(2)}+S_\rho^{(2)})$ for $\tau\neq\rho$; this is also true if $N_\tau N_\rho=0$, because then $S=0$. Again by the Cauchy--Schwarz inequality $[S]^2\le[N_0]\,([S^{(2)}_\tau]+[S^{(2)}_\rho])$. After the summation over $m$ the currents of colours
$1,3$ are independent of those of colours $2,4$. By \eqref{eq:visit2} the mass of the event $z,w\in C_1$ is at most $2G_H(z,w)q(z)q(w)$, and the same holds for $C_2$. Hence $[S_\tau^{(2)}]\le4\sum_{z,w\in Q}G_H(z,w)^2$. This proves \eqref{eq:fourcurrents}.
\end{proof}

\paragraph{The average spin in a box}
Recall that $\pi=\frac12(\pip+\pim)$ is the free state on $\Z^3$.

\begin{lemma}\label{lem:deviation}
For every $\lambda>0$ there is $c_\lambda>0$, and there is a constant $C_1$, with the following property. Let $1\le s\le L\le R/2$ and $v\in(0,1]$ with $v^2\ge\lambda a_s$ and $v^2\ge C_1a_L$. Then
\begin{equation}\label{eq:deviation}
  \pi\Bigl(\sum_{x\in B(L)}\sigma_x\ge\tfrac12v\,\abs{B(L)}\Bigr)\le\exp\Bigl(-c_\lambda\Bigl(\frac Ls\Bigr)^3\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $I=B(L)$, $n=\abs I$, and let $D\supset I$ be a large box with free boundary conditions. For $t\ge 0$ we consider the model on $D$ with the field $t\indic I$. Let $\av{\cdot}_t$ be its expectation, $S_I=\sum_{x\in I}\sigma_x$, and $m(t)=\av{S_I}_t/n$. So $m(0)=0$, and $nm'(t)$ is the variance of $S_I$. We first show that for every integer
$1\le r\le L$
\begin{equation}\label{eq:mprime}
  tm'(t)\le m(t),\qquad\text{and}\qquad tm'(t)\le C\,a_r^{1/4}m(t)^{1/2}\quad\text{if }tm(t)\le r^{-3}.
\end{equation}

\step{Currents with marks} We represent the field by marks: a current with marks is a current $n$ on $D$ together with numbers $j_x\ge 0$, $x\in I$, with the additional weight $\prod_xt^{j_x}/j_x!$. Without sources the degree plus the number of marks is even at every vertex. The sum of the weights is the partition function $Z_D(t\indic I)$. Take two independent currents with marks, called red and blue, and let
$N_{\rm r},N_{\rm b}$ be the total numbers of their marks. Since $Z_D(t\indic I)$ is the expectation of $e^{tS_I}$ up to a constant factor, $\E N_{\rm r}=tnm(t)$ and $\E N_{\rm r}(N_{\rm r}-1)=t^2\av{S_I^2}_t$. Hence
\begin{equation}\label{eq:pairsofmarks}
  nt^2m'(t)=\E\Bigl[\tbinom{N_{\rm r}}2+\tbinom{N_{\rm b}}2-N_{\rm r}N_{\rm b}\Bigr].
\end{equation}
The right side is the expected number of unordered pairs of marks, where a pair counts $+1$ if its marks have the same colour and $-1$ otherwise. We label the marks and the copies of the edges. For a given labelled union of the two currents all colourings that satisfy the parity conditions have the same weight.

Fix the selected pair, and consider the connected components of the union of the two currents, where marks are not regarded as edges. Suppose that one of the two selected marks lies in a component which contains a further mark that is not selected. By a rule that uses only the labelled union and the selected pair, and not the colours, choose a selected mark $a$ with this property, a mark $b$ in the same component that is not selected, and a simple path in the union from the vertex of $a$ to the vertex of $b$; the path has no edges if the two marks are at the same vertex. Now give $a$ the other colour, give $b$ the
other colour, and exchange red and blue on all copies that belong to the path. If the path has edges, then at each of its endpoints the number of red marks and the degree of the red current both change their parity, and the same is true for blue; at the interior vertices of the path the parities of the degrees do not change, because the path is simple. If the path has no edges, the number of red marks at the common vertex keeps its parity. So the parity conditions remain true, and the operation is an involution that preserves the weight. Exactly one of the two selected marks changes its colour. Hence the sign of the selected pair changes, and these contributions cancel. What remains are the pairs whose marks lie in
components without further marks. In every component the number of marks of each colour is even. So both marks lie in the same component, they have the same colour, and there are no other marks in it. Let $N_2$ be the number of components with exactly two marks. We have shown
\begin{equation}\label{eq:N2}
  nt^2m'(t)=\E N_2 .
\end{equation}
Every such component uses up two marks. So $\E N_2\le\frac12\E[N_{\rm r}+N_{\rm b}]=ntm(t)$. This is the first inequality in \eqref{eq:mprime}.

\step{Two identities} Let $H$ be the random graph that remains when all components with at least one mark are deleted from $D$. Let $f=\indic{I\cap V(H)}$ and $q(z)=G_H(f,z)$. We claim that
\begin{equation}\label{eq:twoid}
  nm'(t)=\E\sum_{z\in I\cap V(H)}q(z),\qquad t^4\,\E\,\cJ_H(f,f,f,f)\le2ntm(t).
\end{equation}
Let $\mathcal K$ be a family of disjoint sets of vertices, each of them with an internal configuration of currents and marks that connects it. The probability that $\mathcal K$ is the family of all components with marks is the product of the weights of the internal configurations times $Z_{H}^2/Z_D(t\indic I)^2$, where $H$ is $D$ without these sets. To compute $\E N_2$, distinguish one of the components with exactly two
marks, and let $\mathcal K$ be the family of the other ones and $H$ its complement. The two marks have the same colour, red say; let them be at $x$ and $y$. If we remove them and keep the currents, we get a pair of currents on $H$ in which the red current has the sources $xy$ and the blue one has no sources. If $x=y$, both are sourceless. Conversely, if we put two red marks at $x$ and $y$ into such a pair of currents, then the parity conditions are satisfied, and $x$ and $y$ lie in the same component, because they are the only sources. By \eqref{eq:currentexp} the sum of the weights of these pairs is $Z_H^2\,G_H(x,y)$. So each of the two colours contributes $\frac{t^2}{2!}\sum_{x,y\in I\cap V(H)}G_H(x,y)$; the factor $1/2!$ is correct also for $x=y$. Hence
$\E N_2=t^2\E\,G_H(f,f)$. With \eqref{eq:N2} this is the first identity. In the same way let $N_{2,2}$ be the number of components with exactly two red and two blue marks. If we remove the marks, the red current has the positions of the red marks as sources, the blue current has those of the blue marks, and all four points lie in the same component. So $\E N_{2,2}=\bigl(\frac{t^2}{2!}\bigr)^2\E\,\cJ_H(f,f,f,f)$. Since such a component uses up four marks, $4\,\E N_{2,2}\le\E[N_{\rm r}+N_{\rm b}]=2ntm(t)$.

\step{Proof of \eqref{eq:mprime}} By \eqref{eq:twoid} and the Cauchy--Schwarz inequality $(nm'(t))^2\le n\,\E\sum_zq(z)^2$. We use \cref{lem:fourcurrents} with $Q=I\cap V(H)$ and once more the Cauchy--Schwarz inequality. This gives
\begin{align*}
  (tm'(t))^4&\le\frac{t^4}{n^2}\Bigl(\E\sum_zq(z)^2\Bigr)^2\le\frac{8t^4}{n^2}\,\E\,\cJ_H(f,f,f,f)\;\E\sum_{z,w\in I\cap V(H)}G_H(z,w)^2\\
  &\le\frac{16\,tm(t)}n\,\E\sum_{z,w\in I\cap V(H)}G_H(z,w)^2 .
\end{align*}
For $\abs{z-w}\le r$ we use $G_H\le G$; by \eqref{eq:apowers} these pairs contribute at most $Cnr^3a_r^2$. For the other pairs we estimate one factor by $Ca_r$; by \eqref{eq:twoid} their contribution is at most $Ca_r\cdot nm'(t)$. So
\[
  (tm'(t))^4\le C\,tm(t)\bigl[r^3a_r^2+a_rm'(t)\bigr]\le C\bigl[a_r^2+a_rm(t)^2\bigr],
\]
where we used $tm(t)\le r^{-3}$ and the first inequality in \eqref{eq:mprime}. If $m(t)^2\ge a_r$, the right side is at most $2Ca_rm(t)^2$, and we get the second inequality in \eqref{eq:mprime}. If $m(t)^2<a_r$, it follows from the first one.

\step{Integration} Choose $t$ such that $m(t)=v/4$. This is possible because $m$ is continuous and strictly increasing with $m(t)\to1$ as $t\to\infty$. By Markov's inequality, and since $m$ is increasing,
\begin{equation}\label{eq:chernoff}
  \pi_D\bigl(S_I\ge\tfrac12vn\bigr)\le\exp\Bigl(n\int_0^tm(x)\,dx-\tfrac12ntv\Bigr)\le\exp\bigl(ntm(t)-2ntm(t)\bigr)=e^{-ntm(t)} .
\end{equation}
So we need a lower bound for $tm(t)$. If $tm(t)>1$, the right side of \eqref{eq:chernoff} is at most $e^{-n}$, and we are done. Let $tm(t)\le1$.

By \ref{I-DSS} we have $m'(x)\le\chi_{2L}\le CL^3a_L$ for all $x\ge 0$. If $tm(t)\le L^{-3}$, then $m(t)^2\le tm(t)\cdot CL^3a_L\le Ca_L$. This contradicts $m(t)^2=v^2/16\ge C_1a_L/16$ if $C_1$ is large enough. So let $L^{-3}<tm(t)\le1$ and put $s_0=(tm(t))^{-1/3}\in[1,L)$. On the interval $(8^{-j-1}t,8^{-j}t]$ with $2^js_0<L$ we have $xm(x)\le(2^js_0)^{-3}$. So we can
apply \eqref{eq:mprime} with $r=\floor{2^js_0}$, and $m$ increases on this interval at most by $Ca_{\floor{2^js_0}}^{1/4}m(t)^{1/2}$. At the right endpoint $x_0$ of the remaining interval $[0,x_0]$ we have $x_0m(x_0)\le L^{-3}$, and as before $m(x_0)\le C\sqrt{a_L}$. Since $a_s$ decreases at least like $s^{-1}$, the sum over $j$ is geometric. Hence
\[
  m(t)\le C\sqrt{a_L}+C\,m(t)^{1/2}a_{\floor{s_0}}^{1/4}\quad\text{and therefore}\quad m(t)^2\le C a_{\floor{s_0}} .
\]
Now $\lambda a_s\le v^2=16\,m(t)^2\le Ca_{\floor{s_0}}$. By \eqref{eq:apowers} this implies $s_0\le C_\lambda s$. So $ntm(t)=ns_0^{-3}\ge c_\lambda(L/s)^3$. Insert this into \eqref{eq:chernoff} and let $D\uparrow\Z^3$.
\end{proof}

\paragraph{The price of two pinned sets}
The next lemma bounds the interaction $I_D(P,Q)$ of two pinned sets, which was defined in \eqref{eq:interaction}, in terms of the spins in a set $S$ that separates them.

\begin{lemma}\label{lem:entropy}
Let $D$ be a finite graph without field, and let $P,Q,S$ be disjoint sets of vertices such that $S$ separates $P$ from $Q$. Let $\nu=\pi_D(\,\cdot\mid P^+\cap Q^+)$. Then
\begin{equation}\label{eq:entropy}
  I_D(P,Q)=\log\frac{\pi_D(P^+\cap Q^+)}{\pi_D(P^+)\,\pi_D(Q^+)}\le-\log\inf_{h\in[0,\infty)^S}\nu\Bigl(\exp\Bigl(-\sum_{z\in S}h_z\sigma_z\Bigr)\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
For probability measures on $\{-1,1\}^{V(D)}$ let $\Ent(\rho\,\|\,\pi)=\sum_\sigma\rho(\sigma)\log(\rho(\sigma)/\pi(\sigma))$ be the relative entropy. Write $\pi_J$ for the Ising model on $D$ with couplings $J$ and without field.

\step{A problem with prescribed means} For $\mathbf m\in[-1,1]^{V(D)}$ let $\Theta_J(\mathbf m)$ be the minimum of $\Ent(\rho\,\|\,\pi_J)$ over all $\rho$ whose spins have the means $\mathbf m$. By strict convexity the minimiser $\rho_J$ is unique, and by compactness it depends continuously on $J$. At sites with $m_x=\pm1$ the spins are deterministic. On the other sites $\rho_J$
charges all configurations; otherwise a small admixture of the product measure with the same means would decrease the entropy. By the method of Lagrange multipliers $\rho_J$ is an Ising model with the couplings $J$ and some real field. Comparing the minimisers for nearby $J$ we get
\[
  \partial_{J_{xy}}\Theta_J(\mathbf m)=\pi_J(\sigma_x\sigma_y)-\rho_J(\sigma_x\sigma_y)=\pi_J(\sigma_x\sigma_y)-\Cov_{\rho_J}(\sigma_x,\sigma_y)-m_xm_y\ge-m_xm_y
\]
by \ref{I-DSS}.

\step{Cutting the graph} Let $\rho$ be a probability measure with $\rho(P^+\cap Q^+)=1$ whose means satisfy $m_z\le0$ for $z\in S$. Let $J$ be the couplings of $D$, and let $J'$ be the couplings that arise when all edges between $\{m>0\}$ and $\{m\le0\}$ are removed. For these edges $-m_xm_y\ge0$. So by the previous step $\Theta_{J'}(\mathbf m)\le\Theta_J(\mathbf m)\le\Ent(\rho\,\|\,\pi_J)$. We have $m=1$
on $P\cup Q$ and $m\le0$ on $S$. So for the couplings $J'$ no path joins $P$ to $Q$, and $\pi_{J'}(P^+\cap Q^+)=\pi_{J'}(P^+)\pi_{J'}(Q^+)\le\pi_J(P^+)\pi_J(Q^+)$ by \ref{I-GKS}. A measure that is concentrated on $P^+\cap Q^+$ has the relative entropy at least $-\log\pi_{J'}(P^+\cap Q^+)$ with respect to $\pi_{J'}$. Altogether
\[
  \Ent(\rho\,\|\,\pi_J)\ge-\log\pi_J(P^+)-\log\pi_J(Q^+).
\]
Since $\Ent(\rho\,\|\,\pi_J)=\Ent(\rho\,\|\,\nu)-\log\pi_J(P^+\cap Q^+)$, this says $I_D(P,Q)\le\Ent(\rho\,\|\,\nu)$.

\step{Choice of $\rho$} The function $\varphi(h)=\nu(\exp(-\sum_Sh_z\sigma_z))$ on $[0,\infty)^S$ tends to infinity as $\abs h\to\infty$, because under $\nu$ all spins in $S$ are minus with positive probability. Let $h$ be a minimiser and let $\rho$ be the measure with the density $\varphi(h)^{-1}\exp(-\sum_Sh_z\sigma_z)$ with respect to $\nu$. The conditions for a minimum are
$-\rho(\sigma_z)\ge0$, with equality if $h_z>0$. So the means of $\rho$ are nonpositive on $S$, and $\Ent(\rho\,\|\,\nu)=-\log\varphi(h)-\sum_zh_z\rho(\sigma_z)=-\log\varphi(h)$.
\end{proof}

\begin{lemma}\label{lem:twoshells}
There is $c_1>0$ such that for integers $1\le s\le L$ with $4L\le R$ the following holds. Let $P=B(L)$ and $Q=\partial B(4L)$. If
\begin{equation}\label{eq:smallmean}
  m^+_L\le c_1\sqrt{a_s}\qquad\text{or}\qquad s=1,
\end{equation}
then $0\le I(P,Q)\le C(L/s)^2$, where $I$ refers to the free state $\pi$. Consequently, if $\cE=\Z^3\setminus B(4L-1)$,
\begin{equation}\label{eq:densities}
  \frac{\pi(\sr{\cE}\in d\zeta\mid P^+)}{\pi(\sr{\cE}\in d\zeta)}\le e^{C(L/s)^2},\qquad
  \frac{\pi(\sr{P}=\eta\mid Q^+)}{\pi(\sr{P}=\eta)}\le e^{C(L/s)^2}.
\end{equation}
\end{lemma}

\begin{proof}
We work in a large free box $D$ and let $D\uparrow\Z^3$ at the end. For given $\beta$ and $L$ we choose $D$ so large that $G_D(z,w)\ge\frac12G(z,w)$ for the finitely many pairs of points $z,w\in B(4L)$; this is possible by \ref{O-raoufi}. By \cref{lem:pins} we have $I(P,Q)\ge0$. If $s=1$, we use $I(P,Q)\le-\log\pi(Q^+)\le\abs Q\log2\le CL^2$; here $\pi(Q^+)\ge2^{-\abs Q}$ by \ref{I-FKG}.

Let the first alternative in \eqref{eq:smallmean} hold, and let $S=\partial B(2L)$. Divide $S$ into at most $C(L/s)^2$ pieces $S_j$ with diameter at most $s$. Let $h\ge0$ on $S$, and $X_j=\sum_{z\in S_j}h_z\sigma_z$. Under $\nu=\pi(\,\cdot\mid P^+\cap Q^+)$ the mean of each $\sigma_z$, $z\in S$, is at most $m^+_L$, because neither $P$ nor $Q$ meets $B(z,L-1)$.
So $\nu(X_j)\le m_L^+\sum_{S_j}h_z$. On the other hand, $G_D\ge\frac12G\ge ca_s$ on $S_j\times S_j$, and $\pi(X_j^4)\le3\pi(X_j^2)^2$ by \eqref{eq:fourpoint}. If $h$ vanishes on $S_j$, then $X_j=0$, and the following two displays are trivial for this $j$. Otherwise $\pi(X_j^2)>0$, and by H\"older's inequality
\begin{equation}\label{eq:absX}
  \pi(\abs{X_j})\ge\frac{\pi(X_j^2)^{3/2}}{\pi(X_j^4)^{1/2}}\ge3^{-1/2}\pi(X_j^2)^{1/2}\ge2c_1\sqrt{a_s}\sum_{z\in S_j}h_z
\end{equation}
for a suitable constant $c_1$.

For a random variable $X$ let $\mathsf u(X)$ be twice the supremum of $\E[X\kappa(X)]$ over all functions $\kappa:\R\to[0,1]$ with $\E\kappa(X)=\frac12$. This is the mean of $X$ on the upper half of its distribution, where an atom at the median is divided. It increases if $X$ increases stochastically. Under $\pi$ the law of $X_j$ is symmetric, and
$\mathsf u_\pi(X_j)=\pi(\abs{X_j})$. By \ref{I-FKG} $\nu$ is stochastically larger than $\pi$. Hence $\mathsf u_\nu(X_j)\ge\pi(\abs{X_j})$. Let $\kappa$ be optimal under $\nu$. Then
\[
  2\nu\bigl(X_j(1-\kappa(X_j))\bigr)=2\nu(X_j)-\mathsf u_\nu(X_j)\le2m^+_L\sum_{S_j}h_z-2c_1\sqrt{a_s}\sum_{S_j}h_z\le0 ,
\]
and by Jensen's inequality $\nu(e^{-X_j})\ge\nu\bigl(e^{-X_j}(1-\kappa(X_j))\bigr)\ge\frac12$. The functions $e^{-X_j}$ are decreasing, and $\nu$ satisfies \ref{I-FKG}. So $\nu(e^{-\sum_jX_j})\ge2^{-C(L/s)^2}$ for all $h\ge0$, and \cref{lem:entropy} gives $I(P,Q)\le C(L/s)^2$.

For \eqref{eq:densities} note that the first quotient equals $\pi(P^+\mid\sr{\cE}=\zeta)/\pi(P^+)$. By \ref{I-FKG} and the Markov property it is largest if $\zeta=1$ on $Q$, and then it is $e^{I(P,Q)}$. The second quotient is $\pi(Q^+\mid\sr{P}=\eta)/\pi(Q^+)$, and it is largest for $\eta\equiv1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:onearm}]
Let $L$ be an integer with $5L\le R$, and let $v=m^+_{5L}$. Let $K>1$ be a constant such that $K\ge2\sqrt{a_L/a_{5L}}$ for all these $L$.

If $v<K^{-1}m_L^+$, then
\begin{equation}\label{eq:iterate5}
  \frac{m^+_{5L}}{\sqrt{a_{5L}}}\le\frac1K\sqrt{\frac{a_L}{a_{5L}}}\,\frac{m^+_L}{\sqrt{a_L}}\le\frac12\,\frac{m_L^+}{\sqrt{a_L}} .
\end{equation}

Now let $m_L^+\le Kv$. We show that $v^2\le Ca_L$. We may assume $v^2\ge C_2a_L$ for a large constant $C_2\ge C_1$, where $C_1$ is the constant from \cref{lem:deviation}. In particular $L\ge2$, because $v\le1\le a_1$. Let $s\in\{1,\dots,L\}$ be the largest number with $Kv\le c_1\sqrt{a_s}$, and $s=1$ if there is no such number. Then \eqref{eq:smallmean} holds, because $m_L^+\le Kv$. If $C_2$ is large, then $s<L$, and by the choice of $s$ and doubling $v^2\ge\lambda a_s$ with a constant
$\lambda>0$. Consider $\pi(\,\cdot\mid Q^+)$ with $Q=\partial B(4L)$. Every site $x\in B(L)$ has mean at least $v$ under this measure, because $B(4L)\subseteq B(x,5L)$. By \ref{I-DSS} the variance of the average of $\sigma$ over $B(L)$ is at most $Ca_L$. By Chebyshev's inequality the average is at least $v/2$ with conditional probability at least $1-4Ca_L/v^2\ge\frac12$ if $C_2$ is large. With \eqref{eq:densities} and \cref{lem:deviation} we get
\[
  \tfrac12\le\exp\Bigl(C\Bigl(\frac Ls\Bigr)^2-c_\lambda\Bigl(\frac Ls\Bigr)^3\Bigr).
\]
So $L/s\le C$. If $Kv\le c_1\sqrt{a_s}$, this implies $v^2\le Ca_s\le C'a_L$. Otherwise $s=1$, and $L$ is bounded; then $v^2\le1\le Ca_L$. In both cases $m_{5L}^+\le C\sqrt{a_L}\le C'\sqrt{a_{5L}}$.

So for $L=5^k$ either $m^+_{5L}/\sqrt{a_{5L}}$ is bounded by a constant, or \eqref{eq:iterate5} holds. By induction $m^+_{5^k}\le C\sqrt{a_{5^k}}$ for $5^k\le R$. For other $s\le R$ we use that $m_s^+$ is nonincreasing, and doubling. Finally $M\le m_R^+\le C\sqrt{a_R}\le C'M$.
\end{proof}

From now on we may choose $s$ as a small fixed fraction of $L$ in \cref{lem:twoshells}: by \cref{prop:onearm} and \eqref{eq:apowers}, $m_L^+\le C\sqrt{a_L}\le c_1\sqrt{a_s}$ if $s\le cL$; for bounded $L$ we take $s=1$. Hence, for $4L\le R$,
\begin{equation}\label{eq:densities2}
  \text{both quotients in \eqref{eq:densities} are bounded by a constant.}
\end{equation}

\subsection{Pinned boxes and separated sets}
\label{sec:pinnedbox}

\begin{lemma}\label{lem:PS}
Let $1\le h\le R$, let $D$ be a finite graph without field that is homogeneous in $B(w,h)$, and let $S$ be a set of vertices with $S\cap B(w,h-1)=\emptyset$. Then $\abs{\pi_D(\sigma_w\mid\sr{S})}\le m_h^+$, and $P^D_S(w)\le m_h^+\le C\sqrt{a_h}$.
\end{lemma}

\begin{proof}
Given the spins in $S\cup\partial B(w,h)$, the conditional mean of $\sigma_w$ depends only on the spins in $\partial B(w,h)$, and by \ref{I-FKG} it lies between $-m_h^+$ and $m_h^+$. This proves the first statement. Let $\lambda$ be admissible in \eqref{eq:predictor}, and $X=\sum_{z\in S}\lambda(z)\sigma_z$, so that $\av{X^2}_D=1$. Then
$G_D(w,\lambda)=\av{\pi_D(\sigma_w\mid\sr{S})X}_D\le m_h^+\av{\abs X}_D\le m_h^+$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:localG}]
Let $w,z\in B(x,u)$, $w\ne z$, and let $D'=B(x,C_*u-1)$ with free boundary conditions. By \ref{I-GKS} we have $G_D\ge G_{D'}$. We apply \cref{lem:prediction} to the lattice and $S=\partial B(x,C_*u)$. If $C_*\ge4$ and $C_*u\le R$, \cref{lem:PS} yields
\[
  G(w,z)-G_{D'}(w,z)\le2P_S(w)P_S(z)\le C\,a_{C_*u/2}.
\]
On the other hand $G(w,z)\ge ca_{2u}$. By \eqref{eq:apowers} the quotient $a_{C_*u/2}/a_{2u}$ is at most $C/C_*$. So $G_{D'}(w,z)\ge\frac12G(w,z)$ if $C_*$ is large enough. For the upper bound let $h=\floor{\abs{w-z}/3}$. If $h\ge1$, the boxes $B(w,h)$ and $B(z,h)$ are disjoint, and by \eqref{eq:ES}, \ref{F-markov} and \ref{F-mon}
\[
  G_D(w,z)\le\phi_D\bigl(w\conn\partial B(w,h),\ z\conn\partial B(z,h)\bigr)\le(m_h^+)^2\le Ca_h\le C'a_{\abs{w-z}} .
\]
If $h=0$, we use $G_D\le1\le Ca_{\abs{w-z}}$.
\end{proof}

We now study the effect of pinning a whole box. Let $D$ be a graph without field that contains $B(x,u)$, and let $D^+$ be the graph that arises from $D$ when $B(x,u)$ is identified to one vertex $p$. Let $m_D(z)=\av{\sigma_z\mid B(x,u)^+}_D$, so that $G_{D^+}(p,z)=m_D(z)$ by \eqref{eq:pinident}. Let $S$ be a set of vertices outside $B(x,u)$.

\begin{lemma}\label{lem:quotient}
Let $z\notin B(x,u)$ and $\Lambda_S=\sup\{\sum_i\lambda(i)m_D(i):\lambda\ge0,\ \supp\lambda\subseteq S,\ G_D(\lambda,\lambda)=1\}$, and $\Lambda_\emptyset=0$. Then
\begin{equation}\label{eq:quotient1}
  P_S^{D^+}(p)\le\Lambda_S,\qquad P_S^{D^+}(z)\le P_S^D(z)+m_D(z)\,\Lambda_S .
\end{equation}
If $S$ separates $z$ from $B(x,u)$ and $\Lambda_S\le\frac12$, then $m_D(z)\le4\Lambda_SP_S^D(z)$.
\end{lemma}

\begin{proof}
Identification increases correlations by \ref{I-GKS}. So $G_{D^+}(\lambda,\lambda)=1$ implies $G_D(\lambda,\lambda)\le1$. This gives the first inequality. Given $\sigma_p=1$, the covariance of $\sigma_z$ and $\sigma_i$, $i\in S$, is at most $G_D(z,i)$ by \ref{I-DSS} and \ref{I-GKS}. Hence $G_{D^+}(z,i)\le G_D(z,i)+m_D(z)m_D(i)$. Multiplying by $\lambda(i)$ and summing we get
the second inequality. If $S$ separates $p$ from $z$, then \eqref{eq:separation} in $D^+$ gives $m_D(z)=G_{D^+}(p,z)\le2\Lambda_S(P_S^D(z)+m_D(z)\Lambda_S)$. If $\Lambda_S\le\frac12$, the last term is at most $\frac12m_D(z)$.
\end{proof}

\begin{lemma}[Pinned boxes]\label{lem:pinnedbox}
There are constants $K\ge3$, $D_0\ge4K$ and $c_2>0$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{pb:lattice} For $u\ge1$ and $2u\le\abs z\le R$ we have $\pi(\sigma_z\mid B(u)^+)\le Ca_{\abs z}/\sqrt{a_u}$.
\item\label{pb:general} Let $1\le u\le c_2R$, let $D$ be a finite graph without field that is homogeneous in $B(x,D_0u)$, and let $g$ be a vertex of $D$ outside $B(x,D_0u-1)$. Then
  \begin{equation}\label{eq:pinnedbox}
    \av{\sigma_g\mid B(x,u)^+}_D\le\frac C{\sqrt{a_u}}\max_{i\in\partial B(x,Ku)}G_D(g,i).
  \end{equation}
\end{enumerate}
The statement \ref{pb:general} also holds for the infinite lattice $D=\Z^3$.
\end{lemma}

\begin{proof}
\step{Proof of (i)} Let $m(z)=\pi(\sigma_z\mid B(u)^+)$, $s_j=4^ju$ and $S_j=\partial B(s_j)$ for $1\le j\le J$, where $J$ is a constant that will be chosen below. First suppose $4s_J\le R$. Let $\lambda_j\ge0$ be a function with support in $S_j$ and $G(\lambda_j,\lambda_j)=1$, and $X_j=\sum_i\lambda_j(i)\sigma_i$. By \eqref{eq:massbound}, $\norm{\lambda_j}_1\le Ca_{s_j}^{-1/2}$. For $i<j$ the distance
of $S_i$ and $S_j$ is at least $\frac34s_j-1\ge\frac12s_j$. So
\[
  0\le\pi(X_iX_j)\le\norm{\lambda_i}_1\norm{\lambda_j}_1\,Ca_{s_j}\le C\sqrt{\frac{a_{s_j}}{a_{s_i}}}\le C\,2^{-(j-i)} .
\]
Hence $\pi\bigl((\sum_jt_jX_j)^2\bigr)\le C\sum_jt_j^2$ for all real $t_j$. Let $\varrho=\pi(B(u)^+\mid\sr{\cE})/\pi(B(u)^+)$ with $\cE=\Z^3\setminus B(4u-1)$. By \eqref{eq:densities2}, $\varrho\le C$. Put $t_j=\pi(X_j\mid B(u)^+)=\pi(\varrho X_j)$. Then
\[
  \sum_jt_j^2=\pi\Bigl(\varrho\sum_jt_jX_j\Bigr)\le C\Bigl(\sum_jt_j^2\Bigr)^{1/2}.
\]
So $\sum_jt_j^2\le C'$, where $C'$ does not depend on $J$ and on the choice of $\lambda_1,\dots,\lambda_J$. Since $t_j=\sum_i\lambda_j(i)m(i)$, we have shown $\sum_j\Lambda_{S_j}^2\le C'$. Now choose $J$ with $C'/J\le\frac1{16}$. Then there is a $j$ with $\Lambda_{S_j}\le\frac14$. Let $S=S_j$. If $\abs z\ge2s_J$, then $S$ separates $z$ from $B(u)$, and \cref{lem:quotient} gives
\[
  m(z)\le P_S(z)\le\norm\lambda_1\max_{i\in S}G(i,z)\le C\,\frac{a_{\abs z}}{\sqrt{a_{s_J}}}\le C_J\frac{a_{\abs z}}{\sqrt{a_u}} ,
\]
where $\lambda$ is a maximiser. If $2u\le\abs z<2s_J$, or if $4s_J>R$, then $B(z,\abs z/2-1)$ does not meet $B(u)$, and $\abs z\le C_Ju$ since $\abs z\le R$. By \cref{prop:onearm} $m(z)\le C\sqrt{a_{\abs z}}\le C_Ja_{\abs z}/\sqrt{a_u}$.

\step{Proof of (ii)} We may assume $x=0$. Let $S=\partial B(Ku)$ and $i\in S$. An upper bound for $m_D(i)$ is obtained if the spins on $\partial B(D_0u)$ are pinned plus as well. Then the mean at $i$ is the same as in the lattice, since $D$ is homogeneous in $B(D_0u)$. By \eqref{eq:subadd} it is at most the sum of the means for the two pinned sets separately. By (i) and \cref{prop:onearm}
\[
  m_D(i)\le C\,\frac{a_{Ku}}{\sqrt{a_u}}+C\sqrt{a_{D_0u/2}} .
\]
By \eqref{eq:localG}, or rather by its proof, $G_D\ge ca_{Ku}$ on $S\times S$ if $D_0/K$ is large enough. So $G_D(\lambda,\lambda)=1$ implies $\norm\lambda_1\le Ca_{Ku}^{-1/2}$, and
\[
  \Lambda_S\le C\sqrt{\frac{a_{Ku}}{a_u}}+C\sqrt{\frac{a_{D_0u/2}}{a_{Ku}}} .
\]
First choose $K$ and then $D_0$ so large that this is at most $\frac14$. Finally let $c_2=1/D_0$. So for $u\le c_2R$ all scales that occur here are at most $R$; in particular $2u\le\floor{Ku}\le R$, as is required in (i). Since $S$ separates $g$ from $B(u)$, \cref{lem:quotient} gives
\[
  \av{\sigma_g\mid B(u)^+}_D\le P_S^D(g)\le\norm\lambda_1\max_{i\in S}G_D(g,i)\le\frac{C_K}{\sqrt{a_u}}\max_{i\in S}G_D(g,i).\qedhere
\]
\end{proof}

\begin{proof}[Proof of \eqref{eq:harnack} and \eqref{eq:hitbox}]
Let $x=0$ and $m(y)=G_D(g,y)$. We assume that $C_*$ is so large and $c_*$ so small that \eqref{eq:localG} can be used in $B(20u)$.

\step{Second moments} Let $\lambda,V\ge0$ be functions with support in $B(6u)$. We apply the Cauchy--Schwarz inequality to the function $\lambda(\cC)$ and the measure $W_{gV}$ of total mass $G_D(g,V)=m(V)$. By \eqref{eq:moments}
\begin{equation}\label{eq:CSm}
  \Bigl(\sum_i\lambda(i)m(i)G_D(i,V)\Bigr)^2\le2\,m(V)\sum_{i,j}\lambda(i)\lambda(j)m(i)G_D(i,j)G_D(j,V).
\end{equation}
From now on let $V$ be the uniform probability on $B(6u)\setminus B(5u)$. First let $z\in B(u)$ and use \eqref{eq:CSm} with $\lambda=V$ and with the unit mass at $z$ in place of $V$. By \eqref{eq:localG}, $G_D(i,z)\asymp a_u$ on the support of $V$, and $G_D(i,V)\le Ca_u$ there. So
$ca_u^2m(V)^2\le Cm(z)a_u^2m(V)$, that is,
\begin{equation}\label{eq:mVz}
  m(V)\le C\,m(z)\qquad(z\in B(u)).
\end{equation}
Next let $S\subseteq B(3u)$ and let $\lambda\ge0$ be supported in $S$ with $G_D(\lambda,\lambda)=1$. Since $G_D(i,V)\asymp a_u$ for $i\in S$, \eqref{eq:CSm} gives $ca_u^2(\sum_i\lambda(i)m(i))^2\le Cm(V)a_u\max_Sm$. Hence
\begin{equation}\label{eq:PSg}
  P_S^D(g)^2\le\frac C{a_u}\,m(V)\,\max_{i\in S}m(i).
\end{equation}

\step{Iteration} Let $k=\floor{\log_2u}$. For $0\le j\le k$ let $\rho_j=\floor{(2-2^{-j})u}$ and $M_j=\max_{B(\rho_j)}m$. Let $j<k$, let $y\in B(\rho_j)$ be a point with $m(y)=M_j$, and let $h_j=\floor{2^{-j-1}u}\ge1$ and $S=\partial B(y,h_j)$. Then $S\subseteq B(\rho_{j+1})$, and $S$ separates $y$ from $g$. By \eqref{eq:separation}, \eqref{eq:PSg} and \cref{lem:PS}
\[
  M_j^2\le4P_S^D(g)^2P_S^D(y)^2\le C\,\frac{a_{h_j}}{a_u}\,m(V)\,M_{j+1}\le C\,2^{jb_+}\,m(V)\,M_{j+1} .
\]
Let $z\in B(u)$. If $m(z)=0$, then $g$ is not connected with $z$ in $D$, and hence $m=0$ on $B(u)$. Otherwise let $\mu_j=\log(M_j/m(z))$. With \eqref{eq:mVz} we get $2\mu_j\le C(1+j)+\mu_{j+1}$, and therefore
\[
  \mu_0\le\sum_{j<k}2^{-j-1}C(1+j)+2^{-k}\mu_k\le C+2^{-k}\mu_k .
\]
For two neighbours $y,y'$ in $B(2u)$ we have $m(y')=\phi_D(g\conn y')\ge\phi_D(g\conn y,\ \{y,y'\}\text{ open})\ge c\,m(y)$ by \ref{F-FKG} and \ref{F-markov}. So $\mu_k\le Cu$, and since $2^{-k}u\le2$, we obtain $\mu_0\le C$. This is \eqref{eq:harnack}.

\step{Hitting a box} Wiring $B(u)$ increases the probability that $g$ is joined to $B(u)$ by \ref{F-mon}. In the graph $D^+$, where $B(u)$ is identified to a vertex $p$, this probability is $G_{D^+}(p,g)=\av{\sigma_g\mid B(u)^+}_D$ by \eqref{eq:ES} and \eqref{eq:pinident}. By \cref{lem:pinnedbox} it is at most $Ca_u^{-1/2}\max_{\partial B(Ku)}m$. By \eqref{eq:harnack} for the radius $Ku$ in place
of $u$, the maximum is at most $Cm(z)$ for every $z\in B(u)$. This proves \eqref{eq:hitbox}, if $C_*$ is replaced by a larger and $c_*$ by a smaller constant.
\end{proof}

\begin{proof}[Proof of \cref{prop:separated}]
Fixed spins can be removed if their influence on the neighbours is represented by fields. So we assume that no spins are fixed. If $P$ or $Q$ is empty, the quotient in \eqref{eq:separated} is equal to one; so let both sets be nonempty. For $\eta\in\{-1,1\}^P$ and $\zeta\in\{-1,1\}^Q$ let $p(\eta,\zeta)=\pi(\sr{P}=\eta,\sr{Q}=\zeta)$. We write $\pm$ for the constant configurations.

\step{Reduction to constant configurations} Let
\begin{equation}\label{eq:effcoupling}
  \Gamma=\frac14\log\frac{p(+,+)\,p(-,-)}{p(+,-)\,p(-,+)} .
\end{equation}
We claim that for all $\eta,\zeta$
\begin{equation}\label{eq:Gammabound}
  \biggl|\log\frac{p(\eta,\zeta)}{\pi(\sr{P}=\eta)\,\pi(\sr{Q}=\zeta)}\biggr|\le4\Gamma .
\end{equation}
By \ref{I-FKG} the function $p$ satisfies the lattice condition. So for $\zeta\le\zeta'$ the quotient $p(\eta,\zeta')/p(\eta,\zeta)$ is nondecreasing in $\eta$. Fix $\eta,\eta'$, and let $f(\zeta)=\log\frac{p(\eta,\zeta)}{p(\eta',\zeta)}$ and $f_*(\zeta)=\log\frac{p(+,\zeta)}{p(-,\zeta)}$. Then $\abs{f(\zeta')-f(\zeta)}\le f_*(\zeta')-f_*(\zeta)$ for $\zeta\le\zeta'$. For arbitrary $\zeta,\zeta'$ we
compare $f(\zeta)$ and $f(\zeta')$ with $f(-)$, and also with $f(+)$. The sum of the two bounds for $\abs{f(\zeta)-f(\zeta')}$ obtained in this way is $2(f_*(+)-f_*(-))=8\Gamma$. So one of them is at most $4\Gamma$, that is,
$p(\eta,\zeta)p(\eta',\zeta')\le e^{4\Gamma}p(\eta',\zeta)p(\eta,\zeta')$ for all $\eta,\eta',\zeta,\zeta'$. Summation over $\eta'$ and $\zeta'$ gives one half of \eqref{eq:Gammabound}. If we exchange the roles of $\eta$ and $\eta'$ and then sum, we get the other half.

\step{The effective coupling} Identify $P$ and $Q$ to two vertices $p$ and $q$. The joint law of $\sigma_p$ and $\sigma_q$ is proportional to $\exp(\Gamma\sigma_p\sigma_q+h_p\sigma_p+h_q\sigma_q)$ with some $h_p,h_q\in\R$. If we add the external fields $-h_p$ and $-h_q$ at the two vertices, their covariance becomes $\tanh\Gamma$. By \ref{I-DSS} it is at most the correlation of
$\sigma_p$ and $\sigma_q$ in the model without field on the same graph. By \ref{I-GKS} the latter does not decrease if all couplings are raised to $\beta$, if further edges and vertices of the lattice are added, and if $P$ and $Q$ are replaced by larger disjoint sets. Hence, for all finite disjoint sets $P'\supseteq P$ and $Q'\supseteq Q$,
\begin{equation}\label{eq:tanhGamma}
  \tanh\Gamma\le\sup_nG_{B(n)}[P',Q'] ,
\end{equation}
where $n$ runs through the integers with $P'\cup Q'\subseteq B(n)$. By \ref{I-GKS} the correlation on the right is nondecreasing in $n$. So it suffices to estimate it for large $n$.

\step{Proof of (i) and (ii)} In case (i) let $P'=B(x,u)$ and $Q'=Q\cup\partial B(x,L)$. Given that $\partial B(x,L)$ is identified with $Q$, what happens outside $B(x,L)$ has no influence on the correlation in \eqref{eq:tanhGamma}. Let $D$ be the box $B(x,L)$ with $\partial B(x,L)$ identified to a vertex $g$. By \cref{lem:pinnedbox}
\[
  G_{B(n)}[P',Q']=\av{\sigma_g\mid B(x,u)^+}_D\le\frac C{\sqrt{a_u}}\max_{i\in\partial B(x,Ku)}G_D(g,i)\le C\,\sqrt{\frac{a_L}{a_u}} ,
\]
since $G_D(g,i)$ is the mean of $\sigma_i$ if $\partial B(x,L)$ is pinned plus, and this is at most $m^+_{\floor{L/2}}\le C\sqrt{a_L}$. If $C_*$ is large, the right side is at most $\frac12$, and then $\Gamma\le2\tanh\Gamma$.

In case (ii) let $P'=B(x,u)$ and $Q'=B(y,v)$. If $C_*$ is large, these boxes have distance at least $L/2$ from each other. Let $D$ be a large box $B(n)$ with $B(y,v)$ identified to a vertex $g$. As before, $G_{B(n)}[P',Q']$ is at most $Ca_u^{-1/2}$ times the maximum of $G_D(g,i)$ over $i\in\partial B(x,Ku)$. We have $G_D(g,i)=\av{\sigma_i\mid B(y,v)^+}_{B(n)}$, and by \cref{lem:pinnedbox} for the
graph $B(n)$ this is at most $Ca_v^{-1/2}$ times the maximum of $G_{B(n)}(i,j)$ over $j\in\partial B(y,Kv)$. Since $\abs{i-j}\ge L/4$, we have $G_{B(n)}(i,j)\le G(i,j)\le Ca_L$.

\step{Proof of (iii)} Divide $P$ into at most $C_\kappa$ pieces $P_1,\dots,P_k$ that lie in boxes $B(x_j,u)$ with $u=\floor{\kappa L/(2C_*)}$, $x_j\in P_j$. If $u\ge1$, we write
\[
  \frac{\pi(\sr{P}=\eta,\,\sr{Q}=\zeta)}{\pi(\sr{P}=\eta)\pi(\sr{Q}=\zeta)}=\prod_{j=1}^k\frac{\pi(\sr{P_j}=\eta|_{P_j}\mid\sr{P_i}=\eta|_{P_i}\,(i<j),\ \sr{Q}=\zeta)}{\pi(\sr{P_j}=\eta|_{P_j}\mid\sr{P_i}=\eta|_{P_i}\,(i<j))}
\]
and apply (i) to each factor, with the spins in $P_1,\dots,P_{j-1}$ fixed and with $\kappa L$ in place of $L$. If $u=0$, then $L\le C_\kappa$. In this case we use $\tanh\Gamma\le G_{D}[P,Q]\le\tanh(6\beta\abs P)$. Here the last inequality holds because the correlation does not decrease if all neighbours of $P$ are identified with $Q$.
\end{proof}

\begin{proof}[Proof of \cref{cor:K1}]
If some of the spins in $P$ or $Q$ are fixed, we omit these vertices. This changes the events $\cE$ and $\cF$ only by null events, the diameter of $P$ does not increase, and the distance of $P$ and $Q$ does not decrease. So we assume that no spin in $P\cup Q$ is fixed, and that both sets are nonempty; if one of them is empty, \eqref{eq:K1} is trivial.

Let $\delta=c\rho$ with a small constant $c$, such that $3\delta R\le c_*R$ and $8\delta R\le\rho R$. Divide $P$ into at most $C_{A,\rho}$ disjoint pieces $P_j\subseteq B(x_j,\delta R)$. Let $S_j$ be the set of vertices of $D$ in $\partial B(x_j,3\delta R)$. We may assume that $R$ is so large that $\delta R\ge1$; otherwise we argue as at the end of the previous proof. Let $\eta\in\{-1,1\}^P$. Given the spins in $S_j$ and in $P_1,\dots,P_{j-1}$, the conditional probability of $\{\sr{P_j}=\eta|_{P_j}\}$ depends only on the graph in $B(x_j,3\delta R)$, and this is a finite subgraph of $\Z^3$, also if $D$ is periodic. Let $S_j'$ be the set of those vertices of $S_j$ whose spins are not fixed and which do not belong to $P_1\cup\dots\cup P_{j-1}$. We apply \cref{prop:separated}\ref{sep:prop} in this graph to $P_j$ and $S'_j$, where the spins in $P_1,\dots,P_{j-1}$ are fixed in addition. So the conditional probability varies at most by a factor $C$ if the spins in $S'_j$ are changed; if $S'_j$ is empty, it is a constant. Hence
\[
  \pi\bigl(\sr{P_j}=\eta|_{P_j}\mid\sr{P_i}=\eta|_{P_i}\,(i<j),\ \sr{Q}\bigr)\quad\text{and}\quad\pi\bigl(\sr{P_j}=\eta|_{P_j}\mid\sr{P_i}=\eta|_{P_i}\,(i<j)\bigr),
\]
which are averages of it with respect to two laws of $\sr{S'_j}$, differ at most by the factor $C$. Multiplying over $j$ we obtain \eqref{eq:K1} for $\cE=\{\sr{P}=\eta\}$, and then for all $\cE$ by summation.
\end{proof}

\subsection{Thin graphs}
\label{sec:thin}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-thin}
\caption{Thin graphs. (a) A section through a graph that is contained in the neighbourhoods of a few coordinate planes. The source $P$ lies in the inner box, the target in the outer shell. Away from the places where planes with different directions meet (grey) the graph looks locally like a union of parallel layers; there the correlations decay already by the argument for parallel planes. (b)
After the deletion of these layers only the parts of the graph near the grey places remain (blue); in the proof the layers are deleted only in the annulus between the inner box and the outer shell (arrow in (a)). Suitable translates in the diagonal direction (orange and green) are disjoint from them and from each other.}
\label{fig:thin}
\end{figure}

\begin{proof}[Proof of \cref{prop:thin}]
Since $G_D[P,Q]$ is the mean of the identified spin of $Q$ if all spins in $P$ are pinned plus, \eqref{eq:subadd} implies
\begin{equation}\label{eq:Gsub}
  G_D[P_1\cup P_2,Q]\le G_D[P_1,Q]+G_D[P_2,Q].
\end{equation}
So it suffices to consider nonempty sets $P$ and $Q$ with $\diam P\le w$.

\step{Separating sets} Let $p,q$ be two vertices of a graph $D$ without field, and let $E$ be a set that contains neither of them. Then
\begin{equation}\label{eq:sepmag}
  G_D(p,q)\le G_{D-E}(p,q)+\av{\sigma_p\mid E^+}_D\,\av{\sigma_q\mid E^+}_D .
\end{equation}
Indeed, pinning $E$ increases $\av{\sigma_p\sigma_q}$, and the covariance of $\sigma_p,\sigma_q$ given $E^+$ is at most $G_{D-E}(p,q)$ by \ref{I-DSS}. If $E$ is the disjoint union of $E_1,\dots,E_k$, we delete these sets one after the other. Since $\av{\sigma_p\mid E_j^+}$ does not increase under deletions, we get
\begin{equation}\label{eq:sepmag2}
  G_D(p,q)\le G_{D-E}(p,q)+\sum_{j=1}^k\av{\sigma_p\mid E_j^+}_D\,\av{\sigma_q\mid E_j^+}_D .
\end{equation}

\step{From one scale to exponential decay} Let $C_0$ be an integer such that for all $r\ge1$ the boundary of a box of radius $12r$ can be divided into at most $C_0$ sets of diameter at most $r$, and let $\xi=1/(4C_0)$. We say that $D$ has property $\mathcal P(r)$ if for every vertex $v$ of $D$ and every nonempty set $P$ of vertices of $D$ in $B(v,r)$
\[
  G_{D_v}[P,\partial_v]\le\xi,\qquad D_v=D\cap B(v,8r),\quad \partial_v=V(D)\cap\partial B(v,8r).
\]
If $\partial_v$ is empty, the left side is zero. We claim that $\mathcal P(r)$ implies
\begin{equation}\label{eq:thinr}
  G_D[P,Q]\le C\,e^{-c\dist(v,Q)/r}\qquad(P\subseteq B(v,r),\ v\in V(D)).
\end{equation}
Let $\dist(v,Q)\ge20r$. Divide $V(D)\cap\partial B(v,12r)$ into nonempty sets $E_1,\dots,E_k$ of diameter at most $r$, $k\le C_0$. If $k=0$, then $G_D[P,Q]=0$. Let $D'$ be the graph $D$ with $P$ and $Q$ identified to $p$ and $q$. Since the sets $E_j$ separate $p$ from $q$, \eqref{eq:sepmag2} gives
\[
  G_D[P,Q]\le\sum_j\av{\sigma_p\mid E_j^+}_{D'}\,\av{\sigma_q\mid E_j^+}_{D'} .
\]
Choose $v_j\in E_j$. The box $B(v_j,8r)$ contains neither points of $P$ nor of $Q$ in its interior. So $\av{\sigma_p\mid E_j^+}_{D'}=G_{D'}[E_j,\{p\}]$ is at most the mean of the identified spin of $E_j$ if all spins in $\partial_{v_j}$ are pinned plus. By $\mathcal P(r)$ this is at most $\xi$. To estimate the second factor we pin also the spins in $P$ plus and use \eqref{eq:subadd}. This gives
$\av{\sigma_q\mid E_j^+}_{D'}\le G_D[E_j,Q]+G_D[P,Q]$. Altogether
\[
  G_D[P,Q]\le C_0\xi\bigl(\max_jG_D[E_j,Q]+G_D[P,Q]\bigr)=\tfrac14\bigl(\max_jG_D[E_j,Q]+G_D[P,Q]\bigr),
\]
and therefore $G_D[P,Q]\le\frac13\max_jG_D[E_j,Q]$. Now $E_j\subseteq B(v_j,r)$ and $\dist(v_j,Q)\ge\dist(v,Q)-12r$. So we can repeat the argument, and \eqref{eq:thinr} follows. Note that we used the property $\mathcal P(r)$ only for boxes $B(v',8r)$ that do not meet $Q$ in their interior.

\step{Parallel planes} Let $D$ be a finite subgraph of $\Z^3$, and suppose that the vertices of $D$ lie in the union of the $w$-neighbourhoods of at most $b$ parallel coordinate planes. We claim that there is a constant $C_1=C_1(b)$ such that $\mathcal P(r)$ holds for $r=\ceil{C_1w}$, as long as $r\le c_*R$.

Let $v\in V(D)$, $P\subseteq B(v,r)$, $D_v$ and $\partial_v$ be as above. Let $e$ be the unit vector orthogonal to the planes, and let $m$ be an integer that will be chosen below. We choose integers $t_1,\dots,t_m\in[0,r/2]$ such that for $i\ne j$ every plane that has been shifted by $t_ie$ has a distance larger than $2w$ from every plane that has been shifted by $t_je$. If $t_1,\dots,t_{j-1}$
have been chosen, at most $mb^2(4w+1)$ values are forbidden for $t_j$. So this is possible if $r\ge C_1w$ with $C_1$ depending on $m$ and $b$. The graphs $D_v+t_ie$ are disjoint. Let $D_*$ be their union, without any edges between different translates, and let $P_*=\bigcup(P+t_ie)$ and $Q_*=\bigcup(\partial_v+t_ie)$. Identify $P_*$ and $Q_*$ to one vertex each. Given the
two identified spins, the translates are independent. So the effective couplings add up, and by \eqref{eq:twoend}
\begin{equation}\label{eq:addcoupling}
  \arctanh G_{D_*}[P_*,Q_*]=m\,\arctanh G_{D_v}[P,\partial_v].
\end{equation}
The set $P_*$ has diameter at most $3r$, and its distance from $Q_*$ is at least $r$. By \eqref{eq:twoend} and \cref{prop:separated}\ref{sep:prop} the left side of \eqref{eq:addcoupling} is at most a constant $C_3$. So $G_{D_v}[P,\partial_v]\le C_3/m\le\xi$ if $m\ge C_3/\xi$.

\step{Planes of all directions} Now let $D$ be as in the proposition. By the third part of \cref{prop:separated} there is a constant $C_4$ such that the quantity on the left of \eqref{eq:twoend} is at most $C_4$ for every subgraph of $\Z^3$ if $\diam P\le8l$ and $\dist(P,Q)\ge l$, $l\le c_*R$. Let $m$ be an integer with $C_4/m\le\xi/2$, let $C_1$ be the constant from the previous step, and let
\[
  r=\ceil{C_1w},\qquad l=C_2r,\qquad W=\floor{\frac l{100m(b+1)^2}}
\]
with a large integer $C_2$. So $W\ge100r$ if $C_2$ is large. Let $c_0$ and $\delta_0$ be so small that $8l\le c_0R\le c_*R$ for all $w\le\delta_0R$. We show that $D$ has the property $\mathcal P(l)$.

Let $v\in V(D)$, $\emptyset\ne P\subseteq B(v,l)$, and let $D_v=D\cap B(v,8l)$, $\partial_v=V(D)\cap\partial B(v,8l)$. Consider the at most $b$ planes that belong to $B(v,c_0R)$. Let $E$ be the set of vertices $y$ of $D_v$ with $2l\le\abs{y-v}\le7l$ that do not have distance at most $W$ from two planes with different directions. Divide $E$ into at most $C(l/r)^3$ nonempty sets $E_j$ with diameter at most $r$, and choose
$z_j\in E_j$. There is a plane at distance at most $w$ from $z_j$, and all planes with a different direction have distance larger than $W$ from $z_j$. So in $B(z_j,W/3)$ the graph $D$ is contained in the $w$-neighbourhoods of at most $b$ parallel planes. Hence by Steps 2 and 3
\[
  G_{D\cap B(z_j,W/3)}\bigl[E_j,\ V(D)\cap\partial B(z_j,W/3)\bigr]\le C\,e^{-cW/r} .
\]
Identify $P$ to $p$ and $\partial_v$ to $q$. They lie outside $B(z_j,W/3)$. As in Step 2 it follows that $\av{\sigma_p\mid E_j^+}\le Ce^{-cW/r}$. By \eqref{eq:sepmag2}
\[
  G_{D_v}[P,\partial_v]\le G_{D_v-E}[P,\partial_v]+C\Bigl(\frac lr\Bigr)^3e^{-cW/r} ,
\]
and the last term is at most $\xi/2$ if $C_2$ is large enough.

It remains to estimate the first term on the right. It does not decrease if $P$ is replaced by the set of all vertices of $D_v-E$ at distance at most $3l$ from $v$, and $\partial_v$ by the set of all vertices at distance at least $6l$. After these sets have been identified, only the graph $D^{\rm a}$ in the annulus $3l\le\abs{y-v}\le6l$ matters, with the vertices $P^{\rm a}$ at distance $3l$ as source and the vertices
$Q^{\rm a}$ at distance $6l$ as target. Every vertex of $D^{\rm a}$ has distance at most $W$ from two planes with different directions.

We choose integers $t_1,\dots,t_m\in[0,l/2]$ such that for $i\ne j$ and for any two planes with the same direction, one of them shifted by $t_i(1,1,1)$ and the other one by $t_j(1,1,1)$, the distance of the shifted planes is larger than $2W$. At every step at most $mb^2(4W+1)\le l/20$ values are forbidden. So this is possible. The translates $D^{\rm a}+t_i(1,1,1)$ are disjoint; see
\cref{fig:thin}(b). Indeed, suppose that a vertex belongs to the translates with the numbers $i\neq j$. In each of the two translates it is close to planes of two different directions. Two pairs of directions in three dimensions have a direction in common. So there are two planes of this direction, one from each translate, at distance at most $W$ from the vertex, a contradiction. Now we argue as in
Step 3. The union of the sets $P^{\rm a}+t_i(1,1,1)$ has diameter at most $8l$, and its distance from the union of the sets $Q^{\rm a}+t_i(1,1,1)$ is at least $l$. So $m\,\arctanh G_{D^{\rm a}}[P^{\rm a},Q^{\rm a}]\le C_4$, and hence $G_{D_v-E}[P,\partial_v]\le C_4/m\le\xi/2$.

This proves $\mathcal P(l)$. By Step 2 the estimate \eqref{eq:thinr} holds with $l$ in place of $r$. Since $l\le C_bw$, this is \eqref{eq:thin} for sets $P$ with diameter at most $w$. If $D$ is a subgraph of a periodic lattice with periods at least $4c_0R$, the boxes that occur in the definition of $\mathcal P(l)$ can be regarded as subsets of $\Z^3$, and the proof does not change.
\end{proof}

\subsection{A strict lower bound for the exponent}
\label{sec:strict}

In \cref{prop:twopoint} the lower bound for the quotient $a_s/a_t$ has the exponent $1$. We shall need an exponent that is strictly larger.

\begin{proposition}\label{prop:strict}
After decreasing $\eps>0$ and $\beta_0>\beta_c$, if necessary, we have
\begin{equation}\label{eq:strict}
  c\Bigl(\frac ts\Bigr)^{1+\eps}\le\frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{3/2-\eps}\qquad(1\le s\le t\le R).
\end{equation}
\end{proposition}

If the critical exponent $\eta$ exists, the first inequality implies $\eta>0$. The proof follows \cite[Section~5]{HuangCFT}; we have to consider sequences of temperatures and of scales $r$ with $r/R\to0$ at the same time. The idea is as follows. Suppose that the exponent $1$ is attained on a sequence of scales. Then the two-point function of the scaling limit is $c/\norm x_2$. This is a harmonic
function off the origin. By reflection positivity the four-point function is harmonic in each of its arguments, too, as long as the four points are different. This forces the limit to be Gaussian. But a Gaussian limit contradicts \cref{lem:fourcurrents}, because the normalised bubble is bounded: by \eqref{eq:Ga} the sum of $G(x)^2$ over $\abs x\le r$ is at most of order $r^3a_r^2$. To carry this out we have to know that the limit of the two-point function is invariant under rotations, and we have to continue the equation for the
four-point function to almost all positions of the four points.

\paragraph{The scaling limit of the two-point function}
In the rest of this section $(\beta_i,r_i)$ is a sequence with $\beta_i\downarrow\beta_c$ and positive integers $r_i\to\infty$, $r_i/R(\beta_i)\to0$. We omit the index $i$. By \eqref{eq:alower} and $a_R\asymp M^2$ we have
\[
  \frac{M^2}{a_r}\le C\,\frac{a_R}{a_r}\le C\,\frac rR\longrightarrow0 .
\]
As in \cref{lem:newton} let $K_r=\chi_r^{-1}\sum_zG(z)\delta_{z/r}$. By \eqref{eq:apower}, \eqref{eq:alower} and the same argument as there, we may pass to a subsequence along which $K_r$ converges vaguely to a measure $K(x)\,dx$ with
\begin{equation}\label{eq:Kbounds2}
\begin{gathered}
  0\le K(x)\le C\abs x^{-b_+}\quad(0<\abs x\le1),\qquad 0\le K(x)\le C\abs x^{-1}\quad(\abs x\ge1),\\
  \int_{[-1,1]^3}K(x)\,dx=1 .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:radial}
The function $K$ has a version of the form $K(x)=k(\norm x_2)$, where $k:(0,\infty)\to[0,\infty)$ is real analytic, $k(t)$ and $t\,k(t)$ are nonincreasing, and $k(t)\to0$ as $t\to\infty$.
\end{lemma}

\begin{proof}
\step{A semigroup} Let $n$ be one of the unit vectors $\pm e_i$ and $(\pm e_i\pm e_j)/\sqrt2$, $i\ne j$; we call them the \emph{permitted normals}. Let $\theta$ be the reflection in the plane $n^\perp$, and $H_n=\{x\in\R^3:x\cdot n>0\}$. For complex functions $f,g\in C_c^\infty(H_n)$ let
\[
  \av{f,g}_n=\iint\overline{f(x)}\,g(y)\,K(x-\theta y)\,dx\,dy .
\]
This form is positive semidefinite, since it is the limit of the corresponding sums with $G$, and these are nonnegative by reflection positivity; see the proof of \cref{lem:fourier}. For $h\ge0$ let $(S_hf)(x)=f(x-hn)$. Since $\theta(y+hn)=\theta y-hn$, we have $\av{S_hf,g}_n=\av{f,S_hg}_n$. Hence $\norm{S_hf}_n^2=\av{f,S_{2h}f}_n\le\norm f_n\norm{S_{2h}f}_n$. If we iterate this inequality and use that
$\norm{S_hf}_n$ stays bounded as $h\to\infty$ by \eqref{eq:Kbounds2}, we obtain $\norm{S_hf}_n\le\norm f_n$. So on the Hilbert space $\cH_n$ that arises from this form the operators $S_h=S_{h/2}^2$ are nonnegative self-adjoint contractions. They form a strongly continuous semigroup. Hence $S_h=e^{-h\mathsf A}$ with a self-adjoint operator $\mathsf A\ge0$, and we can define $S_\zeta=e^{-\zeta\mathsf A}$ for
$\operatorname{Re}\zeta>0$. We have $\norm{S_\zeta}\le1$, and $\zeta\mapsto S_\zeta$ is holomorphic.

\step{Analytic continuation in the normal direction} Let $y\in n^\perp$, let $\kappa_\delta\ge0$ be a smooth function with integral one and support in $\{\norm x_2\le\delta\}$, and let $f_\delta=\kappa_\delta(\cdot-2\delta n-y)$ and $g_\delta=\kappa_\delta(\cdot-2\delta n)$. For real $h>0$ the function $\varphi_\delta(h)=\av{f_\delta,S_hg_\delta}_n$ is an average of $K$ over points close to $hn+y$. For complex $\zeta$ with $\operatorname{Re}\zeta=h>0$
\begin{equation}\label{eq:halfplane}
  \abs{\av{f_\delta,S_\zeta g_\delta}_n}\le\norm{S_{h/2}f_\delta}_n\norm{S_{h/2}g_\delta}_n=\bigl(\av{f_\delta,S_hf_\delta}_n\av{g_\delta,S_hg_\delta}_n\bigr)^{1/2}\le C(1+h^{-b_+}).
\end{equation}
By Cauchy's estimates all derivatives of $\varphi_\delta$ are bounded on $[h_0,\infty)$, uniformly in $\delta$ and $y$, for every $h_0>0$. So the distributional derivatives of $K$ in the direction $n$ are bounded functions on $\{x\cdot n\ge h_0\}$. Let $x\ne0$ and let $i$ be an index with $\abs{x_i}=\abs x$. For suitable signs the permitted normals
$\pm e_i$ and $(\pm e_i\pm e_j)/\sqrt2$, $j\neq i$, have scalar products with $x$ that are at least $\abs x/\sqrt2$, and these three vectors are linearly independent. So $K$ has bounded first derivatives in a neighbourhood of every point $x\ne0$, and therefore it has a version that is locally Lipschitz continuous on $\R^3\setminus\{0\}$. From now on $K$ denotes this version.

As $\delta\to0$, the functions $\varphi_\delta(\zeta)$ converge for real $\zeta=h>0$ to $K(hn+y)$. By \eqref{eq:halfplane} and the theorem of Vitali they converge locally uniformly in the half-plane $\{\operatorname{Re}\zeta>0\}$. So there is a holomorphic function $K_n(\,\cdot\,,y)$ in this half-plane with
\begin{equation}\label{eq:Kcont}
  K_n(h,y)=K(hn+y)\quad(h>0),\qquad\abs{K_n(\zeta,y)}\le C\bigl(1+(\operatorname{Re}\zeta)^{-b_+}\bigr),
\end{equation}
and by the same theorem $K_n$ is continuous in $(\zeta,y)$.

\step{Rotations} Consider the plane spanned by $e_1$ and $e_2$, and let $w\in\R$ be a fixed value of the third coordinate. For $\theta\in\R$ let $e_\theta=(\cos\theta,\sin\theta)$. For $d,\lambda>0$ put
\begin{equation}\label{eq:logaverage}
  A(\theta)=\sqrt{\frac\lambda\pi}\int_{\R}e^{-\lambda l^2}K(de^le_\theta,w)\,dl .
\end{equation}
Let $\gamma\in\frac\pi4\Z$. Then $n=(\cos\gamma,\sin\gamma,0)$ is a permitted normal, and $n'=(-\sin\gamma,\cos\gamma,0)$ is orthogonal to it. For $s=\theta-\gamma\in(0,\frac\pi2)$ the point $de^le_\theta$ has the component $de^l\cos s$ in the direction $n$ and the component $de^l\sin s$ in the direction $n'$. We introduce the new variable $v$ by $e^v=de^l\sin s$ and get
\begin{equation}\label{eq:Acont}
  A(\theta)=\sqrt{\frac\lambda\pi}\int_\R e^{-\lambda(v-\log(d\sin s))^2}\,K_n\bigl(e^v\cot s,\ e^vn'+we_3\bigr)\,dv .
\end{equation}
In this formula we may let $s$ be complex with $0<\operatorname{Re}s<\frac\pi2$. Indeed, there $\operatorname{Re}\sin s>0$, so that the principal branch of the logarithm is defined, and
\[
  \operatorname{Re}\cot s=\frac{\sin(2\operatorname{Re}s)}{2\abs{\sin s}^2}>0 .
\]
Let $\operatorname{Re}s$ have distance at least $\frac\pi{16}$ from $0$ and $\frac\pi2$. Put $a=v-\log(d\abs{\sin s})$. Since $\abs{\sin s}\le e^{\abs{\operatorname{Im}s}}$, we have $\operatorname{Re}(e^v\cot s)\ge c\,d\,e^{a-\abs{\operatorname{Im}s}}$, and the modulus of the Gaussian factor is at most $C_\lambda e^{-\lambda a^2}$, because the
argument of $\sin s$ is at most $\frac\pi2$ in absolute value. By \eqref{eq:Kcont} the right side of \eqref{eq:Acont} is holomorphic in $s$ and bounded by $C_{d,\lambda}\,e^{b_+\abs{\operatorname{Im}s}}$. The strips $\{\gamma+\frac\pi{16}<\operatorname{Re}\theta<\gamma+\frac{7\pi}{16}\}$, $\gamma\in\frac\pi4\Z$, cover the complex plane, and the corresponding functions agree on
the intersections of the strips, because they agree on the real line. So $A$ extends to an entire function with $\abs{A(\theta)}\le C_{d,\lambda}e^{b_+\abs{\operatorname{Im}\theta}}$. By the symmetries of the lattice it has the period $\frac\pi2$. Its Fourier coefficients are
\[
  \frac2\pi\int_0^{\pi/2}A(\theta)e^{-4ij\theta}\,d\theta=\frac2\pi\int_0^{\pi/2}A(\theta-i\tau)e^{-4ij(\theta-i\tau)}\,d\theta\qquad(j\in\Z,\ \tau\in\R).
\]
For $j\ne0$ let $\tau\to\infty$ or $\tau\to-\infty$, according to the sign of $j$. The right side is at most $C e^{b_+\abs\tau-4\abs{j\tau}}$, and it tends to zero, since $b_+<4$. So $A$ is constant. Let $\lambda\to\infty$ in \eqref{eq:logaverage}: then $K(de_\theta,w)$ does not depend on $\theta$. Hence $K$ is invariant under rotations about the three coordinate axes, and therefore under all rotations. So $K(x)=k(\norm x_2)$, and $k$ is real
analytic by \eqref{eq:Kcont}.

\step{Monotonicity} For $f\in\cH_n$ the function $h\mapsto\av{f,S_hf}_n=\int e^{-ha}\mu_f(da)$, where $\mu_f$ is the spectral measure of $\mathsf A$ at $f$, is nonincreasing and convex. We apply this with $f=g_\delta$ and let $\delta\to0$. So $k$ is nonincreasing. By \eqref{eq:Kbounds2}, $k(t)\to0$ as $t\to\infty$.

Let $f\in C_c^\infty(\R^2)$, $f\ge0$, $\int f^2=1$, and for $L\ge1$ let $b_L(y)=\int_{\R^2}f(z+y/L)f(z)\,dz$. Then $0\le b_L\le1$ and $b_L\to1$ pointwise as $L\to\infty$. Put
\[
  U_L(t)=\int_{\R^2}b_L(y)\,k\bigl(\sqrt{t^2+\norm y_2^2}\bigr)\,dy\qquad(t>0).
\]
With $f_L(y)=L^{-1}f(y/L)$ we have $b_L(y)=\int f_L(z+y)f_L(z)\,dz$. So $U_L(t)$ is the limit, as $\delta\to0$, of $\av{F_\delta,S_tF_\delta}_{e_1}$, where $F_\delta(x)=\kappa'_\delta(x_1)f_L(x_2,x_3)$ and $\kappa'_\delta$ is an approximation of the unit mass at $0$ with support in $(0,\infty)$. Hence $U_L$ is convex. For $0<t<s$ the difference of the integrands in
$U_L(t)-U_L(s)$ is nonnegative. Since $0\le b_L\le1$ and $b_L\to1$, dominated convergence and polar coordinates give, as $L\to\infty$,
\[
  U_L(t)-U_L(s)\to\lim_{\varrho\to\infty}\Bigl(2\pi\int_t^sv\,k(v)\,dv-2\pi\int_{\sqrt{t^2+\varrho^2}}^{\sqrt{s^2+\varrho^2}}v\,k(v)\,dv\Bigr)=2\pi\int_t^sv\,k(v)\,dv ;
\]
the second integral is at most $\frac12(s^2-t^2)k(\varrho)\to0$. In particular the limit is finite, so that dominated convergence can indeed be used. So $t\mapsto-2\pi\int_1^tv\,k(v)\,dv$ is a limit of convex functions. Its derivative $-2\pi t\,k(t)$ is nondecreasing.
\end{proof}

\begin{lemma}\label{lem:chi2}
Along the subsequence
\begin{equation}\label{eq:chi2}
  \lim\frac{\chi_{2r}}{\chi_r}=\int_{[-2,2]^3}k(\norm x_2)\,dx\le4 ,
\end{equation}
and if equality holds, then $k(t)=c/t$ for all $t>0$ with a constant $c>0$.
\end{lemma}

\begin{proof}
The first equality is clear. By \cref{lem:radial} $k(2t)\le\frac12k(t)$. Hence the integral equals $8\int_{[-1,1]^3}k(2\norm x_2)\,dx\le4\int_{[-1,1]^3}k(\norm x_2)\,dx=4$. If equality holds, then $2k(2t)=k(t)$ for all $t\in(0,\sqrt3)$ by continuity. Since $tk(t)$ is nonincreasing, it is constant on every interval $[t,2t]$ of this kind, hence on $(0,2\sqrt3)$, and by analyticity on $(0,\infty)$.
\end{proof}

\paragraph{The four-point function in the limit}
For $z=(z_1,\dots,z_4)\in(\Z^3)^4$ let $S_4(z)=\pip(\sigma_{z_1}\sigma_{z_2}\sigma_{z_3}\sigma_{z_4})$. We consider the measures
\[
  F_r=\frac1{a_r^2\,r^{12}}\sum_{z\in(\Z^3)^4}S_4(z)\,\delta_{z/r}
\]
on $(\R^3)^4$. By \eqref{eq:fourpoint} and \ref{I-GKS}
\begin{equation}\label{eq:S4bounds}
  G(z_i-z_j)G(z_k-z_l)\le S_4(z)\le\sum_{ij|kl}G(z_i-z_j)G(z_k-z_l)
\end{equation}
for every pairing $ij|kl$ on the left side. The measures $a_r^{-1}r^{-6}\sum_{z_1,z_2}G(z_1-z_2)\delta_{(z_1/r,z_2/r)}$ converge vaguely to $K(x_1-x_2)\,dx_1dx_2$. So we may pass to a further subsequence along which $F_r$ converges vaguely to a measure with a density $F(x_1,\dots,x_4)$, and with $K_{ij}=K(x_i-x_j)$
\begin{equation}\label{eq:Fbounds}
  K_{ij}K_{kl}\le F\le K_{12}K_{34}+K_{13}K_{24}+K_{14}K_{23}\qquad\text{almost everywhere.}
\end{equation}

\paragraph{Directions}
Let $\mathcal V$ be the set of the nine vectors $e_i$ $(1\le i\le3)$ and $e_i\pm e_j$ $(1\le i<j\le3)$. We say that $v\in\mathcal V$ is \emph{usable} at $x=(x_1,\dots,x_4)$ if the four numbers $v\cdot x_1,\dots,v\cdot x_4$ are different. Let $\mathcal O\subset(\R^3)^4$ be the set of all $x$ for which at most one element of $\mathcal V$ is not usable. Then at every point of $\mathcal O$ there are three linearly independent usable directions.
The complement of $\mathcal O$ is a finite union of sets of the form
\begin{equation}\label{eq:badsets}
  \{x:\ v\cdot(x_i-x_j)=0,\ v'\cdot(x_k-x_l)=0\},\qquad v\ne v'\text{ in }\mathcal V,\ i\neq j,\ k\neq l .
\end{equation}
These are linear subspaces of codimension two. So $\mathcal O$ is open, it has full measure, and it is connected: two points of $\mathcal O$ can be joined inside $\mathcal O$ by two line segments through a generic third point.

\begin{lemma}\label{lem:directional}
Let $v\in\mathcal V$ be usable at $x^0\in(\R^3)^4$. There are a neighbourhood $N$ of $x^0$ and a constant $C_0$ such that for every $j\in\{1,2,3,4\}$ and every integer $m\ge1$ the distributional derivative $(v\cdot\nabla_{x_j})^mF$ is, on $N$, a function bounded by $C_0^{m+1}m!$.
\end{lemma}

\begin{proof}
\step{A chain of layers} Let $\ell(x)=v\cdot x$ and $q=\norm v_2^2\in\{1,2\}$. So a translation by $v$ raises $\ell$ by $q$. Let $V_n$ be the infinite cylinder with axis $v$ and width of order $n$: for $v=e_1$ it consists of all $x\in\Z^3$ with $\abs{x_2},\abs{x_3}\le n$, for $v=e_1-e_2$ of all $x$ with $\abs{x_1+x_2},\abs{x_3}\le n$, and similarly for the other $v\in\mathcal V$. Consider the Ising model on the part $\{\abs{\ell}\le qN\}$ of $V_n$ with
plus boundary conditions, and let $N\to\infty$. Let $X_j$ be the configuration on the layer $\{\ell=qj\}\cap V_n$. The Gibbs weight is a product of factors $\mathsf T(X_j,X_{j+1})$, where the energy inside the layers is divided equally between the two neighbouring factors. If $q=2$, then $\mathsf T(X_j,X_{j+1})$ contains the sum over the spins in the layer $\{\ell=2j+1\}$. The matrix $\mathsf T$ is
symmetric, its entries are positive, and it is positive semidefinite: for $q=1$ it is a product $\mathsf B\,\mathsf E\,\mathsf B$ with a diagonal matrix $\mathsf B$ and a tensor product $\mathsf E$ of matrices $(e^{\beta st})_{s,t=\pm1}$, which are positive definite; for $q=2$ the reflection in the layer $\{\ell=2j+1\}$ shows that it is a product of a matrix with its transpose. By the theorem of Perron and Frobenius the
limit $N\to\infty$ exists; we denote it by $\pi^{(n)}$. Under $\pi^{(n)}$ the sequence $(X_j)_{j\in\Z}$ is a stationary reversible Markov chain with a finite state space. Let $\mathsf P$ be its transition operator on $L^2$ of the stationary law. It is self-adjoint with spectrum in $[0,1]$. By \ref{I-FKG} $\pi^{(n)}$ decreases stochastically to $\pip$ as $n\to\infty$.

\step{Insertions} Let $\delta>0$ be small and $w=\floor{\delta r}$. For $z\in V_n$ with $j=\floor{\ell(z)/q}$ consider the operator
\[
  (\mathsf A_zu)(\xi)=a_r^{-1/2}\,\pi^{(n)}\bigl(\sigma_z\,u(X_{j+w+1})\,\big|\,X_{j-w}=\xi\bigr).
\]
If $z$ has distance at least $r$ from the boundary of $V_n$, then $\norm{\mathsf A_z}\le C_\delta$. Indeed, given the spins in the two layers with the numbers $j-w$ and $j+w+1$, the conditional mean of $\sigma_z$ has modulus at most $m^+_{\floor{c\delta r}}\le C_\delta\sqrt{a_r}$ by \ref{I-FKG} and \cref{prop:onearm}. Since $V_n$ is invariant under the translation by $v$, we have $\mathsf A_{z+v}=\mathsf A_z$.

Since $v$ is usable at $x^0$, we can choose the neighbourhood $N$ and $\delta$ such that for $z/r\in N$ the numbers $\ell(z_1),\dots,\ell(z_4)$ always have the same order and differ by at least $100\delta r$. Let $\tau$ be the permutation with $\ell(z_{\tau(1)})<\dots<\ell(z_{\tau(4)})$. By the Markov property
\begin{equation}\label{eq:chainproduct}
  a_r^{-2}\pi^{(n)}(\sigma_{z_1}\cdots\sigma_{z_4})=\bigl\langle1,\ \mathsf A_{z_{\tau(1)}}\mathsf P^{n_1}\mathsf A_{z_{\tau(2)}}\mathsf P^{n_2}\mathsf A_{z_{\tau(3)}}\mathsf P^{n_3}\mathsf A_{z_{\tau(4)}}1\bigr\rangle ,
\end{equation}
where $n_1,n_2,n_3\ge\delta r$ are the numbers of steps between the windows. If one of the points is replaced by $z_i+jv$, only the exponents next to it change, one of them by $j$ and the other one by $-j$; for the first and for the last point there is only one such exponent.

\step{Derivatives} In \eqref{eq:chainproduct} we replace the integer $j$ by $r\zeta$ with a complex number $\zeta$, $\abs\zeta\le\delta/2$. For $\operatorname{Re}\omega>0$ the operator $\mathsf P^\omega=\int\lambda^\omega\,d\mathsf E(\lambda)$, where $0^\omega=0$, has norm at most one and depends holomorphically on $\omega$. So we get a holomorphic function of $\zeta$ that is bounded by $C_\delta^4$, and its values at
$\zeta=j/r$, $j\in\Z$, $\abs j\le\delta r/2$, are $a_r^{-2}\pi^{(n)}$ of the product with $z_i+jv$. Now fix $m$, and let $r\ge4m/\delta$. Then the points $j/r$ with $0\le j\le m$ lie in the disc of radius $\delta/4$. The $m$-th forward difference with respect to translations of $z_i$ by $v$ is $r^{-m}$ times an average of the $m$-th derivative over the interval $[0,m/r]$. So by Cauchy's estimates, with circles of radius $\delta/4$, it is at most $r^{-m}C_0^{m+1}m!$ in modulus, for a
constant $C_0$ that depends on $\delta$, but not on $m$. This passes to the limit $n\to\infty$. Hence for a test function $\psi$ with support in $N$
\[
  \Bigl|\int(v\cdot\nabla_{x_i})^m\psi\,dF\Bigr|=\lim_r\Bigl|\int r^m(\Delta^m_{-v/r}\psi)\,dF_r\Bigr|\le C_0^{m+1}m!\int\abs\psi\,dx ,
\]
where $\Delta_{-v/r}\psi(x)=\psi(\dots,x_i-v/r,\dots)-\psi(x)$: we can move the differences from $\psi$ to $S_4$. This is the assertion.
\end{proof}

\begin{lemma}[Continuation]\label{lem:continuation}
Suppose that $\Delta_{x_1}F=0$, in the sense of distributions, on a nonempty open subset of $\mathcal O$. Then $\Delta_{x_1}F=0$ on $\mathcal O$.
\end{lemma}

\begin{proof}
Since $\mathcal O$ is connected, it suffices to prove the following. Every $x^0\in\mathcal O$ has a neighbourhood $N$ such that $\Delta_{x_1}F=0$ on $N$ if this is true on a nonempty open subset of $N$. Let $v_1,v_2,v_3$ be linearly independent directions that are usable at $x^0$, and let $N$ be a parallelepiped with centre $x^0$ and with edges parallel to the twelve directions that arise when one of the four points is moved in one of the directions
$v_1,v_2,v_3$. We take $N$ so small that \cref{lem:directional} holds in the parallelepiped $2N$. Let $\kappa_\varrho$ be a mollifier and $F_\varrho=(\Delta_{x_1}F)*\kappa_\varrho=F*(\Delta_{x_1}\kappa_\varrho)$. On $N$ the derivatives of order $m$ of $F_\varrho$ in each of the twelve directions are at most $C_\varrho C_0^{m+1}m!$. So on every line in one of these directions $F_\varrho$ is real analytic. If $\varrho$ is small
enough, $F_\varrho$ vanishes on an open parallelepiped $N'\subset N$ with edges in the same directions. By the identity theorem for functions of one variable, applied successively for the twelve directions, $F_\varrho=0$ on $N$. Let $\varrho\to0$.
\end{proof}

\begin{proof}[Proof of \cref{prop:strict}]
We show that equality in \eqref{eq:chi2} is impossible. Suppose it holds, so that $K(x)=c/\norm x_2$.

\step{Harmonicity on an open set} Let $E$ be the coordinate plane $\{x_1=0\}$ with reflection $\theta$; let $f$ be a real test function with support in the open half-space $\{x_1>0\}$ and $g_2,g_3,g_4$ real test functions with support in the other open half-space. For a test function $g$ let $\Phi_r(g)=a_r^{-1/2}r^{-3}\sum_zg(z/r)\sigma_z$. By reflection positivity of $\pip$ and the Cauchy--Schwarz inequality
\[
  \bigl|\pip\bigl(\Phi_r(\Delta f)\Phi_r(g_2)\Phi_r(g_3)\Phi_r(g_4)\bigr)\bigr|^2\le\pip\bigl(\Phi_r(\Delta f)\Phi_r(\theta\Delta f)\bigr)\;\pip\Bigl(\prod_{i=2}^4\Phi_r(g_i)\Phi_r(\theta g_i)\Bigr).
\]
The left side converges to the square of $\int\Delta f(x_1)g_2(x_2)g_3(x_3)g_4(x_4)F\,dx$. The first factor on the right converges to
\[
  \iint\Delta f(x)\,\Delta f(y)\,K(x-\theta y)\,dx\,dy=0 ,
\]
because $K$ is harmonic off the origin, and $x\ne\theta y$ on the support. The second factor is bounded. To see this we use
\begin{equation}\label{eq:newman}
  \av{\sigma_{a_1}\cdots\sigma_{a_{2k}}}_D\le\sum_{j=2}^{2k}G_D(a_1,a_j)\Bigl\langle\prod_{i\ne1,j}\sigma_{a_i}\Bigr\rangle_D ,
\end{equation}
which implies that even moments are at most the sum over all pairings of the products of two-point functions \cite{Newman}. Inequality \eqref{eq:newman} follows by switching: in the sum of a current with sources $a_1\cdots a_{2k}$ and a sourceless current, $a_1$ is joined to at least one other mark $a_j$; the total weight for given $j$ becomes, after switching along a path from $a_1$ to $a_j$, at most the weight of all pairs with the sources $\prod_{i\neq1,j}a_i$ and $a_1a_j$.
So the second factor is at most a sum of products of integrals $\iint\abs{g}\abs{g'}$ with respect to the measures in the convergent sequence of two-point functions, and it is bounded.

By the density of the products $f\otimes g_2\otimes g_3\otimes g_4$ we get $\Delta_{x_1}F=0$ on the open set where the first point and the other three points are separated by the plane $\{x_1=0\}$. By \cref{lem:continuation} $\Delta_{x_1}F=0$ on $\mathcal O$.

\step{A bounded harmonic function} For almost every triple $(x_2,x_3,x_4)$ consider
\[
  U(x_1)=K_{12}K_{34}+K_{13}K_{24}+K_{14}K_{23}-F(x_1,x_2,x_3,x_4)
\]
as a function of $x_1$. By \eqref{eq:Fbounds} $U\ge0$. In the sum we can omit any one of the three products and get an upper bound for $U$. So near $x_2$ we have $U\le K_{13}K_{24}+K_{14}K_{23}$, which is bounded there, and similarly near $x_3$ and $x_4$. Since $K$ is bounded off every neighbourhood of the origin, and $K(x)\to0$ as $\abs x\to\infty$, the function $U$ is bounded and tends to zero at infinity. It is
harmonic in the sense of distributions off a closed set $\Lambda$ that consists of $x_2,x_3,x_4$ and finitely many lines. To see this consider one of the subspaces \eqref{eq:badsets}. If one of the two equations does not involve $x_1$, it is violated for almost every triple. If both equations involve $x_1$, they define two planes for $x_1$ that are not parallel. (To choose the exceptional set of triples we test the equation
$\Delta_{x_1}F=0$ with a countable dense set of test functions in the product boxes of a countable cover of $\mathcal O$, and use Fubini's theorem.)

\step{The lines are removable} Include each of the points $x_2,x_3,x_4$ in an additional line. For a line let $d(x)$ be the Euclidean distance from it, let $\psi:\R\to[0,1]$ be smooth with $\psi=0$ on $(-\infty,0]$ and $\psi=1$ on $[1,\infty)$, and $\eta_\varrho(x)=\psi(\log(d(x)/\varrho^2)/\abs{\log\varrho})$ for $0<\varrho<1$. So $\eta_\varrho=0$ if $d\le\varrho^2$ and $\eta_\varrho=1$ if $d\ge\varrho$. Since $\log d$ is harmonic off
the line, we have on every compact set
\[
  \norm{\nabla\eta_\varrho}_2^2+\norm{\Delta\eta_\varrho}_1\le\frac C{\abs{\log\varrho}^2}\int_{\varrho^2}^{\varrho}\frac{dt}t\le\frac C{\abs{\log\varrho}} .
\]
By the Cauchy--Schwarz inequality the product $\eta$ of finitely many such functions for different lines also satisfies $\norm{\nabla\eta}_1+\norm{\Delta\eta}_1\to0$ on compact sets as $\varrho\to0$. For a test function $\varphi$ we have $\int U\Delta(\eta\varphi)\,dx=0$. Since $U$ is bounded, the limit $\varrho\to0$ gives $\int U\Delta\varphi\,dx=0$. So $U$ agrees almost everywhere with a bounded harmonic function on $\R^3$ that tends to zero at infinity. Hence
$U=0$, for almost every triple. So
\begin{equation}\label{eq:Fgauss}
  F=K_{12}K_{34}+K_{13}K_{24}+K_{14}K_{23}\qquad\text{almost everywhere}.
\end{equation}

\step{Contradiction} Let $f=U_r$ be the uniform probability on $B(r)$ and $Q=B(r)$ in \cref{lem:fourcurrents}, first in large free boxes and then in the limit. By \eqref{eq:boxtest} $q(z)\ge ca_r$ for $z\in Q$, and $\sum_{z,w\in Q}G(z,w)^2\le Cr^6a_r^2$ by \eqref{eq:apowers}. So \eqref{eq:fourcurrents} gives $(cr^3a_r^2)^2\le C\cJ(f,f,f,f)\,r^6a_r^2$, that is, $\cJ(f,f,f,f)\ge ca_r^2$. On the other hand, by \eqref{eq:fourpoint},
$2a_r^{-2}\cJ(f,f,f,f)$ converges to a constant times the integral of $U$ over the product of four cubes $[-1,1]^3$; the boundaries of the cubes do not matter, because the limits of the measures have densities. By \eqref{eq:Fgauss} this integral is zero, a contradiction.

\step{Conclusion} So we have $\lim\chi_{2r}/\chi_r<4$ along every sequence with $\beta_i\downarrow\beta_c$, $r_i\to\infty$ and $r_i/R(\beta_i)\to0$ for which the limit exists. Hence there are constants $r_0<\infty$ and $\delta,\eta\in(0,1)$ such that $\chi_{2r}/\chi_r\le4-\eta$ for all integers $r\in[r_0,\delta R]$, if $\beta_0$ is close enough to $\beta_c$. Then $a_{2r}/a_r\le\frac12-\frac\eta8$, and by iteration $a_s/a_t\ge c(t/s)^{1+\eps'}$ for
$r_0\le s\le t\le\delta R$ with some $\eps'>0$. For the scales in $[1,r_0]$ and $[\delta R,R]$ we use doubling. This proves the first inequality in \eqref{eq:strict}. The second one is \eqref{eq:apower}, and we can use the same $\eps$ in both inequalities.
\end{proof}

%% file: sections/06-tests.tex
\section{Long distances and tests of the plus phase}
\label{sec:propagation}

The estimates of \cref{sec:onearm} concern the scales up to $R$. In this section we prepare the step beyond this scale. \Cref{sec:influence,sec:cylinder} contain three results about the influence of spins over long distances and about correlations in large boxes. In \cref{sec:tests} we explain how the decay of the truncated two-point function can be deduced from a formula for random currents and from a bound for exponential moments in the plus phase, and in \cref{sec:alternating} we prove the formula and the bound.

\subsection{Influence over long distances}
\label{sec:influence}

In this and in the next subsection we prove three results. The first one says how much a distant spin can be influenced by pinning a box: the influence is at most the \emph{truncated} correlation, multiplied by a factor of order $a_\ell^{-1/2}$, where $\ell$ is the radius of the box. The second one compares the value of a change of the magnetisation at a point with its average over a box. The third one
gives lower bounds for correlations in large free boxes.

\begin{proposition}[Pinning a box in nonnegative fields]\label{prop:pinfield}
There are constants $K_2\ge1$ and $c_3>0$ with the following property. Let $1\le\ell\le c_3R$, let $D$ be a finite graph that is homogeneous in $B(x_0,2K_2\ell)$, and let $h\ge0$ be a field on $D$ with
\begin{equation}\label{eq:smallfield}
  h_y\le\frac1{\ell^3\sqrt{a_\ell}}\qquad\text{for }y\in B(x_0,K_2\ell).
\end{equation}
Outside $B(x_0,K_2\ell)$ the field is an arbitrary nonnegative one, and it may be infinite. Let $Q=B(x_0,\ell)$. Then for all vertices $g\notin B(x_0,K_2\ell)$ and $x\in Q$
\begin{equation}\label{eq:pinfield}
  \av{\sigma_g\mid Q^+}_{D,h}-\av{\sigma_g}_{D,h}\le\frac C{\sqrt{a_\ell}}\,\Cov_{D,h}(\sigma_g,\sigma_x).
\end{equation}
Consequently, if $h'\ge h$ is another field with $h'=h$ on $B(x_0,K_2\ell)$, then for every $x\in Q$
\begin{equation}\label{eq:pinfield2}
  0\le\log\frac{\pi_{D,h'}(Q^+)}{\pi_{D,h}(Q^+)}\le\frac C{\sqrt{a_\ell}}\,\bigl(\av{\sigma_x}_{D,h'}-\av{\sigma_x}_{D,h}\bigr).
\end{equation}
\end{proposition}

Of course one may take the average over $x\in Q$ on the right side of both inequalities. In zero field \eqref{eq:pinfield} follows from \cref{lem:pinnedbox}\ref{pb:general} and \eqref{eq:harnack}, because then the covariance is $G_D(g,x)$. The point of the proposition is that the covariance on the right side is truncated.

\begin{proposition}[From averages to points]\label{prop:avgpoint}
For every $\varrho\in(0,c_3]$ and $\eps>0$ there is a constant $C_{\varrho,\eps}$ with the following property. Let $r=\floor{\varrho R}$, and let $D$ be a finite graph that is homogeneous in $B(x_0,6r)$. Let $h^0\le h^1$ be fields on $D$ that vanish on $B(x_0,6r)$; outside this box they may have both signs, and they may be infinite. Let $w(x)=\av{\sigma_x}_{D,h^1}-\av{\sigma_x}_{D,h^0}$. Then $w\ge0$, and
\begin{equation}\label{eq:avgpoint}
  \max_{x\in B(x_0,r)}w(x)\le\eps M+\frac{C_{\varrho,\eps}}{\abs{B(4r)}}\sum_{x\in B(x_0,4r)}w(x).
\end{equation}
The constant $C_{\varrho,\eps}$ can be chosen uniformly for $\varrho$ in compact subintervals of $(0,c_3]$.
\end{proposition}

\begin{proposition}[Correlations in large boxes]\label{prop:largebox}
There are constants $s_0<\infty$ and $c>0$ such that for all $s\ge s_0$ the following is true.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{lb:one} $G_{B(sR)}(0,z)\ge cM^2(\log s)^{-9}$ for $\abs z\le cs^{1/4}R$.
\item\label{lb:two} Let $D$ be a finite graph without field that is homogeneous in $B(x,3sR)$, and let $\abs{x-y}\le sR$. Then $G_D(x,y)\ge M^2\exp(-Cs^{3/4}\log\log s)$.
\item\label{lb:three} In the situation of \ref{lb:two} let $a$ be a vertex of $D$ outside $B(x,3sR-1)$. Then
  \[
    G_D(a,y)\le\exp\bigl(Cs^{3/4}\log\log s\bigr)\,G_D(a,x),
  \]
  and the same is true if $x$ and $y$ are exchanged.
\end{enumerate}
\end{proposition}

The third statement is a Harnack inequality on scales larger than $R$. The exponent $\frac34$ is not optimal, but it is important that it is smaller than $\frac56$: in \cref{sec:freebox} we shall use the proposition for $s$ of order $(\log L)^{6/5}$ with a large number $L$, and then the factor in \ref{lb:three} grows more slowly than every positive power of $L$.

\begin{proof}[Proof of \cref{prop:pinfield}]
We may assume $x_0=0$. By continuity we may assume that $h$ and $h'$ are finite.

\step{Removing the field near the box} Let $\hat h_y=0$ for $y\in B(K_2\ell)$ and $\hat h_y=h_y$ otherwise. We claim that it is enough to prove \eqref{eq:pinfield} for $\hat h$. First,
\[
  \av{\sigma_g\mid Q^+}_{D,h}-\av{\sigma_g}_{D,h}=\int_0^\infty\sum_{y\in Q}\Cov_{D,h+s\indic Q}(\sigma_g,\sigma_y)\,ds ,
\]
and by \ref{I-GHS} the right side does not decrease if $h$ is replaced by $\hat h$. Secondly we show that
\begin{equation}\label{eq:covhat}
  \Cov_{D,\hat h}(\sigma_g,\sigma_x)\le C\,\Cov_{D,h}(\sigma_g,\sigma_x).
\end{equation}
Represent the field $h$ by an additional vertex $t$ and edges $\{t,y\}$ with couplings $h_y$. Let $F_h$ be this graph without field. Given $\sigma_t=1$ we get the original model, and by symmetry $\av{\sigma_y}_{D,h}=G_{F_h}(t,y)$. So by \eqref{eq:visit1}
\begin{equation}\label{eq:covcurrent}
  \Cov_{D,h}(\sigma_g,\sigma_x)=G_{F_h}(g,x)-G_{F_h}(g,t)G_{F_h}(t,x)=W^{F_h}_{gx}(t\notin\cC).
\end{equation}
The right side is a sum of weights, divided by $Z_{F_h}^2$. The sum does not increase if some of the edges at $t$ are removed. Hence
\[
  Z_{F_{\hat h}}^2\,\Cov_{D,\hat h}(\sigma_g,\sigma_x)\le Z_{F_h}^2\,\Cov_{D,h}(\sigma_g,\sigma_x),
\]
and it is enough to bound $Z_{F_h}/Z_{F_{\hat h}}=Z_D(h)/Z_D(\hat h)$ by a constant. Let $d=h-\hat h$. This function vanishes outside $B(K_2\ell)$, and by \eqref{eq:smallfield} $d\le(\ell^3\sqrt{a_\ell})^{-1}$. The second derivative of $s\mapsto\log Z_D(\hat h+sd)$ is
$\sum_{y,y'}d_yd_{y'}\Cov(\sigma_y,\sigma_{y'})$, and by \ref{I-GHS} it is largest at $s=0$. So
\[
  \log\frac{Z_D(h)}{Z_D(\hat h)}\le\sum_yd_y\av{\sigma_y}_{D,\hat h}+\frac12\sum_{y,y'}d_yd_{y'}\Cov_{D,\hat h}(\sigma_y,\sigma_{y'}).
\]
Under $\hat h$ there is no field in $B(K_2\ell)$. If $y$ has distance $j$ from the complement of this box, then $\av{\sigma_y}_{D,\hat h}\le C\sqrt{a_j}$ by \cref{prop:onearm}. Since $a_j\le C(\ell/j)^{b_+}a_\ell$ for $j\le\ell$ and $b_+/2<1$, the first sum is at most $C\ell^3\sqrt{a_\ell}\,(\ell^3\sqrt{a_\ell})^{-1}=C$; the constants may depend on $K_2$. By \ref{I-DSS} the covariances in the second sum are
at most $G_D(y,y')\le Ca_{\abs{y-y'}}$; the last inequality holds as in the proof of \eqref{eq:localG}, since $D$ is homogeneous in $B(2K_2\ell)$. So the second sum is at most $C\ell^3\cdot\ell^3a_\ell\cdot(\ell^6a_\ell)^{-1}=C$. This proves \eqref{eq:covhat}.

From now on we assume $h=\hat h$. Let $F=F_h$. It is a graph without field that is homogeneous in $B(K_2\ell)$, and $t$ lies outside this box.

\step{Two copies} Let $a'=G_F(g,t)$, which is $\av{\sigma_g}_{D,h}$, and let
\[
  b=\av{\sigma_t\mid Q^+}_F,\qquad c'=\av{\sigma_g\mid Q^+}_F,\qquad c_\pm=\av{\sigma_g\mid Q^+,\ \sigma_t=\pm1}_F .
\]
So the left side of \eqref{eq:pinfield} is $c_+-a'$. Add a field at $t$ such that, given $Q^+$, both signs of $\sigma_t$ have probability $\frac12$. This does not change $c_\pm$, and the covariance of $\sigma_g$ and $\sigma_t$ becomes $\frac12(c_+-c_-)$. By \ref{I-DSS} it is at most $a'$. Since $c'=\frac{1+b}2c_++\frac{1-b}2c_-$, we get
\begin{equation}\label{eq:cplus}
  c_+-a'=c'-a'+\tfrac{1-b}2(c_+-c_-)\le c'-a'b .
\end{equation}
Let $X$ and $Y$ be independent Ising models on $F$, let $U=\frac12(X+Y)$, $V=\frac12(X-Y)$ and $A=\{y:U_y\neq0\}$, and for $s\ge0$ let $L_s(X)=\exp(s\sum_{y\in Q}X_y)$. We have $4V_g\ind{t\in A}=(X_g-Y_g)(1+X_tY_t)$. Since $\E Y_g=\E Y_t=0$ and $\E Y_gY_t=a'$,
\begin{equation}\label{eq:Rs}
  \mathsf R_s\coloneqq\frac{4\,\E[V_g\ind{t\in A}L_s(X)]}{\E L_s(X)}=\frac{\E[(X_g-a'X_t)L_s(X)]}{\E L_s(X)}\longrightarrow c'-a'b\qquad(s\to\infty).
\end{equation}
Since $X=U+V$, we have $L_s(X)=\exp(s\sum_{y\in Q}(U_y+V_y))$. For each fixed set $A$ that contains $t$ but not $g$, the contribution of $A$ to the numerator of $\mathsf R_s$ is, as in the proof of \cref{lem:halfsums}, equal to $4\cdot2^{-\abs{V(F)}}Z_F^{-2}$ times the product of the partition functions of two Ising models with doubled couplings and with the field $s$ on $Q$, one for $U$ on $A$ and one for $V$ on the complement, with the additional factor $V_g$ in the second model. The factor $4\cdot2^{-\abs{V(F)}}Z_F^{-2}$ does not depend on $A$. The other sets contribute nothing. We expand the partition function for $U$ in currents, and we represent the
field by marks, as in the proof of \cref{lem:deviation}. So the numerator becomes a sum of nonnegative weights. If all of them are zero, then $\mathsf R_s=0$, and nothing has to be shown for this $s$ in the next two steps. So let the sum be positive. Let $C_t$ be the component of $t$ in this current on $A$, where marks are not regarded as edges.

\step{The component of $t$ rarely reaches the box} Let $B=B(K_1\ell)$, where $K_1$ is a large constant and $K_2/K_1$ is large, too. Let $m_B=\av{\sigma_t\mid B^+}_F$. By \cref{lem:pinnedbox} and \cref{prop:onearm}
\[
  m_B\le\frac C{\sqrt{a_{K_1\ell}}}\max_{i\in\partial B(KK_1\ell)}G_F(t,i)\le C\sqrt{\frac{a_{K_2\ell/2}}{a_{K_1\ell}}}\le\frac14 ,
\]
if $K_2/K_1$ is large enough; here we used that $G_F(t,i)$ is the mean of $\sigma_i$ given $\sigma_t=1$. We claim that under the probability measure that is proportional to the weights in the numerator of $\mathsf R_s$
\begin{equation}\label{eq:CtB}
  \PP(C_t\cap B\ne\emptyset)\le2m_B\le\tfrac12 .
\end{equation}
Consider first the probability measure that is proportional to the weights without the factor $V_g$, where all sets $A$ with $t\in A$ are allowed. By \cref{lem:halfsums} the law of $A$ under this measure satisfies the FKG lattice condition. Given $A$, the current on $A$ is a sourceless current, where the field is represented by edges to an additional vertex. All these edges end in $Q\subset B$. By \cref{lem:lupuwerner} its support is contained in a random-cluster configuration on $A$ with doubled couplings. A path that leaves $t$ and uses a
field edge has to reach $B$ first. So the conditional probability of $C_t\cap B\ne\emptyset$ is at most the probability $\mathsf q(A)$ that $t$ is joined to $B$ in the random-cluster model on the graph that consists of $A$, the additional vertex and the field edges between this vertex and $A$. (The field edges are part of this graph; they may increase the connectivity outside $B$ only through paths that have met $B$ before, but they change the law.) By \ref{F-mon} $\mathsf q(A)$ is nondecreasing in $A$. The factor $V_g$ does not change the conditional law of the current given $A$. It multiplies the weight of $A$ by the mean of $V_g$ in the second model, which is a nonincreasing function of $A$ and vanishes if $g\in A$. By positive association this factor can only decrease the
expectation of $\mathsf q(A)$. So the left side of \eqref{eq:CtB} is at most the expectation of $\mathsf q(A)$ without the factor $V_g$.

This expectation does not decrease if the field of the first model is raised to $2l\ge s$ on all of $B$, and the field of the second model is replaced by zero. Indeed, by \ref{I-GKS} the derivative of the logarithm of the partition function of the first model with respect to the field at $y$ is the mean of $U_y$, which is nondecreasing in $A$, and the corresponding derivative for the second model is nonincreasing in $A$. So $A$ increases stochastically, and $\mathsf q(A)$ increases for given
$A$. After this change we have two independent copies $X,Y$ with the same field $l$ on $B$, conditioned on $t\in A$. Let $l\to\infty$. Then $X=Y=1$ on $B$, hence $B\subseteq A$ and $U=1$ on $B$, and $\mathsf q(A)$ is the conditional mean of $U_t$ given $A$. So its expectation is the mean of $U_t$ given $X_t=Y_t$, that is,
\[
  \frac{(\frac{1+m_B}2)^2-(\frac{1-m_B}2)^2}{(\frac{1+m_B}2)^2+(\frac{1-m_B}2)^2}=\frac{2m_B}{1+m_B^2}\le2m_B .
\]
This proves \eqref{eq:CtB}.

\step{The remaining part} Let $\mathsf R_s'$ be the part of $\mathsf R_s$ that comes from the terms with $C_t\cap B=\emptyset$. By \eqref{eq:CtB} $\mathsf R_s\le2\mathsf R_s'$. We claim that
\begin{equation}\label{eq:Rsprime}
  \mathsf R_s'=\E\Bigl[\ind{\cC_t\cap B=\emptyset}\,\frac{\av{X_gL_s(X)}_{F-\cC_t}}{\av{L_s(X)}_F}\Bigr],
\end{equation}
where $\cC_t$ is the component of $t$ in the sum of two independent sourceless currents on $F$, and the numerator is zero if $g\in\cC_t$. To see this fix a set $C\ni t$ with $C\cap B=\emptyset$ and a labelled multigraph with even degrees and $N$ copies that connects $C$. As in the proof of \cref{lem:replica}, in $4\,\E[V_g\ind{t\in A}L_s(X)]$ the event that $C_t=C$ with this multigraph has the weight
$4\cdot2^{N-\abs C}\prod_eJ_e^{n_e}/n_e!$ times $(Z_{F-C}/Z_F)^2\av{V_gL_s(X)}_{F-C}$, where $\av{\cdot}_{F-C}$ refers to two copies on $F-C$. By the symmetry of $Y$ the last factor is $\frac12\av{X_gL_s(X)}_{F-C}$. On the other hand there are $2^{N-\abs C+1}$ ways to colour the multigraph by two sourceless currents. Since $4\cdot2^{N-\abs C}\cdot\frac12=2^{N-\abs C+1}$, the two sides of \eqref{eq:Rsprime} agree term by term.

By \ref{I-GKS} $\av{L_s(X)}_{F-\cC_t}\le\av{L_s(X)}_F$. If $\cC_t\cap B=\emptyset$, then $F-\cC_t$ is homogeneous in $B(K_1\ell)$. So the fraction in \eqref{eq:Rsprime} is at most the mean of $\sigma_g$ in $F-\cC_t$ with the field $s$ on $Q$, and hence at most $\av{\sigma_g\mid Q^+}_{F-\cC_t}$. If $K_1$ is large, this is at most $Ca_\ell^{-1/2}G_{F-\cC_t}(g,x)$ for every $x\in Q$ by \cref{lem:pinnedbox} and
\eqref{eq:harnack}. By \cref{lem:loss2} and \eqref{eq:covcurrent}
\[
  \E\,G_{F-\cC_t}(g,x)=G_F(g,x)-G_F(g,t)\,G_F(t,x)=\Cov_{D,h}(\sigma_g,\sigma_x).
\]
So $\mathsf R_s\le2\mathsf R'_s\le Ca_\ell^{-1/2}\Cov_{D,h}(\sigma_g,\sigma_x)$. We let $s\to\infty$ and use \eqref{eq:Rs} and \eqref{eq:cplus}. This proves \eqref{eq:pinfield}.

\step{Proof of \eqref{eq:pinfield2}} We have $\partial_{h_g}\log\pi_{D,h}(Q^+)=\av{\sigma_g\mid Q^+}_{D,h}-\av{\sigma_g}_{D,h}$ and $\partial_{h_g}\av{\sigma_x}_{D,h}=\Cov_{D,h}(\sigma_g,\sigma_x)$. So \eqref{eq:pinfield2} follows from \eqref{eq:pinfield} by integration along a path from $h$ to $h'$.
\end{proof}

\subsection{Averages over boxes and correlations in large boxes}
\label{sec:cylinder}

In the proof of \cref{prop:avgpoint} we use that the magnetisation in the middle of a cylinder depends analytically on the height. We state the lemma in a form that will also be used in \cref{sec:alternating}.

Let $s\ge10$ be an integer, $W\ge10$ a real number, and $V\subset\Z^2$ a rectangle with side lengths at most $C_0Ws$, where $C_0$ is a fixed constant. We regard the points of $V\times\{0,\dots,4s\}$ as points of $\Z^3$, where the direction of the axis can be any of the three coordinate directions. Consider the Ising model on this graph with coupling $\beta$, where the spins in the two end layers $t=0$ and $t=4s$ are fixed to
arbitrary values. There may be real fields at the points $(y,t)$ with $y\in\partial V$, and in addition a uniform field $h_0$ with $0\le h_0\le C_0/(MR^3)$. Let $Q\subseteq V$ be a set with $\diam Q\le3s$ and distance at least $s/2$ from $\partial V$. Let $q:Q\to\R$ with $\sum\abs{q(y)}\le1$, and
\begin{equation}\label{eq:gt}
  \mathsf g(t)=\frac1{\sqrt{a_s}}\sum_{y\in Q}q(y)\av{\sigma_{(y,t)}}\qquad(1\le t\le4s-1).
\end{equation}

\begin{lemma}\label{lem:cylinder}
There is $c_4>0$, which does not depend on $C_0$, such that for $10\le s\le c_4R$ the following holds.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{cyl:analytic} If the fields do not depend on $t$, there is an entire function $f$ with $f(t)=\mathsf g(t)$ for all integers $1\le t\le4s-1$, and $\abs{f(\zeta)}\le Ce^{CW^2}$ for $\frac12s\le\operatorname{Re}\zeta\le\frac72s$.
\item\label{cyl:side} Suppose that the fields are changed at points $(y,t)$ with $\dist(y,Q)>\frac12Ws$, or that $V$ is changed at such points. The fields may now depend on $t$, and they may be infinite. Then $\mathsf g(t)$ changes at most by $Ce^{-cW}$ for $s\le t\le3s$.
\end{enumerate}
\end{lemma}

The constants $C$ in the lemma may depend on $C_0$, but $c_4$ only has to be so small that \cref{prop:separated,prop:thin} can be applied in the proof. This is important in \cref{sec:tests}, where $C_0$ depends on a constant $\varrho_0$ that has to be smaller than $c_4$.

\begin{proof}
\step{Changes of the lateral boundary} Let $E$ be the set of all vertices $(y,t)$ with $\dist(y,Q)=\floor{\frac12Ws}$, $0<t<4s$. Given the spins on $E$, the conditional laws of the spins closer to $Q$ agree for the two systems. If $E=\emptyset$, this means that $\mathsf g$ does not change. So let $E\ne\emptyset$. Let $x=(y,t)$ with $y\in Q$, $s\le t\le3s$, and let $S=\partial B(x,\floor{s/10})$. Since $Q$ has distance at least $s/2$ from $\partial V$, the box $B(x,\floor{s/10})$ lies in the graph, and only the uniform field acts in it. If we remove the two end layers, the graph has distance at most $2s$ from one coordinate plane. So by \cref{prop:thin}, if
$c_4$ is small, $G[S,E]\le Ce^{-cW}$ in this graph without fields. As in Steps 1 and 2 of the proof of \cref{prop:separated}, see \eqref{eq:Gammabound} and \eqref{eq:tanhGamma}, the effective coupling between $S$ and $E$ is at most $Ce^{-cW}$, whatever the fields are. Hence the conditional law of $\sr{S}$ given $\sr{E}$ varies, in total variation, at most by $Ce^{-cW}$ if the spins in $E$ are changed. Given $\sr{S}$, the
mean of $\sigma_x$ has modulus at most $C\sqrt{a_s}$. Without the uniform field this is \cref{lem:PS}. By \ref{I-DSS} the uniform field changes the mean at most by
\begin{equation}\label{eq:uniformfield}
  h_0\sum_{y\in B(x,s)}G(x,y)\le C h_0\,\chi_s\le CM\le C\sqrt{a_s}.
\end{equation}
 So the mean of $\sigma_x$ changes at most by $C\sqrt{a_s}\,e^{-cW}$. Summation over $y\in Q$ with the weights $q(y)$ proves \ref{cyl:side}.

\step{The transfer matrix} Let the fields be independent of $t$. Let $\mathsf S$ be the symmetric matrix
\[
  \mathsf S(\xi,\xi')=\frac1\lambda e^{\frac12H(\xi)+\frac12H(\xi')}\prod_{y\in V}e^{\beta\xi_y\xi'_y},\qquad\xi,\xi'\in\{-1,1\}^V ,
\]
where $H(\xi)$ is the sum of the interactions inside a layer and of the fields, and $\lambda$ is chosen such that the largest eigenvalue is one. The matrix is strictly positive definite, because $(e^{\beta st})_{s,t=\pm1}$ has the eigenvalues $e^\beta\pm e^{-\beta}>0$. Let $w$ be the normalised eigenvector with positive entries for the eigenvalue one. We claim that for integers $m\ge s/16$
\begin{equation}\label{eq:perron}
  e^{-CW^2}w(\xi)w(\xi')\le\mathsf S^m(\xi,\xi')\le e^{CW^2}w(\xi)w(\xi').
\end{equation}
Consider the cylinder $V\times\Z$. In the limit of infinite height, $w(\xi)^2$ is the probability of the configuration $\xi$ in a layer, and $w(\xi)\mathsf S^m(\xi,\xi')w(\xi')$ is the joint probability for two layers at distance $m$. So $\mathsf S^m(\xi,\xi')/(w(\xi)w(\xi'))$ is the quotient of the joint probability and of the product of the two probabilities. Divide the first layer into at most $CW^2$ pieces of diameter at most $s$. We reveal the spins of these
pieces one after the other. By \cref{prop:separated}\ref{sep:prop} the second layer influences each of the conditional probabilities only by a factor between $C^{-1}$ and $C$. This is \eqref{eq:perron}.

Let $u$ and $u'$ be the configurations in the end layers. Let $\mathsf Z$ be the diagonal matrix with the entries $a_s^{-1/2}\sum_yq(y)\xi_y$. For integers $t$
\[
  \mathsf g(t)=\frac{(\mathsf S^t\mathsf Z\mathsf S^{4s-t})(u,u')}{\mathsf S^{4s}(u,u')}\eqqcolon f(t),
\]
and the right side is an entire function of $t\in\C$, since $\mathsf S$ is strictly positive definite. Let $k=\floor{s/4}$. Given two layers at distance $k$ above and below a third one, the conditional mean of each spin at a point of $Q$ in the third layer has modulus at most $C\sqrt{a_s}$ by \cref{lem:PS} and \eqref{eq:uniformfield}. So $\abs{(\mathsf S^k\mathsf Z\mathsf S^k)(\xi,\xi')}\le C\,\mathsf S^{2k}(\xi,\xi')$. Applying both sides to vectors with nonnegative entries we see that the operator norm of
$\mathsf S^k\mathsf Z\mathsf S^k$ is at most $C$. For $\frac12s\le\operatorname{Re}t\le\frac72s$ we write
\[
  \mathsf S^t\mathsf Z\mathsf S^{4s-t}=\mathsf S^k\cdot\mathsf S^{t-2k}\cdot(\mathsf S^k\mathsf Z\mathsf S^k)\cdot\mathsf S^{4s-t-2k}\cdot\mathsf S^k .
\]
The second and the fourth factor have norm at most one. Hence the modulus of the matrix element at $(u,u')$ is at most $C(\mathsf S^{2k}(u,u)\,\mathsf S^{2k}(u',u'))^{1/2}$. By \eqref{eq:perron} $\abs{f(t)}\le Ce^{CW^2}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:avgpoint}]
We have $w\ge0$ by \ref{I-FKG}. We may assume $c_3\le c_4$ with the constant $c_4$ of \cref{lem:cylinder}. Let $x\in B(x_0,2r)$, let $e$ be a coordinate direction, $W\ge10$ and $s=\floor{r/W}$; the number $W$ will be chosen below, depending on $\varrho$ and $\eps$. We may assume that $R$ is so large that $s\ge10$. Otherwise $r<10W$. Then $\abs{B(4r)}$ is bounded by a constant that depends only on $W$, and \eqref{eq:avgpoint} is trivial, since $w\ge0$. Consider the cylinder with centre $x$, axis $e$, height $4s$ and radius $\floor{Ws}$ in the two other directions. It lies in $B(x_0,6r-1)$. We condition on the spins outside the cylinder and in its two end layers. By \cref{lem:cylinder}\ref{cyl:side} with $Q=\{x\}$ we may replace the
lateral boundary condition by the free one; the means at the points $x+de$ with $\abs d\le s$ change at most by $C\sqrt{a_s}e^{-cW}$. After this we use \ref{cyl:analytic}. By Cauchy's estimate $\abs{f'}\le Ce^{CW^2}/s$ on $[\frac32s,\frac52s]$. So for $\abs d\le\frac12s$ the conditional means at $x$ and at $x+de$ differ at most by
$C\sqrt{a_s}(e^{-cW}+e^{CW^2}\abs d/s)$. This holds for both fields $h^0$ and $h^1$. We integrate over the spins on which we conditioned, and obtain
\[
  \abs{w(x+de)-w(x)}\le C\sqrt{a_s}\Bigl(e^{-cW}+e^{CW^2}\frac{\abs d}s\Bigr).
\]
Since $s\ge10$, we have $s\ge r/(2W)\ge\varrho R/(4W)$, and \eqref{eq:apowers} gives $\sqrt{a_s}\le C(W/\varrho)^{3/4}M$. So we can choose first $W$ and then $\delta\in(0,\frac1{4W}]$, depending on $\varrho$ and $\eps$, such that $\abs d\le\frac12s$ and the right side is at most $\frac13\eps M$ for $\abs d\le\delta r$. Applying this three times we get $w(x)\le w(y)+\eps M$ for all $x\in B(x_0,r)$ and $y\in B(x,\delta r)$. Take the average over $y$ and use $w\ge0$ and $B(x,\delta r)\subseteq B(x_0,4r)$.

The constant that we have obtained depends only on $W$ and $\delta$. If $W$ and $\delta$ are chosen for some $\varrho$, they can be used for all larger $\varrho\le c_3$ as well. So the constant is uniform for $\varrho$ in compact subintervals of $(0,c_3]$.
\end{proof}

\paragraph{Correlations in large boxes}
For the proof of \cref{prop:largebox} we begin with an inequality for three points. It improves the inequality $G_D(a,z)\,G_D(z,b)\le G_D(a,b)$, which follows from \ref{I-GKS}, by a factor of order $M^2$, if $z$ is not too close to $a$ and $b$.

\begin{lemma}[Three points]\label{lem:threepoint}
For every $\varrho\in(0,1]$ there is $C_\varrho$ such that the following holds. Let $D$ be a finite graph without field that is homogeneous in $B(z,\varrho R)$, and let $a,b$ be vertices of $D$ outside $B(z,\varrho R-1)$. Then
\begin{equation}\label{eq:threepoint}
  G_D(a,z)\,G_D(z,b)\le C_\varrho\,M^2\,G_D(a,b).
\end{equation}
\end{lemma}

\begin{proof}
Let $\lambda$ be the uniform probability on $B(z,\varrho'R)$, where $\varrho'>0$ is a small number that depends on $\varrho$. If $\varrho'R<1$, then $R$ is bounded in terms of $\varrho$, hence $M^2\ge ca_R\ge cR^{-3}\ge c_\varrho$, and the assertion follows from $G_D(a,z)G_D(z,b)\le G_D(a,b)$, see \ref{I-GKS}. So let $\varrho'R\ge1$. By \eqref{eq:moments}, \eqref{eq:harnack} and \eqref{eq:localG}
\begin{align*}
  \int\lambda(\cC)\,dW_{ab}&=\sum_v\lambda(v)G_D(a,v)G_D(v,b)\ge c\,G_D(a,z)G_D(z,b),\\
  \int\lambda(\cC)^2\,dW_{ab}&\le2\sum_{v,w}\lambda(v)\lambda(w)G_D(a,v)G_D(v,w)G_D(w,b)\le C_\varrho M^2G_D(a,z)G_D(z,b),
\end{align*}
because $\sum_{v,w}\lambda(v)\lambda(w)a_{\abs{v-w}}\le C a_{\varrho'R}\le C_\varrho M^2$. Since $W_{ab}$ has total mass $G_D(a,b)$, the square of the first integral is at most $G_D(a,b)$ times the second one.
\end{proof}

\begin{lemma}\label{lem:axial}
For all sufficiently large $l$ we have $G_{B(8lR)}(0,he_1)\ge cM^2(\log l)^{-3}$ with $h=\floor{l^{1/4}R}$.
\end{lemma}

\begin{proof}
Let $I=B(lR)$, $n=\abs I$, $S_I=\sum_{x\in I}\sigma_x$, and let $D=B(4lR)$ with free boundary conditions.

\step{A lower bound for a deviation} Under $\pip$ the average $S_I/n$ has the mean $M$, and by \eqref{eq:Tinfrared} its variance is at most $n^{-1}\chi^T_{2lR}\le Cn^{-1}(lR)^2Ra_R\le CM^2/l$. So $\pip(S_I\ge\frac12Mn)\ge\frac12$ for large $l$. We claim that
\begin{equation}\label{eq:compareplusfree}
  \pip(\cE)\le e^{Cl^2}\pi_D(\cE)
\end{equation}
for every event $\cE$ that depends on the spins in $I$. Divide $\partial I$ into at most $Cl^2$ pieces of diameter at most $R$. Reveal the spins in these pieces one after the other. By \cref{cor:K1} the conditional probability of every configuration in a piece, given the previous ones, changes at most by a constant factor if the spins on $\partial D$ are changed. So the densities of the laws of $\sr{\partial I}$ under $\pip$ and $\pi_D$ differ at most by a factor
$e^{Cl^2}$. Given $\sr{\partial I}$, the two conditional laws in $I$ agree. This proves \eqref{eq:compareplusfree}, and we get
\begin{equation}\label{eq:freedev}
  \pi_D\bigl(S_I\ge\tfrac12Mn\bigr)\ge\tfrac12e^{-Cl^2}.
\end{equation}

\step{Small correlations at distance $h$} Let $\eps=M^{-2}G_{B(8lR)}(0,he_1)$. If $v,w\in I$ and $\abs{v-w}\ge h$, then by \ref{I-GKS} and \cref{lem:monotone} $G_D(v,w)\le G_{B(v,8lR)}(v,w)\le\eps M^2$. For the other pairs we have $\sum_{w:\abs{w-v}<h}G_D(v,w)^2\le Ch^3a_h^2\le Ch^3M^4$. Let $m(t)$ be as in the proof of \cref{lem:deviation}, that is, the average magnetisation in $I$ if the field $t\indic I$ is added in $D$. The calculation there, in which pairs at distance less than $h$ and pairs at
distance at least $h$ are now treated separately, gives
\begin{equation}\label{eq:mprimelarge}
  (tm'(t))^4\le C\,tm(t)\bigl[h^3M^4+\eps M^2m'(t)\bigr].
\end{equation}
Choose $t_*$ with $m(t_*)=\frac14M$. By \eqref{eq:chernoff} with $v=M$ and \eqref{eq:freedev} $nt_*m(t_*)\le Cl^2$, hence $t_*M\le C/(lR^3)$. For $0<t\le t_*$ we have $m(t)\le M$. If the first term in the bracket of \eqref{eq:mprimelarge} is the larger one, then $tm'(t)\le CM(tMh^3)^{1/4}$. If the second one is larger, then $(tm'(t))^4\le C\eps M^2m(t)\cdot tm'(t)$ and $tm'(t)\le C\eps^{1/3}M$. So in any case
\begin{equation}\label{eq:mprimesum}
  tm'(t)\le CM\bigl[(tMh^3)^{1/4}+\eps^{1/3}\bigr]\qquad(0<t\le t_*).
\end{equation}

\step{Integration} Let $t_0=(l^4R^3M)^{-1}$. By \ref{I-DSS} $m'(t)\le\chi_{2lR}\le C(lR)^3M^2$, so $m(t_0)\le CM/l$. In particular $t_0<t_*$, and $t_*/t_0\le Cl^3$. We divide \eqref{eq:mprimesum} by $t$ and integrate from $t_0$ to $t_*$. Since $t_*Mh^3\le Cl^{-1/4}$, this yields
\[
  \tfrac14M=m(t_*)\le CM\bigl[l^{-1}+l^{-1/16}+\eps^{1/3}\log l\bigr].
\]
For large $l$ it follows that $\eps\ge c(\log l)^{-3}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:largebox}]
\step{Proof of (i)} Let $l=c's$ with a small constant $c'$ and $h=\floor{l^{1/4}R}$. By \cref{lem:axial} and \cref{lem:monotone} $G_{B(8lR)}(0,je_i)\ge cM^2(\log s)^{-3}$ for $0\le j\le h$ and $i=1,2,3$. If $c'$ is small, then $B(z',8lR)\subseteq B(sR)$ for $\abs{z'}\le h$. So by translation, reflection and \ref{I-GKS}
\begin{equation}\label{eq:axialstep}
  G_{B(sR)}(z',z'+je_i)\ge cM^2(\log s)^{-3}\qquad(\abs{z'}\le h,\ \abs j\le h,\ i=1,2,3).
\end{equation}
Let $\abs z\le h$, and let $\varrho>0$ be a small constant. If $\abs z\le\varrho R$, the assertion follows from \eqref{eq:localG}. Otherwise we move from $0$ to $z$ by steps parallel to the axes, and we treat the coordinates of $z$ in the order of decreasing modulus. First we consider the coordinates with modulus at least $\varrho R$. For the first step, from $0$ to $z^{(1)}$, we use \eqref{eq:axialstep} directly:
$G_{B(sR)}(0,z^{(1)})\ge cM^2(\log s)^{-3}$. In every further step, from $z'$ to $z''$ say, both $0$ and $z''$ have distance at least $\varrho R$ from $z'$. So we can apply \cref{lem:threepoint} with $z'$ as the point in the middle, and \eqref{eq:axialstep} yields
\[
  G_{B(sR)}(0,z'')\ge\frac{G_{B(sR)}(0,z')\,G_{B(sR)}(z',z'')}{C_\varrho M^2}\ge c_\varrho(\log s)^{-3}\,G_{B(sR)}(0,z').
\]
There are at most three steps, and after them the lower bound is $cM^2(\log s)^{-9}$. The remaining coordinates are smaller than $\varrho R$. We change them by a bounded number of steps of length $c\varrho R$, using \eqref{eq:harnack}. The boxes that are needed for this do not contain the origin, because the largest coordinate has modulus at least $\varrho R$.

\step{Proof of (ii) and (iii)} Let $\abs{x-y}\le sR$. We join $x$ to $y$ by a sequence $x=y_0,y_1,\dots,y_k=y$ with $k\le Cs^{3/4}$ such that the distances of successive points lie between $c\varrho R$ and $cs^{1/4}R$; this is possible if $\abs{x-y}\ge\varrho R$. The boxes $B(y_j,sR)$ lie in $B(x,3sR-1)$. So by (i), $G_D(y_j,y_{j+1})\ge cM^2(\log s)^{-9}$. Let $a$ be as in \ref{lb:three}. By \cref{lem:threepoint}, with $y_j$ as the point in the middle,
\begin{equation}\label{eq:harnackstep}
  G_D(a,y_j)\le\frac{C_\varrho M^2}{G_D(y_j,y_{j+1})}\,G_D(a,y_{j+1})\le C(\log s)^9\,G_D(a,y_{j+1}).
\end{equation}
Multiplying these inequalities we get $G_D(a,x)\le(C(\log s)^9)^{Cs^{3/4}}G_D(a,y)$, which is the second inequality in \ref{lb:three}; the first one follows if we run through the points in the opposite order. For $\abs{x-y}<\varrho R$ we use \eqref{eq:harnack} instead. This proves \ref{lb:three}. For \ref{lb:two} we use $G_D(x,y_1)\ge cM^2(\log s)^{-9}$ and then \eqref{eq:harnackstep} with $a=x$ for $j=1,\dots,k-1$; we may choose the points such
that $\abs{x-y_j}\ge c\varrho R$ for $j\ge1$. If $\abs{x-y}<\varrho R$, we use \eqref{eq:localG}.
\end{proof}

\subsection{Tests of the plus phase}
\label{sec:tests}

Our next aim is the decay of the truncated two-point function $T$ on scales larger than $R$. The idea is the following. By a formula for random currents $T(x-y)$ is bounded by an integral over connected sets $\cC$ that contain $x$ and $y$, with respect to a measure whose total mass is at most one. The integrand is the expectation of $\exp(-\sum_z\lambda_\cC(z)\sigma_z)$ in the plus phase, where $\lambda_\cC\ge0$ is supported in $\cC$ and may be chosen freely. More precisely, the formula is an inequality for finite graphs with a nonnegative field (\cref{prop:clustertest}). We use it in large boxes with plus boundary conditions, which are represented by a field at the boundary, and at the end the boxes tend to $\Z^3$. In the plus phase the mean of the exponent is $-M\sum_z\lambda_\cC(z)$. This number is at most zero, and it is strictly negative if $\lambda_\cC$ does not vanish identically. But a negative mean alone does not make the expectation small. We also need a bound for an exponential moment of the deviation of the exponent from its mean. \Cref{prop:sparsetests} provides such a bound if $\lambda_\cC$ is the sum of $n$ suitable local pieces which are sparse in space. Then the expectation is at most $\exp(-cn/\log^5(2+n))$.

In this subsection we state the formula and this bound, and we prove them in \cref{sec:alternating}. To find the pieces inside the cluster is a different problem, and it will be solved in \cref{sec:deletion,sec:capacity}.

\paragraph{The block scale}
From now on we fix a small constant $\varrho_0\in(0,1)$ and put
\begin{equation}\label{eq:r}
  r=\floor{\varrho_0R}.
\end{equation}
We take $\varrho_0$ so small that $100\varrho_0$ is smaller than the constants $c_*$, $c_3$, $c_4$ of \cref{prop:local,prop:pinfield,lem:cylinder}, smaller than the constant $\delta_0$ of \cref{prop:thin} for $b\le3$, and smaller than the constants $c_5$ and $c_6$ that will be introduced in \cref{sec:deletion,sec:capacity}. Constants may depend on $\varrho_0$. In \cref{sec:freebox} we need more freedom in the choice of this number. Therefore we note that all statements from here to the end of \cref{sec:capacity} are true, with the same proofs and the same constants, for every integer $r$ with $\frac12\varrho_0R\le r\le\varrho_0R$. We shall always assume that $\beta$ is so close to $\beta_c$ that $r$ is larger than any constant that we need. By \cref{prop:twopoint} $a_r\asymp a_R\asymp M^2$, and $r$ and $R$ are
comparable. Divide $\Z^3$ into the \emph{blocks}
\begin{equation}\label{eq:blocks}
  Q_x=rx+\{0,\dots,r-1\}^3,\qquad x\in\Z^3,\qquad\text{and let}\qquad Y_x=\frac1{Mr^3}\sum_{v\in Q_x}\sigma_v .
\end{equation}
Then $\pip(Y_x)=1$.

\paragraph{Sparse tests}
For a function $\gamma$ with finite support we write $\sigma(\gamma)=\sum_v\gamma(v)\sigma_v$.

\begin{proposition}[Sparse tests]\label{prop:sparsetests}
For every $C_0$ there is $u_*>0$ with the following property. Let $x_1,\dots,x_n\in\Z^3$ be points at mutual distances at least $30r$, such that every cube of side length $sr$, $s\ge1$, contains at most $C_0s$ of them. Let $\gamma_i$ be a probability on $B(x_i,r)$ with $G(\gamma_i,\gamma_i)\le C_0M^2$, and let $X=M^{-1}\sum_{i=1}^n\sigma(\gamma_i)$. Then
\begin{equation}\label{eq:sparsetests}
  \log\pip\bigl(e^{-uX}\bigr)\le-\tfrac34\,un\qquad\text{for}\quad0\le u\le\frac{u_*}{\log^5(2+n)} .
\end{equation}
\end{proposition}

Since $\pip(X)=n$, the inequality says that $\log\pip(e^{-u(X-n)})\le\frac14un$. So it is a bound for an exponential moment of the deviation of $X$ from its mean. A bound for the variance of $X$ would not be sufficient, because an event of small probability on which $X$ is very negative can make $\pip(e^{-uX})$ large. The logarithm is probably an artefact of the proof. It leads to the logarithms in \cref{thm:decay}, which will be removed in \cref{prop:expdecay}. Note that the measures $\gamma_i$ may be very irregular, for example concentrated on a fractal subset of the box. The only restriction is the bound for their energy $G(\gamma_i,\gamma_i)$.

\paragraph{The cluster of a single current}
Let $F$ be a finite graph without field, and let $a,b$ be vertices of $F$. Consider a single current $n$ with sources $ab$, and let $\cC$ be its component that contains $a$ and $b$. Let $\cW_{ab}$ be the measure that gives a set the mass
\begin{equation}\label{eq:singlecurrent}
  \cW_{ab}(C)=\frac1{Z_F}\sum_{\partial n=ab,\,\cC(n)=C}w(n).
\end{equation}
Its total mass is $G_F(a,b)$.

\begin{proposition}\label{prop:clustertest}
Let $h\ge0$ be a field on $F$. For every set $C$ let $\lambda_C\ge0$ be a function with support in $C$. Then
\begin{equation}\label{eq:clustertest}
  \Cov_{F,h}(\sigma_a,\sigma_b)\le\int\bigav{e^{-\sigma(\lambda_\cC)}}_{F,h}\,d\cW_{ab}(\cC).
\end{equation}
\end{proposition}

On the right side the expectation is taken for fixed $\cC$; so the spins are independent of the current. Without the exponential this is the inequality $\Cov_{F,h}(\sigma_a,\sigma_b)\le G_F(a,b)$.

\paragraph{Auxiliary vertices}
We shall apply \cref{prop:clustertest} not to two sites of the lattice, but to two additional vertices, each of which is weakly coupled to a whole box. In this way we obtain the factor $M^2$ in \eqref{eq:Tdecay}: by \eqref{eq:auxiliary} below the average of the covariances between the spins in the two boxes is at most $CM^2$ times the covariance of the two additional spins. Let $D$ be a finite graph with a field $h\ge0$. Let $D_1=B(z_1,\varrho r)$ and $D_2=B(z_2,\varrho r)$, where $\varrho\in(0,1]$ is a fixed number with $C_*\varrho\le5$ and $C_*$ is the constant of \cref{prop:local}. We suppose that $D$ is homogeneous in the boxes $B(z_1,10r)$ and
$B(z_2,10r)$, that these boxes are disjoint, and that $h\le(Mr^3)^{-1}$ on them. Let $F$ be the graph $D$ with two additional vertices $a$ and $b$, where $a$ is joined to every $x\in D_1$ by an edge with coupling $(M\abs{D_1})^{-1}$, and $b$ is joined to every $y\in D_2$ by an edge with coupling $(M\abs{D_2})^{-1}$. There is no field at $a$ and $b$.

\begin{lemma}\label{lem:auxiliary}
We have
\begin{equation}\label{eq:auxiliary}
  \frac1{M^2\abs{D_1}\abs{D_2}}\sum_{x\in D_1,y\in D_2}\Cov_{D,h}(\sigma_x,\sigma_y)\le C\,\Cov_{F,h}(\sigma_a,\sigma_b).
\end{equation}
Moreover, for every function $f\ge0$ of the spins in $D$
\begin{equation}\label{eq:auxspins}
  \av{f}_{F,h}\le C\,\bigl(\av{f^2}_{D,h}\bigr)^{1/2}.
\end{equation}
\end{lemma}

A typical example is a large box $D$ with plus boundary conditions, which are represented by a field at $\partial D$.

\subsection{Exponential moments and the cluster of a single current}
\label{sec:alternating}

The proof of \cref{prop:sparsetests} is based on a bound for exponential moments of differences $Y_x-Y_{x'}$ for neighbouring blocks. The linear term in this bound has to be very small. The idea is to replace a difference $F(\sigma_0)-F(\sigma_r)$ of observables in two layers, where $\sigma_t$ is the configuration in the layer with the height $t$, by many small steps, and to use that in the middle of a slab the mean of an observable is an analytic function of the height.

We consider graphs of the form $V\times\Z$ and $V\times(\Z/N'\Z)$ with a finite cross-section $V$ of one of the following two types.
\begin{enumerate}[label=(V\arabic*),ref=(V\arabic*),leftmargin=3.2em]
\item\label{V-plus} $V$ is a square in $\Z^2$, and all spins outside are fixed to $+1$. There are no other fields.
\item\label{V-torus} $V=(\Z/N\Z)\times\{1,\dots,N''\}$ with a multiple $N$ of $r$ such that $N\ge4R$; the spins outside are absent, that is, the boundary condition is free. In this case there may be a uniform field $h_0$ with $0\le h_0\le(Mr^3)^{-1}$.
\end{enumerate}
The second type will only be used in \cref{sec:slab}. For a square $Q\subset V$ of side length $r$, that is, a translate of $\{0,\dots,r-1\}^2$, let $Z_Q(\xi)=(Mr^2)^{-1}\sum_{y\in Q}\xi_y$ for $\xi\in\{-1,1\}^V$. We write $\sigma_t$ for the configuration in the layer $V\times\{t\}$.

\begin{lemma}\label{lem:alternating}
Let $k,h\ge1$ be integers with $\frac12r\le kh\le2r$; in the case \ref{V-torus} let $N\ge100\sqrt k\,r$. Let $Q_1,\dots,Q_m\subset V$ be different squares of a partition into squares of side length $r$, all of them with distance at least $2r$ from the boundary of $V$. Let $b\in\R^m$ and $F=\sum_ib_iZ_{Q_i}$. Let $q$ be a multiple of $4k$ with $qh\ge100r$. Then in the model on $V\times(\Z/qh\Z)$
\begin{equation}\label{eq:alternating}
  \log\E\exp\Bigl(\sum_{i=0}^{q-1}(-1)^iF(\sigma_{ih})\Bigr)\le q\,\bigl[Ck\norm b_2^2+Ce^{-c\sqrt k}\norm b_1\bigr].
\end{equation}
\end{lemma}

\begin{proof}
\step{Differences of high order} Consider the slab $V\times\{0,\dots,4kh\}$, with arbitrary fixed spins in the two end layers. Let $Q$ be one of the squares $Q_i$, and let $\mathsf g(t)$ be the expectation of $Z_Q(\sigma_t)$, where $\sigma_t$ is the configuration in the layer $t$. With $p_j=2^{-k}\binom kj$ we claim
\begin{equation}\label{eq:highorder}
  \Bigl|\sum_{j=0}^k(-1)^jp_j\,\mathsf g((k+j)h)\Bigr|\le Ce^{-c\sqrt k} .
\end{equation}
Let $s=kh$, and let $10\le W\le10\sqrt k$. Let $V'$ be the set of all $y\in V$ with distance at most $Ws$ from $Q$. This is a rectangle in $\Z^2$ with side lengths at most $CWs$; in the case \ref{V-torus} this is true because $N\ge100\sqrt k\,r$. In this case we also have $h_0\le(Mr^3)^{-1}\le8\varrho_0^{-3}/(MR^3)$, since $r\ge\frac12\varrho_0R$; this is required in \cref{lem:cylinder}. Suppose first that the spins at all points $(y,t)$ with $y\in V\setminus V'$ are given. Then the spins over $V'$ form an Ising model in which the given spins
produce additional fields, but only at points $(y,t)$ for which $y$ has a neighbour in $V\setminus V'$. For such $y$ the distance from $Q$ is larger than $Ws-1\ge\frac12Ws$. So by \cref{lem:cylinder}\ref{cyl:side} we can remove these fields, and $\mathsf g(t)$ changes at most by $Ce^{-cW}$ for $s\le t\le3s$; here we used $\sqrt{a_s}\le CM$. What remains is the model on $V'\times\{0,\dots,4kh\}$ with free boundary conditions at the new part of
the boundary. Its fields do not depend on $t$, and it does not depend on the given spins. By \cref{lem:cylinder}\ref{cyl:analytic} there is an entire function $f$, the same for all given spins, with $\abs{f(\zeta)}\le Ce^{CW^2}$ for $\frac12s\le\operatorname{Re}\zeta\le\frac72s$ and $\abs{\mathsf g(t)-f(t)}\le Ce^{-cW}$ for all integers $s\le t\le2s$. Now we take the expectation over the given spins. The last two bounds remain true. By Cauchy's estimates with circles of radius $\frac12s$
and the integral formula for differences, the sum in \eqref{eq:highorder} with $f$ in place of $\mathsf g$ is at most
\[
  2^{-k}h^k\sup_{s\le t\le2s}\abs{f^{(k)}(t)}\le\Bigl(\frac h2\Bigr)^k\frac{k!}{(kh/2)^k}\,Ce^{CW^2}=\frac{k!}{k^k}\,Ce^{CW^2}.
\]
We choose $W=\max(10,\delta\sqrt k)$ with a small constant $\delta$. Since $k!/k^k\le Cke^{-k}$ and $e^{CW^2}\le Ce^{C\delta^2k}$, the right side is at most $Ce^{-ck}$. As $\sum_jp_j=1$, replacing $\mathsf g$ by $f$ costs at most $Ce^{-cW}$. This proves \eqref{eq:highorder}.

\step{Exponential moments in a slab} For the same slab let $\mathsf H=\sum_{j=0}^k(-1)^jp_jF(\sigma_{(k+j)h})$. We claim that, uniformly in the spins in the end layers, for all $v\in\R$
\begin{equation}\label{eq:slabmoment}
  \log\E e^{v\mathsf H}\le C\abs v\,e^{-c\sqrt k}\norm b_1+Cv^2\norm b_2^2 .
\end{equation}
By \eqref{eq:highorder} $\abs{\E\mathsf H}\le Ce^{-c\sqrt k}\norm b_1$. So it suffices to show that the variance of $\mathsf H$ is at most $C\norm b_2^2$ under each of the measures with density proportional to $e^{v\mathsf H}$. These are Ising models with real fields. By the triangle inequality in $L^2$ it is enough to bound the variance of $F(\sigma_t)$ for a fixed $t\in[kh,2kh]$ and arbitrary real fields. By \ref{I-FKG} and \ref{I-DSS} it is at most
\[
  \sum_{i,j}\abs{b_i}\abs{b_j}\,g_{ij},\qquad g_{ij}=\frac1{M^2r^4}\sum_{y\in Q_i,\,y'\in Q_j}G_{\rm slab}\bigl((y,t),(y',t)\bigr),
\]
where $G_{\rm slab}$ is the two-point function of the slab without the end layers and without fields. Let $x=(y,t)$ and $x'=(y',t)$ with $y\in Q_i$ and $y'\in Q_j$. After the removal of the end layers the slab consists of the heights $1,\dots,4kh-1$. Since $\frac12r\le kh\le t\le2kh$, it is homogeneous in $B(x,\floor{r/3})$, and also in $B(x',\floor{r/3})$. So for $\abs{x-x'}\le cr$ with a small constant $c$ we have $G_{\rm slab}(x,x')\le Ca_{\abs{x-x'}}$ by \eqref{eq:localG}. If $\abs{x-x'}=sr$ with $s>c$, let $S$ and $S'$ be the boundaries of the boxes of radius $\floor{cr/3}$ around $x$ and $x'$. Given the
spins in $S$ and $S'$, the spins $\sigma_x$ and $\sigma_{x'}$ are independent with means of modulus at most $CM$. The slab is a graph that is thin in the sense of \cref{prop:thin}, with $w=8r$; in the case \ref{V-torus} its period is at least $4R$, as is required there. So $G_{\rm slab}[S,S']\le Ce^{-cs}$, and as in the proof of \cref{prop:separated} the joint law of $\sr{S}$ and $\sr{S'}$ has a density between $1-Ce^{-cs}$ and $1+Ce^{-cs}$ with respect to the product of the marginals, if $s$ is large. Since the means under the product vanish by symmetry, $G_{\rm
slab}(x,x')\le CM^2e^{-cs}$; for bounded $s$ this is true anyway. Hence
\[
  \sum_jg_{ij}\le\frac C{M^2r^2}\sum_{\abs y\le cr}a_{\abs y}+C\sum_{s=1}^\infty s\,e^{-cs}\le C ,
\]
where the first sum is over points of a plane, and where we used $b_+<2$. So the variance is at most $C\norm b_2^2$.

\step{The periodic cylinder} Let $\mathsf Y=\sum_{i=0}^{q-1}(-1)^iF(\sigma_{ih})$. For $a\in\{0,\dots,4k-1\}$ divide the cylinder into the $q/(4k)$ slabs that begin at the heights $(a+4kl)h$, $l=0,1,\dots$, and have the height $4kh$. Let $\mathsf H_{a,l}$ be the variable $\mathsf H$ for the slab with the number $l$, and let $\mathsf Y_a=4k\sum_l(-1)^{a+k}\mathsf H_{a,l}$. The layer with the number $i=a+4kl+k+j$ occurs in $\mathsf H_{a,l}$ with the coefficient
$(-1)^jp_j$, and $(-1)^{a+k+j}=(-1)^i$. For fixed $j$ every layer occurs exactly once if $a$ and $l$ vary. Hence $\mathsf Y=\frac1{4k}\sum_a\mathsf Y_a$. Given the spins in the layers that separate the slabs, the variables $\mathsf H_{a,l}$, $l=0,1,\dots$, are independent. So by Jensen's inequality and \eqref{eq:slabmoment} with $v=\pm4k$
\[
  \E e^{\mathsf Y}\le\max_a\E e^{\mathsf Y_a}\le\exp\Bigl(\frac q{4k}\bigl[4kCe^{-c\sqrt k}\norm b_1+16k^2C\norm b_2^2\bigr]\Bigr).\qedhere
\]
\end{proof}

We translate the lemma into a statement about transfer matrices. Let
\[
  \mathsf P(\xi,\xi')=\frac1\lambda e^{\frac12H(\xi)+\frac12H(\xi')}\prod_{y\in V}e^{\beta\xi_y\xi'_y}
\]
be the transfer matrix for the cross-section $V$, as in the proof of \cref{lem:cylinder}, normalised such that its largest eigenvalue is one. We regard functions of $\xi$ as diagonal matrices. If $h\ge1$ and $q$ is even, and if $\mathsf A=e^{F/2}\mathsf P^he^{-F/2}$, then $\mathsf A\mathsf A^{\mathsf T}=e^{F/2}\mathsf P^he^{-F}\mathsf P^he^{F/2}$, and hence
\begin{equation}\label{eq:traceY}
  \E\exp\Bigl(\sum_{i=0}^{q-1}(-1)^iF(\sigma_{ih})\Bigr)=\frac{\Tr(\mathsf A\mathsf A^{\mathsf T})^{q/2}}{\Tr\mathsf P^{qh}}\qquad\text{in the model on }V\times(\Z/qh\Z).
\end{equation}

\begin{lemma}\label{lem:transfer}
Let $V$ be as in \ref{V-plus}, and let $Q_1,\dots,Q_m$, $b$ and $F$ be as in \cref{lem:alternating}. Then for every integer $k\ge1$
\begin{equation}\label{eq:transfer}
  \log\norm{e^{F/2}\,\mathsf P^r\,e^{-F/2}}\le Ck^2\norm b_2^2+Ce^{-c\sqrt k}\norm b_1 .
\end{equation}
\end{lemma}

\begin{proof}
Let first $k,h\ge1$ be integers with $\frac12r\le kh\le2r$, and let $\mathsf A=e^{F/2}\mathsf P^he^{-F/2}$. In \eqref{eq:alternating} we use \eqref{eq:traceY}, divide by $q$, and let $q\to\infty$. The left side becomes $\frac12\log\norm{\mathsf A\mathsf A^{\mathsf T}}=\log\norm{\mathsf A}$. So
\begin{equation}\label{eq:transferh}
  \log\norm{e^{F/2}\,\mathsf P^h\,e^{-F/2}}\le Ck\norm b_2^2+Ce^{-c\sqrt k}\norm b_1 .
\end{equation}

Now let $k\le r$. We write $r=h_1+\dots+h_k$ with $h_i\in\{\floor{r/k},\ceil{r/k}\}$. Then $\frac12r\le kh_i\le2r$, and
\[
  e^{F/2}\mathsf P^re^{-F/2}=\prod_{i=1}^k\bigl(e^{F/2}\mathsf P^{h_i}e^{-F/2}\bigr).
\]
So \eqref{eq:transferh} gives \eqref{eq:transfer}, where the additional factor $k$ in the second term is absorbed by the exponential.

If $k>r$, we consider single steps. Let $\mathsf L=(e^{\beta st})_{s,t=\pm1}$ and $\mathsf D_x=\operatorname{diag}(e^{x/2},e^{-x/2})$. We claim
\begin{equation}\label{eq:singlesite}
  \log\norm{\mathsf L^{-1/2}\mathsf D_x\mathsf L\mathsf D_{-x}\mathsf L^{-1/2}}\le Cx^2\qquad(x\in\R).
\end{equation}
For $x=0$ the matrix is the identity. Its derivative at $x=0$ is antisymmetric. So in the product of the matrix with its transpose the term of first order vanishes. This gives \eqref{eq:singlesite} for $\abs x\le1$. For larger $x$ it is clear. We have $\mathsf P=\mathsf B\mathsf L^{\otimes V}\mathsf B$ with a positive diagonal matrix $\mathsf B$, and $\norm{\mathsf B(\mathsf L^{\otimes V})^{1/2}}^2=\norm{\mathsf P}=1$. Since $F$ commutes with $\mathsf B$,
\eqref{eq:singlesite} implies
\[
  \log\norm{e^{F/2}\mathsf Pe^{-F/2}}\le C\sum_ir^2\Bigl(\frac{b_i}{Mr^2}\Bigr)^2=\frac{C\norm b_2^2}{M^2r^2} .
\]
So the left side of \eqref{eq:transfer} is at most $C\norm b_2^2/(M^2r)$. By \eqref{eq:apowers} $M^2\ge cR^{-b_+}$, hence $1/(M^2r)\le Cr^{1/2}\le Ck^2$.
\end{proof}

\paragraph{Differences of block averages}
Let $E_*$ be the set of pairs $(x,i)$ with $x\in\Z^3$ and $i\in\{1,2,3\}$. We regard $(x,i)$ as the directed edge from $x$ to $x+e_i$ of the block lattice.

\begin{lemma}\label{lem:gradient}
For every $a:E_*\to\R$ with finite support and every integer $k\ge1$
\begin{equation}\label{eq:gradient}
  \log\pip\Bigl(\exp\sum_{(x,i)}a_{x,i}(Y_x-Y_{x+e_i})\Bigr)\le Ck^2\sum_{(x,i)}a_{x,i}^2+Ce^{-c\sqrt k}\sum_{(x,i)}\abs{a_{x,i}} .
\end{equation}
\end{lemma}

\begin{proof}
By H\"older's inequality we may assume that $a_{x,i}=0$ except for one direction $i$, say $i=3$. For $\tau\in\{0,\dots,r-1\}$ let $Y_x^\tau$ be the average $(Mr^2)^{-1}\sum\sigma_v$ over the points $v\in Q_x$ with height $rx_3+\tau$. Then $Y_x$ is the average of the $Y_x^\tau$. By Jensen's inequality it is enough to prove the bound with $Y_x^\tau$ in place of $Y_x$ for fixed $\tau$. Consider the model on $V\times\Z$ with plus spins outside. It is
described by the transfer matrix $\mathsf P$ and its normalised eigenvector $w$ for the eigenvalue one. Let $F_n=\sum_{x:x_3=n}a_{x,3}Z_{Q'_x}$, where $Q'_x$ is the projection of $Q_x$. So
\[
  \sum_xa_{x,3}(Y^\tau_x-Y^\tau_{x+e_3})=\sum_n\bigl(F_n(\sigma_{rn+\tau})-F_n(\sigma_{r(n+1)+\tau})\bigr),
\]
and the expectation of the exponential is $\bigl(w,\prod_n(e^{F_n}\mathsf P^re^{-F_n})\,w\bigr)$, with the factors in increasing order of $n$. By \cref{lem:transfer}, applied to $2F_n$, the logarithm is at most the right side of \eqref{eq:gradient}. Now let $V\uparrow\Z^2$. By \ref{I-FKG} the state on $V\times\Z$ with plus boundary conditions converges to $\pip$.
\end{proof}

\begin{lemma}\label{lem:sparseblocks}
Let $J\subset\Z^3$ be a set with $n$ elements such that every cube of side length $s\ge1$ contains at most $C_0s$ elements of $J$. For every $\eps>0$ there is $C_{\eps}$, which depends only on $\eps$, $C_0$ and the fixed number $\varrho_0$ in \eqref{eq:r}, such that for all $b\in\R$
\begin{equation}\label{eq:sparseblocks}
  \log\pip\Bigl(\exp\Bigl(b\sum_{x\in J}(1-Y_x)\Bigr)\Bigr)\le\eps\abs bn+C_\eps b^2n\log^5(2+n).
\end{equation}
\end{lemma}

\begin{proof}
\step{Spreading the mass} For $j\ge0$ and $x\in J$ let $\overline Y_{x,j}$ be the average of $Y_{x'}$ over the cube $x'\in x+\{0,\dots,2^j-1\}^3$. To pass from $\overline Y_{x,j}$ to $\overline Y_{x,j+1}$ we double the cube successively in the three coordinate directions: each time half of the mass is moved by the distance $s=2^j$. So $\overline Y_{x,j}-\overline Y_{x,j+1}$ is a sum of differences $a_e(Y_{x'}-Y_{x'+e_i})$ over edges $e=(x',i)$ with distance at most $Cs$ from $x$.
The total of $\abs{a_e}$ is at most $Cs$, and every $\abs{a_e}$ is at most $C/s^2$, because the mass per point is at most $s^{-3}$ and at most $s$ points on a line send their mass through a given edge. Let $a^j$ be the sum of these functions over $x\in J$. At most $C\min(s,n)$ points $x\in J$ contribute to a given edge. Hence with $s=2^j$
\begin{equation}\label{eq:flows}
\begin{gathered}
  \norm{a^j}_1\le Cns,\qquad\norm{a^j}_\infty\le\frac C{s^2}\min(s,n),\\
  \sum_e\abs{a^i_ea^j_e}\le\norm{a^i}_1\norm{a^j}_\infty\le Cn\,2^{i-j}\min(1,n2^{-j})\qquad(i\le j).
\end{gathered}
\end{equation}

\step{Application of \cref{lem:gradient}} Let $J_*=\ceil{\log_2(2+n)}$. By \eqref{eq:flows} the function $A_0=\sum_{j\le J_*}a^j$ satisfies $\norm{A_0}_2^2\le Cn(1+J_*)$ and $\norm{A_0}_1\le Cn2^{J_*}$. For $l\ge1$ let $A_l=a^{J_*+l}$. Then $\norm{A_l}_2^2\le Cn2^{-l}$ and $\norm{A_l}_1\le Cn2^{J_*+l}$. Fix $N$. We apply H\"older's inequality to the product of the exponentials that belong to $A_0,\dots,A_N$, with the weights $\theta_0=\frac12$ and
$\theta_l=c2^{-l/2}$, where $c$ is such that $\sum_{l\ge0}\theta_l=1$. For the function $bA_l/\theta_l$ we use \eqref{eq:gradient} with $k=\ceil{K^2(1+J_*+l)^2}$. The linear terms add up to at most
\[
  C\abs bn\sum_{l\ge0}2^{J_*+l}e^{-cK(1+J_*+l)}\le\eps\abs bn ,
\]
if $K$ is large enough. The quadratic terms are at most
\[
  C_Kb^2n\Bigl[(1+J_*)^4(1+J_*)+\sum_{l\ge1}2^{l/2}(1+J_*+l)^4\,2^{-l}\Bigr]\le C_\eps b^2n\log^5(2+n).
\]
So the right side of \eqref{eq:sparseblocks} is a bound for the logarithm of $\pip(\exp(b\sum_{x\in J}(\overline Y_{x,J_*+N+1}-Y_x)))$, up to the sign of $b$, uniformly in $N$. Now let $N\to\infty$ for fixed $\beta$. Since $T$ is summable, $\overline Y_{x,j}\to1$ in $L^2(\pip)$ as $j\to\infty$. We pass to a subsequence that converges almost surely and use Fatou's lemma.
\end{proof}

\begin{proof}[Proof of \cref{prop:sparsetests}]
For $v\ge0$ let $\nu_v$ be the probability with density proportional to $e^{-vX}$ with respect to $\pip$. The function $v\mapsto\nu_v(X)$ is continuous and nonincreasing, and $\nu_0(X)=n$. We show that $\nu_v(X)>\frac34n$ for all $v\le u_*\log^{-5}(2+n)$ if $u_*$ is small. Then the proposition follows, because $\log\pip(e^{-uX})=-\int_0^u\nu_v(X)\,dv$.

Otherwise let $v$ be the first number with $\nu_v(X)=\frac34n$, and suppose $v\le u_*\log^{-5}(2+n)$. By Jensen's inequality $\log\pip(e^{-vX})\ge-vn$. So the relative entropy satisfies
\begin{equation}\label{eq:entupper}
  \Ent(\nu_v\,\|\,\pip)=-v\,\nu_v(X)-\log\pip(e^{-vX})\le\tfrac14vn .
\end{equation}

\step{Average deficit near the tests} For fixed $i$ let $\nu^{(i)}$ be the measure that arises from $\nu_v$ if the term with $\gamma_i$ is omitted from $X$. By \ref{I-DSS} the variance of $\sigma(\gamma_i)$ is at most $G(\gamma_i,\gamma_i)\le C_0M^2$ for all fields. Hence
\[
  0\le\nu^{(i)}(\sigma(\gamma_i))-\nu_v(\sigma(\gamma_i))\le\frac vM\,C_0M^2=C_0vM .
\]
The measures $\pip$ and $\nu^{(i)}$ are limits of Ising models in large boxes with plus boundary conditions; in $\nu^{(i)}$ there are additional negative fields, but none of them in $B(x_i,6r)$, because the points $x_j$ have mutual distances at least $30r$. So we can apply \cref{prop:avgpoint} with $\varrho=r/R\in[\frac12\varrho_0,\varrho_0]$ and $\eps=\frac1{16}$; the constant is uniform for these $\varrho$. Since $\nu^{(i)}(\sigma_z)\ge\nu_v(\sigma_z)$ by \ref{I-FKG}, we get
\[
  M-\nu_v(\sigma(\gamma_i))\le C_0vM+\max_{z\in B(x_i,r)}\bigl(M-\nu^{(i)}(\sigma_z)\bigr)\le\Bigl(C_0v+\frac1{16}\Bigr)M+\frac C{r^3}\sum_{z\in B(x_i,4r)}\bigl(M-\nu_v(\sigma_z)\bigr).
\]
All terms in the last sum are nonnegative. We divide by $M$ and sum over $i$. The left side becomes $n-\nu_v(X)=\frac14n$. Let $J$ be the set of all $x$ for which the block $Q_x$ meets one of the boxes $B(x_i,4r)$. If $u_*$ is small, then $C_0v\le\frac1{16}$, and it follows that
\begin{equation}\label{eq:lackofmass}
  \sum_{x\in J}\nu_v(1-Y_x)\ge c_1n .
\end{equation}
Moreover $\abs J\le C_1n$, and every cube of side length $s\ge1$ contains at most $C_1's$ elements of $J$.

\step{Contradiction} By the variational characterisation of the relative entropy and \cref{lem:sparseblocks} with $\eps=c_1/(2C_1)$, for every $b>0$
\[
  \Ent(\nu_v\,\|\,\pip)\ge b\sum_{x\in J}\nu_v(1-Y_x)-\log\pip\bigl(e^{b\sum_{x\in J}(1-Y_x)}\bigr)\ge\tfrac12c_1bn-Cb^2n\log^5(2+n).
\]
With $b=c\log^{-5}(2+n)$ the right side is at least $c'n\log^{-5}(2+n)$. This contradicts \eqref{eq:entupper} if $u_*<4c'$.
\end{proof}

\begin{proof}[Proof of \cref{prop:clustertest}]
Represent the field by an additional vertex $t$ that is joined to $y$ by an edge with coupling $h_y$, and let $H$ be this graph. By \eqref{eq:covcurrent} the covariance is the mass of the pairs $(n_1,n_2)$ of currents on $H$ with sources $ab$ and $\emptyset$ for which the component of $a$ in $n_1+n_2$ does not contain $t$.

\step{Revealing the component of one current} Let $C$ be the component of $a$ in $n_1$ alone. It must not contain $t$. The weight of the currents $n_1$ with this component is a product of a weight that depends only on the part of $n_1$ in $C$, and of $Z_{H-C}/Z_H$. For the graph $F$ the last quotient has to be replaced by $Z_{F-C}/Z_F$. Since $Z_H=Z_F(h)$ and $Z_{H-C}=Z_{F-C}(h)$,
\[
  \frac{Z_{H-C}}{Z_H}\cdot\frac{Z_F}{Z_{F-C}}=\frac{\av{e^{h\cdot\sigma}}_{F-C}}{\av{e^{h\cdot\sigma}}_F}\le1
\]
by \ref{I-GKS}. Given $C$, there remain a sourceless current on $H-C$, which is the rest of $n_1$, and the sourceless current $n_2$ on $H$. The component of $t$ in their sum must not meet $C$. Let $\mathsf a(C)$ be the probability of this event. So we have to show
\begin{equation}\label{eq:aC}
  \mathsf a(C)\le\bigav{e^{-\sigma(\lambda_C)}}_{F,h}.
\end{equation}

\step{Reduction to two currents on the same graph} For a set $K\ni t$ with $K\cap C=\emptyset$ let $p(K)$ be the probability that $K$ is the component of $t$ in the sum of two independent sourceless currents on $H$, and let $p'(K)$ be the corresponding probability for $H-C$. By \eqref{eq:avoid}
\[
  \mathsf a(C)=\sum_{K\cap C=\emptyset}\sqrt{p(K)\,p'(K)}\le\Bigl(\sum_{K\cap C=\emptyset}p(K)\Bigr)^{1/2}.
\]

\step{Spins on $C$} For $\zeta\in\{-1,1\}^C$ let $p_\pm(\zeta)=\pi_H(\sr{C}=\zeta\mid\sigma_t=\pm1)$, and for a set $K$ as above let $\mathsf y_\zeta(K)=\pi_{H-K}(\sr{C}=\zeta)$. We claim
\begin{equation}\label{eq:pplusminus}
  p_+(\zeta)\,p_-(\zeta)=\sum_{K\cap C=\emptyset}p(K)\,\mathsf y_\zeta(K)^2 .
\end{equation}
Let $X,X'$ be two independent copies with law $\pi_H$. The probability that $X=X'=\zeta$ on $C$ and $X_t\neq X'_t$ is one half of the left side. We compute it as in the proof of \cref{lem:replica}: the set where the copies differ contains $t$ and does not meet $C$. We expand the weight of this set in currents and denote the component of $t$ by $K$. For a labelled multigraph on $K$ with $N$ copies the weight is $2^{N-\abs K}\prod J_e^{n_e}/n_e!$ times $Z_{H-K}^2/Z_H^2$ times
$\mathsf y_\zeta(K)^2$; for two sourceless currents there are $2^{N-\abs K+1}$ colourings. So we get one half of the right side of \eqref{eq:pplusminus}.

\step{Conclusion} Since $\sum_\zeta\mathsf y_\zeta(K)=1$, the triangle inequality in $L^2$ with respect to the weights $p(K)$ and \eqref{eq:pplusminus} give
\[
  \Bigl(\sum_{K\cap C=\emptyset}p(K)\Bigr)^{1/2}\le\sum_\zeta\Bigl(\sum_{K\cap C=\emptyset}p(K)\,\mathsf y_\zeta(K)^2\Bigr)^{1/2}=\sum_\zeta\sqrt{p_+(\zeta)p_-(\zeta)} .
\]
By the Cauchy--Schwarz inequality the right side is at most
\[
  \Bigl(\sum_\zeta p_+(\zeta)e^{-\zeta\cdot\lambda_C}\Bigr)^{1/2}\Bigl(\sum_\zeta p_-(\zeta)e^{\zeta\cdot\lambda_C}\Bigr)^{1/2}=\sum_\zeta p_+(\zeta)e^{-\zeta\cdot\lambda_C},
\]
because $p_-(\zeta)=p_+(-\zeta)$. Since $p_+$ is the law of $\sr{C}$ in the field $h$, this proves \eqref{eq:aC}.
\end{proof}

\begin{proof}[Proof of \cref{lem:auxiliary}]
For $x\in D_1\cup D_2$ we have
\begin{equation}\label{eq:localmean}
  0\le\av{\sigma_x}_{D,h}\le CM .
\end{equation}
To see this fix the spins at distance $r$ from $x$ to $+1$. Without the field near $x$ the mean is then at most $m_r^+\le CM$ by \cref{prop:onearm}, and by \ref{I-DSS} the field adds at most $(Mr^3)^{-1}\sum_{\abs{y-x}\le r}G(x,y)\le CM$. Let
\[
  \theta_i=\frac{\sigma(\indic{D_i})}{M\abs{D_i}}\quad(i=1,2),\qquad\Xi=\cosh(\theta_1)\cosh(\theta_2).
\]
Summing over $\sigma_a$ and $\sigma_b$ we see that $\av f_{F,h}=\av{f\,\Xi}_{D,h}/\av\Xi_{D,h}$ for functions $f$ of the spins in $D$. We show that $\av{\Xi^2}_{D,h}\le C$. Since $\Xi\ge1$, this implies \eqref{eq:auxspins}. We have to bound $\av{e^{\theta}}_{D,h}$ for $\theta=\pm2\theta_1\pm2\theta_2$. By \eqref{eq:localmean} $\abs{\av\theta_{D,h}}\le C$. By \ref{I-DSS} the second derivative of $s\mapsto\log\av{e^{s\theta}}_{D,h}$ is at most
\[
  8\sum_{i=1,2}\frac1{M^2\abs{D_i}^2}\sum_{x,y\in D_i}G_D(x,y)\le\frac{C\,a_r}{M^2}\le C,
\]
since $G_D$ is positive semidefinite and by \eqref{eq:localG}. This proves $\av{e^\theta}_{D,h}\le C$.

For \eqref{eq:auxiliary} we use \eqref{eq:covcurrent} for the graph $F$. Among the pairs of currents with sources $ab,\emptyset$ consider only those for which the first current has exactly one copy of an edge at $a$, say $\{a,x\}$, and exactly one copy of an edge at $b$, say $\{b,y\}$, and the second current has no copies at $a$ and $b$. What remains is a pair of currents on $D$ with sources $xy,\emptyset$, and the condition that the component of the sources does not contain the vertex $t$ that
represents the field is the same as before. Hence
\[
  \Cov_{F,h}(\sigma_a,\sigma_b)\ge\Bigl(\frac{Z_D(h)}{Z_F(h)}\Bigr)^2\sum_{x\in D_1,y\in D_2}\frac{\Cov_{D,h}(\sigma_x,\sigma_y)}{M^2\abs{D_1}\abs{D_2}},\qquad\frac{Z_F(h)}{Z_D(h)}=\av\Xi_{D,h}\le C.\qedhere
\]
\end{proof}

%% file: sections/07-deletion.tex
\section{Random currents in graphs with deleted vertices}
\label{sec:deletion}

To apply \cref{prop:clustertest} we have to find, inside the cluster $\cC$ of a single current with two distant sources, many separated pieces on which there is a probability with small energy. In this section and in the first part of the next one we study clusters of currents on scales that are at most a small multiple of $R$. In explorations we reveal clusters one after the other, and the remaining currents live on the graph from which these
clusters have been deleted. So all estimates have to be true for graphs with deleted vertices. On the other hand, lower bounds for the two-point function cannot hold for an arbitrary deleted set. We introduce a number, the \emph{loss index}, which measures how much the two-point function in an annulus is changed by the deletion, and we prove estimates in terms of this number. Suppose that we delete all clusters of two independent sourceless currents that meet a given set, and that the distance of this set from the annulus is at least comparable with the radius of the annulus. Then the loss index increases in expectation at most by a constant (\cref{cor:qJ}).

The main result of the section is \cref{lem:volume}. It concerns the clusters that cross an annulus of radius $m$, if the loss index in this annulus is bounded. The two sources of these clusters are not fixed: on each side of the annulus the source is averaged with a weight $f$ whose energy $G_F(f,f)$, and whose potential $G_F(f,x)$ at the points $x$ of the annulus, are at most of order $a_m$; here $F$ is the graph before the deletions. Suppose that the total mass of these clusters is of order $a_m$, and let $h$ be a small multiple of $m$. Then, apart from a small part of this mass, the clusters contain at least $\chi_h=h^3a_h$ points of the annulus.

The following example explains why one expects a volume of this order. Let $F$ be a large box with free boundary conditions, in which no vertex has been deleted, and let $m$ be a small multiple of $R$. We consider two independent currents with the sources $0,8me_1$ and $\emptyset$, and we divide the measure $W^F_{0,8me_1}$ by its total mass. By \eqref{eq:visit1} a point $x$ belongs to the cluster of the sources with the probability
\[
  \frac{G_F(0,x)\,G_F(x,8me_1)}{G_F(0,8me_1)} .
\]
Let $x\in B(6m)\setminus B(2m-1)$. Then the distances between the points $0$, $x$ and $8me_1$ are of order $m$, and by \eqref{eq:localG} and \eqref{eq:doubling} the probability is of order $a_m$. So the expected number of points of this annulus in the cluster is of order $m^3a_m=\chi_m$. This is only a motivation. If $x$ is close to one of the sources, the probability can be much larger. In a graph with deleted vertices some points may be isolated, and then they never belong to the cluster. Moreover, the expected number alone does not show that a small number of points is unlikely. The lemma shows this for averaged sources. It cannot be applied to the two sources of this example, because the energy $G_F(f,f)$ of a unit mass $f$ at a single point is one, and $a_m$ is small if $m$ is large.

The methods of this section and of the next one go back to \cite{GoelMag,GoelScaling,GoelQFT,HuangCFT}.

\paragraph{Exponents}
By \cref{prop:strict}
\begin{equation}\label{eq:strictpowers}
  c\Bigl(\frac ts\Bigr)^{1+\eps}\le\frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{3/2-\eps}\qquad(1\le s\le t\le R).
\end{equation}
We fix $\zeta=\eps/100$. Sums over $b$ or $t$ with the addition ``dyadic'' extend over powers of two. We recall that $\chi_s=s^3a_s$ for integers $s$. In sums over dyadic scales we shall often use that $s^2a_s$ and $s^3a_s^2$ increase at least like a positive power of $s$, whereas $sa_s$ decreases at least like $s^{-\eps}$.

\paragraph{Graphs}
In this section $F$ is a finite graph without field. We always assume that the boxes that occur are well inside a region in which $F$ is homogeneous: if an estimate concerns a box $B(z,km)$ with a numerical constant $k$, then $F$ is homogeneous in $B(z,10km)$, and $m\le c_5R$ with a small constant $c_5$. This also concerns the comparison of $G_F(x,y)$ with $G(x,y)$ for two distant points: here the boxes that occur include $B(x,C_*\abs{x-y})$, with the constant $C_*$ of \cref{prop:local}. Elsewhere $F$ may have arbitrary additional vertices, edges and identifications. A \emph{deletion} of $F$ is a graph $J=F-S$ with an arbitrary set $S$ of vertices. As before, $G_J(x,y)=0$
if $x$ or $y$ has been deleted. If some vertices of a set $T$ have been deleted, $P^J_T$ stands for $P^J_{T\cap V(J)}$.

For a finite set $B\ne\emptyset$ let $u_B$ be the uniform probability on $B$. A \emph{dyadic cube} of side $b=2^i$ is a set $bx+\{0,\dots,b-1\}^3$ with $x\in\Z^3$.

\paragraph{Simple bounds}
Let $1\le m\le c_5R$, let $F$ be homogeneous in $B(x,2m)$, and let $\abs{x-y}\le m$. Then
\begin{equation}\label{eq:GFG}
  \abs{G_F(x,y)-G(x,y)}\le Ca_m .
\end{equation}
Indeed both correlations lie between the correlation $G^0(x,y)$ in the free box $B(x,2m-1)$ and the correlation $G^1(x,y)$ in the box $B(x,2m)$ in which $\partial B(x,2m)$ is identified to one vertex. If this vertex has the spin $+1$, the covariance of $\sigma_x$ and $\sigma_y$ is at most $G^0(x,y)$ by \ref{I-DSS}, and the two means are at most $C\sqrt{a_m}$ by \cref{prop:onearm}. So $G^1(x,y)\le G^0(x,y)+Ca_m$.

Let $J$ be a deletion of $F$, let $x\in V(J)$ and $S\subseteq V(J)$ with $\dist(x,S)\ge s$, where $1\le s\le m$. Then
\begin{equation}\label{eq:PJS}
  P_S^J(x)\le C\sqrt{a_s}.
\end{equation}
To see this argue as in \cref{lem:PS}: given the spins in $S$ and on $\partial B(x,s)$ the mean of $\sigma_x$ has modulus at most the mean for plus spins on $\partial B(x,s)$, and this does not decrease if the deleted vertices in $B(x,s)$ are restored.

\subsection{Clusters that visit several boxes}
\label{sec:visits}

Let $J$ be a deletion of $F$. For two independent sourceless currents on $J$ and a set $T$ let $q_J(x,T)$ be the probability that the component $\cC_x$ of $x$ in their sum meets $T$; if $x$ has been deleted, we put $q_J(x,T)=0$. Delete from $J$ all components that meet $T$, and let $J'$ be the remaining random graph.

\begin{lemma}\label{lem:QJT}
The matrix
\begin{equation}\label{eq:QJT}
  \Theta_{J,T}(x,y)=G_J(x,y)-\E\,G_{J'}(x,y)
\end{equation}
is equal to $W^J_{xy}(\cC\cap T\ne\emptyset)$. It is positive semidefinite with $\Theta_{J,T}(x,x)=q_J(x,T)$. More precisely, let $T=\{t_1,t_2,\dots\}$, and delete the components that contain $t_1,t_2,\dots$ one after the other. If $J_k$ is the random graph before the step with the number $k$, then
\begin{equation}\label{eq:outer}
  \Theta_{J,T}(x,y)=\sum_k\E\bigl[G_{J_k}(x,t_k)\,G_{J_k}(t_k,y)\bigr].
\end{equation}
\end{lemma}

\begin{proof}
Given the deleted components, the remaining currents are independent sourceless currents on $J'$. Inserting the sources $xy$ into one of them changes the weight by the factor $G_{J'}(x,y)$, and we obtain exactly the pairs with sources $xy,\emptyset$ for which the component of the sources does not meet $T$. So $\E\,G_{J'}(x,y)=W^J_{xy}(\cC\cap T=\emptyset)$. Equation \eqref{eq:outer} follows from \cref{lem:loss2} if we sum the expected losses over the steps. The right side of \eqref{eq:outer} is
positive semidefinite. For $x=y$ we have $W^J_{xx}(\cC\cap T\neq\emptyset)=q_J(x,T)$.
\end{proof}

\begin{lemma}[Several boxes]\label{lem:severalboxes}
Let $D_1,\dots,D_k$ be disjoint boxes that do not contain the vertices $a,b$, let $L_i=\partial D_i$, and let $S_i\subseteq D_i\setminus L_i$. Let $F$ be homogeneous in neighbourhoods of these boxes, and let $J$ be a deletion of $F$. Let $J_i$ be the graph $J$ restricted to $D_i$, in which the remaining vertices of $L_i$ are identified to one vertex $g_i$, and let $p_i=q_{J_i}(g_i,S_i)$; if all vertices of $L_i$ have been deleted, we put $p_i=0$. Then
\begin{equation}\label{eq:severalboxes}
  W^J_{ab}\bigl(\cC\cap S_i\ne\emptyset\text{ for }i=1,\dots,k\bigr)\le\prod_{i=1}^kp_i .
\end{equation}
The bound also holds for the larger event that for every $i$ a path in $n_1+n_2$ joins $S_i$ to $L_i$ inside $D_i$, and it holds for sourceless currents on $J$ instead of currents with the sources $ab$.
\end{lemma}

\begin{proof}
We prove the bound for the larger event. The difficulty is that we cannot simply condition on what happens outside the boxes, because the parity of the currents at the vertices of $L_i$ is random. We represent the exterior by spins instead.

\step{Spins outside, currents inside} Let an \emph{inner edge} of $D_i$ be an edge of $J$ with at least one endpoint in $D_i\setminus L_i$. In the formula \eqref{eq:currentexp} for $Z_J(ab)$, and in the one for $Z_J$, we expand only the exponentials that belong to inner edges. Let $\sigma$ and $\tau$ be the spins for the first and for the second current. After summation over the spins in $D_i\setminus L_i$ the box $D_i$ contributes the factor
\[
  \sum_{n_1,n_2}w(n_1)w(n_2)\prod_{v\in L_i}\sigma_v^{\deg n_1(v)}\tau_v^{\deg n_2(v)} ,
\]
where $n_1,n_2$ are currents on the inner edges with even degree at all vertices of $D_i\setminus L_i$. This is $Z_i(\sigma)Z_i(\tau)$, where $Z_i(\sigma)$ is the partition function of the spins in $D_i\setminus L_i$ with the boundary values $\sigma$ on $L_i$. Let $N_i(\sigma,\tau)$ be the part of the sum in which no path in $n_1+n_2$ joins $S_i$ to $L_i$. We show that for all $\sigma,\tau$
\begin{equation}\label{eq:Nbounds}
  0\le Z_i(\sigma)Z_i(\tau)-N_i(\sigma,\tau)\le p_i\,Z_i(\sigma)Z_i(\tau).
\end{equation}
Then the lemma follows: the mass of the event is $Z_J^{-2}$ times an expectation with respect to the remaining spins, in which the product of the differences in \eqref{eq:Nbounds} occurs together with positive exponentials and the factor $\sigma_a\sigma_b$, whose modulus is one. If we replace the differences by the upper bounds and $\sigma_a\sigma_b$ by one, we get $\prod_ip_i$.

\step{The upper bound in \eqref{eq:Nbounds}} We omit the index $i$. Let $U$ be the union of the components of $n_1+n_2$ that meet $S$. Decomposing with respect to $U$ we get
\begin{equation}\label{eq:NU}
  N(\sigma,\tau)=\sum_{U\cap L=\emptyset}c_U\,Z_{-U}(\sigma)\,Z_{-U}(\tau),\qquad c_U\ge0,
\end{equation}
where $Z_{-U}$ is the partition function for the box without $U$. We claim that $Z_{-U}(\sigma)/Z(\sigma)$ is smallest if $\sigma\equiv1$. Multiply the couplings of all edges at $U$ by $s\in[0,1]$. Then the derivative of $\log Z$ with respect to $s$ is a combination of expectations $\av{\sigma_x\sigma_y}$ for edges $\{x,y\}$ with positive coefficients. Let $X$ and $Y$ be two independent configurations with the boundary values $1$ and $\sigma$. The fields that come from the boundary satisfy
the assumption of \cref{lem:halfsums}. Since $X_xX_y-Y_xY_y=2(U_xV_y+V_xU_y)$ with the half-sums and half-differences of that lemma, \ref{I-GKS} shows that $\av{X_xX_y}\ge\av{Y_xY_y}$. This proves the claim. Hence
\[
  \frac{N(\sigma,\tau)}{Z(\sigma)Z(\tau)}\ge\sum_Uc_U\Bigl(\frac{Z_{-U}(1)}{Z(1)}\Bigr)^2=\frac{N(1,1)}{Z(1)^2} .
\]
If $\sigma=\tau\equiv1$, we have the sourceless currents on the graph in which $L$ is identified to a vertex; the degree at this vertex is even automatically. So the right side is $1-p$.

\step{The lower bound in \eqref{eq:Nbounds}} By \eqref{eq:NU} $N$ is a positive semidefinite kernel. So it suffices to show $N(\sigma,\sigma)\le Z(\sigma)^2$. Order the vertices of $S$ and consider their components one after the other until the first one is found that reaches $L$. The components that have been found before have nonnegative weight. Let $x$ be the vertex whose component reaches $L$. Switch the two currents along a path from $x$ to $L$ that is stopped at its first vertex in $L$. Since both currents have the same boundary values $\sigma$, the
product of the signs does not change. Afterwards both currents have odd degree at $x$, and this forces a path from $x$ to $L$. So the contribution is a square, $(Z'(\sigma)\av{\sigma_x}')^2\ge0$, where the prime refers to the remaining graph. Hence $Z(\sigma)^2-N(\sigma,\sigma)\ge0$.
\end{proof}

\begin{corollary}\label{cor:qJ}
Let $1\le s\le m$. If $\dist(x,T)\ge s$ and $\dist(y,T)\ge s$, then
\begin{equation}\label{eq:qJ}
  q_J(x,T)\le Ca_s,\qquad W^J_{xy}(\cC\cap T\neq\emptyset)\le Ca_s .
\end{equation}
\end{corollary}

\begin{proof}
If $\cC_x$ meets $T$, it joins $x$ to $\partial B(x,s)$. By \cref{lem:severalboxes} for sourceless currents and $S_1=\{x\}$, $D_1=B(x,s)$, the probability is at most $q_{J_1}(g_1,\{x\})=G_{J_1}(g_1,x)^2\le(m_s^+)^2\le Ca_s$. The second statement follows from the first one, because $\Theta_{J,T}$ is positive semidefinite.
\end{proof}

\subsection{The loss index and crossings of an annulus}
\label{sec:loss}

For a vertex $z$ and an integer $m\ge1$ let $E_m(z)=B(z,6m)\setminus B(z,2m-1)$. For a deletion $J$ of $F$ and a dyadic cube $B$ we call $\Delta_J(B)=G_F(u_B,u_B)-G_J(u_B,u_B)\ge0$ the \emph{loss} in $B$. The \emph{loss index} of $J$ in the annulus $E_m(z)$ is
\begin{equation}\label{eq:lossindex}
  \mathsf K_m(z,J)=1+\frac1{a_m}\sum_{b\le m\text{ dyadic}}\Bigl(\frac bm\Bigr)^{3+\zeta}\sum_{\substack{B\subseteq E_m(z)\\\text{dyadic of side }b}}\Delta_J(B).
\end{equation}
It is nondecreasing if further vertices are deleted. Without the factor $(b/m)^\zeta$ the contribution of the scale $b$ would be, up to a constant factor, the average loss of the cubes of side $b$, in units of $a_m$. Since $\Delta_J(B)$ can be of order $a_b$, a bounded loss index does not exclude that in a few cubes everything is deleted; but it says that such cubes are rare.

Let $1\le h\le m$. We say that a cube $B$ of side $b$ \emph{passes at level $h$} if
\begin{equation}\label{eq:passes}
  \Delta_J(B)\le\Bigl(\frac bh\Bigr)^\zeta a_b .
\end{equation}
If $x\in V(J)$, the cube $\{x\}$ passes, because $G_J(x,x)=1$.

\begin{lemma}[Regular points]\label{lem:regular}
There is a constant $\tau_0\in(0,1)$ such that the following holds. Let $x\in V(J)$, $1\le h\le m$, let $b\le\tau_0h$ be dyadic, and suppose that all dyadic cubes of side at most $b$ that contain $x$ pass at level $h$. Let $B$ be the cube of side $b$ that contains $x$. Then
\begin{equation}\label{eq:regular}
  c\,a_b\le G_J(x,u_B)\le C\,a_b .
\end{equation}
\end{lemma}

\begin{proof}
The upper bound holds because $G_J\le G_F$ and by \eqref{eq:localG}. For a dyadic $s\le b$ let $B_s$ be the cube of side $s$ that contains $x$, let $\mathsf a(s)=G(x,u_{B_s})\asymp a_s$ and $\alpha_s=G_J(x,u_{B_s})/\mathsf a(s)$. We have to bound $\alpha_b$ from below. Let $j=\log_2(h/b)$; this number is large if $\tau_0$ is small.

\step{Translations} For $y\in B_v$ and dyadic $v\le s$ we have
\begin{equation}\label{eq:cubetranslate}
  \abs{G(y,u_{B_s})-\mathsf a(s)}\le C\,\frac vs\,a_s .
\end{equation}
Indeed $G(y,u_{B_s})=G(x,u_{B_s+x-y})$. The symmetric difference of $B_s$ and $B_s+x-y$ contains at most $C\min(t^3,vt^2)$ points at distance between $t$ and $2t$ from $x$. So the left side is at most $Cs^{-3}\sum_{t\le 2s\text{ dyadic}}vt^2a_t\le Cs^{-3}vs^2a_s$.

\step{Small cubes} Let $d=\zeta/20$. If $b<2^{2dj}$, we compare the single point $x$ with the average over $B=B_b$: since losses are nonnegative,
\[
  G_F(x,u_B)-G_J(x,u_B)\le b^3\Delta_J(B)\le b^3\,2^{-\zeta j}a_b\le2^{6dj-\zeta j}a_b .
\]
By \eqref{eq:GFG} and since $a_m/a_b\le C2^{-j}$, we get $1-\alpha_b\le C2^{-cj}$.

\step{Recursion} Let $b\ge2^{2dj}$. Let $v_1<\dots<v_n$ be all powers of two in the interval $[2^{-dj}b,2^{-dj/2}b]$. So $n\asymp j$. Consider the measure $\mathsf a(b)^{-1}W^J_{x,u_B}$ with total mass $\alpha_b$, and let $\mathsf Z_i=u_{B_{v_i}}(\cC)/\mathsf a(v_i)$. We claim that
\begin{equation}\label{eq:Zmoments}
  \int\mathsf Z_i\ge\alpha_{v_i}-C2^{-cj},\qquad\int\mathsf Z_i^2\le C,\qquad\int\mathsf Z_i\mathsf Z_k\le\alpha_{v_i}+C\bigl(2^{i-k}+2^{-cj}\bigr)\quad(i<k).
\end{equation}
By \eqref{eq:visit1} the first integral is the average of $\frac{G_J(x,y)}{\mathsf a(v_i)}\cdot\frac{G_J(y,u_B)}{\mathsf a(b)}$ over $y\in B_{v_i}$. The second factor is bounded. The average of its distance from $1$ is at most
\[
  C\Bigl(2^{-dj/2}+\frac{a_m}{a_b}+2^{3dj}2^{-\zeta j}\Bigr)\le C2^{-cj};
\]
the first term comes from \eqref{eq:cubetranslate}, the second one from \eqref{eq:GFG}, and the third one from the loss, since the average of a nonnegative function over $B_{v_i}$ is at most $(b/v_i)^3$ times its average over $B$. The average of $G_J(x,y)^2$ over $y\in B_{v_i}$ is at most $Ca_{v_i}^2$. So the first inequality in \eqref{eq:Zmoments} follows from the Cauchy--Schwarz inequality.

For the other inequalities we use \eqref{eq:visit2}. Let $i\le k$, $y\in B_{v_i}$ and $w\in B_{v_k}$. The term $G_J(x,y)G_J(y,w)G_J(w,u_B)$ contributes at most $\alpha_{v_i}(1+C2^{i-k}+C2^{-cj})$ for $i<k$: the last factor is at most $\mathsf a(b)(1+C2^{-cj})$, and the average of $G_J(y,w)$ over $w$ is at most $\mathsf a(v_k)(1+C2^{i-k}+C2^{-cj})$ by \eqref{eq:cubetranslate} and \eqref{eq:GFG}. In the term
$G_J(x,w)G_J(w,y)G_J(y,u_B)$ the average over $w$ of the first two factors is at most $Ca_{v_k}^2$ by the Cauchy--Schwarz inequality. So this term contributes at most $Ca_{v_k}/a_{v_i}\le C2^{i-k}$. This proves \eqref{eq:Zmoments}.

Integrating $(1-\frac1n\sum_i\mathsf Z_i)^2\ge0$ we get
\[
  \alpha_b\ge\frac2n\sum_i\alpha_{v_i}-\frac2{n^2}\sum_{i<k}\alpha_{v_i}-\frac Cj=\sum_{i=1}^n\frac{2i}{n^2}\,\alpha_{v_i}-\frac Cj\ge\min_i\alpha_{v_i}-\frac Cj .
\]
For the cubes of side $v_i$ the number $j$ has to be replaced by $\log_2(h/v_i)\ge(1+\frac d2)j$. So if we repeat the argument, the error terms form a geometric series, until the case of Step~2 is reached. Hence $\alpha_b\ge1-C/j\ge\frac12$ if $\tau_0$ is small enough.
\end{proof}

\paragraph{Crossing an annulus}
In the rest of the section $z$ is fixed, and we write $E_m=E_m(z)$ and $\mathsf u=u_{E_m}$.

\begin{lemma}\label{lem:annulus}
There is an exponent $p<\infty$ with the following property. Let $J$ be a deletion of $F$ and $\mathsf K=\mathsf K_m(z,J)$. Let $f_1\ge0$ be supported in $B(z,m)$, and let $f_2\ge0$ be supported outside $B(z,8m-1)$; additional vertices of $F$ are allowed here. Then
\begin{equation}\label{eq:annulus}
  G_J(f_1,f_2)\le\frac{C\,\mathsf K^p}{a_m}\,G_J(f_1,\mathsf u)\,G_J(f_2,\mathsf u).
\end{equation}
More precisely, if $f$ is one of these functions, then the average of $P^J_{\partial B(z,t)}(f)^2$ over the integers $t\in[\frac72m,4m]$ is at most $C\mathsf K^pa_m^{-1}G_J(f,\mathsf u)^2$.
\end{lemma}

\begin{proof}
For $t\in[\frac72m,4m]$ the set $\partial B(z,t)$ separates the supports of $f_1$ and $f_2$. So \eqref{eq:annulus} follows from the second statement, \eqref{eq:separation} and the Cauchy--Schwarz inequality in the average over $t$. We prove the second statement. We may assume that $m$ is large; otherwise one uses the crude bound in Step~3.

Let $\mathsf f(y)=G_J(f,y)$ and $\mathsf h=\mathsf f(\mathsf u)$, the average of $\mathsf f$ over $E_m$.

\step{One interval of radii} Let $I\subseteq[\frac52m,5m]$ be an interval of length $\theta m\ge8$, and let $\mathsf q$ be the maximum of $\mathsf f$ on $\bigcup_{t\in I}\partial B(z,t)$. We claim that for every $\tau\in(0,\tau_1]$, with a small constant $\tau_1$, the average of $P^J_{\partial B(z,t)}(f)^2$ over the integers $t\in I$ is at most
\begin{equation}\label{eq:oneinterval}
  \frac C{a_m}\Bigl(\mathsf K\,\tau^\eps\,\frac{\mathsf q^2}\theta+\tau^{-3}\,\mathsf q\,\mathsf h\Bigr).
\end{equation}
Let $\tau m\ge1$, and let $b_*$ be the largest power of two that is at most $\tau m$. Let $x\in V(J)$ be a point with $\abs{x-z}\in I$. We assign to $x$ the smallest dyadic cube $B\ni x$ of side at most $b_*$ that does not pass at level $m$; if there is no such cube, we assign to $x$ the cube of side $b_*$ that contains it. In the first case $B$ is not a single point, and the half-size cube that contains $x$ passes together with all smaller ones. In any case let $B'\subseteq B$ be the largest cube containing
$x$ for which \cref{lem:regular} can be used. So $G_J(x,u_{B'})\asymp a_b$, where $b$ is the side of $B$.

Fix $t$ and let $S$ be the set of points of $\partial B(z,t)$ that are assigned to $B$ with a given $B'$. Let $\lambda\ge0$ be supported in $S$ with $G_J(\lambda,\lambda)=1$. By the Cauchy--Schwarz inequality
\[
  c\,a_b\norm\lambda_1\le G_J(\lambda,u_{B'})\le G_J(u_{B'},u_{B'})^{1/2}\le C\sqrt{a_b},
\]
so $G_J(f,\lambda)\le\mathsf q\norm\lambda_1\le C\mathsf q/\sqrt{a_b}$. On the other hand, as in \eqref{eq:CSm},
\[
  \Bigl(\sum_x\lambda(x)\mathsf f(x)G_J(x,u_{B'})\Bigr)^2\le2\,\mathsf f(u_{B'})\sum_{x,y}\lambda(x)\lambda(y)\mathsf f(x)G_J(x,y)G_J(y,u_{B'})\le C\,\mathsf f(u_{B'})\,\mathsf q\,a_b ,
\]
and the left side is at least $(ca_bG_J(f,\lambda))^2$. Since $\mathsf f(u_{B'})\le8\mathsf f(u_B)$, we have proved
\begin{equation}\label{eq:twobounds}
  P_S^J(f)^2\le\frac C{a_b}\min\bigl(\mathsf q^2,\ \mathsf q\,\mathsf f(u_B)\bigr).
\end{equation}
By \cref{lem:prediction} we may add these bounds for the different cubes. By the definition of $\mathsf K$ the number of cubes of side $b$ that do not pass at level $m$ is at most
\[
  \mathsf K\,a_m\Bigl(\frac mb\Bigr)^{3+\zeta}\cdot\Bigl(\frac mb\Bigr)^\zeta\frac1{a_b} .
\]
Each of them meets at most $Cb$ of the spheres $\partial B(z,t)$. For them we use the first bound in \eqref{eq:twobounds}. So their contribution to the average over $t\in I$ is at most
\[
  \frac{C\mathsf K\mathsf q^2}{\theta\,a_m}\sum_{b\le\tau m\text{ dyadic}}\Bigl(\frac mb\Bigr)^{2+2\zeta}\Bigl(\frac{a_m}{a_b}\Bigr)^2\le\frac{C\mathsf K\mathsf q^2}{\theta\,a_m}\,\tau^{\eps},
\]
since $a_m/a_b\le C(b/m)^{1+\eps}$ and $2\zeta<\eps$. For the cubes of side $b_*$ that pass we use the second bound, $a_{b_*}\ge ca_m$, and $\sum_B\mathsf f(u_B)\le C\tau^{-3}\mathsf h$. This gives \eqref{eq:oneinterval}.

If $\tau m<1$, we consider all points separately. Then $P_{\partial B(z,t)}^J(f)^2\le\sum_x\mathsf f(x)^2\le\mathsf q\sum_x\mathsf f(x)$, and the average over $t\in I$ is at most $\frac{C}{\theta m}\,\mathsf q\,m^3\mathsf h\le Cm^3\mathsf q\mathsf h\le C\tau^{-3}\mathsf q\mathsf h$, because $\theta m\ge8$.

\step{Iteration} Let $I_0=[\frac72m,4m]$. On the side of $I_0$ that is closer to the support of $f$ we choose further intervals $I_1,I_2,\dots,I_k$ such that the length of $I_{j+1}$ is half the length of $I_j$, and the gap between them is equal to the length of $I_{j+1}$. We stop when the length is between $8$ and $16$. All intervals lie in $[\frac52m,5m]$. Let $\mathsf P_j$ be the average of $P^J_{\partial B(z,t)}(f)^2$ over $t\in I_j$, and let $\mathsf q_j$ be the maximum of $\mathsf f$ on the corresponding
spheres. For $t\in I_{j+1}$ the sphere $\partial B(z,t)$ separates the spheres with radius in $I_j$ from the support of $f$. By \eqref{eq:separation} and \eqref{eq:PJS}, with the distance $c2^{-j}m$,
\[
  \mathsf q_j^2\le C\,2^{2j}a_m\,\mathsf P_{j+1}.
\]
Let $\delta\in(0,1)$. In \eqref{eq:oneinterval} for $I_j$, where $\theta\asymp2^{-j}$, we choose $\tau=c_\delta(2^{3j}\mathsf K)^{-1/\eps}$. The first term is then at most $\frac\delta2\mathsf P_{j+1}$. The second one is at most $C\tau^{-3}\mathsf h\,2^ja_m^{-1/2}\mathsf P_{j+1}^{1/2}\le\frac\delta2\mathsf P_{j+1}+C_\delta\tau^{-6}2^{2j}\mathsf h^2/a_m$. So with an exponent $p$ that does not depend on $\delta$
\begin{equation}\label{eq:Precursion}
  \mathsf P_j\le\delta\,\mathsf P_{j+1}+C_\delta\,2^{pj}\,\mathsf K^p\,\frac{\mathsf h^2}{a_m}\qquad(0\le j<k).
\end{equation}

\step{The last interval} For $I_k$ we use the crude bound $\mathsf P_k\le(\sum_{x\in E_m}\mathsf f(x))^2\le Cm^6\mathsf h^2$. We may assume $p>6$. Choose $\delta=2^{-p-1}$. Since $2^k\asymp m$, iteration of \eqref{eq:Precursion} gives $\mathsf P_0\le C\mathsf K^p\mathsf h^2/a_m$.
\end{proof}

\begin{lemma}[Sourceless crossings]\label{lem:crossing}
In the situation of \cref{lem:annulus} let $S\subseteq B(z,m)$, and let $T$ be a set of vertices outside $B(z,8m-1)$. If $p$ is large enough, then for two independent sourceless currents on $J$
\begin{equation}\label{eq:crossing}
  \PP_J(S\conn T)\le\frac{C\,\mathsf K^p}{a_m}\,\sum_x\mathsf u(x)\,q_J(x,T),
\end{equation}
where $S\conn T$ means that some component of the sum of the currents meets $S$ and $T$.
\end{lemma}

\begin{proof}
Let $\mathsf w=\sum_x\mathsf u(x)q_J(x,T)$. We delete first all components that meet $T$; this decides whether the event $\cE=\{S\conn T\}$ occurs. Then we delete all components that meet $S$. Let $J_1$ and $J_2$ be the graphs after the first and after the second round.

\step{The loss index after the deletions} By \cref{lem:QJT} the expected increase of the loss in a cube $B$ in the first round is $\Theta_{J,T}(u_B,u_B)\le\sum_xu_B(x)q_J(x,T)$, since $\Theta_{J,T}$ is positive semidefinite. If we insert this into \eqref{eq:lossindex}, the sum over the cubes of side $b$ gives at most $C(b/m)^\zeta\mathsf w$. Hence $\E[\mathsf K_m(z,J_1)-\mathsf K]\le C\mathsf w/a_m$. In the second round the conditional expectation of the increase is at most a constant by \eqref{eq:qJ}, because $S$ has
distance at least $m$ from $E_m$. So
\[
  \E\bigl[\indic{\cE}\mathsf K_m(z,J_2)\bigr]\le(\mathsf K+C)\,\PP(\cE)+\frac{C\mathsf w}{a_m}.
\]
Let $\mathsf K_*=2(\mathsf K+C)$. By Markov's inequality $\PP(\cE,\mathsf K_m(z,J_2)>\mathsf K_*)\le\frac12\PP(\cE)+C\mathsf w/a_m$. So it remains to bound $\PP(\cE,\mathsf K_m(z,J_2)\le\mathsf K_*)$.

\step{The first pair of points} We order the vertices of $T$ and of $S$. If $\cE$ occurs, there is a component that meets both sets; let $i$ be the first vertex of $T$ that belongs to such a component, and $j$ the first vertex of $S$ in this component. For fixed $i$ and $j$ we delete first the components of the vertices of $T$ that precede $i$ and then those of the vertices of $S$ that precede $j$. Let $J_i$ and $J_{ij}$ be the graphs after these two steps. In the event under consideration $i$ and $j$ belong to
$J_{ij}$, and all components that have been deleted so far are also deleted in the two rounds above. So $\mathsf K_m(z,J_{ij})\le\mathsf K_*$. Given $J_{ij}$, the probability that $i$ and $j$ are joined is $G_{J_{ij}}(i,j)^2$. By \eqref{eq:annulus}
\[
  \PP(\cE,\mathsf K_m(z,J_2)\le\mathsf K_*)\le\frac{C\mathsf K_*^{2p}}{a_m^2}\sum_{i\in T}\sum_{j\in S}\E\bigl[G_{J_{ij}}(i,\mathsf u)^2\,G_{J_{ij}}(j,\mathsf u)^2\bigr].
\]
In the first factor we replace $J_{ij}$ by the larger graph $J_i$. Given $J_i$, the sum over $j$ of the conditional expectations of the second factor is $\Theta_{J_i,S}(\mathsf u,\mathsf u)\le G_F(\mathsf u,\mathsf u)\le Ca_m$ by \eqref{eq:outer}. Then the sum over $i$ of the expectations of $G_{J_i}(i,\mathsf u)^2$ is $\Theta_{J,T}(\mathsf u,\mathsf u)\le\mathsf w$. So the left side is at most $C\mathsf K_*^{2p}\mathsf w/a_m$. We replace $2p$ by $p$.
\end{proof}

\subsection{Exponential moments of losses and random deletions}
\label{sec:expmoments}

Let $H$ be a symmetric matrix with nonnegative entries, indexed by the vertices of $F$. For a matrix $A$ let $H:A=\sum_{x,y}H(x,y)A(x,y)$, and let
\[
  \norm H_F=\bigl(\Tr(HG_FHG_F)\bigr)^{1/2} .
\]
This is the Hilbert--Schmidt norm of $G_F^{1/2}HG_F^{1/2}$.

\begin{lemma}\label{lem:expmoments}
There are constants $c,C>0$ with the following property. Let $J$ be a deletion of $F$, and let $i,j\ge0$ be functions. Then for $0\le t\norm H_F\le c$
\begin{equation}\label{eq:expmoments}
  \int e^{t\,H:(G_J-G_{J-\cC})}\,dW^J_{ij}\le C\,\sqrt{G_F(i,i)\,G_F(j,j)}\;e^{Ct^2\norm H_F^2}.
\end{equation}
\end{lemma}

\begin{proof}
For a vector $X$ let $\mathsf Q(X)=H:XX^{\mathsf T}$. Let $X,X'$ be independent with law $\pi_J$, extended by zero to $V(F)$, and let $U=\frac12(X+X')$, $V=\frac12(X-X')$.

\step{Comparison with Gaussian vectors} By \eqref{eq:newman} the moments of $X$ are at most those of a centred Gaussian vector with covariance $G_J$. So the moments of $U$ and of $V$ are at most those of a centred Gaussian vector with covariance $\frac12G_J$. By \cref{lem:halfsums} and \ref{I-GKS} the conditional expectation of a product of variables $U_x$, given the set $A$ where $U\ne0$, is nonnegative and nondecreasing in $A$, and for products of variables $V_x$ it is nonnegative and nonincreasing. Since the law of $A$ has positive association,
\[
  \E\Bigl[\prod_lU_{x_l}\prod_lV_{y_l}\Bigr]\le\E\prod_lU_{x_l}\;\E\prod_lV_{y_l}.
\]
We have $\mathsf Q(X)-\mathsf Q(X')=4\,U^{\mathsf T}HV$. Let $\mathsf Y,\mathsf Y'$ be independent centred Gaussian vectors with covariance $G_F$. We have $G_J\le G_F$ for every entry of these matrices. In general this is not an inequality between quadratic forms. But it is sufficient for our purpose, because the moments of a centred Gaussian vector are sums of products of covariances with nonnegative coefficients. So by Jensen's inequality and by comparing the power series we get for real $v$
\begin{equation}\label{eq:gausscompare}
  \E e^{v(\mathsf Q(X)-\E\mathsf Q(X))}\le\E e^{v(\mathsf Q(X)-\mathsf Q(X'))}\le\E e^{2\abs v\mathsf Y^{\mathsf T}H\mathsf Y'}=\prod_\alpha(1-4v^2\lambda_\alpha^2)^{-1/2}\le e^{Cv^2\norm H_F^2},
\end{equation}
if $\abs v\norm H_F\le c$, where $\lambda_\alpha$ are the eigenvalues of $G_F^{1/2}HG_F^{1/2}$, so that $\sum_\alpha\lambda_\alpha^2=\norm H_F^2$. In the same way $\E e^{vX^{\mathsf T}HX'}\le e^{Cv^2\norm H_F^2}$. Since
\[
  \mathsf Q(\sqrt2\,U)=\tfrac12\mathsf Q(X)+\tfrac12\mathsf Q(X')+X^{\mathsf T}HX',\qquad\E\mathsf Q(\sqrt2\,U)=H:G_J ,
\]
H\"older's inequality shows that \eqref{eq:gausscompare} also holds for $\sqrt2\,U$ in place of $X$, with other constants.

\step{Conclusion} By \cref{lem:replica}, for every function $f$,
\begin{equation}\label{eq:replicaf}
  \int\E_{J-\cC}\bigl[f(\sqrt2\,U)\bigr]\,dW^J_{ij}=\E\bigl[2V(i)V(j)f(\sqrt2\,U)\bigr],
\end{equation}
where $V(i)=\sum_xi(x)V_x$, and $\E_{J-\cC}$ refers to two copies on $J-\cC$. Jensen's inequality gives $e^{-tH:G_{J-\cC}}\le\E_{J-\cC}[e^{-t\mathsf Q(\sqrt2U)}]$. We multiply by $e^{tH:G_J}$, integrate, and use \eqref{eq:replicaf} and the Cauchy--Schwarz inequality:
\[
  \int e^{tH:(G_J-G_{J-\cC})}dW_{ij}^J\le\bigl(\E[4V(i)^2V(j)^2]\bigr)^{1/2}\bigl(\E e^{-2t(\mathsf Q(\sqrt2U)-\E\mathsf Q(\sqrt2U))}\bigr)^{1/2}.
\]
The first factor is at most $C\sqrt{G_F(i,i)G_F(j,j)}$ by the Gaussian bound for the moments of $V$, and for the second one we use Step~1.
\end{proof}

We need two examples. First, $\mathsf K_m(z,J)-1=H_m:(G_F-G_J)$ with
\begin{equation}\label{eq:Hm}
  H_m=\frac1{a_m}\sum_{b\le m\text{ dyadic}}\Bigl(\frac bm\Bigr)^{3+\zeta}\sum_Bu_Bu_B^{\mathsf T},
\end{equation}
where $B$ runs through the dyadic cubes of side $b$ in $E_m(z)$. The sum of the entries of $H_m$ is at most $C/a_m$. We have $\norm{H_m}_F\le C$: for a fixed side $b$ the square of the norm of $\sum_Bu_Bu_B^{\mathsf T}$ is $\sum_{B,B'}G_F(u_B,u_{B'})^2\le b^{-6}\sum_{x,y\in E_m}G_F(x,y)^2\le Cb^{-6}m^6a_m^2$, and by the triangle inequality we may sum over $b$. Secondly, let $B$ be a cube of side $b$, and
let $H$ be the diagonal matrix with the entries $\indic B(x)/\chi_b$. Then
\begin{equation}\label{eq:Hdiag}
  \norm H_F^2=\chi_b^{-2}\sum_{x,y\in B}G_F(x,y)^2\le C,\qquad H:(G_F-G_{F-\cC})=\frac{\abs{B\cap\cC}}{\chi_b} .
\end{equation}

\begin{lemma}\label{lem:expmoments2}
For every $C_1$ there are constants $c_2,C_2$ with the following property. Let $B(y_1,4s),\dots,B(y_k,4s)$ be disjoint boxes in which $F$ is homogeneous, $1\le s\le c_5R$, let $a,b$ be vertices of $F$, and let $H_i$ be symmetric matrices with nonnegative entries, supported in $B(y_i,s)\times B(y_i,s)$, with $\norm{H_i}_F\le C_1$. Then for $0\le t\le c_2$
\begin{equation}\label{eq:expmoments2}
  \int\exp\Bigl(t\sum_{i=1}^kH_i:(G_F-G_{F-\cC})\Bigr)\,dW^F_{ab}\le C_2^k .
\end{equation}
\end{lemma}

\begin{proof}
As in the proof of \cref{lem:expmoments}, and since $\abs{2V_aV_b}\le2$, the left side is at most
\[
  2\,\E\prod_{i=1}^k\exp\bigl(-t(\mathsf Q_i(\sqrt2U)-\E\mathsf Q_i(\sqrt2U))\bigr),
\]
where $\mathsf Q_i$ is the quadratic form with the matrix $H_i$. We condition in both copies on the spins outside the boxes $B(y_i,2s)$. Then the spins in different boxes are independent. By \cref{prop:separated}\ref{sep:prop}, applied in $B(y_i,2s)$ to $B(y_i,s)$ and $\partial B(y_i,2s)$, the conditional law of the spins in $B(y_i,s)$ has a bounded density with respect to their law without conditioning. So the expectation of the
product is at most $C^k$ times the product of the expectations, and for each of them we use Step~1 of the proof of \cref{lem:expmoments}.
\end{proof}

\paragraph{Deleting clusters at random}
\label{sec:randomdeletion}We want to show that, apart from a small part of the mass, a cluster that crosses $E_m$ contains many points of $E_m$, if its sources are averaged as in \cref{lem:volume}. To see this we delete components at random and ask whether the cluster survives.

Let $J$ be a deletion of $F$. Consider two independent sourceless currents on $J$ and independent exponential clocks with rate one at the vertices. Let $v_x\ge0$ be given numbers, and let $\mathsf A_x\in\{0,1\}$ be the indicator of the event that the clock at $x$ has rung before the time $v_x$. So the numbers $\mathsf A_x$, $x\in V(J)$, are independent, and $\mathsf A_x=0$ has the probability $e^{-v_x}$. We delete all components of the sum of the two currents that contain a vertex $x$ with $\mathsf A_x=1$. Let
$J_*$ be the remaining graph. The \emph{record} consists of the deleted components with the currents inside them, and of the numbers $\mathsf A_x$ for \emph{all} $x\in V(J)$, also for those vertices whose component has been deleted because of another vertex. On $J_*$ these numbers vanish. Given the record, the currents on $J_*$ are independent and sourceless, because the event that a set is one of the deleted components only involves the currents and the numbers $\mathsf A_x$ inside this set and the fact that no copy of
an edge leaves it.

\begin{lemma}[Survival of a cluster]\label{lem:survival}
Let $a,b$ be vertices, let $\mathcal L$ be a set of subsets of $V(J)$, and let $\mathsf w(J_*)=W^{J_*}_{ab}(\cC\in\mathcal L)$, which is zero if $a$ or $b$ has been deleted. Then
\begin{equation}\label{eq:survival}
  \E\,\mathsf w(J_*)=\int\ind{\cC\in\mathcal L}\exp\Bigl(-\sum_{x\in\cC}v_x\Bigr)\,dW_{ab}^J .
\end{equation}
Moreover, if the law of the record is weighted with $\mathsf w(J_*)$, it can be generated as follows: choose $\cC$ with the weight that is integrated in \eqref{eq:survival}, put $\mathsf A_x=0$ for $x\in\cC$, and perform the same procedure with independent sourceless currents and clocks on $J-\cC$.
\end{lemma}

\begin{proof}
The weight of a record contains the factor $Z_{J_*}^2$ for the two currents on the remaining graph, and the factor $\exp(-\sum_{x\in V(J_*)}v_x)$ for the vanishing numbers $\mathsf A_x$. If we multiply it by $\mathsf w(J_*)$, we insert the sources $ab$ into one of these currents, with the restriction that their component belongs to $\mathcal L$. Now consider the component $\cC$ of the sources first. No copy of an edge leaves it, and $\mathsf A_x=0$ for all $x\in\cC$; this has the probability
$\exp(-\sum_{\cC}v_x)$. Outside $\cC$ we have two sourceless currents on $J-\cC$ and the original clocks.
\end{proof}

\begin{lemma}[Volume of crossing clusters]\label{lem:volume}
There is $c>0$, and for every $M_1$ there is a constant $C_{M_1}$, such that the following holds. Let $J$ be a deletion of $F$ with $\mathsf K_m(z,J)\le M_1$. Let $f_1,f_2\ge0$ with $\norm{f_1}_1,\norm{f_2}_1\le1$, where $f_1$ is supported in $B(z,m)$ and $f_2$ outside $B(z,8m-1)$, and suppose that $G_F(f_i,f_i)\le M_1a_m$ and $G_F(f_i,x)\le M_1a_m$ for $x\in E_m$, $i=1,2$. Then for $1\le h\le m$
\begin{equation}\label{eq:volume}
  \int\exp\Bigl(-\frac{\abs{\cC\cap E_m}}{\chi_h}\Bigr)\,dW_{f_1f_2}^J\le C_{M_1}\Bigl(\frac hm\Bigr)^c a_m .
\end{equation}
\end{lemma}

The total mass of $W^J_{f_1f_2}$ is $G_J(f_1,f_2)$. If this number is of order $a_m$, and if $h$ is a small multiple of $m$, then the lemma says that, apart from a small part of the mass, $\cC$ contains at least $\chi_h$ points of $E_m$.

\begin{proof}
The constants in this proof may depend on $M_1$, but the exponents do not. By \ref{I-GKS} and the inequality of Cauchy and Schwarz
\[
  G_J(f_1,f_2)\le\sqrt{G_F(f_1,f_1)\,G_F(f_2,f_2)}\le M_1a_m .
\]
So we may assume that $h/m$ is smaller than a given constant.

For $v\ge0$ let $J_v$ be the graph that remains if all components are deleted that contain a point of $E_m$ whose clock has rung before the time $v$. This is the procedure above with $v_x=v$ for $x\in E_m$ and $v_x=0$ for the other vertices. By \cref{lem:survival} the left side of \eqref{eq:volume} is $\E\,G_{J_{1/\chi_h}}(f_1,f_2)$. Since $G_{J_v}$ is nonincreasing in $v$, it is at most
\[
  \E_*G_{J_v}(f_1,f_2)\le\E_*\bigl[\text{average over }t\in[\tfrac72m,4m]\text{ of }2P^{J_v}_{\partial B(z,t)}(f_1)\,P^{J_v}_{\partial B(z,t)}(f_2)\bigr],
\]
where $\E_*$ also includes the average over a time $v$ that is uniform in $[0,1/\chi_h]$. By the Cauchy--Schwarz inequality it suffices to show that for $f\in\{f_1,f_2\}$
\begin{equation}\label{eq:PJvgoal}
  \E_*\bigl[\text{average over }t\in[\tfrac72m,4m]\text{ of }P^{J_v}_{\partial B(z,t)}(f)^2\bigr]\le C\Bigl(\frac hm\Bigr)^{c}a_m .
\end{equation}

\step{The sum of the squares} Let $\mathsf f(x)=G_{J_v}(f,x)$. Then $\mathsf f(x)\le Ca_m$ for $x\in E_m$. Moreover
\begin{equation}\label{eq:sumsquares}
  \E_*\sum_{x\in E_m}\mathsf f(x)^2\le C\chi_ha_m .
\end{equation}
Indeed, at the time $v$ every clock at a surviving vertex $x\in E_m$ rings with rate one, and then $G_{J_v}(f,f)$ decreases in expectation by $G_{J_v}(f,x)^2$ by \cref{lem:loss2}. So the expectation of $\sum_{x\in E_m}\mathsf f(x)^2$ is $-\frac d{dv}\E G_{J_v}(f,f)$. The integral over $[0,1/\chi_h]$ is at most $G_F(f,f)\le Ca_m$.

If $h$ is bounded, we estimate $P^{J_v}_{\partial B(z,t)}(f)^2\le\sum_{x\in\partial B(z,t)}\mathsf f(x)^2$. By \eqref{eq:sumsquares} the left side of \eqref{eq:PJvgoal} is at most $C\chi_ha_m/m\le C(h/m)a_m\cdot h^2$, which is sufficient. So let $h$ be large.

\step{Decomposition into cubes} We use the decomposition from the proof of \cref{lem:annulus}, now for the graph $J_v$, with cubes that pass at level $h$, and with the largest side $b_*\le\tau h$, where $\tau\le\tau_0$ is a small constant. We use the second bound in \eqref{eq:twobounds}, with $\mathsf q\le Ca_m$. There are of order $(m/b)^3$ cubes of side $b$, and each of them meets at most $Cb$ of the spheres. So the cubes of side $b$ that do not pass contribute to the left side of \eqref{eq:PJvgoal} at most
\begin{equation}\label{eq:failing}
  C\,a_m\cdot\Bigl(\frac mb\Bigr)^2\frac{a_m}{a_b}\;\E_B\E_*\Bigl[\ind{B\text{ does not pass}}\,\frac{\mathsf f(u_B)}{a_m}\Bigr],
\end{equation}
where $\E_B$ is the average over all dyadic cubes of side $b$ that meet one of the spheres. For the cubes of side $b_*$ we omit the indicator function. By \eqref{eq:sumsquares} and Jensen's inequality
\begin{equation}\label{eq:fsquare}
  \E_B\E_*\Bigl[\Bigl(\frac{\mathsf f(u_B)}{a_m}\Bigr)^2\Bigr]\le\frac{C}{m^3a_m^2}\,\chi_ha_m=C\,\frac{\chi_h}{\chi_m}.
\end{equation}
Since
\begin{equation}\label{eq:scaleproduct}
  \Bigl(\frac mb\Bigr)^2\frac{a_m}{a_b}\sqrt{\frac{\chi_b}{\chi_m}}=\sqrt{\frac{m\,a_m}{b\,a_b}}\le C\Bigl(\frac bm\Bigr)^{\eps/2},
\end{equation}
the cubes of side $b_*\asymp h$ contribute at most $C(h/m)^{\eps/2}a_m$. It remains to bound \eqref{eq:failing} for $b\le\tau h$.

Let $B$ be such a cube, let $y$ be one of its corners, and let $d=\ceil{C_0b(h/b)^{2\zeta}}$. First $C_0$ is chosen large and then $\tau$ small, such that $32d\le h$ for all $b\le\tau h$; recall that $h$ is large. We have $a_d\le C(b/d)^{1+\eps}a_b\le CC_0^{-1}(b/h)^{2\zeta}a_b$. So every fixed multiple of $a_d$ that occurs below is at most $\frac13(b/h)^\zeta a_b$. If $B$ does not pass at level $h$ in the graph $J_v$, then at least one of the following three events occurs.

\emph{(A) Initial loss:} $\Delta_J(B)>\frac13(b/h)^\zeta a_b$ or $\mathsf K_d(y,J)>2$.

\emph{(B) Clocks near the cube:} Delete from $J$ only the components that contain a point of $B(y,16d)$ whose clock has rung before the time $v$. This increases the loss in $B$ by more than $\frac13(b/h)^\zeta a_b$.

\emph{(C) A component from far away:} (A) does not occur, and there is a component of the sum of the two original currents that meets $B(y,d)$ and contains a point of $E_m\setminus B(y,16d)$ whose clock has rung before the time $v$.

Note that $B(y,16d)\subseteq E_m$, since $16d\le\frac12m$ and since $B$ meets one of the spheres $\partial B(z,t)$ with $\frac72m\le t\le4m$. So every component that is deleted in the construction of $J_v$ contains a point of $B(y,16d)$ or of $E_m\setminus B(y,16d)$ whose clock has rung. Suppose now that none of the three events occurs. After the deletions in (B) the further deletions concern only points outside $B(y,d)$. By \cref{lem:prediction} and \eqref{eq:PJS} they increase the loss in $B$ at most by $Ca_d\le\frac13(b/h)^\zeta a_b$. So $B$ passes.

\step{Contribution of (A)} The condition $\mathsf K_m(z,J)\le M_1$ implies $\sum_B\Delta_J(B)\le C(m/b)^{3+\zeta}a_m$ for the cubes of side $b$. So the fraction of cubes with $\Delta_J(B)>\frac13(b/h)^\zeta a_b$ is at most $C(m/b)^\zeta(h/b)^\zeta a_m/a_b$. Next, a dyadic cube of side $b'\le d$ belongs to at most $C(d/b)^3$ of the annuli $E_d(y)$. Comparing the coefficients $(b'/d)^{3+\zeta}/a_d$ and $(b'/m)^{3+\zeta}/a_m$ we get $\E_B[\mathsf K_d(y,J)-1]\le C(m/d)^\zeta a_m/a_d$. Since
$a_b/a_d\le C(h/b)^{3\zeta}$, the event (A) has under $\E_B$ a probability of at most $C(m/b)^{4\zeta}a_m/a_b$. With $\mathsf f(u_B)\le Ca_m$ its contribution to \eqref{eq:failing} is at most $Ca_m(m/b)^{2+4\zeta}(a_m/a_b)^2\le Ca_m(b/m)^{2\eps-4\zeta}$.

\step{Contribution of (B)} Let $T$ be the set of all $x\in B(y,16d)$ whose clock has rung before $v\le1/\chi_h$. By \cref{lem:QJT} and \eqref{eq:visit1} the expectation of the additional loss is at most
\[
  \E\,W^J_{u_Bu_B}(\cC\cap T\ne\emptyset)\le\frac1{\chi_h}\sum_{x\in B(y,16d)}G_J(u_B,x)^2\le\frac{C\,d^3a_d^2}{\chi_h}\le\frac{C\,d}b\cdot\frac{b^3a_b^2}{\chi_h} .
\]
So (B) has probability at most $C(d/b)(h/b)^\zeta\chi_b/\chi_h\le C(h/b)^{3\zeta}\chi_b/\chi_h$. By the Cauchy--Schwarz inequality, \eqref{eq:fsquare} and \eqref{eq:scaleproduct} the contribution to \eqref{eq:failing} is at most
\[
  C\,a_m\Bigl(\frac mb\Bigr)^2\frac{a_m}{a_b}\Bigl(\frac hb\Bigr)^{3\zeta/2}\sqrt{\frac{\chi_b}{\chi_h}\cdot\frac{\chi_h}{\chi_m}}\le C\,a_m\Bigl(\frac bm\Bigr)^{\eps/2}\Bigl(\frac hb\Bigr)^{3\zeta/2}.
\]

\step{Contribution of (C)} A component as in (C) is always deleted. So we can see from the record whether (C) occurs: this is the case if and only if (A) does not occur and one of the deleted components meets $B(y,d)$ and contains a point $x\in E_m\setminus B(y,16d)$ with $\mathsf A_x=1$. Hence by \cref{lem:survival}, for fixed $v$,
\begin{equation}\label{eq:Cevent}
  \E\bigl[\indic{(\mathrm C)}\,\mathsf f(u_B)\bigr]\le\int e^{-v\abs{\cC\cap E_m}}\,\PP_{J-\cC}\bigl((\mathrm C)'\bigr)\,dW^J_{f,u_B},
\end{equation}
where $(\mathrm C)'$ is the event that in the sum of two sourceless currents on $J-\cC$ a component meets both $B(y,d)$ and the set $T'$ of points of $E_m\setminus B(y,16d)$ whose clocks have rung. The cluster $\cC$ of the sources does not contribute to (C), because $\mathsf A_x=0$ on $\cC$. Let $x\in E_d(y)$. For $J-\cC$ the probability of $\cC_x\cap T'\neq\emptyset$ is at most $C\chi_h^{-1}\sum_{\abs{x'-y}\le2h}G_F(x,x')^2+Ca_h\le C'a_h$: for the points of $T'$ at distance at most $2h$ from $y$ we use \eqref{eq:visit1} and the probability that the clock has rung,
and for the other ones \eqref{eq:qJ}. So by \cref{lem:crossing} for the scale $d$
\[
  \PP_{J-\cC}\bigl((\mathrm C)'\bigr)\le C\,\mathsf K_d(y,J-\cC)^p\,\frac{a_h}{a_d}.
\]
We have $\mathsf K_d(y,J)\le2$, since (A) does not occur. By \cref{lem:expmoments} for the matrix $H_d$ of the annulus $E_d(y)$, the part of $W^J_{f,u_B}$ on which $\mathsf K_d(y,J-\cC)>C_3(1+\log(m/b))$ has a mass of at most $C\sqrt{a_ma_b}\,(b/m)^{cC_3}\le Ca_m(b/m)^6$, if $C_3$ is large. On this part we estimate the probability by one; its contribution to \eqref{eq:failing} is at most $Ca_m(b/m)^4$. On the remaining part the integrand in \eqref{eq:Cevent} is at most
$C(1+\log(m/b))^p(a_h/a_d)\,e^{-v\abs{\cC\cap E_m}}$, and the integral of the last factor with respect to $W^J_{f,u_B}$ is $\E\,\mathsf f(u_B)$ by \eqref{eq:survival}. We average over $B$ and $v$ and use \eqref{eq:fsquare}. Since
\[
  \Bigl(\frac mb\Bigr)^2\frac{a_m}{a_b}\sqrt{\frac{\chi_h}{\chi_m}}\;\frac{a_h}{a_d}=\sqrt{\frac{m\,a_m}{h\,a_h}}\;\Bigl(\frac{h\,a_h}{b\,a_b}\Bigr)^2\frac{a_b}{a_d}\le C\Bigl(\frac hm\Bigr)^{\eps/2}\Bigl(\frac bh\Bigr)^{2\eps-3\zeta},
\]
the contribution to \eqref{eq:failing} is at most $Ca_m(1+\log(m/b))^p(h/m)^{\eps/2}(b/h)^{2\eps-3\zeta}$.

\step{Summation} All bounds are summable over the dyadic numbers $b\le\tau h$; for the last one we use $\log(m/b)=\log(m/h)+\log(h/b)$ and $2\eps-3\zeta>0$. The sum is at most $C(h/m)^ca_m$ with some $c>0$. This proves \eqref{eq:PJvgoal}.
\end{proof}

%% file: sections/08-decay.tex
\section{Capacity of clusters and decay beyond the scale \texorpdfstring{$R$}{R}}
\label{sec:capacity}

In this section we complete the analysis of the ordinary Ising model. The main result is \cref{thm:decay}: beyond the distance $R$ the truncated two-point function decays almost exponentially in the rescaled distance. In \cref{sec:capresults,sec:visitsproof,sec:clearannulus} we continue the study of random currents in the background graph $F$ of \cref{sec:deletion}, with the same conventions: all boxes that occur lie well inside a region where $F$ is homogeneous, and all scales are at most a small multiple of $R$. There are two results about clusters of two independent currents. The first one bounds the mass of the clusters that visit many given boxes, but have, near at least half of them, a small volume or a large potential; see \eqref{eq:volumetest}. The second one bounds the
probability that a cluster hits an arbitrary set $T$ in terms of the capacity of $T$. In \cref{sec:decay} we combine them in order to bound the mass of the clusters of a \emph{single} current that visit many given places, but have a small capacity near each of them.

\subsection{Volume and capacity of clusters}
\label{sec:capresults}

\paragraph{Visits of many boxes}
Let $a,b$ be vertices of $F$, and let $y_1,\dots,y_k\in\Z^3$ be points such that the boxes $B(y_i,4d)$ are disjoint, do not contain $a$ or $b$, and lie in the homogeneous region; here $d\le c_6R$ with a small constant $c_6$. Let $N$ be a large number, let $m$ be the largest power of two that is at most $d/N$, where $d$ is so large that $m\ge64$, and let
\begin{equation}\label{eq:threescales}
  m_-=m/64,\qquad m_+=64m,\qquad S_i=B(y_i,m_-),\qquad E_i=E_m(y_i).
\end{equation}

\begin{proposition}\label{prop:visits}
For every $p_0>0$ and all sufficiently large $N$ there are constants $\alpha>0$ and $H,d_0<\infty$ such that the following is true for $d\ge d_0$. We say that a set $\cC$ passes the test with the number $i$ if
\begin{equation}\label{eq:volumetest}
  \abs{\cC\cap E_i}\ge\alpha\,\chi_m\qquad\text{and}\qquad\max_{x\in E_i}\sum_{y\in\cC\cap E_i}G(x,y)\le H\,m^3a_m^2 .
\end{equation}
Then
\begin{equation}\label{eq:visits}
  W^F_{ab}\bigl(\cC\cap S_i\ne\emptyset\text{ for all }i,\text{ and at least }k/2\text{ of the tests are not passed}\bigr)\le N^{-p_0k}.
\end{equation}
\end{proposition}

The sets that occur in the definition and in the proof are shown in \cref{fig:visits}. It is essential that we can take $p_0>3$ and $N$ arbitrarily large: later we have to sum over the choices of the points $y_i$, and for each $i$ there will be at most $CN^3$ of them. Note that the left side of \eqref{eq:visits} is a mass. It has not been divided by the total mass $G_F(a,b)$ of $W^F_{ab}$, which may be very small.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-visits}
\caption{The sets that belong to a point $y_i$ (not to scale). If the cluster $\cC$ meets the small box $S_i$, it has to cross all annuli. In the annulus $E_i$ (green) it is tested whether $\cC$ contains sufficiently many points, and whether their potential, that is, the sum in \eqref{eq:volumetest}, is not too large. The two other annuli are used in the proof, to measure how well the two sides of $E_i$ are connected.}
\label{fig:visits}
\end{figure}

\paragraph{Capacity}
For a finite set $T\subset\Z^3$, $T\neq\emptyset$, let
\begin{equation}\label{eq:capacity}
  \capa(T)^{-1}=\min\{G(\pi,\pi):\pi\text{ a probability on }T\},\qquad\text{and let}\quad\capa(\emptyset)=0 .
\end{equation}
Here $G$ is the two-point function of the infinite lattice. The capacity is increasing in $T$, and $\capa(\{x\})=1$. Let $\pi_T$ be a minimiser, $\mu_T=\capa(T)\,\pi_T$, and let $\mathsf U_T(x)=G(x,\mu_T)$ be the potential of $\mu_T$. For the empty set we put $\mu_\emptyset=0$ and $\mathsf U_\emptyset=0$. Moving a small amount of mass to a point of $T$ does not decrease the energy. So
\begin{equation}\label{eq:equilibrium}
  \mathsf U_T\ge1\text{ on }T,\qquad\mathsf U_T=1\text{ on }\supp\mu_T,\qquad G(\mu_T,\mu_T)=\mu_T(T)=\capa(T).
\end{equation}

If a set $\cC$ passes the test with the number $i$, then by \eqref{eq:volumetest} the uniform probability on $\cC\cap E_i$ has an energy of at most $Hm^3a_m^2/(\alpha\chi_m)=Ha_m/\alpha$, and hence $\capa(\cC\cap E_i)\ge\alpha/(Ha_m)$. The converse is not true. To see this, note that \cref{prop:visits} remains true if $\alpha$ is decreased or $H$ is increased; so we may assume that $\alpha/H$ is small. The whole annulus $E_i$ has a capacity of order $1/a_m$, and this is larger than $\alpha/(Ha_m)$. But for large $m$ it does not pass the test, because the maximum in \eqref{eq:volumetest} is of order $m^3a_m$ for this set, and $a_m$ is small.

\begin{proposition}[Hitting a set]\label{prop:hitting}
There are constants $C$ and $\kappa>0$ such that the following holds if $F$ is homogeneous in $B(0,Cr_*)$ and $r_*\le c_6R$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{hit:cap} If $T\subseteq B(z,s)$ with $\abs z+2s\le2r_*$, and $16s\le\abs{v-z}\le r_*$, then
  \begin{equation}\label{eq:hitcap}
    q_F(v,T)\le C\,G(v,z)^2\,\capa(T).
  \end{equation}
\item\label{hit:sum} If $T\subseteq B(r_*/10)$, then
  \begin{equation}\label{eq:hitsum}
    \sum_{x\in B(r_*/10),\ \mathsf U_T(x)<\kappa}q_F(x,T)\le C\,r_*^3a_{r_*}^2\,\capa(T).
  \end{equation}
\item\label{hit:large} For every finite set $A$ we have $\abs{\{x\in A:\mathsf U_T(x)\ge\kappa\}}\le C\bigl(G(\indic A,\indic A)\,\capa(T)\bigr)^{1/2}$.
\end{enumerate}
\end{proposition}

For random walks and for critical branching structures such estimates are well known. For two sourceless random currents on the whole lattice at the critical point, \eqref{eq:hitcap} is due to Huang \cite[Theorem~13.1]{HuangCFT}, with the same geometric condition; there the capacity is defined by the two-point function of the infinite lattice, as in \eqref{eq:capacity}. A version for finite free boxes, for points and sets well inside the box, is given by Goel in \cite[Theorem~A.1(2)]{GoelMag}. We need the estimate
for all temperatures slightly below the critical one, for scales up to a small multiple of $R$, and for graphs which are homogeneous only in a part of the space. We give a proof for this situation; its idea, a recursive distribution of mass on a tree of cubes, is taken from these papers. The third part is elementary: by \eqref{eq:equilibrium} and the Cauchy--Schwarz inequality, with $A'$ the set on the left side,
\[
  \kappa\abs{A'}\le G(\indic{A'},\mu_T)\le\bigl(G(\indic{A'},\indic{A'})\,G(\mu_T,\mu_T)\bigr)^{1/2}.
\]

\subsection{Clusters that visit many boxes}
\label{sec:visitsproof}

In this subsection we prove \cref{prop:visits}. For a deletion $J$ of $F$ let $\mathsf w(J)=W_{ab}^J(\cC\cap S_i\neq\emptyset\text{ for all }i)$, which is zero if $a$ or $b$ has been deleted. Let $\mathsf u_i^-$ and $\mathsf u_i^+$ be the uniform probabilities on $E_{m_-}(y_i)$ and on $E_{m_+}(y_i)$, and let
\[
  \mathsf t_i(J)=\frac1{a_m}G_J(\mathsf u_i^-,\mathsf u_i^+),\qquad\mathsf K_s(i,J)=\mathsf K_s(y_i,J).
\]
The number $\mathsf t_i(J)$ tells us how well the two sides of $E_i$ are connected in the graph $J$. Note that $E_{m_-}(y_i)\subset B(y_i,m)$, and that $E_{m_+}(y_i)$ lies outside $B(y_i,8m)$ and inside $B(y_i,d/4)$ if $N$ is large.

\begin{lemma}\label{lem:wproduct}
There are constants $C_1,p$ with the following property. Let $K\ge1$ with $C_1K^pa_d/a_{m_+}\le\frac12$, and let $\mathcal I$ be a set of indices $i$ with $\mathsf K_{m_-}(i,J)\le K$ and $\mathsf K_{m_+}(i,J)\le K$. Then
\begin{equation}\label{eq:wproduct}
  \mathsf w(J)\le\prod_{i\in\mathcal I}C_1K^p\,\mathsf t_i(J).
\end{equation}
\end{lemma}

\begin{proof}
By \cref{lem:severalboxes} it is enough to show that $q_{J_i}(g_i,S_i)\le C_1K^p\mathsf t_i(J)$ for $i\in\mathcal I$, where $J_i$ is the graph $J$ restricted to $B(y_i,d)$ in which the remaining vertices of $\partial B(y_i,d)$ are identified to a vertex $g_i$. We omit the index $i$ and write $J^{\rm w}$ for this graph. Let $\mathsf h(x)=G_{J^{\rm w}}(x,g)$. We claim that for $x,y\in B(y_i,d/4)$
\begin{equation}\label{eq:wiredJ}
  \mathsf h(x)\le C\sqrt{a_d},\qquad G_{J}(x,y)\le G_{J^{\rm w}}(x,y)\le G_J(x,y)+\mathsf h(x)\mathsf h(y).
\end{equation}
The first bound follows from \cref{prop:onearm} if the deleted vertices are restored. For the second one we identify the vertices of $\partial B(y_i,d)$ in the whole graph $J$; this increases the correlation, and after that the exterior has no influence. For the third one let $g$ have the spin $+1$. By \ref{I-DSS} the covariance of $\sigma_x$ and $\sigma_y$ is at most their correlation in the graph without $g$, and this is at most $G_J(x,y)$.

We want to apply \cref{lem:annulus,lem:crossing} to $J^{\rm w}$. Let $F^{\rm w}$ be the box $B(y_i,d)$ with an additional vertex $g$ that is joined to every vertex of $\partial B(y_i,d)$ by an edge with coupling $\Lambda$, and let $J^{\rm w}_\Lambda$ be the graph that remains when the vertices which do not belong to $J$ are deleted. This is a deletion of $F^{\rm w}$. As $\Lambda\to\infty$, all correlations of $J^{\rm w}_\Lambda$ converge to those of $J^{\rm w}$. The same is true for the probabilities $q(g,S)$:
a current on an edge with coupling $\Lambda$ is positive with probability tending to one, and given its parity the weight $\cosh\Lambda$ or $\sinh\Lambda$ does in the limit not depend on the parity. So we may use the lemmas for $\Lambda\to\infty$. As in \eqref{eq:wiredJ} $G_{F^{\rm w}}\le G_F+Ca_d$ on $B(y_i,d/4)$. Hence the losses for $J^{\rm w}$ with respect to $F^{\rm w}$ exceed those for $J$ with respect to $F$ at most by $Ca_d$, and the loss indices for the
scales $m_\pm$ are at most $K+C$.

By \cref{lem:annulus} for the annulus $E_{m_+}$ and by \eqref{eq:wiredJ}
\[
  \mathsf h(\mathsf u^-)\le\frac{CK^p}{a_{m_+}}\,G_{J^{\rm w}}(\mathsf u^-,\mathsf u^+)\,\mathsf h(\mathsf u^+)\le\frac{CK^p}{a_{m_+}}\bigl[G_J(\mathsf u^-,\mathsf u^+)+\mathsf h(\mathsf u^-)\mathsf h(\mathsf u^+)\bigr]\mathsf h(\mathsf u^+).
\]
Since $\mathsf h(\mathsf u^+)^2\le Ca_d$, the assumption on $K$ allows us to absorb the second term, if $C_1$ is large enough. So $\mathsf h(\mathsf u^-)\le CK^pa_{m_+}^{-1}\sqrt{a_d}\,a_m\mathsf t(J)$. Now we use \cref{lem:crossing} for the annulus $E_{m_-}$ and $T=\{g\}$. Since $q_{J^{\rm w}}(x,\{g\})=\mathsf h(x)^2$,
\[
  q_{J^{\rm w}}(g,S)\le\frac{CK^p}{a_{m_-}}\sum_x\mathsf u^-(x)\,\mathsf h(x)^2\le\frac{CK^p}{a_{m_-}}\sqrt{a_d}\,\mathsf h(\mathsf u^-)\le CK^{2p}\,\frac{a_d\,a_m}{a_{m_-}a_{m_+}}\,\mathsf t(J)\le CK^{2p}\,\mathsf t(J).
\]
We replace $2p$ by $p$.
\end{proof}

\begin{proof}[Proof of \cref{prop:visits}]
Let $\mathsf d=(p_0+20)\log N$.

\step{Volume near many of the points} Let $\mathcal A$ be a set of at least $k/4$ indices, and $q=\abs{\mathcal A}$. Let $h=\floor{\eta m}$, where $\eta\in(0,1)$ will be chosen depending on $p_0$ and $N$. We claim that
\begin{equation}\label{eq:Zbound}
  \mathsf Z\coloneqq\int\ind{\cC\cap S_i\neq\emptyset\ \forall i}\exp\Bigl(-\sum_{i\in\mathcal A}\frac{\abs{\cC\cap E_i}}{\chi_h}\Bigr)dW_{ab}^F\le e^{-\mathsf dk},
\end{equation}
if $m$ is large enough. We use the random deletion of \cref{sec:randomdeletion} with $J=F$: the clocks are at the vertices of $E_i$, $i\in\mathcal A$, and run until the time $1/\chi_h$. We treat the annuli $E_i$ one after the other in a fixed order. In the step that belongs to $E_i$ we reveal the numbers $\mathsf A_x$ for all $x\in E_i$, also for those $x$ that have been deleted before, and we delete those components of the remaining currents that contain a point $x\in E_i$ with $\mathsf A_x=1$. Let $\cG_i$ be the information that is available before this step: it consists of
the numbers $\mathsf A_x$ for the points $x$ of the annuli that have been treated before, and of the components that have been deleted so far with the currents inside them. The numbers $\mathsf A_x$ for the points of $E_i$ and of the later annuli do not belong to $\cG_i$. After the last step we have found the complete record of \cref{sec:randomdeletion}. Let $\PP_0$ be its law. Let $J_i^-$ and $J_i^+$ be the graphs before and after the step that belongs to $E_i$, and let $J_*$ be the final graph. By \cref{lem:survival} $\mathsf Z=\E_0\mathsf w(J_*)$. Suppose that \eqref{eq:Zbound} is false. Let
$\PP_*$ be the law with density $\mathsf w(J_*)/\mathsf Z$ with respect to $\PP_0$. Since $\mathsf w\le1$,
\begin{equation}\label{eq:P0Pstar}
  \PP_0(\cdot)\ge\mathsf Z\,\PP_*(\cdot)\ge e^{-\mathsf dk}\,\PP_*(\cdot).
\end{equation}

\emph{The loss indices.} We show that with $\PP_*$-probability at least $\frac34$
\begin{equation}\label{eq:lossestotal}
  \sum_{i\in\mathcal A}\bigl[\mathsf K_m(i,J_i^-)+\mathsf K_{m_-}(i,J_*)+\mathsf K_{m_+}(i,J_*)\bigr]\le C_2(\mathsf d+1)k .
\end{equation}
By \cref{lem:survival} we can generate the record under $\PP_*$ by first choosing $\cC$ with the weight in \eqref{eq:Zbound}, divided by $\mathsf Z$, and then performing the procedure on $F-\cC$. First consider the same sum with $F-\cC$ in place of the three graphs. The density of the law of $\cC$ with respect to $W^F_{ab}$ is at most $e^{\mathsf dk}$. By \eqref{eq:Hm} and \cref{lem:expmoments2}, applied to the sum of the three matrices that belong to $E_m,E_{m_\pm}$, the sum is larger than
$\frac12C_2(\mathsf d+1)k$ with probability at most $\frac18$ if $C_2$ is large. Now we add the losses that are due to the deletions in $F-\cC$. For the first term in \eqref{eq:lossestotal} only the clocks in the annuli $E_j$ that have been treated before $E_i$ have been used, and they have distance at least $m$ from $E_i$. For the other two terms all clocks have been used, also those in $E_i$ and in the later annuli. They have distance at least $m_-$ from $E_{m_-}(y_i)$ and at least $m_+$ from $E_{m_+}(y_i)$. So by \eqref{eq:qJ}, given $\cC$, the expected additional loss in every entry is at most $Ca_m$, $Ca_{m_-}$ and $Ca_{m_+}$, and the expectation of the sum increases at most by $Ck$. By Markov's inequality this gives the
remaining probability $\frac18$. If $\cC$ is not deleted, the losses are smaller.

\emph{Good steps.} Let $K=C_3(\mathsf d+1)$. If $C_3$ is large, then \eqref{eq:lossestotal} implies that for at least $\frac34q$ indices $i\in\mathcal A$ all three numbers in the bracket are at most $K$. Since $K\le C_{p_0}\log N$ and $a_d/a_{m_+}\le C/N$, \cref{lem:wproduct} can be applied for large $N$. Fix $N$, and choose $\delta>0$ with $C_1K^p\delta\le e^{-32(\mathsf d+1)}$. If $\mathsf t_i(J_*)<\delta$ for at least $\frac q4\ge\frac k{16}$ of these indices, then
$\mathsf w(J_*)\le e^{-2(\mathsf d+1)k}$, and this event has the $\PP_*$-probability at most $e^{-2(\mathsf d+1)k}/\mathsf Z\le e^{-2}$. Since $\mathsf t_i(J_i^+)\ge\mathsf t_i(J_*)$, we conclude that with $\PP_*$-probability at least $\frac12$ there are at least $q/2$ indices $i\in\mathcal A$ with
\begin{equation}\label{eq:goodstep}
  \mathsf K_m(i,J_i^-)\le K\qquad\text{and}\qquad\mathsf t_i(J_i^+)\ge\delta .
\end{equation}

\emph{Contradiction.} Under $\PP_0$, given $\cG_i$, the two currents on $J_i^-$ are independent and sourceless, for the same reason as at the end of the procedure in \cref{sec:randomdeletion}. Moreover the clocks in $E_i$ have not been used before, so they are independent of these currents and of $\cG_i$. The graph $J_i^-$ and the number $\mathsf K_m(i,J_i^-)$ are functions of $\cG_i$. If $\mathsf K_m(i,J_i^-)\le K$, we can apply \cref{lem:volume} to the graph $J_i^-$, the annulus $E_i$ and the functions $\mathsf u_i^\pm$, whose energies and whose potentials on $E_i$ are at most $Ca_m$ by \eqref{eq:localG}: the conditional expectation of $G_{J_i^+}(\mathsf u_i^-,\mathsf u_i^+)$ given $\cG_i$ is at most $C_K(h/m)^ca_m$. By Markov's inequality the conditional probability of \eqref{eq:goodstep} is at most $\varpi=C_K\eta^c/\delta$. So the
$\PP_0$-probability that \eqref{eq:goodstep} holds for at least $q/2$ indices is at most $2^q\varpi^{q/2}$. On the other hand it is at least $\frac12e^{-\mathsf dk}$ by \eqref{eq:P0Pstar}. Since $q\ge k/4$, this is impossible if $\eta$ has been chosen small enough. So \eqref{eq:Zbound} is true.

Now let $\alpha=\alpha(p_0,N)>0$ be such that $\alpha\chi_m\le\chi_h$ for all large $m$. Consider the event that $\cC$ meets all sets $S_i$, and that $\abs{\cC\cap E_i}<\alpha\chi_m$ for at least $k/4$ indices. For a given set $\mathcal A$ of such indices the exponential in \eqref{eq:Zbound} is at least $e^{-k}$. Summing over $\mathcal A$ we see that the mass of the event is at most $2^ke^{k}e^{-\mathsf dk}\le\frac12N^{-p_0k}$.

\step{Potential near many of the points} Let $0<\xi<3-2b_+$. For $j\ge0$ with $b=2^{-j}m\ge1$ consider the dyadic cubes of side $b$ that meet $E_i$. There are at most $C2^{3j}$ of them. We call $i$ exceptional if for some $j$ one of these cubes, $B$, satisfies $\abs{\cC\cap B}>H_02^{\xi j}\chi_b$. Suppose that there are at least $k/4$ exceptional indices. For each of them we choose such a cube and apply \cref{lem:expmoments2} with the matrices in \eqref{eq:Hdiag}. Summing over all
choices we see that the mass of this event is at most
\[
  \sum_{l\ge k/4}\binom kl\Bigl(C\sum_{j\ge0}2^{3j}e^{-cH_02^{\xi j}}\Bigr)^l\le\tfrac12N^{-p_0k},
\]
if $H_0$ is large enough, depending on $p_0$ and $N$. If $i$ is not exceptional and $x\in E_i$, we sum over dyadic shells around $x$. The part of $\cC\cap E_i$ at distance of order $b\le m$ from $x$ is covered by a bounded number of cubes of side $b$. Hence
\[
  \sum_{y\in\cC\cap E_i}G(x,y)\le C\sum_{j:\,b=2^{-j}m\ge1}H_02^{\xi j}\chi_ba_b=CH_0\sum_j2^{\xi j}\,b^3a_b^2\le C'H_0\,m^3a_m^2 ,
\]
because $b^3a_b^2\le C(b/m)^{3-2b_+}m^3a_m^2$. So with $H=C'H_0$ the second condition in \eqref{eq:volumetest} is satisfied.

If at least $k/2$ tests are not passed, then one of the two events occurs. This proves \eqref{eq:visits}.
\end{proof}

\subsection{Hitting a set}
\label{sec:clearannulus}

This subsection is devoted to the proof of \cref{prop:hitting}. We need to know how the two-point function depends on deletions near one of its arguments. The next lemma says that it factorises, up to constants.

\begin{lemma}\label{lem:clearannulus}
There is a constant $\Lambda_0$ with the following property. Let $s\ge1$ be an integer and $\Lambda\ge\Lambda_0s$. Let $J^{\rm in}$ and $J^{\rm out}$ be deletions of $F$, where only vertices in $B(z,s-1)$ and only vertices outside $B(z,\Lambda)$ are deleted, respectively, and let $J$ be the graph in which both sets are deleted. For $x\in B(z,s-1)$ and a vertex $a$ outside $B(z,\Lambda)$ let
\[
  \alpha_x=\frac1{a_s}\,G_{J^{\rm in}}(x,z+2se_1),\qquad h_a=G_{J^{\rm out}}(z,a).
\]
Then $G_J(x,a)\asymp\alpha_xh_a$.
\end{lemma}

The constants in the comparison do not depend on the sizes of $\alpha_x$ and $h_a$, which may be very small.

\begin{proof}
Let $z=0$ and $t=\Lambda_1s$ with a large constant $\Lambda_1$; then $\Lambda/t$ has to be large. Let $E=B(2t)\setminus B(t-1)$ and $S=\partial B(\Lambda/2)$.

\step{Correlations in the clear region} All correlations $G_{J^{\rm in}}(y,y')$ with $y,y'\in E$ are at least $ca_t$, and those with $y,y'\in S$ are at least $ca_\Lambda$. This is true for $F$. By \cref{lem:prediction} the loss by the deletions in $B(s)$ is at most $2P_{B(s)}(y)P_{B(s)}(y')$. By \eqref{eq:massbound} an admissible function on $B(s)$ has $\ell^1$-norm at most $Ca_s^{-1/2}$. So the loss is at most $Ca_t^2/a_s$, or $Ca_\Lambda^2/a_s$, and we can absorb it if $\Lambda_1$ is large. If $S$ is
deleted in addition, the correlations in $E$ decrease at most by $Ca_\Lambda$ by \eqref{eq:PJS}. Inside $S$ the deletions far away have no influence. So $G_J(y,y')\ge ca_t$ for $y,y'\in E$.

\step{From the inside to the annulus} Let $x\in B(s-1)$. We can join $2se_1$ to every $y\in E$ by a chain of boxes with radius $cs$ whose number depends only on $\Lambda_1$ and whose enlargements by the factor $C_*$ do not meet $B(s-1)$. (For bounded $s$ we open a path of bounded length instead.) So the Harnack inequality \eqref{eq:harnack} gives $G_{J^{\rm in}}(x,y)\asymp\alpha_xa_t$ for $y\in E$, where the constants depend on $\Lambda_1$. Since $E$ separates $x$ from $S$, \eqref{eq:separation} and Step~1
yield for $w\in S$
\[
  G_{J^{\rm in}}(x,w)\le2P_E^{J^{\rm in}}(x)\,P_E^{J^{\rm in}}(w)\le\frac C{\sqrt{a_t}}\,\alpha_xa_t\cdot\frac C{\sqrt{a_t}}\,a_\Lambda=C\alpha_xa_\Lambda .
\]
Hence the deletion of $S$ decreases $G_{J^{\rm in}}(x,y)$, $y\in E$, at most by $2P_S(x)P_S(y)\le C\alpha_xa_\Lambda$, and this is at most half of it if $\Lambda/t$ is large. Since $G_J(x,y)$ lies between the values with and without $S$, we get $G_J(x,y)\asymp\alpha_xa_t$ for $y\in E$.

\step{From the outside to the annulus} By the Harnack inequality in $J^{\rm out}$ we have $G_{J^{\rm out}}(a,y)\asymp h_a$ for $y\in B(2t)$. The deletions in $B(s-1)$ decrease it for $y\in E$ at most by $2P_{B(s)}(a)P_{B(s)}(y)\le Ca_s^{-1/2}h_a\cdot a_s^{-1/2}a_t=Ch_aa_t/a_s$. Since the constants in this step do not depend on $\Lambda_1$, this is at most half of $G_{J^{\rm out}}(a,y)$ if $\Lambda_1$ has been chosen large enough. So $G_J(a,y)\asymp h_a$ for $y\in E$.

\step{Conclusion} The set $E$ separates $x$ from $a$. So $G_J(x,a)\le2P_E^J(x)P_E^J(a)\le C\alpha_xh_a$. For the lower bound consider the function $u_E(\cC)$ under $W_{xa}^J$. By \eqref{eq:moments} its first moment is at least $c\alpha_xa_th_a$ and its second moment at most $C\alpha_xa_t\cdot a_t\cdot h_a$. By the Cauchy--Schwarz inequality the total mass $G_J(x,a)$ is at least $c\alpha_xh_a$.
\end{proof}

\paragraph{What remains after a hit}
Let $T\subseteq B(z,s)$ with an integer $s\ge1$, let $l=32s$, and let $v$ be a vertex with $\abs{v-z}\ge16l$. We now compare $G_F(v,x)$ for points $x$ near $z$ with the number $g=G(v,z)$. So the region in which $F$ is homogeneous has to contain the boxes that are needed for the whole distance between $v$ and $z$. We suppose that
\[
  \abs{v-z}\le2c_6R\qquad\text{and}\qquad F\text{ is homogeneous in }B(z,10C_*\abs{v-z}),
\]
where $C_*$ is the constant of \cref{prop:local}. Then $G_F(v,x)\asymp g$ for $\abs{x-z}\le\frac12\abs{v-z}$ by \eqref{eq:localG}. It would not be sufficient that $F$ is homogeneous near $z$ and near $v$: if an additional edge with coupling $\beta$ joins a point at a fixed distance from $z$ to a point at a fixed distance from $v$, then $G_F(v,z)$ is bounded from below by a constant, whereas $g\asymp a_{\abs{v-z}}$ is small if $\abs{v-z}$ is large.

Let $q=q_F(v,T)>0$. We also assume that for some $L_0\ge1$
\begin{equation}\label{eq:regularhit}
  q_F(x,T)\le L_0\Bigl(\frac{a_l}g\Bigr)^2q\qquad\text{for }l\le\abs{x-z}\le7l .
\end{equation}
It says that the quotient of the probabilities of hitting $T$ from $x$ and from $v$ is at most as large as if $T$ were a single point, up to the factor $L_0$. Let $\cC_v$ be the component of $v$ in the sum of two independent sourceless currents on $F$, and let $\E_*$ be the expectation given that $\cC_v$ meets $T$.

\begin{lemma}\label{lem:lossafterhit}
Under the assumption \eqref{eq:regularhit} we have $\E_*\mathsf K_l(z,F-\cC_v)\le C(1+\sqrt{L_0})$. Moreover, if $16l\le t\le\abs{v-z}$, then the conditional probability, given that $\cC_v$ meets $T$, that a component different from $\cC_v$ meets $T$ and $\partial B(z,t)$ is at most $C(1+\sqrt{L_0})(l/t)^c$.
\end{lemma}

\begin{proof}
Let $z=0$. We order $T$. For $i\in T$ let $J_i$ be the graph that remains when the components of all points of $T$ that precede $i$ have been deleted. Given this, $i$ is the first point of $T$ in $\cC_v$ with the conditional probability $G_{J_i}(v,i)^2$. This is zero if $v$ or $i$ has been deleted, or if $v$ and $i$ are not joined by a path of edges of $J_i$ with positive coupling. So below we only consider the realisations of $J_i$ with $G_{J_i}(v,i)>0$; then there are currents on $J_i$ with the sources $vi$ and positive weight.

\step{The loss by the deletion of $\cC_v$} Let $J=J_i$. By switching, the event that $v$ and $i$ are joined by two sourceless currents on $J$ corresponds to pairs of currents which both have the sources $vi$; let $W^J_{vi,vi}$ be the corresponding measure, with total mass $G_J(v,i)^2$. We claim that for all $x,y$
\begin{equation}\label{eq:doublesource}
\begin{aligned}
  \int\bigl[G_J(x,y)-G_{J-\cC_v}(x,y)\bigr]dW^J_{vi,vi}&=\int\bigl[G_J(v,i)^2-G_{J-\cC}(v,i)^2\bigr]dW_{xy}^J(\cC)\\
  &\le2\,G_J(v,i)\,G_J(v,x)\,G_J(i,y).
\end{aligned}
\end{equation}
Consider two disjoint components $C_1\ni v,i$ and $C_2\ni x,y$ of $n_1+n_2$, where both currents have the sources $vi$ in $C_1$, and the sources in $C_2$ are $xy$ for $n_1$ and $\emptyset$ for $n_2$. The total mass of these configurations is equal to the integral of $G_{J-\cC_v}(x,y)$ on the left side, and also to the integral of $G_{J-\cC}(v,i)^2$ on the right side. This proves the equality. It holds for every finite graph $J$ without field and all vertices $v,i$ of $J$; if $G_J(v,i)=0$, both sides are zero. By \eqref{eq:lossJ} the right integral is at most
$2G_J(v,i)\int d_\cC(v,i)dW^J_{xy}=2G_J(v,i)\cJ_J(x,y,v,i)$, and $\cJ_J(x,y,v,i)\le G_J(v,x)G_J(i,y)$ by \cref{lem:switching}.

Let $x,y$ lie in the annulus $\frac32l\le\abs\cdot\le\frac{13}2l$. Then $G_J(v,x)\le Cg$. We sum \eqref{eq:doublesource} over $i$ and take the expectation over $J_i$. By \eqref{eq:outer}, \cref{lem:QJT} and \eqref{eq:regularhit} we get at most
\[
  Cg\,\Theta_{F,T}(v,y)\le Cg\sqrt{q\,q_F(y,T)}\le C\sqrt{L_0}\,a_l\,q .
\]
So, given that $\cC_v$ meets $T$, the expected loss at $(x,y)$ that arises when $\cC_v$ is deleted from $J_i$, where $i$ is the first point of $T$ in $\cC_v$, is at most $C\sqrt{L_0}a_l$.

\step{The loss by the other components} Now we reveal $\cC_v$ first. Let $D=F-\cC_v$. The remaining currents on $D$ are independent and sourceless. Let $\mathsf B$ be the union of all their components that meet $T$. For $0\le\alpha\le\frac12$ let $E(\alpha)$ be the annulus $\{(2-\alpha)l\le\abs\cdot\le(6+\alpha)l\}$, and for a deletion $J$ of $F$ let
\[
  \mathsf X(\alpha;J)=\frac1{a_l}\sum_{b\le l\text{ dyadic}}\Bigl(\frac bl\Bigr)^{\zeta/2}\mathsf S_b(\alpha;J),\qquad\mathsf S_b(\alpha;J)=\Bigl(\frac bl\Bigr)^3\sum_{\substack{B\subseteq E(\alpha)\\\text{dyadic of side }b}}\Delta_J(B).
\]
Then $\mathsf K_l(0,J)-1\le\mathsf X(0;J)$. We claim that for $0\le\alpha<\alpha'\le\frac12$ and every $K_0\ge2$
\begin{equation}\label{eq:Xrecursion}
  \E\bigl[\mathsf X(\alpha;F-\mathsf B)\,\big|\,\cC_v\bigr]\le C_{K_0}(\alpha'-\alpha)^{-2}+\frac C{K_0}\,\mathsf X(\alpha';D).
\end{equation}
Let $h=(\alpha'-\alpha)l/64$. For cubes of side $b>h$ we use $\Delta_{F-\mathsf B}(B)\le Ca_b$. Their contribution to $\mathsf X$ is at most $Ca_l^{-1}\sum_{b>h}a_b\le C(l/h)^{3/2}$. Let $b\le h$, and let $y$ be a corner of $B$. We claim
\begin{equation}\label{eq:lossdyadic}
  \Delta_{F-\mathsf B}(B)\le Ca_h+C\sum_{\substack{b\le t\le4h\\t\text{ dyadic}}}a_t\,\ind{B(y,t)\cap\mathsf B\neq\emptyset} .
\end{equation}
If $\mathsf B$ has distance less than $2b$ from $y$, then $\Delta_{F-\mathsf B}(B)\le Ca_b$ is bounded by a term of the sum. If this distance is between $2b$ and $2h$, \cref{lem:prediction} and \eqref{eq:PJS} bound the loss by $Ca_t$ for a $t$ in the sum of the order of the distance. If it is larger, the loss is at most $Ca_h$.

If $B(y,t)\cap\mathsf B\ne\emptyset$, then there is a component of the sourceless currents on $D$ that joins $B(y,t)$ to $T$. The annulus $E_t(y)$ has a distance of order $l$ from $T$. So by \cref{lem:crossing} and \eqref{eq:qJ}, if $\mathsf K_t(y,D)\le1+K_0$, the conditional probability is at most $CK_0^pa_l/a_t$. In any case it is at most
\[
  CK_0^p\,\frac{a_l}{a_t}+\frac{\mathsf K_t(y,D)-1}{K_0} .
\]
We insert this into \eqref{eq:lossdyadic}. The term $Ca_h$ there contributes at most $Ca_h/a_l\le C(l/h)^{3/2}$ to $\mathsf X$. The contribution of the first term of the last bound is at most $C_{K_0}\sum_b(b/l)^{\zeta/2}(1+\log(l/b))\le C_{K_0}$. In the second term we insert the definition \eqref{eq:lossindex} of $\mathsf K_t(y,D)$. A cube of side $b'\le t$ belongs to the annuli $E_t(y)$ of at most $C(t/b)^3$ cubes of side $b$ with corners $y$, and it lies in $E(\alpha')$ by the choice of $h$. So the contribution to $\mathsf S_b(\alpha;F-\mathsf B)$ is at most
\[
  \frac C{K_0}\sum_{b\le t\le4h}\ \sum_{b'\le t}\Bigl(\frac{b'}t\Bigr)^\zeta\mathsf S_{b'}(\alpha';D).
\]
We multiply by $(b/l)^{\zeta/2}$ and sum over $b\le t$; this gives the factor $C(t/l)^{\zeta/2}$. The sum over $t\ge b'$ of $(t/l)^{\zeta/2}(b'/t)^\zeta$ is at most $C(b'/l)^{\zeta/2}$. So we obtain $CK_0^{-1}\mathsf X(\alpha';D)$, and \eqref{eq:Xrecursion} is proved.

\step{Conclusion} If $i$ is the first point of $T$ in $\cC_v$, the components that are deleted in $J_i$ are contained in $\mathsf B$. Hence $F-\mathsf B\subseteq J_i$ and $J_i-\cC_v\subseteq D$, and
\[
  G_F-G_D\le(G_F-G_{F-\mathsf B})+(G_{J_i}-G_{J_i-\cC_v}).
\]
The sum of the coefficients in $\mathsf X$ is at most $C/a_l$. By Step~1 and \eqref{eq:Xrecursion}
\[
  \E_*\mathsf X(\alpha;D)\le C_{K_0}(\alpha'-\alpha)^{-2}+C\sqrt{L_0}+\frac C{K_0}\,\E_*\mathsf X(\alpha';D).
\]
We choose $K_0$ with $C/K_0\le\frac18$ and iterate this with $\alpha_j=\frac12(1-2^{-j})$. Since $(\alpha_{j+1}-\alpha_j)^{-2}=4^{j+2}$, the series converges. The remainder tends to zero, because $\mathsf X$ is bounded for a fixed graph. This proves the first statement.

For the second statement let $D=F-\cC_v$. If $\mathsf K_l(0,D)\le(t/l)^{1/(2p)}$, then by \cref{lem:crossing} and \eqref{eq:qJ} the conditional probability that a component on $D$ joins $T$ to $\partial B(t)$ is at most $C(t/l)^{1/2}a_t/a_l\le C(l/t)^{1/2}$. By Markov's inequality and the first statement the opposite inequality has conditional probability at most $C(1+\sqrt{L_0})(l/t)^{1/(2p)}$.
\end{proof}

\begin{lemma}[Hitting two sets]\label{lem:twohits}
For every $L_0$ there are constants $c_{L_0}>0$ and $C_{L_0}$ with the following property. Let $T_1\subseteq B(z_1,s)$ and $T_2\subseteq B(z_2,s)$ with an integer $s\ge1$. Let $d=\abs{z_1-z_2}\ge C_{L_0}s$, and let $2d\le\abs{v-z_i}\le2c_6R$ for $i=1,2$. Suppose that $F$ is homogeneous in $B(z_i,10C_*\abs{v-z_i})$ for $i=1,2$, and that \eqref{eq:regularhit} holds for both sets. Then
\begin{equation}\label{eq:twohits}
  \PP(\cC_v\cap T_1\neq\emptyset,\ \cC_v\cap T_2\ne\emptyset)\ge c_{L_0}\,\frac{a_d}{G(v,z_1)^2}\;q_F(v,T_1)\,q_F(v,T_2).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that $q_F(v,T_1)$ and $q_F(v,T_2)$ are positive; otherwise the right side of \eqref{eq:twohits} is zero. Let $t$ be a large integer multiple of $s$, such that the second bound in \cref{lem:lossafterhit} is at most $\frac12$, and let $d/t$ be large. Order both sets. For $x\in T_1$ let $\mathsf A_x$ be the union of the components of the points of $T_1$ that precede $x$, and $D_x=F-\mathsf A_x$; for $y\in T_2$ we define $\mathsf A_y$ and $D_y$ in the same way. Decomposing with respect to the first point of $T_1$ in $\cC_v$ we get from \cref{lem:lossafterhit}
\begin{equation}\label{eq:confinedhits}
  \sum_{x\in T_1}\E\bigl[\ind{\mathsf A_x\subseteq B(z_1,t)}\,G_{D_x}(v,x)^2\bigr]\ge\tfrac12q_F(v,T_1),
\end{equation}
because a component that contains a preceding point and leaves $B(z_1,t)$ is different from $\cC_v$. The same is true for $T_2$.

Fix $x\in T_1$, $y\in T_2$ and possible values $A_1\subset B(z_1,t)$, $A_2\subset B(z_2,t)$ of $\mathsf A_x,\mathsf A_y$, together with the currents inside. The joint probability of these values, divided by the product of their probabilities, is
\[
  \Bigl(\frac{Z_{F-A_1-A_2}\,Z_F}{Z_{F-A_1}\,Z_{F-A_2}}\Bigr)^2\ge1
\]
by \cref{lem:inducedZ}. We only consider values with $x\notin A_1$ and $y\notin A_2$, because the other ones do not contribute to the sums in \eqref{eq:confinedhits}. Let $D=F-A_1-A_2$. The boxes $B(z_1,t)$ and $B(z_2,t)$ are disjoint and do not contain $v$. So $v$, $x$ and $y$ are vertices of $D$. Given these values, the remaining currents on $D$ are sourceless, and we claim that the conditional probability that $v$, $x$ and $y$ belong to the same component is at least $G_D(v,x)G_D(v,y)G_D(x,y)$. By switching, this probability is $W^D_{vx,vx}(y\in\cC)$. Since $G_D(y,y)-G_{D-\cC}(y,y)=\ind{y\in\cC}$, the equality in \eqref{eq:doublesource} shows that it is equal to
\begin{align*}
  \int\bigl[G_D(v,x)^2-G_{D-\cC}(v,x)^2\bigr]dW^D_{yy}(\cC)&\ge G_D(v,x)\int d_\cC(v,x)\,dW^D_{yy}\\
  &=G_D(v,x)\,G_D(v,y)\,G_D(y,x),
\end{align*}
where the last step is \cref{lem:loss2}.

Now we compare the three factors with correlations in $D_x$ and $D_y$. Let $g=G(v,z_1)\asymp G(v,z_2)$, and let $\alpha_x=a_{2t}^{-1}G_{D_x}(x,z_1+4te_1)$, $\alpha_y=a_{2t}^{-1}G_{D_y}(y,z_2+4te_1)$. By \cref{lem:clearannulus} for the box $B(z_1,2t)$ and the outer radius $d/2$ we have $G_{D_x}(v,x)\asymp g\alpha_x$. The set $A_2$ changes the correlation of $v$ and $z_1$ in $F$ only by $Cga_d/a_t$, by \cref{lem:prediction} and \eqref{eq:massbound}; so also $G_D(v,x)\asymp g\alpha_x$ if $d/t$ is
large. In the same way $G_D(v,y)\asymp G_{D_y}(v,y)\asymp g\alpha_y$. Applying \cref{lem:clearannulus} twice, first at $x$ and then at $y$, we get $G_D(x,y)\asymp\alpha_x\alpha_ya_d$. Hence
\[
  G_D(v,x)G_D(v,y)G_D(x,y)\ge c\,a_dg^2\alpha_x^2\alpha_y^2\ge c'\,\frac{a_d}{g^2}\,G_{D_x}(v,x)^2\,G_{D_y}(v,y)^2 .
\]
For different pairs $(x,y)$ the events that $x$ and $y$ are the first points of $T_1$ and $T_2$ in $\cC_v$ are disjoint. We sum over $x$, $y$ and the values of $\mathsf A_x,\mathsf A_y$ and use \eqref{eq:confinedhits} for both sets.
\end{proof}

\begin{proof}[Proof of \cref{prop:hitting}\ref{hit:cap}]
Fix $F$ and $r_*$. Let $\mathsf R$ be the supremum, over all admissible $v,z,s$ and all nonempty sets $T$, of the quotient $q_F(v,T)/(G(v,z)^2\capa(T))$. It is finite. We have to bound it by a constant that does not depend on $F$ and $r_*$. All constants below are independent of $F$, $r_*$ and $\mathsf R$.

Let $v,z,s$ be admissible and $w\in B(z,s)$. Then $\abs w\le2r_*$ and $\abs{v-w}\le2r_*\le2c_6R$. So if the constant $C$ in the proposition is large enough, $F$ is homogeneous in $B(w,10C_*\abs{v-w})$. Therefore $G_F(v,x)\asymp G(v,z)$ for $x\in B(z,8s)$, and the assumptions on the graph in \cref{lem:twohits} are satisfied for all centres $w\in B(z,s)$. We use this below without further mention. If $T=\{x\}$, then $q_F(v,T)=G_F(v,x)^2\le CG(v,z)^2$. So let $T$ have at least two points. Then $s\ge1$. Let $g=G(v,z)$.

\step{A tree of cubes} Let $B_0\supseteq T$ be a cube whose side is a power of two and at most $6s$. We divide it successively into eight cubes of half the side, down to single points. The eight cubes of the next generation are called the children of a cube. For a cube $B$ of this family with $T_B=T\cap B\neq\emptyset$ let $u_B=g^{-2}q_F(v,T_B)>0$. We have
\begin{equation}\label{eq:uB}
  u_B\le\frac C{a_b}\qquad\text{if }B\text{ has side }b .
\end{equation}
To see this, let first $b\ge8$, and divide $B$ into $8^3$ cubes of side $t=b/8$. Let $B^\circ$ be one of them with $T_{B^\circ}\ne\emptyset$, and let $w\in T_{B^\circ}$. So $T_{B^\circ}\subseteq B(w,t)$. Since $T\subseteq B(z,s)$ and $\abs{v-z}\ge16s$, we have $\abs{v-w}\ge15s$, and $8t=b\le6s$. Hence $v$ lies outside $B(w,8t)$, and we can apply \cref{lem:crossing} with $J=F$ to the annulus $E_t(w)$, the set $T_{B^\circ}$ and the exterior set $\{v\}$. The points $x\in E_t(w)$ have distance at most
$6t\le\frac92s$ from $w$. So $\abs{x-v}$ is comparable with $\abs{z-v}$, and $q_F(x,\{v\})=G_F(x,v)^2\le Cg^2$. It follows that $q_F(v,T_{B^\circ})\le Cg^2/a_t$. We sum over the $8^3$ cubes and use $a_t\asymp a_b$. If $b<8$, then \eqref{eq:visit1} gives $q_F(v,T_B)\le\sum_{x\in T_B}G_F(v,x)^2\le C\,8^3g^2$, and $a_b\le27$.

Let $\alpha\in(0,1)$ be a small constant. We \emph{stop} at single points and at cubes $B$ with $u_B\le\alpha\mathsf R\capa(T_B)$. A cube is \emph{active} if $T_B\neq\emptyset$ and if neither $B$ nor a cube that contains $B$ is a cube where we stop. We define a measure $\rho$ on $T$ with total mass $u_{B_0}$. If $B$ is active, its mass is distributed among the children $B'$ with $T_{B'}\neq\emptyset$ proportionally to $u_{B'}$. If we stop at $B$, we distribute the mass of $B$ according to the probability that
minimises the energy on $T_B$. For active cubes and for those where we stop let $\theta_B=\rho(B)/u_B$. So $\theta_{B_0}=1$. Let $B$ be active, and let $\Sigma_B$ be the sum of $u_{B'}$ over its children, and $e_B=\Sigma_B-u_B$. Since $u_{B'}\le u_B\le\Sigma_B$, all children have the same value $\theta_{B'}=\theta_Bu_B/\Sigma_B\in[\frac18\theta_B,\theta_B]$. Moreover $e_B\ge0$, and
\[
  \sum_{B'}\rho(B')(\theta_B-\theta_{B'})=\rho(B)\,\theta_B\,\frac{e_B}{\Sigma_B}=\theta_B^2e_B\,\frac{u_B}{\Sigma_B}\ge\tfrac18\,\theta_B^2e_B .
\]
We sum over the active cubes. On the left side the differences telescope along the sequence of cubes that contain a given point. So
\begin{equation}\label{eq:thetasum}
  \sum_{B\text{ active}}\theta_B^2e_B\le8u_{B_0}.
\end{equation}

\step{The energy of $\rho$} Let $\mathcal E=\sum_Ba_{b(B)}\rho(B)^2$, where the sum is over all cubes of the tree, including those below the cubes where we stop, and $b(B)$ is the side of $B$. Then
\begin{equation}\label{eq:energytree}
  G(\rho,\rho)\asymp\mathcal E .
\end{equation}
For two points the sum of $a_b$ over the cubes that contain both of them is at most $C$ times their correlation, because $a_b$ decreases at least like $b^{-1}$. Conversely, divide the pairs of points according to their distance. Two points at distance of order $b$ lie in the same cube of side $b$ or in neighbouring ones, and $2\rho(B)\rho(B')\le\rho(B)^2+\rho(B')^2$. This gives \eqref{eq:energytree}. The cubes where we stop and the cubes inside them contribute to $\mathcal E$ at most
$C(1+\alpha\mathsf R)u_{B_0}$. Indeed, by \eqref{eq:energytree} for the restriction of $\rho$ to such a cube $B$, the contribution is at most $C\rho(B)^2/\capa(T_B)=C\rho(B)\theta_Bu_B/\capa(T_B)$. This is at most $C\alpha\mathsf R\rho(B)$ if $u_B\le\alpha\mathsf R\capa(T_B)$, and at most $C\rho(B)$ for a single point by \eqref{eq:uB}.

\step{Pairs of descendants} Let $k_0<k_1$ be integers; first $k_0$ and then $k_1$ will be chosen large. For an active cube $B$ of side $b$ we expand $\rho(B)^2$ as a sum over ordered pairs of cubes in the generation $k_1$ below $B$, where a branch ends earlier if we stop. Pairs in which one of the cubes is a cube where we stop contribute to $\mathcal E$ at most $Ck_1u_{B_0}$: by \eqref{eq:uB} $a_b\rho(B)\le a_bu_B\le C$, and every cube where we stop is used by at most $k_1$ cubes $B$. Let $B',B''$ be two
active cubes in the generation $k_1$ below $B$, and choose $x'\in T_{B'}$, $x''\in T_{B''}$.

If $\abs{x'-x''}<2^{-k_0}b$, then these points lie in the same or in neighbouring cubes of side $2^{-k_0}b$. Since $a_b\le C2^{-k_0}a_{2^{-k_0}b}$, the sum of the corresponding terms over all $B$ is at most $C2^{-k_0}\mathcal E$. We choose $k_0$ such that this is at most $\frac12\mathcal E$.

Let $\abs{x'-x''}\ge2^{-k_0}b$, and $s'=2^{-k_1}b$. Since $B'$ is active, $\mathsf R\capa(T_{B'})<u_{B'}/\alpha$. For $32s'\le\abs{x-x'}\le224s'$ we can use the definition of $\mathsf R$ for the set $T_{B'}\subseteq B(x',s')$ and the point $x$, if $k_1$ is so large that $224s'\le s$. This gives
\[
  q_F(x,T_{B'})\le Ca_{32s'}^2\,\mathsf R\capa(T_{B'})\le\frac C\alpha\,a_{32s'}^2\,u_{B'}=\frac C\alpha\,\frac{a_{32s'}^2}{g^2}\,q_F(v,T_{B'}).
\]
So \eqref{eq:regularhit} holds for $T_{B'}$ with $L_0=C/\alpha$, and also for $T_{B''}$. The distance of $x'$ and $x''$ is at most $2s$, and their distance from $v$ is at least $15s$. If $k_1$ is large enough, depending on $\alpha$ and $k_0$, \cref{lem:twohits} yields
\begin{equation}\label{eq:pairbound}
  a_b\,\rho(B')\rho(B'')\le a_b\,\theta_B^2\,u_{B'}u_{B''}\le\frac{C_\alpha\theta_B^2}{g^2}\,\PP(\cC_v\text{ meets }T_{B'}\text{ and }T_{B''}).
\end{equation}
If $\cC_v$ meets both sets, then the number of the sets $T_{\tilde B}$ that are hit, where $\tilde B$ runs through the cubes at the ends of the branches below $B$, exceeds the indicator function of $\{\cC_v\cap T_B\neq\emptyset\}$ by at least one. This excess is the sum of the corresponding excesses at the active cubes in between. So the probability in \eqref{eq:pairbound} is at most $g^2\sum_{\tilde B}e_{\tilde B}$, where $\tilde B$ runs through the active cubes in the first $k_1$ generations, beginning with $B$.
Since $\theta_B\le8^{k_1}\theta_{\tilde B}$, and since every $\tilde B$ occurs for at most $k_1$ cubes $B$ and $8^{2k_1}$ pairs, \eqref{eq:thetasum} shows that these pairs contribute at most $C_{\alpha,k_1}u_{B_0}$ to $\mathcal E$.

\step{Conclusion} Altogether $\mathcal E\le\frac12\mathcal E+(C_{\alpha,k_1}+C\alpha\mathsf R)u_{B_0}$. The measure $\rho$ is supported in $T$ and has the mass $u_{B_0}$. Hence
\[
  \frac{u_{B_0}^2}{\capa(T)}\le G(\rho,\rho)\le C\mathcal E\le(C_{\alpha,k_1}+C_4\alpha\mathsf R)\,u_{B_0},
\]
where $C_4$ depends neither on $\alpha$ nor on $k_1$. So $q_F(v,T)\le g^2\capa(T)(C_{\alpha,k_1}+C_4\alpha\mathsf R)$, and by taking the supremum $\mathsf R\le C_{\alpha,k_1}+C_4\alpha\mathsf R$. With $\alpha=1/(2C_4)$ we get $\mathsf R\le2C_{\alpha,k_1}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:hitting}\ref{hit:sum}]
Let $\kappa<1$ be a small constant and let $x\in B(r_*/10)$ with $\mathsf U_T(x)<\kappa$. In particular $x\notin T$. Let $b\ge1$ be a power of two, $T'=T\cap B(x,2b)$, and suppose $T'\neq\emptyset$. For $y\in B(x,2b)$ and $w\notin B(x,4b)$ we have $G(y,w)\le CG(x,w)$. So the part of $\mathsf U_T(y)$ that comes from points outside $B(x,4b)$ is at most $C\kappa\le\frac12$. Let $\pi'$ be the minimiser of the energy on $T'$, and let $\nu$ be the restriction of $\mu_T$ to $B(x,4b)$. Since $\mathsf U_T\ge1$ on $T'$,
\[
  \tfrac12\le G(\pi',\nu)\le\bigl(G(\pi',\pi')\,G(\nu,\nu)\bigr)^{1/2}\le\Bigl(\frac{\mu_T(B(x,4b))}{\capa(T')}\Bigr)^{1/2};
\]
here we used that $G(\nu,\nu)\le G(\nu,\mu_T)=\nu(\mathsf U_T)=\nu(\Z^3)$. Hence $\capa(T')\le4\mu_T(B(x,4b))$. Now consider the points of $T$ whose distance from $x$ lies in $[b,2b)$. We cover them by a bounded number of boxes with radius $b/32$ and centres at such distances, and apply part \ref{hit:cap} to each box. For $b<32$ we use $q_F(x,\{y\})\le Ca_b^2$ and $\capa(T')\ge1$ instead. So the probability that $\cC_x$ contains one of these points is at most $Ca_b^2\capa(T')\le Ca_b^2\mu_T(B(x,4b))$.
Summation over $x$ and over $b\le r_*$ gives
\[
  \sum_xq_F(x,T)\le C\sum_{b\le r_*\text{ dyadic}}a_b^2\,b^3\,\mu_T(\Z^3)\le C\,r_*^3a_{r_*}^2\,\capa(T),
\]
since $b^3a_b^2$ increases at least like a power of $b$.
\end{proof}

\subsection{Decay beyond the scale \texorpdfstring{$R$}{R}}
\label{sec:decay}

We now show that beyond the distance $R$ the truncated two-point function decays almost exponentially in the rescaled distance. By a correlation inequality this implies that finite clusters of the random-cluster model with a diameter much larger than $R$ are very rare. In these estimates the exponents contain logarithmic corrections. They will be removed in \cref{prop:expdecay}. Only then does it follow that the correlation length, which is defined by the exponential rate of the decay at infinity, is at most of order $R$. Exponential bounds for $T$ that are uniform as $\beta\downarrow\beta_c$ are also contained in \cite[Theorem~1.2]{GoelQFT} and in \cite[Theorem~1.1]{XuLength}; there the unit of length is defined in a different way.

The proof combines the results about clusters of two currents with the formula in \cref{prop:clustertest} and the bound for sparse tests in \cref{prop:sparsetests}. We have to find many tests inside the cluster of a single current. First we transfer \cref{prop:visits} to a single current: the clusters that visit $k$ given separated places, but have a small capacity near each of them, have together a mass of at most $e^{-Pk}$, where $P$ can be chosen arbitrarily large (\cref{prop:singlecap}). Near a place where the capacity is large, the cluster carries a probability with small energy. Then we use that the cluster contains a path between two distant points, and that such a path cannot be covered by a few small cubes.

\paragraph{The random-cluster model on the lattice}
We collect some standard facts about the random-cluster model in infinite volume; see \cite[Chapters 4 and 5]{GrimmettRC}. For an increasing event $\cE$ that depends on finitely many edges the probabilities $\phi^{\free}_{B(n)}(\cE)$ and $\phi^{\wired}_{B(n)}(\cE)$ are monotone in $n$ for large $n$, by \ref{F-mon} and \ref{F-markov}. So both sequences of measures converge. Here $\beta>\beta_c$ is fixed.

\begin{lemma}\label{lem:fkinfinite}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{fki:limit} The measures $\phi^{\free}_{B(n)}$ and $\phi^{\wired}_{B(n)}$ converge to the same measure $\phi=\phi_\beta$ on $\{0,1\}^{E(\Z^3)}$. It is invariant and ergodic under translations. For every box $B$ and every increasing event $\cE$ that depends only on the edges in $B$
  \begin{equation}\label{eq:sandwich}
    \phi_B^{\free}(\cE)\le\phi(\cE)\le\phi^{\wired}_B(\cE).
  \end{equation}
\item\label{fki:unique} Almost surely under $\phi$ there is exactly one infinite cluster, and $\phi(0\conn\infty)=M$.
\item\label{fki:spins} Let $\omega$ have the law $\phi$. Give all vertices of the infinite cluster the spin $+1$, and give the finite clusters independent fair signs. Then the spins have the law $\pip$. Moreover, given the spins, the edges whose endpoints have equal spins are open independently of each other with probability $1-e^{-2\beta}$, and all other edges are closed.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $p=1-e^{-2\beta}$. By \ref{F-ES} the probability that the edge $e=\{x,y\}$ is open is $\frac p2(1+\av{\sigma_x\sigma_y})$, where the expectation refers to the free box or to the box with plus boundary conditions. By \ref{O-raoufi} both expectations converge to $\pip(\sigma_x\sigma_y)$. So the two limits have the same one-edge marginals. Since one of them dominates the other stochastically, they are equal. The inequalities \eqref{eq:sandwich} follow from \ref{F-mon}. Given the edges
outside $B(n)$, the conditional probability of an increasing local event $\cE$ lies between $\phi_{B(n)}^{\free}(\cE)$ and $\phi_{B(n)}^{\wired}(\cE)$. The difference tends to zero. So $\phi$ is mixing, and therefore ergodic. This proves \ref{fki:limit}.

For $m<n$ we have $\av{\sigma_0\mid(\partial B(n))^+}_{B(n)}=\phi^{\wired}_{B(n)}(0\conn\partial B(n))\le\phi^{\wired}_{B(n)}(0\conn\partial B(m))$. Let first $n$ and then $m$ tend to infinity. This gives $M\le\phi(0\conn\infty)$. The opposite inequality holds because $\phi(0\conn\infty)\le\phi(0\conn\partial B(n))\le\phi_{B(n)}^{\wired}(0\conn\partial B(n))$. By \ref{F-markov} the conditional probability that an edge is open, given all other edges, lies between $p/(2-p)$ and
$p$. So $\phi$ has finite energy, and by \ref{fki:limit} it is invariant under translations. Hence the theorem of Burton and Keane \cite{BurtonKeane} shows that there is at most one infinite cluster, and since $M>0$ and $\phi$ is ergodic, there is exactly one.

For \ref{fki:spins} let $A$ be a finite set and $A\subset B(m)\subset B(n)$. In the box $B(n)$ with wired boundary the clusters that meet $\partial B(n)$ get the spin $+1$, and the other ones get fair signs. By \ref{fki:limit} and \ref{fki:unique} the probability that $x\in A$ is joined to $\partial B(m)$ but not to $\partial B(n)$ is
\[
  \phi_{B(n)}^{\wired}(x\conn\partial B(m))-\phi_{B(n)}^{\wired}(x\conn\partial B(n))\longrightarrow\phi(x\conn\partial B(m))-M\qquad(n\to\infty),
\]
and this tends to zero as $m\to\infty$. Apart from these events the signs on $A$ can be determined from the edges in $B(m)$ and from independent fair signs, in $B(n)$ and in $\Z^3$ by the same rule. So for every finite set $E$ of edges with endpoints in $A$ the joint law of the signs on $A$ and the states of the edges in $E$ for the box $B(n)$ converges to their joint law in $\Z^3$. By \ref{F-ES} the spins in $B(n)$ have the law of the Ising model with plus boundary conditions, which converges to $\pip$, and given these spins the edges in $E$ are independent and have the stated probabilities. This conditional law does not depend on $n$. So the same description is true in the limit.
\end{proof}

\begin{theorem}[Decay beyond $R$]\label{thm:decay}
There are constants $c,C>0$ such that for $\beta_c<\beta\le\beta_0$
\begin{equation}\label{eq:Tdecay}
  0\le T(x)\le CM^2\exp\Bigl(-\frac{c\,s}{\log^5(2+s)}\Bigr),\qquad s=\frac{\abs x}R\ge1,
\end{equation}
\begin{equation}\label{eq:finitecluster}
  \phi\bigl(\text{a finite cluster meets }B(R)\text{ and }\partial B(tR)\bigr)\le C\exp\Bigl(-\frac{c\,t}{\log^5(2+t)}\Bigr),\qquad t\ge1.
\end{equation}
\end{theorem}

\paragraph{The capacity of the cluster of a single current}
\label{sec:singlecap}Recall the block scale $r=\floor{\varrho_0R}$ from \eqref{eq:r}, and the mass $\cW_{ab}$ of the cluster of a single current from \eqref{eq:singlecurrent}. For $\delta\in(0,1)$ let $d=\floor{\delta r}$, and divide $\Z^3$ into the \emph{cells} $dx+\{0,\dots,d-1\}^3$, $x\in\Z^3$. For a cell $Q=dx+\{0,\dots,d-1\}^3$ let $z_Q=dx+\floor{d/2}(1,1,1)$.

\begin{proposition}\label{prop:singlecap}
For every $P>0$ there are $\delta\in(0,\frac1{100})$ and $c_1>0$ such that the following holds for all $\beta>\beta_c$ that are sufficiently close to $\beta_c$. Let $F$ be a finite graph without field, let $a,b$ be vertices of $F$, and let $Q_1,\dots,Q_k$ be cells at mutual distances at least $20d$, such that $F$ is homogeneous in $B(z_{Q_i},2r)$ and $a,b\notin B(z_{Q_i},2r)$ for all $i$. Then
\begin{equation}\label{eq:singlecap}
  \cW_{ab}\Bigl(\cC\cap Q_i\neq\emptyset\ \text{ and }\ \capa\bigl(\cC\cap B(z_{Q_i},r/2)\bigr)<\frac{c_1}{M^2}\ \text{ for }i=1,\dots,k\Bigr)\le e^{-Pk}.
\end{equation}
\end{proposition}

\begin{proof}
The idea is to add a second current without sources. By \cref{prop:visits} the pairs of currents for which the cluster of the sources in the sum visits all cells, but at least half of the tests \eqref{eq:volumetest} near the cells are not passed, have together a very small mass. On the other hand, if the first cluster has a small capacity near a cell, then by \cref{prop:hitting} the test there is passed only with a small conditional probability, given this cluster.

\step{Choice of the scales} We use \cref{prop:visits} with $p_0=12$. Let $m$, $m_-$, $S_i$ and $E_i$ be as in \eqref{eq:threescales}. Each cell is covered by at most $C_1N^3$ boxes $B(y,m_-)$ with centres $y$ in the cell, where $C_1$ is a numerical constant. We choose $N$ so large that $\frac43C_1N^{3-p_0}\le e^{-P}$, and we fix the constants $\alpha$ and $H$ that belong to $p_0$ and $N$. If $\beta$ is sufficiently close to $\beta_c$, then $d$ is as large as \cref{prop:visits} requires. We show that for given centres $y_i\in Q_i$ the mass of the event in \eqref{eq:singlecap}, with the condition
$\cC\cap Q_i\ne\emptyset$ replaced by $\cC\cap S_i\neq\emptyset$, is at most $\frac43N^{-p_0k}$. The proposition follows by summation over the centres.

\step{A second current} If $G_F(a,b)=0$, then $\cW_{ab}=0$, and there is nothing to prove. So let $G_F(a,b)>0$. Let $n_1$ be a random current with the sources $ab$ whose law is proportional to $w(n_1)$, let $\cC$ be the component of $a$ in $n_1$, and let $n_2$ be an independent sourceless current on $F$. Let $\cC'\supseteq\cC$ be the component of $a$ in $n_1+n_2$. We condition on the vertex set $\cC$. We claim that for every vertex $x$
\begin{equation}\label{eq:addone}
  \PP(x\in\cC'\mid\cC)\le q_F(x,\cC),
\end{equation}
where $q_F(x,T)$ is the probability, defined in \cref{sec:visits}, that in the sum of two sourceless currents on $F$ the component of $x$ meets $T$. This is clear for $x\in\cC$. Given $\cC$, the rest of $n_1$ is a sourceless current on $F-\cC$. Let $x\notin\cC$. By \eqref{eq:avoid} the probability that the component of $x$ in this rest and $n_2$ is a given set $U$ with $U\cap\cC=\emptyset$ is
\[
  w_x(U)\,\frac{Z_{F-\cC-U}}{Z_{F-\cC}}\,\frac{Z_{F-U}}{Z_F}\ge w_x(U)\Bigl(\frac{Z_{F-U}}{Z_F}\Bigr)^2 ,
\]
because $Z_{F-\cC}Z_{F-U}\le Z_FZ_{F-\cC-U}$ by \cref{lem:inducedZ}. The right side is the corresponding probability for two sourceless currents on $F$. Summing over all these sets $U$ we get $\PP(x\notin\cC'\mid\cC)\ge1-q_F(x,\cC)$, and this is \eqref{eq:addone}.

\step{Few points near a set of small capacity} Let $K>20$ be a large constant, $r_*=20Km$, and $T_i=\cC\cap B(y_i,Km)$. If $\delta$ is small enough, depending on $K$, then \cref{prop:hitting} can be applied in the boxes $B(y_i,r_*)$, and $B(y_i,Km)\subseteq B(z_{Q_i},r/2)$. Since $m\ge d/(2N)$, we have $a_m\le C_{\delta,N}M^2$. So, given $\eta>0$, we can choose $c_1$ such that $\capa(T_i)\le\eta/a_m$ in the event under consideration. Let $\mathsf U_i$ be the potential of $T_i$ as in
\eqref{eq:equilibrium}. For $x\in E_i$ every path from $x$ to $\cC\setminus T_i$ leaves $B(x,(K-6)m)$. So by \eqref{eq:addone}, \eqref{eq:qJ}, \eqref{eq:hitsum} and \eqref{eq:strict}
\[
  \E\bigl[\abs{\{x\in\cC'\cap E_i:\mathsf U_i(x)<\kappa\}}\bigm|\cC\bigr]\le C\,m^3a_{(K-6)m}+C\,r_*^3a_{r_*}^2\capa(T_i)\le\Bigl(\frac{C}{K}+C_K\,\eta\Bigr)\chi_m .
\]
We choose first $K$ and then $\eta$ such that the right side is at most $\frac\alpha{16}\chi_m$.

\step{Most tests are not passed} Suppose that $\cC'$ passes the test with the number $i$ in \eqref{eq:volumetest}. Then the set $A=\cC'\cap E_i$ satisfies $\abs A\ge\alpha\chi_m$ and $G(\indic A,\indic A)\le Hm^3a_m^2\abs A$. By \cref{prop:hitting}\ref{hit:large}
\[
  \abs{\{x\in A:\mathsf U_i(x)\ge\kappa\}}\le C\Bigl(Hm^3a_m^2\abs A\,\frac\eta{a_m}\Bigr)^{1/2}=C\bigl(H\eta\,\chi_m\abs A\bigr)^{1/2}\le C\Bigl(\frac{H\eta}\alpha\Bigr)^{1/2}\abs A\le\tfrac12\abs A,
\]
if $\eta$ is small enough. So $A$ contains at least $\frac\alpha2\chi_m$ points $x$ with $\mathsf U_i(x)<\kappa$. By Step~3 and Markov's inequality this has conditional probability at most $\frac18$, given $\cC$. Hence the conditional expectation of the number of tests that are passed is at most $k/8$; no independence of the tests is needed for this. By Markov's inequality more than $k/2$ tests are passed with conditional probability at most $\frac14$. So with conditional probability at least $\frac34$ the number of tests that are not passed is at least $k/2$. Since $\cC'\supseteq\cC$ meets all sets $S_i$, \eqref{eq:visits} shows that $\frac34$ of the mass of the event is at most
$N^{-p_0k}$.
\end{proof}

\subsection{Many separated tests on a path}
\label{sec:manytests}

Let $D$ be a finite graph without field, and let $F$ be the graph that is constructed from $D$ and two boxes $D_1=B(z,\varrho r)$ and $D_2=B(z',\varrho r)$ in \cref{lem:auxiliary}, with the additional vertices $a$ and $b$. Let $l\ge1$, and suppose that $D$ is homogeneous in $B(z,(l+10)r)$ and that $D_2\cap B(z,lr)=\emptyset$.

\begin{lemma}\label{lem:manytests}
There are constants $c,C>0$ and $l_0$, which do not depend on $D$, such that for $l\ge l_0$ the following holds; see \cref{fig:currenttests}. Apart from a part of $\cW_{ab}$ with mass at most $Ce^{-cl}$ the set $\cC$ has the following property. There are $n=\floor{cl}$ points $x_1,\dots,x_n\in B(z,lr)$ and probabilities $\gamma_1,\dots,\gamma_n$ such that
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{mt:sparse} $\abs{x_i-x_j}\ge30r$ for $i\ne j$, and every box $B(y,sr)$, $s\ge0$, contains at most $C(1+s)$ of the points $x_i$;
\item\label{mt:energy} $\supp\gamma_i\subseteq\cC\cap B(x_i,r)$ and $G(\gamma_i,\gamma_i)\le CM^2$.
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-currenttests}
\caption{The cluster $\cC$ of a single current with the sources $a$ and $b$ (not to scale). The additional vertices $a$ and $b$ are joined to all vertices of $D_1$ and of $D_2$, respectively. Apart from a small exceptional part of the mass $\cW_{ab}$ there are many places $x_i$ near which $\cC$ carries a probability $\gamma_i$ with small energy.}
\label{fig:currenttests}
\end{figure}

\begin{proof}
We choose a large number $P$ below and take $\delta$, $d$ and $c_1$ from \cref{prop:singlecap}.

\step{A path of cells} The set $\cC$ is connected in $F$ and contains $a$ and $b$. We choose, by a fixed rule, a shortest path from $a$ to $b$ in the graph $F$ restricted to $\cC$. Except for its first and its last step it is a path in $D$ that leads from $D_1$ to $D_2$. We consider the part between the last visit to $B(z,\floor{lr/4})$ before the first visit to $\partial B(z,\floor{lr/2})$ and this first visit. Let $l$ be large. Then every cell $Q$ that meets this part satisfies the conditions that \cref{prop:singlecap} imposes on a single cell: $F$ is homogeneous in $B(z_Q,2r)$, and this box does not contain $a$ or $b$. The cells that are visited by this part of the path form, in the order of the visits, a sequence in which successive cells have a common face. The number of possible first cells is at most $C(1+l/\delta)^3$. Cells with the mutual distances that are required in \cref{prop:singlecap} will be chosen in the next step.

We call a cell $Q$ of this sequence \emph{good} if $\capa(\cC\cap B(z_Q,r/2))\ge c_1/M^2$, and \emph{bad} otherwise. We regard the cells as points of $\Z^3$ and cover the good cells by dyadic cubes of cells. Let $\mathsf H$ be the smallest possible sum of the side lengths of such cubes.

\step{Few good cells} Let $\theta_1>0$ be a small numerical constant, and suppose $\mathsf H<\theta_1lr/d$. We choose an optimal covering. Since dyadic cubes are disjoint or nested, we may assume that its cubes are disjoint. We follow the sequence of cells. When it enters one of the cubes, we replace the part until the last visit to this cube by a shortest path of cells inside the cube. So every cube is used at most once. Then we erase loops. We get a simple path of cells. Since it still leads from distance $lr/4$ to distance $lr/2$, up to
an error of order $d$, its length $s$ is at least $c_0lr/d$ with a numerical constant $c_0$. At most $3\mathsf H$ of its cells lie in cubes of the covering. If $\theta_1\le c_0/6$, then at least $s/2$ of its cells are bad cells of the original sequence. Among them we can choose at least $c's$ cells at mutual distances at least $20d$, with a numerical constant $c'>0$.

For a given $s$ there are at most $C(1+l/\delta)^36^s$ simple paths of cells of length $s$, and at most $2^s$ subsets of each of them. So by \eqref{eq:singlecap} the mass of this case is at most
\[
  \sum_{s\ge c_0lr/d}C\Bigl(1+\frac l\delta\Bigr)^312^s\,e^{-Pc's}\le Ce^{-cl},
\]
if $P$ is larger than a numerical constant; although $\delta$ depends on $P$, we have $1+l/\delta\le Cs$ with a numerical constant $C$ for all $s$ in the sum. We fix such a number $P$.

\step{Many good cells} Let $\mathsf H\ge\theta_1lr/d$. We divide the set $\Z^3$ of all cells into eight octants according to the signs of the three coordinates, where zero counts as a positive number. No dyadic cube meets two octants. So $\mathsf H$ is the sum of the corresponding smallest sums for the good cells in the different octants. In each octant we take a dyadic cube that contains all good cells of this octant, and we consider its dyadic subcubes, down to single cells. Beginning with the single cells we assign to every cube a
set of good cells in it: to a good cell we assign itself, and to a cube of side $b$ the union of the sets of its eight children, where we omit cells if there are more than $b$. By induction the number of cells that are assigned to a cube is the smallest sum of side lengths that is needed to cover the good cells in this cube. Hence the eight largest cubes together get $\mathsf H$ cells, and at most $b$ of them lie in any dyadic cube of side $b$. Every box of cells with radius $t$ is covered by a bounded number of dyadic cubes whose
side is at most $2(1+t)$. So it contains at most $C(1+t)$ of the cells that we have found. We choose successively cells from this set whose points $z_Q$ have mutual distances at least $30r$. Each choice excludes at most $Cr/d$ cells. So we can choose at least $c\,\mathsf Hd/r\ge cl$ cells. Their points $z_Q$ satisfy \ref{mt:sparse}. For $\gamma_i$ we take a probability on $\cC\cap B(z_Q,r/2)$ with minimal energy. By the definition of the
capacity its energy is at most $M^2/c_1$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:Tdecay}]
Fix $\varrho\in(0,1)$ with $C_*\varrho\le5$, as in the definition of the auxiliary vertices before \cref{lem:auxiliary}. We may assume $l_0\ge20$. Let $l\ge l_0$ be an integer and $z'=z+(l+1)re_1$. So $D_2=B(z',\varrho r)$ does not meet $B(z,lr)$, and the boxes $B(z,10r)$ and $B(z',10r)$ are disjoint. Let $D$ be a large box with the field $h\ge0$ that arises from plus spins outside. Let $F$ be the graph in \cref{lem:manytests} and $n=\floor{cl}$. If $\cC$ has the property in the lemma, let $\lambda_\cC=\frac uM\sum_i\gamma_i$ with $u=\frac12u_*\log^{-5}(2+n)$, where $u_*$ is the constant in \cref{prop:sparsetests}; otherwise let $\lambda_\cC=0$. We choose the points $x_i$ and the minimisers $\gamma_i$ by a fixed rule which does not depend on $D$. Then for fixed $\beta$ and $l$ there is a finite list of functions that
does not depend on $D$ and contains $\lambda_\cC$ for all sets $\cC$ that have the property in the lemma. By \eqref{eq:clustertest} and \eqref{eq:auxspins}
\[
  \Cov_{F,h}(\sigma_a,\sigma_b)\le Ce^{-cl}+\max_\lambda\,C\bigl(\av{e^{-2\sigma(\lambda)}}_{D,h}\bigr)^{1/2},
\]
since $\cW_{ab}$ has total mass $G_F(a,b)\le1$. Here the maximum is over the functions $\lambda$ in this list only; the other sets $\cC$ contribute at most $Ce^{-cl}$. Now let $D\uparrow\Z^3$. The expectations on the right side converge to $\pip(e^{-2\sigma(\lambda)})$, and by \cref{prop:sparsetests} the limits are at most $\exp(-\frac32un)$. Hence \eqref{eq:auxiliary} gives
\begin{equation}\label{eq:averagedecay}
  \frac1{\abs{D_1}\abs{D_2}}\sum_{x\in D_1,\,y\in D_2}T(x-y)\le CM^2\exp\Bigl(-\frac{cl}{\log^5(2+l)}\Bigr)\qquad(l\ge l_0).
\end{equation}

Now let $x\in\Z^3$ with $\abs x=sR$. If $s$ is bounded, then $T(x)\le G(x)\le CM^2$ by \eqref{eq:Ga}. If $s$ is large, let $l=\floor{\abs x/(2r)}$. For $x'\in D_1$ and $y'\in D_2$ we have $\norm{x'-y'}_1\le(l+1)r+6r\le\abs x$. So by \eqref{eq:monotone} $G(x'-y')\ge g(\norm{x'-y'}_1)\ge g(\abs x)\ge G(x)$. Hence $T(x)$ is at most the left side of \eqref{eq:averagedecay}.
\end{proof}

For the second part of the theorem we need a bound for the interaction of two distant boxes. Recall the definition of $I_{D,h}(U,V)$ in \eqref{eq:interaction}.

\begin{lemma}\label{lem:distantpins}
There are constants $\varrho_1\in(0,1)$ and $l_1$ such that for every fixed $\varrho\in(0,\varrho_1]$ the following holds. Let $D$ be a finite graph with a field $h\ge0$. Let $U=B(z,\varrho r)$ and $V=B(z',\varrho r)$, where $D$ is homogeneous in $B(z,r)$ and in $B(z',r)$, these boxes are disjoint, and $h\le(Mr^3)^{-1}$ on them. Then
\begin{equation}\label{eq:distantpins}
  0\le I_{D,h}(U,V)=\log\frac{\pi_{D,h}(U^+\cap V^+)}{\pi_{D,h}(U^+)\,\pi_{D,h}(V^+)}\le\frac{C_\varrho}{M^2\abs U\abs V}\sum_{x\in U,\,y\in V}\Cov_{D,h}(\sigma_x,\sigma_y).
\end{equation}
The same is true for the plus state $\pip$ if $\abs{z-z'}\ge l_1r$; then the covariances are $T(x-y)$.
\end{lemma}

\begin{proof}
First let $\varrho r<1$. Then $U=\{z\}$ and $V=\{z'\}$. The difference $\pi_{D,h}(U^+\cap V^+)-\pi_{D,h}(U^+)\,\pi_{D,h}(V^+)$ is equal to $\frac14\Cov_{D,h}(\sigma_z,\sigma_{z'})$, and $\pi_{D,h}(U^+)$ and $\pi_{D,h}(V^+)$ are at least $\frac12$. So $I_{D,h}(U,V)\le\Cov_{D,h}(\sigma_z,\sigma_{z'})$, because $\log(1+x)\le x$. Since $M\le1$, this is sufficient.

Now let $\varrho r\ge1$. If $\varrho$ is small, the field satisfies the condition \eqref{eq:smallfield} for both boxes, since $\sqrt{a_{\varrho r}}\le C\varrho^{-3/4}M$. We apply \eqref{eq:pinfield2} to the box $U$, where $h'$ is the field that is infinite on $V$ and equal to $h$ otherwise. For every $x\in U$ it shows that $I_{D,h}(U,V)$ is at most $\frac CM(\av{\sigma_x\mid V^+}_{D,h}-\av{\sigma_x}_{D,h})$. By \eqref{eq:pinfield} for the box $V$ and the vertex $x$ the last difference is at most
$\frac CM\Cov_{D,h}(\sigma_x,\sigma_y)$ for every $y\in V$. We average over $x$ and $y$. The plus state is a limit of large boxes with plus boundary conditions.
\end{proof}

\begin{proof}[Proof of \eqref{eq:finitecluster}]
Let $U=B(z,\varrho r)$ and $V=B(z',\varrho r)$, where $\varrho\le\varrho_1$ is a small constant and $\abs{z-z'}=lr$ with $l$ larger than a constant. We write $3U=B(z,3\varrho r)$, $6U=B(z,6\varrho r)$ and similarly for $V$. We show
\begin{equation}\label{eq:commoncluster}
  \phi(\text{a finite cluster meets }U\text{ and }V)\le C\Bigl(\frac{\pip(U^+\cap V^+)}{\pip(U^+)\,\pip(V^+)}-1\Bigr).
\end{equation}
Consider a box $B(n)$ whose interior contains $6U$ and $6V$. Let $\nu$ be the law of the spins with $\partial B(n)$ pinned plus, and $\phi_n=\phi^{\wired}_{B(n)}$. We call a cluster \emph{inner} if it does not meet $\partial B(n)$.

\step{Counting inner clusters} Let $Z_U$ and $Z_V$ be the numbers of inner clusters that meet $U$ and $V$, respectively, let $Z$ be the number of those that meet both boxes, and let $\mathsf a_U=2^{-Z_U}$, $\mathsf a_V=2^{-Z_V}$. Given the clusters, the inner ones have independent fair signs. So
\[
  \phi_n(\mathsf a_U)=\nu(U^+),\qquad\phi_n(\mathsf a_V)=\nu(V^+),\qquad\phi_n(\mathsf a_U\mathsf a_V2^Z)=\nu(U^+\cap V^+).
\]
The functions $\mathsf a_U$ and $\mathsf a_V$ are increasing. By \ref{F-FKG}
\begin{equation}\label{eq:aUaV}
  \phi_n\bigl(\mathsf a_U\mathsf a_V(2^Z-1)\bigr)\le\nu(U^+\cap V^+)-\nu(U^+)\,\nu(V^+).
\end{equation}

\step{The event $\cH$} Let $E$ be the set of all vertices of $B(n)$ that are neither in the interior of $3U$ nor in the interior of $3V$, and let $\omega_E$ be the states of the edges with both endpoints in $E$. Let $\cH$ be the event that neither $3U$ nor $3V$ is joined to $\partial B(n)$. It depends only on $\omega_E$: consider the part of a path from $3U\cup3V$ to $\partial B(n)$ after its last visit to $3U\cup3V$. We claim
\begin{equation}\label{eq:aUrecord}
  \phi_n(\mathsf a_U\mid\omega_E)\ge c\,\nu(U^+),\qquad\phi_n(\mathsf a_V\mid\omega_E)\ge c\,\nu(V^+).
\end{equation}
In the Edwards--Sokal coupling the edges in $E$ are determined by the spins in $E$ and by independent random variables. So $\phi_n(\mathsf a_U\mid\omega_E)=\nu(U^+\mid\omega_E)$ is an average of the conditional probabilities of $U^+$ given the spins in $E$. The spins in $\partial B(n)\subseteq E$ are fixed. So we only have to condition on the spins in $E\setminus\partial B(n)$, and by \cref{prop:separated}\ref{sep:prop} for the sets $U$ and $E\setminus\partial B(n)$ each of these conditional probabilities is at least $c\,\nu(U^+)$.

Given $\omega_E\in\cH$, the remaining edges have the law of a random-cluster model by \ref{F-markov}, and $\{Z>0\}$ is the increasing event $\{U\conn V\}$. So by \ref{F-FKG} and \eqref{eq:aUrecord} the left side of \eqref{eq:aUaV} is at least $\phi_n(\mathsf a_U\mathsf a_V;\cH,Z>0)\ge c^2\nu(U^+)\nu(V^+)\phi_n(\cH,Z>0)$. Hence
\begin{equation}\label{eq:Hbound}
  \phi_n(\cH,Z>0)\le C\Bigl(\frac{\nu(U^+\cap V^+)}{\nu(U^+)\,\nu(V^+)}-1\Bigr).
\end{equation}

\step{The expected number of common clusters} Let $A$ be a connected set of vertices that meets $U$ and $V$ but not $\partial B(n)$. Given that $A$ is a cluster, all edges between $A$ and its complement are closed, and the edges that do not touch $A$ have the law of the random-cluster model on $B(n)-A$ in which the vertices of $\partial B(n)$ are wired. No other vertices are wired; in particular there is no wiring of the vertices next to $A$. We claim that in this model, with a probability that is at least a constant $\kappa>0$, there is no path from $3U$ to $\partial(6U)$. By \ref{F-mon} and \ref{F-markov} the probability decreases if we wire all vertices of $\partial(3U)$ and of $\partial(6U)$ that do not belong to $A$. Then it is
equal to the quotient in \eqref{eq:signratio} for these two sets and for the graph $6U$, without the interior of $3U$ and without $A$; if one of the sets is empty, there is nothing to prove. By \cref{prop:separated}\ref{sep:prop} the quotient is at least a constant. The same is true for $V$. Both events are decreasing, and so they occur together with probability at least $\kappa^2$. If they occur, then $A$ is the only inner cluster that meets $U$ and $V$, and $\cH$ holds. For different sets $A$ these events are disjoint. Therefore
\[
  \kappa^2\,\phi_n(Z>0)\le\kappa^2\sum_A\phi_n(A\text{ is a cluster})\le\phi_n(\cH,Z=1).
\]
Together with \eqref{eq:Hbound} this bounds $\phi_n(Z>0)$. The event that a cluster contained in $B(m)$ meets $U$ and $V$ depends on finitely many edges. So its probability under $\phi$ is the limit of its probabilities under $\phi_n$, and for $n>m$ it implies $Z>0$. We let first $n$ and then $m$ tend to infinity and obtain \eqref{eq:commoncluster}.

\step{Conclusion} We use \eqref{eq:distantpins} and \eqref{eq:Tdecay} and see that the right side of \eqref{eq:commoncluster} is at most $C\exp(-cl/\log^5(2+l))$. We cover $B(R)$ by a bounded number of boxes of radius $\varrho r$, and $\partial B(tR)$ by at most $C(1+t)^2$ such boxes. If $t$ is large, we sum over all pairs of these boxes and decrease the constant $c$. For bounded $t$ \eqref{eq:finitecluster} is true if $C$ is large.
\end{proof}

%% file: sections/09-freebox.tex
\section{Large clusters in boxes with free boundary conditions}
\label{sec:freebox}

In this section and in the next one we study the random-cluster model in finite boxes with arbitrary boundary conditions, on scales larger than $R$. In this section we show that a box of side length $LR$ contains, with high probability, a cluster whose density in the inner part of the box is almost as large as the density $M$ of the infinite cluster. This is an increasing event. So free boundary conditions are the worst case. In \cref{sec:mixing} we deduce that the influence of the boundary conditions decays exponentially on the scale $R$.

For a fixed temperature such results are known. They go back to Pisztora \cite{Pisztora}, and Bodineau \cite{BodineauSlab} proved that they hold for all $\beta>\beta_c$. Here we need estimates that are uniform as $\beta\downarrow\beta_c$, if lengths are measured in units of $R(\beta)$.

\paragraph{Order of the limits}
In this section and in the first part of the next one there is a large integer $L\ge2$. All estimates are supposed to hold for $\beta_c<\beta\le\beta_1(L)$ with a number $\beta_1(L)>\beta_c$ that may depend on $L$ and on the other fixed parameters. So we may assume that $R$ is larger than any given function of $L$. We may also assume that $L$ is larger than any given constant; for bounded $L$ the statements are trivial or follow by a change of the constants.

We write $O(L^{-\infty})$ for a quantity whose modulus is at most $C_AL^{-A}$ for every integer $A\ge1$, where $C_A$ depends neither on $L$ nor on $\beta$. Such a bound is proved for one number $A$ at a time, for $L\ge L_0(A)$ and $\beta_c<\beta\le\beta_1(L,A)$. In order to have all these bounds for the same temperatures we let $\beta_1(L)$ be the minimum of $\beta_0$ and of the numbers $\beta_1(L,A)$ over the finitely many integers $A\le L$ with $L_0(A)\le L$. For a given $A$ there remain finitely many values of $L$; for them the bound is true if $C_A$ is large, because all
quantities for which we use this notation are bounded by a constant.

Some proofs use a statement of this section also with a smaller number in place of $L$, for example with $\floor{w/50}$, where $w=\floor{L^a}$ is the scale in \eqref{eq:scales}, or with $\floor{cL}$ for a constant $c<1$. Therefore we finally replace $\beta_1(L)$ by the minimum of the numbers $\beta_1(L')$ over the finitely many integers $L'$ with $2\le L'\le L$. Then for $\beta\le\beta_1(L)$ all statements are true for $L$ and at the same time for all smaller numbers.

\begin{theorem}[A giant cluster]\label{thm:giant}
Let $c_0\in(0,1)$ and $J\in\N$. There are $a_*>0$ and $C<\infty$, and for every integer $L\ge2$ a number $\beta_1(L)>\beta_c$, such that the following holds for $\beta_c<\beta\le\beta_1(L)$. Let $D\subset\Z^3$ be a box with side lengths between $c_0LR$ and $LR/c_0$. Let $V\subset D$ be a cube with side length at least $c_0LR$ and distance at least $c_0LR$ from $\Z^3\setminus D$, and let $V_1,\dots,V_J\subset V$ be boxes with side lengths at least $c_0LR$. Then for every partition $\xi$ of $\partial D$
\begin{equation}\label{eq:giant}
  \phi_D^\xi\Bigl(\text{there is a cluster }\cC\text{ with }\abs{\cC\cap V_j}\ge(1-L^{-a_*})M\abs{V_j}\text{ for all }j\le J\Bigr)\ge1-CL^{-a_*}.
\end{equation}
\end{theorem}

Recall that vertices belong to the same cluster only if they are joined by open paths. So the theorem does not count connections that use the wiring $\xi$.

\paragraph{Strategy}
It is difficult to compare the model with free and with wired boundary conditions directly. We compare the probabilities of closing many edges instead.
\begin{enumerate}[label=(\arabic*)]
\item We consider a slab of thickness $2nr$ with free boundary conditions and a very weak field, where $n\le L$ is at least a fixed positive power of $L$, and we show that the magnetisation in its middle is almost $M$ (\cref{sec:slab}). Here we use again random currents and tests. Since now we may move the tests horizontally, without changing the means, their exponential moments can be controlled.
\item It follows that the logarithm of the probability that all edges in the cube $B(4Lr)$ are closed changes at most by a multiple of $L^{1+\xi}$, for every $\xi>0$, if free boundary conditions are replaced by wired ones at distance of order $Lr$ (\cref{sec:closing}). A comparison of the surfaces would only give $L^2$.
\item We close the edges in many small cubes that are placed at random, but sparsely, in the large cube. The cost of closing one more cube is the negative logarithm of the conditional probability that its edges are closed, given that the edges in the other small cubes are closed. By (2) the average of this cost, over the density of the cubes and over the position of the additional cube, is almost the same for free and for wired boundary conditions. For a fixed number of cubes this would not follow from (2), because the last cube could be responsible for the whole difference. The cost is never smaller for wired boundary conditions than for free ones. So for most choices of the cubes the two costs almost agree, and the additional cube is isolated from the other ones, because these are sparse. In this case the two-point functions for the two boundary conditions, before the additional cube is closed, are almost the same in the middle of this cube, and almost as large as $G$ (\cref{sec:closing}).
\item So far the distance of the two points is at most of order $r(\log L)^{6/5}$. With the help of an inequality for the quotient of two magnetisations we pass to pairs of blocks at distances up to $Lr$, where one coordinate of the difference is of order $L^\gamma r$ with a small constant $\gamma>0$ (\cref{sec:ratio}). For such pairs the average of the two-point function with free boundary conditions is almost $M^2$. The theorem follows by a second-moment argument, in which a triangle inequality takes care of the other pairs.
\end{enumerate}

\paragraph{The unit of length in this section}
In this section $r$ is a fixed integer with $\frac12\varrho_0R\le r\le\varrho_0R$, for example $\floor{\varrho_0R}$. It does not depend on $L$. It is the unit of length for all boxes, layers and blocks. The statements of \cref{sec:tests,sec:alternating,sec:deletion,sec:capacity} are true for every such number $r$.

Only in \cref{sec:slab} is it necessary that the side length of the blocks is divisible by an integer that grows with $L$. Let $K_1$ be a large constant, and let
\begin{equation}\label{eq:kandr}
  k=\ceil{K_1\log^2L}.
\end{equation}
In \cref{sec:slab} we suppose in addition that $r$ is a multiple of $k$. There are such numbers $r$ between $\frac12\varrho_0R$ and $\varrho_0R$, because $R$ is larger than any given function of $L$. How large $K_1$ has to be depends on the exponent $P$ in the main result of that subsection, \cref{prop:slab}. In the later subsections we need this result for different exponents. But the graphs that we consider there are given in terms of the fixed unit $r$, and they must not change with $P$. So for each exponent we then choose an
\emph{auxiliary unit} $r'$, which is a multiple of the corresponding number $k$ with $\frac12\varrho_0R\le r'\le\varrho_0R$, and we compare a slab that is defined with the unit $r'$ with a part of the given graph. Note that $\frac12\le r'/r\le2$.

Blocks $Q_x$ and block averages $Y_x$ are defined as in \eqref{eq:blocks}. We say that there is a field with the parameter $\lambda\ge0$ in a region if at every vertex of the region the field is $\lambda/(Mr^3)$; in a slab that is defined with an auxiliary unit, $r$ is replaced by $r'$. So the field contributes $\lambda\sum_xY_x$ to the exponent of the Gibbs weight. Other nonnegative fields in this section may be infinite at some vertices; as in \cref{sec:isingtools} these vertices are then pinned plus.

\subsection{Preliminary estimates}
\label{sec:freeprelim}

\paragraph{Clusters in wired boxes}
The first lemma transfers bounds for finite clusters to boxes with wired boundary conditions.

\begin{lemma}\label{lem:wiredexploration}
Let $B$ be a box. There is a coupling of $\omega$ with law $\phi$ and $\omega^1$ with law $\phi_B^{\wired}$ such that $\omega\le\omega^1$ on the edges of $B$, and such that every cluster of $\omega^1$ that does not meet $\partial B$ is a cluster of $\omega$.
\end{lemma}

\begin{proof}
Given the edges outside $B$, the law of $\omega$ in $B$ is $\phi_B^\xi$ with a partition $\xi$ of $\partial B$. We reveal the edges in $B$ in both samples simultaneously, beginning with the edges at $\partial B$, and always choose an edge that touches the part of the clusters of $\partial B$ in $\omega^1$ that has been found so far. By \ref{F-mon} and \ref{F-markov} the conditional probability that the edge is open is at least as large for $\omega^1$ as for $\omega$, as long as $\omega\le\omega^1$ for all edges that have been revealed. So
we can keep this relation. At the end the union $\cC$ of all clusters of $\omega^1$ that meet $\partial B$ is known, and all edges between $\cC$ and its complement are closed in both samples. So on the remaining graph $B\setminus\cC$ both conditional laws are the random-cluster model with free boundary conditions, and we take the same sample.
\end{proof}

\paragraph{Crossings}
Up to the scale $R$ the number of clusters that cross a region whose thickness is comparable with its diameter has an exponential tail, and with a probability that is bounded from below there is no crossing at all. Both statements are uniform in the boundary conditions. We shall use this in \cref{sec:tensionproof}, and it is also needed in \cite{Roughening}.

\begin{lemma}[Counting crossings]\label{lem:countcrossings}
For every $A\ge1$ and $\rho\in(0,1]$ there is $\kappa>0$ such that the following holds. Let $D$ be a finite subgraph of $\Z^3$ with couplings in $[0,\beta]$, and let $P,Q$ be disjoint sets of vertices of $D$ with $\diam P\le As$ and $\dist(P,Q)\ge\rho s$, where $1\le s\le AR$. Let $\xi$ be a partition of a subset of $P\cup Q$. Then
\begin{equation}\label{eq:countcrossings}
  \phi_D^\xi(P\nconn Q)\ge\kappa\qquad\text{and}\qquad\phi_D^\xi\bigl(\text{at least }j\text{ clusters meet }P\text{ and }Q\bigr)\le(1-\kappa)^j .
\end{equation}
\end{lemma}

\begin{proof}
By \ref{F-mon} the first probability is smallest if all vertices of $P\cup Q$ are wired. Then it is the quotient in \eqref{eq:signratio}, which is bounded from below by \cref{prop:separated}\ref{sep:prop} for small $s/R$, and by \cref{cor:K1} otherwise. For the second statement we reveal the clusters of the vertices of $P$ one after the other until we find the first one that meets $Q$. Given these clusters, the remaining edges have the law of a random-cluster model on the graph from which these clusters have been deleted, where
the boundary condition is again a partition of a subset of $P\cup Q$. So the probability that there is a further cluster of this kind is at most $1-\kappa$. We iterate this.
\end{proof}

\paragraph{The magnetisation in large boxes}
By \cref{thm:decay} and \eqref{eq:Ga}
\begin{equation}\label{eq:sumT}
  \sum_{x\in\Z^3}T(x)\le C\,M^2R^3 .
\end{equation}

\begin{lemma}\label{lem:mplus}
For $t\ge1$
\begin{equation}\label{eq:mplus}
  M\le m^+_{tR}\le M\Bigl(1+C\exp\Bigl(-\frac{ct}{\log^5(2+t)}\Bigr)\Bigr).
\end{equation}
If there is in addition a field with parameter $\lambda\in[0,1]$ in $B(tR)$, the magnetisation at the centre increases at most by $C\lambda M$.
\end{lemma}

\begin{proof}
The lower bound is clear. For bounded $t$ the upper bound follows from \cref{prop:onearm}. Let $t$ be large. We start with the plus state $\pip$ and pin $\partial B(tR)$ plus. We cover $\partial B(tR)$ by at most $Ct^2$ boxes $V_i=B(x_i,\varrho r)$ with $\abs{x_i}=\floor{tR}$, where $\varrho$ is a fixed small number, and pin them one after the other. By \eqref{eq:increment} each of them increases the magnetisation at the origin at most by as much as it would do alone in the plus state. So by \eqref{eq:pinfield} the magnetisation increases at most by
\[
  \sum_i\bigl(\pip(\sigma_0\mid V_i^+)-M\bigr)\le\sum_i\frac CM\,T(x_i)\le Ct^2M\exp\Bigl(-\frac{ct}{\log^5(2+t)}\Bigr).
\]
This proves \eqref{eq:mplus}. By \ref{I-GHS} the covariances in the box with plus boundary conditions and a nonnegative field are at most $T(x-y)$. So the last statement follows from \eqref{eq:sumT}.
\end{proof}

\begin{lemma}[A box with an interior field]\label{lem:cubefield}
Let $l\ge1$ be larger than a constant and $\lambda\in(0,1]$. Consider the Ising model on $B(4lR)$ with free boundary conditions and with a field with parameter $\lambda$ in $B(lR)$. Then there is $x\in B(lR)$ with $\av{\sigma_x}\ge\bigl(1-\frac C{\lambda l}\bigr)M$.
\end{lemma}

\begin{proof}
Let $I=B(lR)$, $S_I=\sum_{x\in I}\sigma_x$ and $h_0=\lambda/(Mr^3)$. By \eqref{eq:compareplusfree} and Jensen's inequality the expectation without field satisfies
\[
  \log\av{e^{h_0S_I}}_{B(4lR)}\ge-Cl^2+\log\pip(e^{h_0S_I})\ge-Cl^2+h_0M\abs I .
\]
As a function of $h_0$ the left side is convex and vanishes at zero. So its derivative at $h_0$, which is the expectation of $S_I$ with the field, is at least $M\abs I-Cl^2/h_0\ge M\abs I(1-C/(\lambda l))$.
\end{proof}

\paragraph{Increasing distant fields}
The next lemma shows that the influence of distant fields on the spins in a box can be controlled by the change of the average magnetisation in the box.

\begin{lemma}\label{lem:density}
Let $\varrho\in(0,\varrho_1]$ be a fixed number, with the constant $\varrho_1$ of \cref{lem:distantpins}; the constants may depend on $\varrho$, and $\varrho r\ge1$. Let $D$ be a finite graph with a field $h\ge0$, let $U=B(z,\varrho r)$, where $D$ is homogeneous in $B(z,r)$ and $h\le(Mr^3)^{-1}$ on $B(z,r)$. Let $h'\ge h$ be another field, possibly infinite, with $h'=h$ on $B(z,r)$, and let
\[
  \Delta_U=\frac1{M\abs U}\sum_{x\in U}\bigl(\av{\sigma_x}_{D,h'}-\av{\sigma_x}_{D,h}\bigr).
\]
The density of the law of $\sr{U}$ under $\pi_{D,h'}$ with respect to its law under $\pi_{D,h}$ is nondecreasing and at most $e^{C\Delta_U}$. So the total variation distance of the two laws is at most $C\Delta_U$. Moreover $0\le\av{\sigma_z}_{D,h'}-\av{\sigma_z}_{D,h}\le CM\Delta_U$.

If $U_1,\dots,U_m$ are several boxes of this kind, the total variation distance of the laws of $(\sr{U_1},\dots,\sr{U_m})$ is at most $C\sum_j\Delta_{U_j}$.
\end{lemma}

\begin{proof}
We may assume that $h$ and $h'$ are finite. Otherwise we replace them by $\min(h,t)$ and $\min(h',t)$ with the same number $t\ge(Mr^3)^{-1}$, which does not change them on $B(z,r)$, and let $t\to\infty$; then the laws of the spins converge, and with them all quantities in the lemma.

The density at $\eta$ is proportional to the conditional expectation of $\exp(\sum_y(h'_y-h_y)\sigma_y)$ given $\sr{U}=\eta$. So by \ref{I-FKG} it is nondecreasing in $\eta$, and its largest value is $\pi_{D,h'}(U^+)/\pi_{D,h}(U^+)\le e^{C\Delta_U}$ by \eqref{eq:pinfield2}. If a probability has a density $f\le e^s$ with respect to another one, the total variation distance is at most $1-e^{-s}\le s$. Given the spins in $\partial U$, the mean of $\sigma_z$ is the same under both laws, and its modulus is at most $CM$; see
\eqref{eq:localmean}. This gives the bound for $\av{\sigma_z}$. Finally, by \ref{I-GHS}
\[
  \log\frac{\pi_{D,h'}((U_1\cup\dots\cup U_m)^+)}{\pi_{D,h}((U_1\cup\dots\cup U_m)^+)}\le\sum_j\log\frac{\pi_{D,h'}(U_j^+)}{\pi_{D,h}(U_j^+)} .
\]
Indeed, both sides vanish for $h'=h$. The derivative of the left side with respect to the field at a vertex $y$ is the increase of the mean of $\sigma_y$ when $\bigcup_jU_j$ is pinned. If we pin the sets $U_j$ one after the other and use \eqref{eq:increment} with the present field and the previous pins as background, we see that this is at most the sum of the increases for the single sets, and this sum is the derivative of the right side. Now we argue as before.
\end{proof}

\subsection{A slab with a weak field}
\label{sec:slab}

\paragraph{The model}
For integers $n\ge1$ and $W\in4\N$ let
\[
  \mathbb S_n=(\Z/Wr\Z)^2\times\{-nr,\dots,nr-1\}.
\]
This slab is periodic in the two horizontal directions and has free boundary conditions at its two horizontal \emph{faces}. It consists of $2nW^2$ blocks. Let $\rho=\rho_{n,\lambda}$ be the Ising model on $\mathbb S_n$ with a field with parameter $\lambda\ge0$ everywhere. The magnetisation $\mathsf m_{n,\lambda}(t)=\rho_{n,\lambda}(\sigma_{(y,t)})$ depends only on the height $t$.

\begin{proposition}[Weak fields]\label{prop:slab}
There is a constant $\lambda_*\in(0,1)$ with the following property. Let $a_0,c_0\in(0,1)$ and $P,A\ge1$. If $K_1$ is sufficiently large, depending on $P$, and $D_*$ is sufficiently large, the following holds. Let $L^{a_0}\le n\le L$, $L^{-P}\le\lambda\le\lambda_*$ and $L^{D_*}\le W\le L^{D_*+1}$. If the distance of $t$ from the faces is at least $c_0nr$, then
\begin{equation}\label{eq:slabmag}
  \mathsf m_{n,\lambda}(t)\ge(1-CL^{-A})M .
\end{equation}
Moreover, if $x$ is a vertex at such a height $t$, and if arbitrary nonnegative fields, possibly infinite ones, are added at vertices with heights $t'$, $\abs{t'-t}\ge c_0nr$, then the mean of $\sigma_x$ increases at most by $M\cdot O(L^{-\infty})$.
\end{proposition}

For $\lambda=L^{-P}$ the field is so weak that it contributes very little to the free energy. But it breaks the symmetry, and by the proposition this is enough for a nearly complete magnetisation in the middle of the slab. The proof is inspired by \cite{BodineauSlab}. It consists of four steps. We first control differences of block averages for horizontal neighbours; here we use that the slab is periodic. Then we find tests along a source path that crosses many layers. We bound the exponential moments of these tests under the assumption that there is already some magnetisation. This shows that two distant horizontal sections are almost independent, and therefore the magnetisation is almost
complete. In the last step the assumption is removed by an induction, in which the slab grows and the field decreases.

\begin{lemma}[Horizontal differences]\label{lem:torusgradient}
Let $W\ge100\sqrt k$, $Wr\ge4R$ and $0\le\lambda\le1$. Let $a$ be a real function on the pairs $(x,i)$ of a block $x$ of $\mathbb S_n$ and $i\in\{1,2\}$, and suppose that $a_{x,i}=0$ if the distance of $Q_x$ from the faces is less than $2r$. Then
\begin{equation}\label{eq:torusgradient}
  \log\rho_{n,\lambda}\Bigl(\exp\sum_{x,i}a_{x,i}(Y_x-Y_{x+e_i})\Bigr)\le Ck^2\norm a_2^2+Ce^{-c\sqrt k}\norm a_1 .
\end{equation}
\end{lemma}

\begin{proof}
By H\"older's inequality and symmetry we may assume $a_{x,2}=0$ for all $x$. As in the proof of \cref{lem:gradient} it is enough to consider, for a fixed $\tau\in\{0,\dots,r-1\}$, the averages $Y_x^\tau$ over the points of $Q_x$ whose first coordinate is $rx_1+\tau$. We regard the first coordinate as time. The cross-section is $V=(\Z/Wr\Z)\times\{-nr,\dots,nr-1\}$, which is of type \ref{V-torus}. Let $\mathsf P$ be the normalised transfer matrix. For $j\in\{0,\dots,W-1\}$ let
$F_j=\sum_{x:x_1=j}a_{x,1}Z_{Q_x'}$, where $Q_x'$ is the projection of $Q_x$ to $V$. Let $h=r/k$; this is an integer. With $\mathsf A_j=e^{F_j}\mathsf P^he^{-F_j}$ we get
\[
  \rho_{n,\lambda}\Bigl(\exp\sum_xa_{x,1}(Y^\tau_x-Y^\tau_{x+e_1})\Bigr)=\frac{\Tr\prod_j\bigl(e^{F_j}\mathsf P^re^{-F_j}\bigr)}{\Tr\mathsf P^{Wr}}=\frac{\Tr\prod_j\mathsf A_j^k}{\Tr\mathsf P^{Wr}} .
\]
Let $q=kW$, which is a multiple of $4k$, and $\norm{\mathsf A}_q=(\Tr(\mathsf A\mathsf A^{\mathsf T})^{q/2})^{1/q}$. By H\"older's inequality for traces, the trace of a product of $q$ matrices is at most the product of their norms $\norm\cdot_q$. By \eqref{eq:traceY} and \eqref{eq:alternating}, applied to $2F_j$, and since $qh=Wr$,
\[
  \norm{\mathsf A_j}_q^q\le\Tr\mathsf P^{Wr}\,\exp\bigl(q\,[Ck\norm{a_j}_2^2+Ce^{-c\sqrt k}\norm{a_j}_1]\bigr),
\]
where $a_j$ is the restriction of $a$ to the blocks with $x_1=j$. Hence
\[
  \prod_j\norm{\mathsf A_j}_q^k=\prod_j\bigl(\norm{\mathsf A_j}_q^q\bigr)^{1/W}\le\Tr\mathsf P^{Wr}\,\exp\Bigl(\sum_jk\,[Ck\norm{a_j}_2^2+Ce^{-c\sqrt k}\norm{a_j}_1]\Bigr).
\]
This proves \eqref{eq:torusgradient}; the factor $k$ in the second term is absorbed by the exponential.
\end{proof}

\paragraph{Tests along a path}
Let $U=B(z,\varrho r)$ and $V=B(z',\varrho r)$ be two boxes in $\mathbb S_n$, and let $F$ be the graph $\mathbb S_n$ without field, with the two additional vertices $a$ and $b$ of \cref{lem:auxiliary}. Let $[t_1,t_2]$, with integers $t_1<t_2$, be an interval of heights that separates the two boxes, with distance at least $10r$ from their heights and at least $100r$ from the faces.

\begin{lemma}\label{lem:bandtests}
Let $L^{a_0}\le n\le L$, $t_2-t_1\ge c_0nr$ and $L\le W\le L^{D_*+1}$. For every $A>0$ there is $c_A\in(0,1)$ such that, apart from a part of $\cW_{ab}$ with mass at most $L^{-A}$, the set $\cC$ has the following property. There are $N=\floor{c_An/\log L}$ points $z_1,\dots,z_N\in\mathbb S_n$ with heights in $[t_1,t_2]$, whose heights have mutual distances at least $30r$, and probabilities $\gamma_1,\dots,\gamma_N$ with $\supp\gamma_i\subseteq\cC\cap B(z_i,r)$ and $G(\gamma_i,\gamma_i)\le CM^2$. Here $c_A$ does not depend on $L$, $n$ and $W$, and $C$ does not depend on $A$.
\end{lemma}

\begin{proof}
We may assume that $U$ lies below the heights in $[t_1,t_2]$ and $V$ above them. Otherwise we exchange $U$ and $a$ with $V$ and $b$; this does not change the statement, because $\cW_{ab}=\cW_{ba}$.

We use the cells $Q$ of side length $d=\floor{\delta r}$ and the points $z_Q$ from \cref{sec:singlecap}. Let $c'$ be a numerical constant such that among $m$ different cells there are at least $c'm$ with mutual distances at least $20d$. We take $P=(2+\log6)/c'$ in \cref{prop:singlecap}, which gives us $\delta$ and $c_1$. Let $B$ be a large number, and $\mathsf l=\ceil{B\log L}r$. We divide $[t_1,t_2]$ into intervals of length $3\mathsf l$. Their number is at least $cn/(B\log L)$. Let $[t,t+\mathsf l]$ be the middle part of one of these intervals. The set $\cC$ contains a path from $a$ to $b$ that visits $a$ and $b$ only at its ends. Without its two ends it leads from $U$ to $V$, and so from a height below $t$ to a height above $t+\mathsf l$. Consider the
part between the last visit to the height $t$ before the first visit to the height $t+\mathsf l$, and this first visit. We look at this part in local coordinates, that is, we lift it to $\Z^3$ such that its first point is in a fixed fundamental domain of the horizontal periods, and we consider the sequence of cells in $\Z^3$ that it visits. After the erasure of loops we take the first $m_0=\floor{\mathsf l/(2d)}$ cells. They form a simple path of cells with diameter at most $\mathsf l/2$. Since $\mathsf l$ is much smaller than the period $Wr$, the neighbourhood of these cells can be identified with a part of $\mathbb S_n$, and \cref{prop:singlecap}, which only concerns the
graph near the given cells, can be applied in these coordinates. It is not necessary that the period is a multiple of $d$. If one of these cells satisfies $\capa(\cC\cap B(z_Q,r/2))\ge c_1/M^2$, we have found a point $z_i=z_Q$ and, by the definition
of the capacity, a probability $\gamma_i$.

There are at most $L^{C}$ possible first cells, where $C$ depends on $D_*$ and $\delta$, and at most $6^{m_0}$ simple paths of cells from a given first cell. If none of the cells has the desired property, we choose by a fixed rule $\ceil{c'm_0}$ of them with mutual distances at least $20d$. So by \eqref{eq:singlecap} this case has the mass at most $L^C6^{m_0}e^{-Pc'm_0}\le L^Ce^{-2m_0}$. Since $m_0\ge cB\log L/\delta$, this is at most $L^{-A-1}$ if $B$ is large enough. We sum over the intervals; since $n\le L$, there are at most $L$ of them if $L$ is large. Points in different intervals have heights with distance at least $\mathsf l\ge30r$.
\end{proof}

\begin{lemma}[Exponential moments of the tests]\label{lem:slabtests}
There is a constant $\lambda_*\in(0,1)$ with the following property. Let $P\ge1$ and $C_0<\infty$. If $K_1$ in \eqref{eq:kandr} is large enough, depending on $P$, there is $u_0>0$, depending on $P$, $C_0$ and $K_1$, such that the following holds for $L^{-P}\le\lambda\le\lambda_*$ and $W\ge L^{P+3}$. Let $z_1,\dots,z_N\in\mathbb S_n$, $N\le L$, be points with distance at least $100r$ from the faces, whose heights have mutual distances at least $30r$. Let $\gamma_i$ be a probability on $B(z_i,r)$ with
$G(\gamma_i,\gamma_i)\le C_0M^2$, and suppose that
\begin{equation}\label{eq:halfmag}
  \mathsf m_{n,\lambda}(t)\ge\tfrac13M\quad\text{if }t\text{ has distance at most }10r\text{ from the height of some }z_i .
\end{equation}
Then for $X=M^{-1}\sum_{i=1}^N\sigma(\gamma_i)$
\begin{equation}\label{eq:slabtests}
  \rho_{n,\lambda}(e^{-uX})\le e^{-uN/4}\qquad\text{for}\quad0\le u\le u_0(\log L)^{-6}.
\end{equation}
\end{lemma}

\begin{proof}
The structure of the proof is the same as for \cref{prop:sparsetests}. We write $\rho=\rho_{n,\lambda}$. In this proof $C$ and $c$ denote constants that do not depend on $C_0$ and $P$; a constant that depends on $C_0$ is denoted by $C'_0$. Let $x,y\in B(z_i,6r)$. Then $\abs{x-y}\le12r$, and the distance of $x$ from the faces is at least $94r$. So $\mathbb S_n$ is homogeneous in $B(x,24r)$, and \eqref{eq:GFG} with $m=12r$ gives $G_{\mathbb S_n}(x,y)\le G(x,y)+CM^2$. So \ref{I-DSS} implies two statements. First, for all fields on $\mathbb S_n$ the variance of $\sigma(\gamma_i)$ is at most $C'_0M^2$. Secondly, changing the field in $B(z_i,6r)$ by $\lambda/(Mr^3)$ changes the mean of $\sigma_x$, $x\in B(z_i,4r)$, at most by $C\lambda M$; here the measures $\gamma_i$ do not
occur, and the constant does not depend on $C_0$. By \eqref{eq:localmean} $\rho(\sigma_x)\le CM$ for these $x$.

\step{First passage} For $v\ge0$ let $\rho_v$ be the probability with density proportional to $e^{-vX}$ with respect to $\rho$. By \eqref{eq:halfmag} $\rho(X)\ge\frac13N$. If $\rho_v(X)\ge\frac14N$ for all $v\le u$, then \eqref{eq:slabtests} follows by integration, since $\log\rho(e^{-uX})=-\int_0^u\rho_v(X)dv$. Otherwise let $v\le u$ be the first number with $\rho_v(X)=\frac14N$. By Jensen's inequality
\begin{equation}\label{eq:entslab}
  \Ent(\rho_v\,\|\,\rho)=-v\rho_v(X)-\log\rho(e^{-vX})\le v\rho(X)\le CvN .
\end{equation}

\step{Loss of magnetisation near the tests} Let $w_i(x)$ be the difference of the means of $\sigma_x$ under the following two measures: in the first one the uniform field is omitted in $B(z_i,6r)$; in the second one it is also omitted there, and the additional field $-\frac vM\sum_{j\neq i}\gamma_j$ is present. Both fields vanish in $B(z_i,6r)$, and \cref{prop:avgpoint} can be applied with $\varrho=r/R\in[\frac12\varrho_0,\varrho_0]$; its constant is uniform for these $\varrho$. Omitting $\gamma_i$ changes the mean of $\sigma(\gamma_i)$ at most by $C'_0vM$. So for every $\eps>0$
\begin{align*}
  \rho(\sigma(\gamma_i))-\rho_v(\sigma(\gamma_i))&\le(C'_0v+C\lambda)M+\max_{x\in B(z_i,r)}w_i(x)\\
  &\le\bigl(C'_0v+C\lambda+\eps\bigr)M+\frac{C_\eps}{r^3}\sum_{x\in B(z_i,4r)}w_i(x),\\
  w_i(x)&\le\rho(\sigma_x)-\rho_v(\sigma_x)+C\lambda M\qquad(x\in B(z_i,4r)).
\end{align*}
We divide by $M$ and sum over $i$. The left side becomes $\rho(X)-\rho_v(X)\ge\frac1{12}N$. We choose first $\eps$ and then $\lambda_*$ small enough; these are numerical constants. Then we choose $u_0$ so small that $C'_0u_0$ is small. This gives
\begin{equation}\label{eq:slabdeficit}
  \sum_{x\in J}\bigl(\rho(Y_x)-\rho_v(Y_x)\bigr)\ge c_1N ,
\end{equation}
with a numerical constant $c_1$, where $J$ is the set of all blocks that meet one of the boxes $B(z_i,4r)$. We have $\abs J\le CN$, and at most $C$ blocks of $J$ have the same third coordinate.

\step{Spreading the mass horizontally} Let $H$ be a power of two with $\lambda^{-1/2}\le H<2\lambda^{-1/2}$; so $H<W/4$. We move a unit mass from each $x\in J$ to the uniform distribution on a horizontal square of $H\times H$ blocks, by doubling the square successively in the two horizontal directions. Let $p_y$ be the total mass that arrives at the block $y$. As in the proof of \cref{lem:sparseblocks}
\[
  \sum_{x\in J}Y_x-\sum_yp_yY_y=\sum_{x,i}f_{x,i}(Y_x-Y_{x+e_i}).
\]
When a square of side $s$ is doubled, the function $f$ changes by at most $C/s$ on at most $Cs^2$ pairs $(x,i)$. Since at most $C$ blocks of $J$ have the same height, the changes at the scale $s$ have the $\ell^2$-norm at most $C\sqrt N$ and the $\ell^1$-norm at most $CNs$. Hence
\begin{equation}\label{eq:spreadnorms}
  \norm p_1\le CN,\quad\norm p_\infty\le CH^{-2}\le C\lambda,\quad\norm f_1\le CNH,\quad\norm f_2^2\le CN(1+\log H)^2 .
\end{equation}

\step{Contradiction} Since $\rho$ is invariant under horizontal translations, $\rho(Y_x)=\rho(Y_{x+e_i})$. Let $b>0$. By the Cauchy--Schwarz inequality
\[
  \log\rho\Bigl(e^{b\sum_{x\in J}(\rho(Y_x)-Y_x)}\Bigr)\le\tfrac12\log\rho\Bigl(e^{-2b\sum f_{x,i}(Y_x-Y_{x+e_i})}\Bigr)+\tfrac12\log\rho\Bigl(e^{2b\sum_yp_y(\rho(Y_y)-Y_y)}\Bigr).
\]
The first term is at most $Cb^2k^2\norm f_2^2+Cbe^{-c\sqrt k}\norm f_1$ by \eqref{eq:torusgradient}. For the second one we need the variance of $\sum_yp_yY_y$ under the measures in which a field $-\theta p_y$, $0\le\theta\le2b$, is added to the parameter $\lambda$ in the block $y$. If $2b\norm p_\infty\le\lambda/2$, which is true for small $b$, then the parameter is still at least $\lambda/2$ everywhere. So by \ref{I-GHS} the variance is at most
\[
  \sum_{x,y}p_xp_y\Cov_{\rho_{n,\lambda/2}}(Y_x,Y_y)\le\norm p_1\norm p_\infty\max_x\frac d{d\lambda'}\rho_{n,\lambda'}(Y_x)\big|_{\lambda'=\lambda/2}\le\frac{CN}{H^2\lambda}\le CN,
\]
since $\rho_{n,\lambda'}(Y_x)$ is a concave function of $\lambda'\ge0$ that vanishes at zero and is at most $C$ for $\lambda'\le1$; blocks near the faces do not occur. Altogether
\[
  \log\rho\Bigl(e^{b\sum_{x\in J}(\rho(Y_x)-Y_x)}\Bigr)\le Cb^2N\bigl[k^2(1+\log H)^2+1\bigr]+CbNHe^{-c\sqrt k}\le C'b^2N\log^6L+\tfrac14c_1bN,
\]
if $K_1$ is large, because $H\le2L^{P/2}$; here $C'$ depends on $P$ and $K_1$. On the other hand the variational characterisation of the relative entropy and \eqref{eq:slabdeficit} show that $\Ent(\rho_v\,\|\,\rho)$ is at least $c_1bN$ minus the left side. With $b=c_2(\log L)^{-6}$ and a small number $c_2$, which depends on $C'$, we get $\Ent(\rho_v\,\|\,\rho)\ge\frac12c_1bN$. This contradicts \eqref{eq:entslab} if $u_0$ is small enough.
\end{proof}

\begin{lemma}[Two horizontal sections]\label{lem:sections}
Let $a_0,\eta\in(0,1)$, $P,A\ge1$ and $D_*\ge P+A+3$, and let $K_1$ be so large that \cref{lem:slabtests} can be used with the exponent $P$. Let $L^{a_0}\le n\le L$, $L^{-P}\le\lambda\le\lambda_*$ and $L^{D_*}\le W\le L^{D_*+1}$. Let $t_0$ be a height such that $\mathsf m_{n,\lambda}(t)\ge\frac13M$ for $\abs{t-t_0}\le\eta nr+20r$, and such that these heights have distance at least $\eta nr$ from the faces.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{sec:shield} If arbitrary nonnegative fields are added at heights $t$ with $\abs{t-t_0}\ge\frac12\eta nr$, then the mean of $\sigma_x$ increases at most by $M\cdot O(L^{-\infty})$ for every vertex $x$ at the height $t_0$.
\item\label{sec:full} $\mathsf m_{n,\lambda}(t_0)\ge(1-CL^{-A-1})M$.
\end{enumerate}
\end{lemma}

\begin{proof}
\step{Covariances} Let $U=B(x,\varrho r)$ with a vertex $x$ at the height $t_0$, and let $V=B(y,\varrho r)$, where the height of $y$ is $t_0\pm\floor{\frac12\eta nr}$. We claim
\begin{equation}\label{eq:slabcov}
  \frac1{M^2\abs U\abs V}\sum_{x'\in U,\,y'\in V}\Cov_\rho(\sigma_{x'},\sigma_{y'})=O(L^{-\infty}).
\end{equation}
Let $F$ be the graph $\mathbb S_n$ with the auxiliary vertices $a,b$ for the boxes $U$ and $V$. By \eqref{eq:auxiliary} the left side is at most $C\Cov_{F,\lambda}(\sigma_a,\sigma_b)$. Let $A'>0$. Apart from a mass of $L^{-A'}$ the cluster $\cC$ has the property in \cref{lem:bandtests} for an interval of heights between $U$ and $V$. Let then $\lambda_\cC=\frac u{2M}\sum_i\gamma_i$ with $u=u_0(\log L)^{-6}$, and $\lambda_\cC=0$ otherwise. By \eqref{eq:clustertest}, \eqref{eq:auxspins} and \cref{lem:slabtests}
\[
  \Cov_{F,\lambda}(\sigma_a,\sigma_b)\le L^{-A'}+C\max\rho(e^{-uX})^{1/2}\le L^{-A'}+Ce^{-uN/8},
\]
and $uN\ge c\,n(\log L)^{-7}\ge L^{a_0/2}$. Since $A'$ is arbitrary, \eqref{eq:slabcov} follows.

\step{Pinning two sections} We cover the two sections of $\mathbb S_n$ at the heights $t_0\pm\floor{\frac12\eta nr}$ by at most $CW^2$ boxes $V_j$ of this kind. If we pin all of them plus, then by \eqref{eq:increment}, \eqref{eq:pinfield} and \eqref{eq:slabcov} the average of the magnetisation in $U$ increases at most by
\[
  \sum_j\frac C{M\abs U\abs{V_j}}\sum_{x'\in U,\,y'\in V_j}\Cov_\rho(\sigma_{x'},\sigma_{y'})=M\cdot O(L^{-\infty}),
\]
because the number of boxes is at most a power of $L$. By \cref{lem:density} the same is true for the mean at the single vertex $x$. Once the sections are pinned, additional fields beyond them have no influence on $\sigma_x$. Since pinning the sections only increases the mean, \ref{sec:shield} follows.

\step{A lower bound if the sections are pinned} Let $l=\floor{L^{P+A+1}}$. By \cref{lem:cubefield} there are a box $B(4lR)$ with free boundary conditions and with the parameter $\lambda$ in $B(lR)$, and a vertex in it whose magnetisation is at least $(1-C/(\lambda l))M\ge(1-CL^{-A-1})M$. We translate the box such that this vertex becomes $x$. Since $W\ge L^{P+A+3}$, its horizontal extension is smaller than the period. We pin those of its vertices that lie in the two sections, and omit everything beyond them. This does not decrease the
magnetisation at $x$. Then we add the vertices, the edges and the fields that are missing in the part of $\mathbb S_n$ between the two sections. By \ref{I-GKS} this does not decrease the magnetisation either. So if the two sections are pinned plus, the mean of $\sigma_x$ is at least $(1-CL^{-A-1})M$. By Step~2 the pins increase this mean only by $M\cdot O(L^{-\infty})$. So the same lower bound, with another constant, is true without pins.
\end{proof}

\begin{proof}[Proof of \cref{prop:slab}]
Let $\lambda_*$ be the constant of \cref{lem:slabtests}. We choose $K_1$ and $D_*$ so large that \cref{lem:sections} can be used with the exponent $P$ and also with $P+1$ in place of $P$, and such that $L^{D_*}r\ge4R$ for all $L\ge2$. It suffices to find a height $n_*\le n^{3/4}$ such that
\begin{equation}\label{eq:seed}
  \mathsf m_{n_*,\lambda_{\min}}(0)\ge\tfrac12M,\qquad\lambda_{\min}=L^{-P}.
\end{equation}
Indeed, if this is true, we place translates of $\mathbb S_{n_*}$ in $\mathbb S_n$. By \ref{I-GKS} $\mathsf m_{n,\lambda}(t)\ge\frac12M$ for all $\lambda\ge L^{-P}$ and all heights $t$ with distance at least $n_*r$ from the faces. So \cref{lem:sections} can be applied with $\eta=c_0/4$ and with every height $t_0$ whose distance from the faces is at least $c_0nr$. This is the proposition.

Let $\eta>0$ be a small number, which is chosen below, and let
\[
  n_0=\floor{n^{1/2}},\qquad n_{j+1}=\ceil{(1+2\eta)n_j},\qquad\lambda_j=\bigl(\tfrac34\bigr)^jn^{-1/4}.
\]
Let $J$ be the first number with $\lambda_J\le\lambda_{\min}$. So $\frac34L^{-P}\le\lambda_j\le\lambda_*$ for $j\le J$ if $L$ is large, and $J\le C_P\log L$. We have $n_J\le(1+3\eta)^Jn_0$, and if $\eta$ is small enough, depending on $P$ and $a_0$, this is at most $n^{3/4}$. We show by induction that $\mathsf m_{n_j,\lambda_j}(0)\ge\frac12M$ for $0\le j\le J$. For $j=J$ this gives \eqref{eq:seed}.

Let $j=0$. By \cref{lem:cubefield} with $l=cn_0$ and a small constant $c$ there is a box that fits into the slab $\mathbb S_{n_0}$, even if one of the points of its inner box is moved to the height zero, and by \ref{I-GKS} $\mathsf m_{n_0,\lambda_0}(0)\ge(1-C/(\lambda_0n_0))M\ge\frac12M$, since $\lambda_0n_0\ge cn^{1/4}$.

Suppose that the claim is true for $j<J$. We consider the slab $\mathbb S_{n_{j+1}}$ with the parameter $\lambda_j$. The slab $\mathbb S_{n_j}$ can be placed in it such that its centre has any height $t$ with $\abs t\le2\eta n_jr$. So by \ref{I-GKS} $\mathsf m_{n_{j+1},\lambda_j}(t)\ge\frac12M$ for these $t$. If $\eta$ is small, this includes all $t$ with $\abs t\le\eta n_{j+1}r+20r$. By \cref{lem:sections}\ref{sec:full}, with $P+1$ in place of $P$ and $a_0/3$ in place of $a_0$,
$\mathsf m_{n_{j+1},\lambda_j}(0)\ge(1-CL^{-1})M$. By \ref{I-GHS} the function $\lambda\mapsto\mathsf m_{n_{j+1},\lambda}(0)$ is concave on $[0,\infty)$, and it vanishes at zero. Therefore
\[
  \mathsf m_{n_{j+1},\lambda_{j+1}}(0)\ge\tfrac34\,\mathsf m_{n_{j+1},\lambda_j}(0)\ge\tfrac34(1-CL^{-1})M\ge\tfrac12M.\qedhere
\]
\end{proof}

\subsection{The cost of closing cubes}
\label{sec:closing}

For a set $E'$ of edges we write $\{\omega_{E'}=0\}$ for the event that all edges in $E'$ are closed. For a set $Q$ of vertices let $E(Q)$ be the set of edges with both endpoints in $Q$.

\begin{proposition}\label{prop:closing}
Let $D=B(6Lr)$ and $Q=B(4Lr)$. For every $\xi>0$
\begin{equation}\label{eq:closing}
  0\le\log\frac{\phi_D^{\free}(\omega_{E(Q)}=0)}{\phi_D^{\wired}(\omega_{E(Q)}=0)}\le C_\xi\,L^{1+\xi}.
\end{equation}
\end{proposition}

\begin{proof}
The lower bound follows from \ref{F-mon}.

\step{Reduction to pinned faces} Let $S=\partial B(5Lr)$. By \ref{F-mon} $\phi_D^{\wired}(\omega_{E(Q)}=0)\ge\phi^{\wired}_{B(5Lr)}(\omega_{E(Q)}=0)$. In the Edwards--Sokal coupling for $D$ with free boundary conditions the law of the edges in $B(5Lr)$, given $S^+$, is $\phi^{\wired}_{B(5Lr)}$. If we require instead that the edges in $E(Q)$ are closed, the spins have the law of the Ising model on the graph $D\setminus E(Q)$, from which these edges have been removed. So by Bayes' formula
\[
  \frac{\phi_D^{\free}(\omega_{E(Q)}=0)}{\phi_D^{\wired}(\omega_{E(Q)}=0)}\le\frac{\phi_D^{\free}(\omega_{E(Q)}=0)}{\phi^{\wired}_{B(5Lr)}(\omega_{E(Q)}=0)}=\frac{\pi_D(S^+)}{\pi_{D\setminus E(Q)}(S^+)} .
\]
Let $\mathbb A=\{x:\frac92Lr\le\abs x\le\frac{11}2Lr\}$. Denote by $\pi_{\mathbb A}^+$ and $\pi_{\mathbb A}^0$ the Ising models on $\mathbb A$ with plus spins outside and with free boundary conditions. By \ref{I-FKG} $\pi_D(S^+)\le\pi^+_{\mathbb A}(S^+)$, and by \ref{I-GKS} $\pi_{D\setminus E(Q)}(S^+)\ge\pi_{\mathbb A}^0(S^+)$. The sphere $S$ has six faces $A_1,\dots,A_6$. As in the proof of \cref{lem:density}
\[
  \log\frac{\pi_{\mathbb A}^+(S^+)}{\pi_{\mathbb A}^0(S^+)}\le\sum_{i=1}^6\log\frac{\pi_{\mathbb A}^+(A_i^+)}{\pi_{\mathbb A}^0(A_i^+)} .
\]
Let $n=\ceil{L^{\xi'}}$ with $0<\xi'<\min(\xi,1)$. We shall use \cref{prop:slab} with $P=3$, $A=1$, $a_0=\frac12\xi'$ and $c_0=\frac12$. This determines $K_1$ and $D_*$. Let $r'$ be an auxiliary unit, that is, a multiple of $k=\ceil{K_1\log^2L}$ with $\frac12\varrho_0R\le r'\le\varrho_0R$, and let
\[
  s=\ceil{10Lr/r'}+30 .
\]
So $s\asymp L$. In the rest of this proof all slabs are defined with the unit $r'$. For a face $A=A_i$ let $\mathbb B\subset\mathbb A$ be a box with $A$ in its middle plane, with height $2nr'$ and with a square base of side length $sr'$, such that $A$ has distance at least $10r'$ from the lateral sides of $\mathbb B$. This is possible for large $L$, because $sr'\le10Lr+31r'$ and $nr'$ is much smaller than $Lr$. Let $\pi^+_{\mathbb B}$ and $\pi^0_{\mathbb B}$ be the Ising models on $\mathbb B$ without field, where for $\pi_{\mathbb B}^+$ all spins at the neighbours of $\mathbb B$ in $\Z^3\setminus\mathbb B$ are fixed to $+1$, and for $\pi_{\mathbb B}^0$ these spins are absent. The spins of $\mathbb B$ itself are not fixed in either case. Then
$\pi_{\mathbb A}^+(A^+)\le\pi_{\mathbb B}^+(A^+)$ by \ref{I-FKG}, because $\pi_{\mathbb B}^+$ arises from $\pi_{\mathbb A}^+$ if all spins in $\mathbb A\setminus\mathbb B$ are pinned plus, and $\pi_{\mathbb A}^0(A^+)\ge\pi_{\mathbb B}^0(A^+)$ by \ref{I-GKS}. So it is enough to show
\begin{equation}\label{eq:oneface}
  \log\frac{\pi_{\mathbb B}^+(A^+)}{\pi^0_{\mathbb B}(A^+)}\le C\,L^{1+\xi'} .
\end{equation}

\step{Many copies} The lateral sides of $\mathbb B$ have an area of order $Ln$ in units of $R^2$, whereas its horizontal faces have an area of order $L^2$. We show that the horizontal faces are not important. Let $W$ be a multiple of $4s$ with $L^{D_*}\le W\le L^{D_*+1}$. We divide the slab $\mathbb S_n$ into $b=(W/s)^2$ translates of $\mathbb B$. Let $\mathcal A$ be the union of the corresponding translates of $A$. Let $\rho^0=\rho_{n,0}$, and let $\rho^+$ be the model on $\mathbb S_n$ without field in which the spins above and below
the slab are fixed to $+1$. We claim that
\begin{equation}\label{eq:manycopies}
  \log\frac{\rho^+(\mathcal A^+)}{\rho^0(\mathcal A^+)}\le C\,W^2n\,L^{-3}+O(L^{-\infty}) .
\end{equation}

Let $\lambda=L^{-3}$, and let $\rho^+_\lambda$ and $\rho^0_\lambda$ be the same models with the additional field with parameter $\lambda$. Let $\mathsf Y=\sum_xY_x$ be the sum over all blocks. Since $\rho^+_\lambda(\mathcal A^+)=\rho^+(\indic{\mathcal A^+}e^{\lambda\mathsf Y})/\rho^+(e^{\lambda\mathsf Y})$, and similarly for $\rho^0$,
\[
  \log\frac{\rho^+(\mathcal A^+)}{\rho^0(\mathcal A^+)}=\log\frac{\rho^+_\lambda(\mathcal A^+)}{\rho^0_\lambda(\mathcal A^+)}+\log\frac{\rho^+(e^{\lambda\mathsf Y})}{\rho^0(e^{\lambda\mathsf Y})}-\log\frac{\rho^+(e^{\lambda\mathsf Y}\mid\mathcal A^+)}{\rho^0(e^{\lambda\mathsf Y}\mid\mathcal A^+)} .
\]
The last quotient is at least one by \ref{I-FKG}. The derivative of the second term with respect to $\lambda$ is $\rho^+_\lambda(\mathsf Y)-\rho^0_\lambda(\mathsf Y)$, which is nonincreasing in $\lambda$ by \ref{I-GHS}. So the second term is at most $\lambda\rho^+(\mathsf Y)$. By \cref{prop:onearm} the mean of a spin at distance $s'$ from the boundary of the slab is at most $C\sqrt{a_{s'}}$ for $s'\le r'$ and at most $CM$ for $s'\ge r'$. Since $\sum_{s'\le r'}\sqrt{a_{s'}}\le Cr'\sqrt{a_{r'}}$ by \eqref{eq:apowers}, we get $\rho^+(\mathsf Y)\le CW^2n$.

For the first term we cover $\mathcal A$ by at most $CW^2$ boxes $U_j$ of radius $\varrho r'$ whose centres have the height of $\mathcal A$. By \eqref{eq:pinfield2}, \ref{I-GHS} and \ref{I-FKG}, as in the proof of \cref{lem:density}, it is at most
\[
  \sum_j\log\frac{\rho^+_\lambda(U_j^+)}{\rho^0_\lambda(U_j^+)}\le\sum_j\frac C{M\abs{U_j}}\sum_{x\in U_j}\bigl(\rho^+_\lambda(\sigma_x)-\rho^0_\lambda(\sigma_x)\bigr).
\]
The spins outside the slab act as fields in the two outermost layers. So by \cref{prop:slab} each term is $O(L^{-\infty})$, and the number of terms is at most a power of $L$. This proves \eqref{eq:manycopies}.

\step{Separating the copies} Let $\cU$ be the set of all vertices of $\mathbb S_n$ that are incident to an edge between two different translates of $\mathbb B$. Given the spins in $\cU$, the spins in the interiors of the different copies are independent. We divide $\cU$ into at most $Cbsn$ pieces of diameter at most $r'$. Their distance from $\mathcal A$ is at least $9r'$. By \cref{cor:K1}, applied to one piece after the other, the conditional probability of $\mathcal A^+$ given $\sr{\cU}$ changes at most by the factor
$e^{Cbsn}$ if $\sr{\cU}$ is changed. This is true for $\rho^+$ and for $\rho^0$, and also for the model in which the edges between the copies have been removed; for the last one the probability of $\mathcal A^+$ is $\pi_{\mathbb B}^0(A^+)^b$, and given $\sr{\cU}$ the interiors have the same law as under $\rho^0$.

On the other hand $\pi_{\mathbb B}^+(A^+)^b\le\rho^+(\mathcal A^+\mid\cU^+)$. To see this compare one copy of $\mathbb B$ under $\rho^+(\,\cdot\mid\cU^+)$ with $\pi_{\mathbb B}^+$. Above and below the copy the fixed spins outside produce the same field for both measures. At the lateral sides the vertices of the copy belong to $\cU$, so they are pinned plus under the first measure, whereas under the second one there is only the finite field that comes from the plus spins at their neighbours outside. So the
inequality follows from \ref{I-GKS}. Altogether
\[
  \pi^+_{\mathbb B}(A^+)^b\le\rho^+(\mathcal A^+\mid\cU^+)\le e^{Cbsn}\rho^+(\mathcal A^+),\qquad\pi_{\mathbb B}^0(A^+)^b\ge e^{-Cbsn}\rho^0(\mathcal A^+).
\]
Together with \eqref{eq:manycopies} and $W^2=bs^2$ we obtain
\[
  \log\frac{\pi_{\mathbb B}^+(A^+)}{\pi_{\mathbb B}^0(A^+)}\le Csn+C\,s^2nL^{-3}+O(L^{-\infty}).
\]
Since $s\asymp L$ and $n\le2L^{\xi'}$, this is at most $CL^{1+\xi'}$.
\end{proof}

\paragraph{Scales and deleted edges}
In the next step we close the edges in many small cubes. We fix the exponents
\begin{equation}\label{eq:exponents}
  a=\tfrac1{40},\qquad\delta=\tfrac a5,\qquad0<\gamma<\tfrac{a\delta}{10},
\end{equation}
and the scales
\begin{equation}\label{eq:scales}
  u=\ceil{(\log L)^{6/5}}\ \ll\ d=\ceil{L^\gamma}\ \ll\ w=\floor{L^a}\ \ll\ L .
\end{equation}
Let $D$ be a cube with side length between $Lr$ and $1000Lr$. We delete a set $H$ of edges from $D$ and denote the remaining graph by $D\setminus H$. Let $g^{\free}_H(x,y)$ and $g^{\wired}_H(x,y)$ be the two-point functions of the random-cluster models on $D\setminus H$ with free and with wired boundary conditions; for the wired model we count the connections through $\partial D$, so that $g_H^{\wired}$ is the correlation in the graph in which $\partial D$ is identified to one vertex. Let $m_H(x)$ be the magnetisation in $D\setminus H$ with plus boundary
conditions on $\partial D$. We always suppose that the deleted edges lie in \emph{layers}
\[
  \{x:\abs{x_3-t_j}\le32ur\},\qquad\abs{t_i-t_j}\ge20dr\quad(i\neq j).
\]
We say that a point or a set is \emph{far from the boundary} if its distance from $\partial D$ is at least $c_0Lr$, where $c_0$ is a fixed small constant.

The exponent $6/5$ in the definition of $u$ has been chosen such that
\begin{equation}\label{eq:uchoice}
  \exp\Bigl(-\frac{cu}{\log^5(2+u)}\Bigr)=O(L^{-\infty}),\qquad\exp\bigl(Cu^{3/4}\log\log u\bigr)=L^{o(1)} .
\end{equation}

\paragraph{The magnetisation in the graph with deleted edges}
If the distance of $x$ from $\partial D$ is at least $c_0ur$, then
\begin{equation}\label{eq:mHupper}
  m_H(x)\le(1+O(L^{-\infty}))M ,
\end{equation}
also if arbitrary nonnegative fields are added at a distance of at least $c_0ur$ from $x$. This follows from \eqref{eq:mplus} and \eqref{eq:uchoice}, if we restore the deleted edges and pin a sphere around $x$.

\begin{lemma}[Between the layers]\label{lem:betweenlayers}
Let $x$ be far from the boundary, and let the distance of $x_3$ from all numbers $t_j$ be at least $c_0dr$. Then $m_H(x)=(1+O(L^{-\infty}))M$. Consequently, if $U_1,\dots,U_m$ are boxes of radius $\varrho r$ whose centres have these properties, and if $m$ is at most a power of $L$, then the law of the spins in $U_1\cup\dots\cup U_m$ for plus boundary conditions on $\partial D$ changes, in total variation, only by $O(L^{-\infty})$ if arbitrary nonnegative fields are added at a distance of at least $c_0ur$ from these boxes.
\end{lemma}

\begin{proof}
The graph $D\setminus H$ and the point $x$ are given. Let $A\ge1$ be an integer. We show that
\begin{equation}\label{eq:mHlower}
  m_H(x)\ge(1-C_AL^{-A})M
\end{equation}
if $L\ge L_0(A)$ and $\beta\le\beta_1(L,A)$. For this purpose we use \cref{prop:slab} with the exponents $A$ and $P=A+3$, with $\frac12\gamma$ in place of $a_0$ and $\frac12$ in place of $c_0$. This determines constants $K_1$ and $D_*$ that depend on $A$. Let $r'$ be an auxiliary unit, that is, a multiple of $k=\ceil{K_1\log^2L}$ with $\frac12\varrho_0R\le r'\le\varrho_0R$, and let $n=\floor{c_0d/8}$. Then $nr'\le\frac14c_0dr$, and $L^{\gamma/2}\le n\le L$ if $L$ is large.

Consider the slab $\{y\in D:-nr'\le y_3-x_3<nr'\}$. No edge has been deleted in it, because $32ur$ is smaller than $\frac14c_0dr$. By \ref{I-GKS} $m_H(x)$ does not increase if we keep only this slab, with free boundary conditions at its horizontal faces and with plus boundary conditions at its lateral sides. We add a field with parameter $\lambda=L^{-P}$ in the slab, that is, the field $\lambda/(Mr'^3)$ at every vertex. The magnetisation at $x$ is then at least the number $\mathsf m_{n,\lambda}(0)$ of a periodic slab $\mathbb S_n$ that is
defined with the unit $r'$ and has a period $Wr'$ larger than the side length of $D$, because pinning the lateral sides in $\mathbb S_n$ increases the magnetisation. Here $L^{D_*}\le W\le L^{D_*+1}$. By \cref{prop:slab} $\mathsf m_{n,\lambda}(0)\ge(1-C_AL^{-A})M$. Now we remove the field. By \ref{I-DSS} the magnetisation decreases at most by
\[
  \frac\lambda{Mr'^3}\sum_{\abs y\le1000Lr}G(y)\le\frac\lambda{Mr'^3}\,C(Lr)^3M^2\le C\lambda L^3M=CL^{-A}M .
\]
This proves \eqref{eq:mHlower}. Since $A$ is arbitrary, the first statement follows together with \eqref{eq:mHupper}; only the auxiliary slab, and not the graph $D\setminus H$, depends on $A$. The first statement is also true with $\frac12c_0$ in place of $c_0$. So we can use it for all points of the boxes $U_i$, and the second statement follows from \cref{lem:density}, because by the first statement and \eqref{eq:mHupper} the magnetisation in these boxes increases only by $M\cdot O(L^{-\infty})$.
\end{proof}

We call a point $x$ that is far from the boundary \emph{accessible} if $\abs{x_3-t_j}\le40ur$ for some $j$, and if in the layer with the number $j$ no edge at a horizontal distance of less than $10wr$ from $x$ has been deleted.

\begin{lemma}[Inside the layers]\label{lem:accessible}
Suppose that the side length of $D$ is at most $100Lr$ and that all deleted edges lie in the smaller layers $\{x:\abs{x_3-t_j}\le30ur\}$. Then for every accessible point $x$
\begin{equation}\label{eq:accessible}
  m_H(x)\ge(1-CL^{-a/4})M .
\end{equation}
Moreover, if a nonnegative field is added in a box $U$ of radius $\varrho r$ whose centre has the properties in \cref{lem:betweenlayers} and a distance of at least $c_0dr$ from $x$, then $m_H(x)$ increases at most by $M\cdot O(L^{-\infty})$.
\end{lemma}

\begin{proof}
\step{A column of blocks} Consider the vertical column that consists of the points with heights in $[x_3-3dr,x_3+3dr)$ and has as its base a square of $5wr\times5wr$ points around $x$. No edges have been deleted in it: for the layer with the number $j$ this follows from the definition of an accessible point, and the other layers do not meet the column, because $\abs{t_i-t_j}\ge20dr$. In this proof we use a partition into blocks that is translated such that the column is a union of blocks. So there is a horizontal layer of blocks with the
heights in $[x_3-r,x_3)$. Let $\mathsf Z$ be the average of $Y$ over a square array of $w\times w$ blocks of this layer in the middle of the column, and let $\mathsf Z'$ be the average over the same array, translated by $3dr$ upwards. These blocks have the heights in $[x_3+3dr-r,x_3+3dr)$. Let $S$ be the union of the two end plates of the column with thickness $r$. So $\mathsf Z'$ is a function of $\sr{S}$. We claim that
\begin{equation}\label{eq:Zcolumn}
  \pi\bigl(\mathsf Z'-\mathsf Z>\eps\bigr)=O(L^{-\infty}),\qquad\eps=L^{-a/4},
\end{equation}
where $\pi$ is the model on $D\setminus H$ with plus boundary conditions.

First, the laws of $\sr{S}$ under $\pi$ and under $\pip$ differ in total variation only by $O(L^{-\infty})$. Indeed, in both cases we pin plus the boundaries of the two boxes whose points have distance at most $\floor{dr/4}$ from one of the plates. By \cref{lem:betweenlayers}, and for $\pip$ by \cref{lem:mplus,lem:density}, this changes the law of $\sr{S}$ only by $O(L^{-\infty})$. After this the two laws agree, because there are no deleted edges near the plates.

Secondly, $\mathsf Z'-\mathsf Z$ is a sum of $3dw^2$ differences $Y_{x+e_3}-Y_x$ with the coefficient $w^{-2}$. By \eqref{eq:gradient} with $\ceil{K\log^2L}$ in place of $k$ and a large constant $K$, and by Chebyshev's inequality with an optimal exponent,
\begin{equation}\label{eq:columnplus}
  \pip(\mathsf Z'-\mathsf Z>\eps)\le\exp\Bigl(-\frac{c\,\eps^2w^2}{d\log^4L}\Bigr).
\end{equation}

Thirdly, let $\mathsf p(\zeta)$ and $\mathsf p_+(\zeta)$ be the conditional probabilities of $\mathsf Z'-\mathsf Z>\eps$ given $\sr{S}=\zeta$ under $\pi$ and $\pip$. If also the spins in the lateral sides of the column are given, the two conditional laws in the column agree. The lateral sides can be divided into at most $Cwd$ pieces of diameter at most $r$, whose distance from the blocks in the middle is at least $r$. By \cref{cor:K1} the conditional probability changes at most by the factor $e^{Cwd}$ if the spins in the
lateral sides are changed. So $\mathsf p(\zeta)\le\min(1,e^{Cwd}\mathsf p_+(\zeta))$. Now we replace the law of $\sr{S}$ under $\pi$ by the one under $\pip$ and use \eqref{eq:columnplus}:
\[
  \pi(\mathsf Z'-\mathsf Z>\eps)\le\pip\bigl(\min(1,e^{Cwd}\mathsf p_+(\sr{S}))\bigr)+O(L^{-\infty})\le\exp\Bigl(Cwd-\frac{c\,\eps^2w^2}{d\log^4L}\Bigr)+O(L^{-\infty}).
\]
Since $\eps^2w/d^2\ge cL^{a/2-2\gamma}$ is much larger than $\log^4L$, this is $O(L^{-\infty})$.

\step{The average magnetisation} By \eqref{eq:mHupper} and \ref{I-DSS} the second moments of $\mathsf Z$ and $\mathsf Z'$ under $\pi$ are bounded. By \cref{lem:betweenlayers} $\pi(\mathsf Z')=1+O(L^{-\infty})$. So \eqref{eq:Zcolumn} and the Cauchy--Schwarz inequality give $\pi(\mathsf Z)\ge1-2\eps$.

\step{A single point} We deduce \eqref{eq:accessible} by comparison with a graph that does not depend on the details of $H$. Let $D'$ be the largest cube with centre $0$ whose side length is at most ten times the side length of $D$. We translate all layers by $-x_3$ in the vertical direction and enlarge their half-widths by $2r$. We delete all edges in these layers, except for those in the layer with the number $j$ whose horizontal distance from the vertical axis is at most $4wr$. Let $m'$ be the magnetisation with plus boundary conditions in this graph. Steps 1 and 2 can be applied to
it with the column around the axis. Indeed, no edge in this column has been deleted, since its base has the side length $5wr$; the layers have half-widths at most $30ur+2r\le32ur$, and the side length of $D'$ is at most $1000Lr$. So the average of $m'$ over the array of $w\times w$ blocks around the origin is at least $(1-2\eps)M$.

Let $z$ be a point in this array, and consider the translate $D+z-x$ of $D$, which is contained in $D'$. We claim that every edge of the translate that corresponds to an edge of $H$ has been deleted in $D'$. Since $\abs{z_3}\le r$, such an edge lies in one of the enlarged layers. If this is not the layer with the number $j$, then it has been deleted in $D'$, because there all edges of the other layers have been deleted. If it is the layer with the number $j$, then the edge has a horizontal distance of at least $10wr$ from $z$, since $x$ is
accessible. So its distance from the axis is larger than $4wr$, and it has been deleted in $D'$ as well. We pin the boundary of the translate plus and then restore edges until we get the translate of $D\setminus H$. This does not decrease the magnetisation at $z$. So $m_H(x)\ge m'(z)$, and \eqref{eq:accessible} follows if we take the
average over $z$.

\step{Adding a field} We may assume that the field is infinite, so that $U$ is pinned plus. Let $S_x=\partial B(x,r)$. By symmetry
\[
  \log\frac{\pi(S_x^+\mid U^+)}{\pi(S_x^+)}=\log\frac{\pi(U^+\mid S_x^+)}{\pi(U^+)} .
\]
By \eqref{eq:pinfield2}, \eqref{eq:mHupper} and \cref{lem:betweenlayers} the right side is $O(L^{-\infty})$. As in the proof of \cref{lem:density} it follows that the law of $\sr{S_x}$ changes only by $O(L^{-\infty})$ in total variation. Given $\sr{S_x}$, the mean of $\sigma_x$ does not change, and its modulus is at most $CM$.
\end{proof}

\paragraph{Closing one small cube}
For $i\in\Z^3$ let $E_i$ be the set of edges with both endpoints in $B(ri,20ur)$. For a set $H$ of deleted edges let
\begin{equation}\label{eq:Di}
  \mathsf D_i(H)=\log\frac{\phi^{\free}_{D\setminus H}(\omega_{E_i\setminus H}=0)}{\phi^{\wired}_{D\setminus H}(\omega_{E_i\setminus H}=0)}\ge0 .
\end{equation}

\begin{lemma}\label{lem:oneclosure}
Let $B(ri,20ur)\subset D\setminus\partial D$ be a box in which no edge has been deleted. Then for all $x,y\in B(ri,4ur)$
\begin{equation}\label{eq:oneclosure}
  0\le g^{\wired}_H(x,y)-g^{\free}_H(x,y)\le M^2\,L^{o(1)}\,\mathsf D_i(H).
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathbb K=B(ri,20ur)$. The states of the edges outside $E_i$, together with the boundary condition on $\partial D$, induce a partition $\zeta$ of $\partial\mathbb K$. Let $\phi^\zeta$ be the random-cluster model on $\mathbb K$ with this boundary condition, let $g_\zeta(x,y)$ be the probability under $\phi^\zeta$ that $x$ and $y$ are connected, where the connections through $\zeta$ are counted, and let $\mathsf w(\zeta)=1/\phi^\zeta(\omega_{E_i}=0)$.

\step{Undoing the closure} Let $\nu_{\free}$ and $\nu_{\wired}$ be the laws of $\zeta$ under the free and the wired model on $D\setminus H$, conditioned on $\omega_{E_i}=0$. The unconditional laws of $\zeta$ arise from $\nu_{\free}$ and $\nu_{\wired}$ by the densities $\phi^{\free}_{D\setminus H}(\omega_{E_i}=0)\,\mathsf w(\zeta)$ and $\phi^{\wired}_{D\setminus H}(\omega_{E_i}=0)\,\mathsf w(\zeta)$. Hence
\begin{equation}\label{eq:undo}
  \mathsf D_i(H)=\log\frac{\nu_{\wired}(\mathsf w)}{\nu_{\free}(\mathsf w)},\qquad g^{\free}_H(x,y)=\frac{\nu_{\free}(\mathsf wg_\zeta(x,y))}{\nu_{\free}(\mathsf w)},\qquad g^{\wired}_H(x,y)=\frac{\nu_{\wired}(\mathsf wg_\zeta(x,y))}{\nu_{\wired}(\mathsf w)} .
\end{equation}
By \ref{F-mon} $\nu_{\free}$ and $\nu_{\wired}$ can be coupled such that the partition $\zeta_1$ with law $\nu_{\wired}$ is coarser than the partition $\zeta_0$ with law $\nu_{\free}$.

\step{Merging two classes} Let $v$ and $v'$ belong to different classes of $\zeta$, and let $\zeta'$ arise from $\zeta$ if these two classes are merged. In the random-cluster weights the number of components decreases by one if $v$ and $v'$ are not connected, and it does not change otherwise. Comparing the partition functions, and the weights of the configuration without open edges, in which $v$ and $v'$ are not connected, we find
\begin{equation}\label{eq:merge}
  \mathsf w(\zeta')=\mathsf w(\zeta)\bigl(1+g_\zeta(v,v')\bigr).
\end{equation}
Let $\av\cdot$ be the expectation for the Ising model on $\mathbb K$ in which the classes of $\zeta$ are identified. Identifying $v$ and $v'$ is the same as conditioning on $\sigma_v\sigma_{v'}=1$. So
\[
  g_{\zeta'}(x,y)-g_\zeta(x,y)=\frac{\av{\sigma_x\sigma_y\sigma_v\sigma_{v'}}-\av{\sigma_x\sigma_y}\av{\sigma_v\sigma_{v'}}}{1+\av{\sigma_v\sigma_{v'}}}\le g_\zeta(v,x)g_\zeta(y,v')+g_\zeta(v,y)g_\zeta(x,v')
\]
by \eqref{eq:fourpoint} and $\cJ\ge0$, and the left side is nonnegative by \ref{I-GKS}. The points $x$ and $y$ can be joined by a bounded number of steps of length at most $cur$ in $B(ri,4ur)$. So \cref{prop:largebox}\ref{lb:three} with $s=cu$ and a small constant $c$ shows $g_\zeta(y,v')\le L^{o(1)}g_\zeta(x,v')$; see \eqref{eq:uchoice}. By \eqref{eq:threepoint} the right side is at most $M^2L^{o(1)}g_\zeta(v,v')$.

\step{Telescoping} Let $g_*$ be the two-point function of $\mathbb K$ with free boundary conditions. For all $\zeta$ we have
\begin{equation}\label{eq:gzeta}
  0\le g_\zeta(x,y)-g_*(x,y)\le CM^2 .
\end{equation}
For the upper bound pin $\partial\mathbb K$ plus. The covariance of $\sigma_x$ and $\sigma_y$ is then at most $g_*(x,y)$ by \ref{I-DSS}, and the two means are at most $CM$. Let $\zeta'$ be as in Step~2. By \eqref{eq:merge}
\begin{align*}
  &\mathsf w(\zeta')(g_{\zeta'}-g_*)(x,y)-\mathsf w(\zeta)(g_\zeta-g_*)(x,y)\\
  &\qquad=\bigl(\mathsf w(\zeta')-\mathsf w(\zeta)\bigr)(g_{\zeta'}-g_*)(x,y)+\mathsf w(\zeta)(g_{\zeta'}-g_\zeta)(x,y)\\
  &\qquad\le M^2L^{o(1)}\bigl(\mathsf w(\zeta')-\mathsf w(\zeta)\bigr).
\end{align*}
The coarser partition $\zeta_1$ arises from $\zeta_0$ by successive mergers of two different classes. We add the inequalities for these mergers and see that the inequality also holds for $\zeta_0,\zeta_1$ in place of $\zeta,\zeta'$. We take the expectation with respect to the coupling and divide by $\nu_{\wired}(\mathsf w)$. By \eqref{eq:undo}
\[
  g^{\wired}_H(x,y)-g_*(x,y)\le\frac{\nu_{\free}(\mathsf w)}{\nu_{\wired}(\mathsf w)}\bigl(g^{\free}_H(x,y)-g_*(x,y)\bigr)+M^2L^{o(1)}\Bigl(1-\frac{\nu_{\free}(\mathsf w)}{\nu_{\wired}(\mathsf w)}\Bigr).
\]
The quotient is $e^{-\mathsf D_i(H)}\le1$, and $g^{\free}_H\ge g_*$. This gives \eqref{eq:oneclosure}.
\end{proof}

\paragraph{Random closures}
Let $D=B(6Lr)$ and $Q=B(4Lr)$, and let $\cI$ be a set of points $i\in\Z^3$ with $B(ri,20ur)\subset Q$. For $A\subseteq\cI$ let $H(A)=\bigcup_{i\in A}E_i$ and
\[
  \Phi(A)=\log\frac{\phi_D^{\free}(\omega_{H(A)}=0)}{\phi_D^{\wired}(\omega_{H(A)}=0)} .
\]
Given $\omega_{H(A)}=0$, the remaining edges have the law of the random-cluster model on $D\setminus H(A)$. So for $i\notin A$ we have $\Phi(A\cup\{i\})-\Phi(A)=\mathsf D_i(H(A))\ge0$. In the same way $\Phi$ does not decrease if further edges are closed. Hence $0\le\Phi(A)\le C_\xi L^{1+\xi}$ by \eqref{eq:closing}.

We now choose $A$ at random: first $t$ is uniformly distributed in $[L^{-1/8},2L^{-1/8}]$, and given $t$ every point of $\cI$ belongs to $A$ with probability $t$, independently of the others. Since the derivative of $\E[\Phi(A)\mid t]$ with respect to $t$ is $\E[\sum_i\mathsf D_i(H(A\setminus\{i\}))\mid t]$, we get, with $\xi=\frac18$,
\begin{equation}\label{eq:sparseclosure}
  \E\sum_{i\in\cI}\mathsf D_i\bigl(H(A\setminus\{i\})\bigr)\le C\,L^{1+1/8+1/8}.
\end{equation}

\begin{proposition}\label{prop:freelocal}
Let $D_0$ be a box that contains $B(z,10Lr)$. Let $g^{\free}$ and $g^{\wired}$ be the two-point functions in $D_0$ with free and with wired boundary conditions. Then for all $x,y\in B(z,ur)$
\begin{equation}\label{eq:freelocal}
  G(x-y)-g^{\free}(x,y)\le CM^2L^{-\delta}\qquad\text{and}\qquad g^{\wired}(x,y)-g^{\free}(x,y)\le CM^2L^{-\delta}.
\end{equation}
\end{proposition}

\begin{proof}
Let $\cI=\{i\in\Z^3:i_3=0,\ \abs i\le L\}$, and let $A$ be the random subset of $\cI$ above. Let $i$ be uniformly distributed in $\cI$ and independent of $A$. By \eqref{eq:sparseclosure} the expectation of $\mathsf D_i(H(A\setminus\{i\}))$ is at most $CL^{5/4}/\abs\cI\le CL^{-3/4}$. The probability that $A\setminus\{i\}$ contains a point with distance at most $30w$ from $i$ is at most $Cw^2L^{-1/8}$, which tends to zero. So we can fix $i$ and $A$ such that there is no such point and $\mathsf D_i(H)\le L^{-1/2}$, where $H=H(A\setminus\{i\})$. All deleted edges lie in one
layer around the height zero, and all points of $B(ri,4ur)$ are accessible.

Let $x,y\in B(ri,4ur)$. We pin $S=\partial B(ri,10ur)$ plus in the model on $D\setminus H$ with plus boundary conditions. Let $g_S$ and $m_S$ be the corresponding two-point function and magnetisation. Since no edge in $B(ri,10ur)$ has been deleted, $g_S$ and $m_S$ do not change if $D\setminus H$ is replaced by another graph that agrees with $\Z^3$ in this box. So by \ref{I-FKG} and \ref{I-GKS} $g_S(x,y)$ is at least as large as $G(x-y)$, and at least as large as the two-point function of every box that contains $B(ri,10ur)$, with any boundary conditions. By
\ref{I-GHS} the covariance of $\sigma_x$ and $\sigma_y$ does not increase if $S$ is pinned. Hence by \eqref{eq:accessible} and \eqref{eq:mplus}
\[
  g_S(x,y)-g_H^{\wired}(x,y)\le m_S(x)m_S(y)-m_H(x)m_H(y)\le CM^2L^{-a/4}.
\]
By \cref{lem:oneclosure} $g^{\wired}_H(x,y)-g_H^{\free}(x,y)\le M^2L^{-1/2+o(1)}$. Since $\abs{ri}\le Lr$, a translate of $D=B(6Lr)$ that maps $ri$ to $z$ is contained in $B(z,10Lr)$. If we restore the deleted edges and enlarge the box to $D_0$, the two-point function with free boundary conditions does not decrease. So $g^{\free}(x+z-ri,y+z-ri)\ge g_S(x,y)-CM^2L^{-\delta}$.
\end{proof}

\subsection{From short to long distances}
\label{sec:ratio}

\paragraph{An inequality}
Let $D$ be a box from which edges may have been deleted, let $Y=Q_x$ be a block in $D$, and let $0<h<1$. We add a field with the parameter $h$ in the block $Y$. Let $m^h_{\free}$, $g^h_{\free}$ be the magnetisation and the two-point function with free boundary conditions, and $m^h_{\wired}$, $g^h_{\wired}$ those with plus boundary conditions. We omit the index $h$ if $h=0$. So $m_{\free}=0$, and $g_{\wired}$ is the two-point function with wired boundary conditions. Let
\[
  \mathsf q(z)=\frac{m^h_{\free}(z)}{m^h_{\wired}(z)}\in[0,1],\qquad\text{and}\quad\mathsf q(z)=0\quad\text{if }m^h_{\wired}(z)=0 .
\]
The second case occurs if $z$ has been separated from $\partial D$ and from $Y$ by the deletion of edges. Then also $m^h_{\free}(z)=0$, because $m^h_{\free}\le m^h_{\wired}$. So $m^h_{\free}=\mathsf q\,m^h_{\wired}$ in all cases.
For functions of one or two vertices we write $\mathsf q(Z)$, $g(Y,Z)$ for the average over blocks.

\begin{lemma}\label{lem:ratio}
For all vertices $z,z'$
\begin{align}
  m_{\wired}^h(z)\,m_{\wired}^h(z')\,\abs{\mathsf q(z)-\mathsf q(z')}&\le g_{\wired}(z,z')-g_{\free}(z,z')+m^h_{\wired}(z)m_{\wired}^h(z')-m_{\wired}(z)m_{\wired}(z'), \label{eq:ratio}\\
  h\,e^{-Ch^2}\,\frac{g_{\free}(z,Y)}M&\le m^h_{\free}(z)\le h\,\frac{g_{\free}(z,Y)}M . \label{eq:smallh}
\end{align}
The constant $C$ is uniform if $D$ is homogeneous in the boxes $B(y,r)$, $y\in Y$.
\end{lemma}

\begin{proof}
Let $X$ and $X'$ be independent, where $X$ has the plus boundary conditions, $X'$ the free ones, and both have the field with parameter $h$ in $Y$. Let $U=\frac12(X+X')$ and $V=\frac12(X-X')$. The sums and the differences of the fields are nonnegative. By \cref{lem:halfsums} and \ref{I-GKS} we have $\E[U_zV_{z'}]\ge0$ and $\E[U_{z'}V_z]\ge0$. Expanding the products we get
\[
  \bigl|m^h_{\free}(z)m^h_{\wired}(z')-m^h_{\wired}(z)m^h_{\free}(z')\bigr|\le g^h_{\wired}(z,z')-g^h_{\free}(z,z') .
\]
The left side is equal to the left side of \eqref{eq:ratio}. By \ref{I-GHS} $g^h_{\wired}(z,z')-m^h_{\wired}(z)m^h_{\wired}(z')\le g_{\wired}(z,z')-m_{\wired}(z)m_{\wired}(z')$, and $g^h_{\free}\ge g_{\free}$ by \ref{I-GKS}. This proves \eqref{eq:ratio}.

Let $\mathsf y=\frac1{Mr^3}\sum_{v\in Y}\sigma_v$. Then $m^h_{\free}(z)=\av{\sigma_ze^{h\mathsf y}}/\av{e^{h\mathsf y}}$, with expectations for free boundary conditions without field. The upper bound in \eqref{eq:smallh} holds because $m^h_{\free}(z)$ is concave in $h$ by \ref{I-GHS}. By \ref{I-GKS} all terms in the expansion of $\av{\sigma_ze^{h\mathsf y}}$ are nonnegative, and the linear one is $h\av{\sigma_z\mathsf y}=hg_{\free}(z,Y)/M$. The denominator is at most $e^{Ch^2}$, because $\av{\mathsf y^2}\le C$ and by \ref{I-GHS}.
\end{proof}

\begin{lemma}[Short distances]\label{lem:shortdist}
Consider a box with free boundary conditions that contains $B(z,wr)$. Let $Y$ and $Z$ be blocks in $B(z,wr/2)$ whose distance is between $\frac12dr$ and $3dr$. Then $g_{\free}(Y,Z)\ge M^2(1-Cw^{-\delta/2})$.
\end{lemma}

\begin{proof}
By \ref{I-GKS} we may assume that the box is $B(z,wr)$. We use the field with parameter $h=w^{-\delta/4}$ in $Y$. Let $u_w=\ceil{(\log w)^{6/5}}$ and $L'=\floor{w/50}$. So $\ceil{(\log L')^{6/5}}\ge\frac9{10}u_w$ if $w$ is large. We shall use \cref{prop:freelocal} with $L'$ in place of $L$ and with the same unit $r$; for $z'\in B(z,\frac34wr)$ the box $B(z',10L'r)$ is contained in $B(z,wr)$. We choose a path of neighbouring blocks that begins with a block $Z_0$ at a distance between $\frac12u_wr$ and $\frac34u_wr$ from $Y$ and ends with $Z$, such that its length is at most $Cd$, its
blocks have distance at least $\frac14u_wr$ from $Y$, and it stays in $B(z,\frac34wr)$. By \eqref{eq:mplus} and \eqref{eq:uchoice}, with $w$ in place of $L$, we have $M\le m_{\wired}\le m^h_{\wired}\le(1+O(w^{-\infty}))M$ on these blocks. By
\cref{prop:freelocal}, and since $G\ge M^2$, we have $g_{\free}(Z_0,Y)\ge M^2(1-Cw^{-\delta})$. So \eqref{eq:smallh} gives $\mathsf q(Z_0)\ge h(1-Cw^{-\delta/2})$. Let $Z_1$ and $Z_2$ be neighbouring blocks of the path. We take the average of \eqref{eq:ratio} over $z_1\in Z_1$ and $z_2\in Z_2$ and use again \cref{prop:freelocal}. This gives $\abs{\mathsf q(Z_1)-\mathsf q(Z_2)}\le Cw^{-\delta}$. Therefore
\[
  \mathsf q(Z)\ge h(1-Cw^{-\delta/2})-Cd\,w^{-\delta}\ge h(1-C'w^{-\delta/2}),
\]
because $d\le Cw^{\delta/10}$ by \eqref{eq:exponents}. The upper bound in \eqref{eq:smallh} and $m^h_{\wired}\ge M$ show that $g_{\free}(Z,Y)\ge\frac Mh\cdot M\,\mathsf q(Z)$.
\end{proof}

\begin{lemma}[Long distances]\label{lem:longdist}
Let $\delta_1=a\delta/4$. Let $Y=Q_y$ and $Z=Q_z$ be blocks such that one coordinate of $z-y$ has an absolute value in $[d,2d]$, and the other two have absolute value at most $L$. Consider a box with free boundary conditions that contains $B(ry,20Lr)$. Then
\begin{equation}\label{eq:longdist}
  g_{\free}(Y,Z)\ge M^2(1-CL^{-\delta_1}).
\end{equation}
\end{lemma}

\begin{proof}
By symmetry we may assume that the third coordinate of $y-z$ is $v\in[d,2d]$. Let $Z_0=Q_{z_0}$ be the block below $Y$ at the height of $Z$, that is, $z_0=y-ve_3$. We write $z=z_0+\bar z$ with a horizontal vector $\bar z$, $\abs{\bar z}\le L$.

The plan is to place these blocks in the box $D=B(6Lr)$, from which edges have been deleted at random, and to follow the function $\mathsf q$ along a path from $Z_0$ to $Z$. Then we restore the deleted edges and translate the picture into the given box. See \cref{fig:closures}.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-closures}
\caption{The proof of \cref{lem:longdist} (not to scale); lengths are measured in units of $r$. (a) One of the layers, seen from above. In the small cubes (black) all edges have been deleted. The grey squares are blocked. The path $\Gamma$ from $z_0$ to $z$ keeps away from the deleted edges. (b) The heights of two neighbouring layers differ by $20d$. The block $Y$ lies between two layers, above the block $Z_0$. The quotient $\mathsf q$ is compared along $\Gamma$ with its value at $Z_0$.}
\label{fig:closures}
\end{figure}

\step{A random position} Let $\cI$ be the set of all $i\in\Z^3$ with $\abs{i_1},\abs{i_2}\le3L$, $\abs{i_3}\le L$ and $i_3\in20d\Z$. Let $A\subseteq\cI$ be the random set defined before \eqref{eq:sparseclosure}, and $H=H(A)$. Independently of $A$ we choose $z_0$ uniformly among the points of $\cI$ with $\abs{i_1},\abs{i_2}\le L$. Then $y$ and $z$ are determined. We claim that for large $L$ there is a choice of $A$ and $z_0$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{pos:intact} No edge in $B(rz_0,5wr)$ has been deleted.
\item\label{pos:path} There is a simple path $\Gamma\subset\cI$ of neighbouring points from $z_0$ to $z$ in the plane $i_3=(z_0)_3$, such that no point of $A$ in this plane has distance less than $20w$ from $\Gamma$.
\item\label{pos:cost} $\sum_{i\in\Gamma}\mathsf D_i(H)\le L^{-1/2}$.
\end{enumerate}
The probability that \ref{pos:intact} fails is at most $Cw^3L^{-1/8}\to0$, since $3a<\frac18$.

For \ref{pos:path} consider the path that first changes the first coordinate and then the second one. Divide the plane into squares of side length $w$. We call a square \emph{blocked} if a point of $A$ in this plane has distance less than $21w$ from it. We first argue for fixed values of $t$ and $z_0$. Given these, the points of $\cI$ belong to $A$ independently of each other, and a given square is blocked with a conditional probability of at most $Cw^2t$. The squares can be divided into a bounded number $N_0$ of classes such that the squares in the same class are blocked independently, given $t$ and $z_0$. Among $m$ given squares there are at least $m/N_0$ that belong to the same class. So they are all blocked with a conditional probability of at most
$(Cw^2t)^{m/N_0}\le(2Cw^2L^{-1/8})^{m/N_0}$, since $t\le2L^{-1/8}$. The same bound holds after we have averaged over $t$ and $z_0$. Let $B$ be a large constant.
In the region under consideration there are at most $C_BL^2$ sets of $B$ squares that are connected with respect to common edges or corners, and $w^2L^{-1/8}\le L^{-3/40}$. So with probability $1-o(1)$ none of these sets consists of blocked squares, and no square with distance at most $5Bw$ from one of the two end points or from the corner of the path is blocked. In this case every straight part of the path can be replaced by a path of squares that are not blocked, in a strip with $2B$ squares on each side. Otherwise, by planar duality, a connected set of blocked squares would cross the strip. So we find $\Gamma$ in a set
$\mathsf T$ of at most $C_BwL$ points that is determined by $z_0$ and $\bar z$.

For \ref{pos:cost} let $i\in\cI$. Since there are at least $cL/d$ possible heights, and $cL^2$ horizontal positions of $z_0$, we have $\PP(i\in\mathsf T)\le C_B\frac dL\cdot\frac{wL}{L^2}$. Since $z_0$ is independent of $(t,A)$, \eqref{eq:sparseclosure}, in which the average over $t$ has already been taken, gives
\[
  \E\sum_{i\in\mathsf T}\mathsf D_i(H(A\setminus\{i\}))\le C_B\,\frac{dw}{L^2}\,L^{5/4}=O\bigl(L^{-3/4+a+\gamma}\bigr)=o(L^{-1/2}).
\]
By \ref{pos:path} the points of $\Gamma$ do not belong to $A$. So \ref{pos:cost} holds with probability $1-o(1)$.

\step{Following the quotient} We fix such a choice. The deleted edges lie in layers around the heights in $20dr\Z$. All points of the blocks $Q_i$, $i\in\Gamma$, are accessible, and no edge in $B(ri,20ur)$ has been deleted. The distance of $Y$ from all layers and from all these blocks is at least $\frac12dr$. Let $h=L^{-a/10}$. By \eqref{eq:mHupper} and \cref{lem:accessible}, on the blocks $Q_i$ with $i\in\Gamma$,
\begin{equation}\label{eq:mwired}
  (1-CL^{-a/4})M\le m_{\wired}\le m^h_{\wired}\le(1+O(L^{-\infty}))M,\qquad m^h_{\wired}-m_{\wired}=M\cdot O(L^{-\infty}).
\end{equation}
For the last statement the field in $Y$ is added successively in a bounded number of boxes of radius $\varrho r$; by \ref{I-GHS} each of them has less influence if the other ones are present. By \ref{pos:intact} and \cref{lem:shortdist} $g_{\free}(Y,Z_0)\ge M^2(1-Cw^{-\delta/2})$. Hence by \eqref{eq:smallh}
\[
  \mathsf q(Z_0)\ge h\,(1-Cw^{-\delta/2}-Ch^2).
\]
For two successive points $i,i'$ of $\Gamma$ we take the average of \eqref{eq:ratio} over $Q_i\times Q_{i'}$. By \cref{lem:oneclosure} and \eqref{eq:mwired} $\abs{\mathsf q(Q_i)-\mathsf q(Q_{i'})}\le L^{o(1)}\mathsf D_i(H)+O(L^{-\infty})$. Since $\Gamma$ is simple, \ref{pos:cost} gives
\[
  \mathsf q(Z)\ge h\bigl(1-Cw^{-\delta/2}-Ch^2\bigr)-L^{-1/2+o(1)} .
\]
By \eqref{eq:smallh} and \eqref{eq:mwired} $g_{\free}(Z,Y)\ge\frac Mh\,(1-CL^{-a/4})M\,\mathsf q(Z)$, and therefore
\[
  g_{\free}(Y,Z)\ge M^2\bigl(1-CL^{-a/4}-CL^{-a\delta/2}-CL^{-a/5}-L^{-1/2+a/10+o(1)}\bigr)\ge M^2(1-CL^{-\delta_1}).
\]

\step{Conclusion} We restore the deleted edges and translate $D=B(6Lr)$ such that $Y$ gets its original position. The translate is contained in $B(ry,20Lr)$. By \ref{I-GKS} the two-point function does not decrease.
\end{proof}

\begin{proof}[Proof of \cref{thm:giant}]
The event in \eqref{eq:giant} is increasing. So by \ref{F-mon} we may assume that the boundary conditions are free. Since $r\asymp R$, we may also measure the sizes of the boxes in units of $r$.

\step{Coupling with the infinite cluster} By \eqref{eq:sandwich} there are $\omega$ with law $\phi$ and $\omega^0$ with law $\phi_D^{\free}$ such that $\omega^0\le\omega$ in $D$. Let $I_x$ be the indicator function of the event that $x$ belongs to the infinite cluster of $\omega$. By \cref{lem:fkinfinite}
\[
  \E I_x=M,\qquad G(x-y)=\E[I_xI_y]+\phi(x\text{ and }y\text{ belong to the same finite cluster}).
\]
In particular $\Cov(I_x,I_y)\le T(x-y)$. If $x$ and $y$ are joined in $\omega^0$, then they belong both to the infinite cluster or to the same finite cluster of $\omega$. Hence, if $x\nconn y$ refers to $\omega^0$,
\begin{equation}\label{eq:IxIy}
  \E\bigl[I_xI_y\ind{x\nconn y}\bigr]\le G(x-y)-g_{\free}(x,y).
\end{equation}
For sets $X,Y\subset D$ let
\[
  \mathsf N_X=\frac1{M\abs X}\sum_{x\in X}I_x,\qquad\mathsf M(X,Y)=\frac1{M^2\abs X\abs Y}\sum_{x\in X,\,y\in Y}\E\bigl[I_xI_y\ind{x\nconn y}\bigr].
\]
Then $\E\mathsf N_X=1$, and by \eqref{eq:sumT}
\begin{equation}\label{eq:varN}
  \Var\mathsf N_X\le\frac{Cr^3}{\abs X}.
\end{equation}

\step{A triangle inequality} For a cluster $\cC$ of $\omega^0$ let $\mathsf p_X(\cC)=\frac1{M\abs X}\sum_{x\in X\cap\cC}I_x$. So $\mathsf N_X=\sum_\cC\mathsf p_X(\cC)$, and
\[
  \mathsf M(X,Y)=\E\Bigl[\mathsf N_X\mathsf N_Y-\sum_\cC\mathsf p_X(\cC)\mathsf p_Y(\cC)\Bigr].
\]
Let $\mathsf d(X,Y)\ge0$ be defined by
\begin{equation}\label{eq:dXY}
  \mathsf d(X,Y)^2=\E(\mathsf N_X-\mathsf N_Y)^2+2\mathsf M(X,Y)=\E\sum_\cC(\mathsf p_X(\cC)-\mathsf p_Y(\cC))^2+\mathsf M(X,X)+\mathsf M(Y,Y).
\end{equation}
Then $\mathsf d(X,Y)\le\mathsf d(X,U)+\mathsf d(U,Y)$ for all sets $X,U,Y$. To see this let $\xi_1$ be the vector with the components $\mathsf p_X-\mathsf p_U$, $\mathsf M(X,X)^{1/2}$ and $0$, and $\xi_2$ the vector with the components $\mathsf p_U-\mathsf p_Y$, $0$ and $\mathsf M(Y,Y)^{1/2}$, in the Hilbert space $L^2(\ell^2)\oplus\R^2$. By the second formula in \eqref{eq:dXY} $\norm{\xi_1+\xi_2}=\mathsf d(X,Y)$, $\norm{\xi_1}\le\mathsf d(X,U)$ and $\norm{\xi_2}\le\mathsf d(U,Y)$.

\step{Columns} Let $\ell=\floor{cL}$ with a constant $c$ that is so small that $V$ has distance at least $40\ell r$ from $\partial D$, and let $m=\floor{\ell/10}$. We cover $V$ by columns that consist of $m$ blocks on top of each other. Let $X$ and $Y$ be two such columns whose lowest blocks have the indices $x,y\in\Z^3$ with $\abs{x-y}\le\ell/3$. Let $d_\ell=\ceil{\ell^\gamma}$, and let $U$ be the column of $m$ blocks whose lowest block has the index $(x_1+d_\ell,y_2+d_\ell,x_3)$. For every block in $X$ and every block in $U$ the first
coordinate of the difference has absolute value $d_\ell$, and the other coordinates have absolute value at most $\ell$. For $Y$ and $U$ the same is true for the second coordinate. So by \eqref{eq:IxIy}, \eqref{eq:longdist} with $\ell$ in place of $L$ and with the same unit $r$, and \eqref{eq:Tdecay}
\[
  \mathsf M(X,U)+\mathsf M(Y,U)\le CL^{-\delta_1}.
\]
By \eqref{eq:varN} $\E(\mathsf N_X-\mathsf N_U)^2\le C/m$, and the same is true for $Y$. Hence $\mathsf d(X,Y)\le\mathsf d(X,U)+\mathsf d(U,Y)\le CL^{-\delta_1/2}$. Any two columns of the covering can be joined by a bounded number of such steps. So $2\mathsf M(X,Y)\le\mathsf d(X,Y)^2\le CL^{-\delta_1}$ for all columns $X,Y$ of the covering, and therefore $\mathsf M(V,V)\le CL^{-\delta_1}$.

\step{One large cluster} Since $\sum_\cC\mathsf p_V(\cC)=\mathsf N_V$, we have
\[
  \mathsf N_V\bigl(\mathsf N_V-\max_\cC\mathsf p_V(\cC)\bigr)\le\mathsf N_V^2-\sum_\cC\mathsf p_V(\cC)^2,
\]
and the expectation of the right side is $\mathsf M(V,V)$. By Markov's inequality and by Chebyshev's inequality with \eqref{eq:varN}, the right side is at most $L^{-\delta_1/2}$, and $\mathsf N_V,\mathsf N_{V_j}\ge1-L^{-\delta_1/2}$ for all $j$, apart from an event with probability at most $CL^{-\delta_1/2}$. Let $\cC_*$ be the cluster for which the maximum is attained. Then at most $2L^{-\delta_1/2}M\abs V$ vertices of $V$ belong to the infinite cluster of $\omega$ but not to $\cC_*$. So
\[
  \abs{\cC_*\cap V_j}\ge\bigl(1-L^{-\delta_1/2}\bigr)M\abs{V_j}-2L^{-\delta_1/2}M\abs V\ge\bigl(1-L^{-a_*}\bigr)M\abs{V_j}
\]
for a suitable $a_*>0$ and all large $L$. For bounded $L$ the theorem is trivial if $C$ is large.
\end{proof}

%% file: sections/10-mixing.tex
\section{Mixing of the random-cluster model}
\label{sec:mixing}

In this section we prove that the influence of the boundary conditions on the random-cluster model decays exponentially on the scale $R$. The error is relative: on scales much larger than $R$ it is small compared with the probability of the event under consideration, however small this probability may be (\cref{thm:mixing}). For boxes with a thin margin the bound has an additional factor, which measures the surface area (\cref{prop:thinmargin}). We also remove the logarithms in \cref{thm:decay}. The results stated below contain \cref{thm:mainmixing,thm:longpaths}. A bound for the influence of arbitrary boundary partitions in total variation, with an exponential rate, is stated in \cite[Theorem~1.2]{XuLength}, and uniform estimates for the crossings of blocks are contained in \cite{XuBlock,XuWeak}; there the unit of length is defined in a different way, see \cref{sec:related}.

As before, $E(Q)$ is the set of edges with both endpoints in a set $Q$ of vertices.

\begin{theorem}[Mixing]\label{thm:mixing}
There are $\beta_0>\beta_c$ and $c,C>0$ such that the following holds for $\beta_c<\beta\le\beta_0$ and $L\ge1$. Let $D=B(6LR)$ and $Q=B(2LR)$. For every nonempty event $\cF$ that depends only on the edges in $E(Q)$ and all partitions $\xi,\xi'$ of $\partial D$
\begin{equation}\label{eq:mixing}
  \Bigl|\log\frac{\phi_D^\xi(\cF)}{\phi_D^{\xi'}(\cF)}\Bigr|\le C\,e^{-cL}.
\end{equation}
The same is true if the radii $6LR$ and $2LR$ are replaced by $b_1LR$ and $b_2LR$ with fixed $b_1>b_2>0$; then $c$ and $C$ depend on $b_1$ and $b_2$.
\end{theorem}

\begin{proposition}[Long paths]\label{prop:longpaths}
Let $0<a<b\le1$ and $\alpha,\eta\in(0,1)$. There are $c,C>0$ such that for $\beta_c<\beta\le\beta_0$, $L\ge1$ and $z\in\Z^3$, with $s=LR$, the following two events have probability at least $1-Ce^{-cL}$ under $\phi^\xi_{B(z,(1+\eta)s)}$ for every partition $\xi$:
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{lp:cross} there is an open path in $B(z,bs)$ from $B(z,as)$ to $\partial B(z,bs)$;
\item\label{lp:unique} any two open paths in $B(z,s)$ with diameter at least $\alpha s$ are joined by an open path in $B(z,(1+\eta)s)$.
\end{enumerate}
\end{proposition}

As in \cref{thm:longpaths}, connections through the wiring $\xi$ do not count. Since the event in \ref{lp:unique} is not monotone, the proof treats all partitions $\xi$ at the same time.

\paragraph{Other graphs}
We also use the two results for the infinite-volume measure $\phi$ and for finite graphs that are homogeneous in the larger one of the two boxes, whatever happens outside. One has to observe that \cref{def:homogeneous} does not say anything about the edges with both endpoints on the boundary of the homogeneous box. Therefore we use the results with a slightly smaller outer radius: with $5LR$ in place of $6LR$ in \cref{thm:mixing}, with $\frac12(b_1+b_2)LR$ in place of $b_1LR$ for other radii, and with $\frac\eta2$ in place of $\eta$ in \cref{prop:longpaths}. If the new radius is smaller than the old one after rounding, then all edges in the smaller box
are nearest-neighbour edges with coupling $\beta$. By \ref{F-markov} the conditional law of these edges, given all other edges, is the random-cluster model on this box with some partition of its boundary. So the results can be applied, and the probabilities of $\cF$ for different graphs, or for different configurations outside the smaller box, are compared by \eqref{eq:mixing}. In \ref{lp:unique} the joining path lies in $B(z,(1+\frac\eta2)s)$, and so it consists of such edges.

If the two radii agree after rounding, then $LR$ is smaller than a number that depends only on $b_1$ and $b_2$, or on $\eta$. In this case \cref{prop:longpaths} is trivial if $C$ is large. The comparison in \eqref{eq:mixing} then only makes sense for two partitions of the same graph and for an event $\cF$ with positive probability, because the edges on the boundary of the box may have other couplings. It is also trivial if $C$ is large: if $\partial D$ has $m$ vertices, then the numbers of components for two partitions differ at most by $m$, so the probabilities of $\cF$ differ at most by the factor $4^m$, and $m$ is bounded. This case does not occur in the applications. In the same way we use the other results about boxes with
arbitrary boundary conditions.

\begin{proposition}[Exponential decay]\label{prop:expdecay}
There are $c,C>0$ such that for $\beta_c<\beta\le\beta_0$:
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{ed:T} $0\le T(x)\le CM^2e^{-c\abs x/R}$ for $\abs x\ge R$.
\item\label{ed:cluster} $\phi(\text{a finite cluster meets }B(R)\text{ and }\partial B(LR))\le Ce^{-cL}$ for $L\ge1$. For every box $B$ and $z\in\Z^3$ the probability under $\phi_B^{\wired}$ that a cluster which does not meet $\partial B$ meets $B(z,R)$ and $\partial B(z,LR)$ is at most $Ce^{-cL}$.
\item\label{ed:pins} Let $A_0\ge1$, and let $P,Q\subset\Z^3$ be finite sets with $P\subset B(z,A_0R)$ and $\dist(P,Q)\ge LR$, $L\ge1$. Then
  \begin{equation}\label{eq:pinsdecay}
    0\le\log\frac{\pip(P^+\cap Q^+)}{\pip(P^+)\,\pip(Q^+)}\le C_{A_0}e^{-cL}.
  \end{equation}
  The bound remains true if nonnegative fields are added or if further vertices are pinned plus.
\end{enumerate}
\end{proposition}

\begin{proposition}[Avoiding the infinite cluster]\label{prop:avoid}
Let $S\subset\Z^3$ be a finite set such that the projection of $S$ to one of the coordinate axes contains $l+1$ successive integers. Then
\begin{equation}\label{eq:avoidinf}
  \phi(S\nconn\infty)\le e^{-cl/R}.
\end{equation}
In particular this holds with $l=\diam S$ if $S$ is connected, and with $l=2\floor t$ if $S=B(t)$.
\end{proposition}

\paragraph{Thin margins}
In \cref{thm:mixing} the distance between $Q$ and $\partial D$ is proportional to the size of $Q$. Sometimes one also needs boxes that are much larger than their margin, for example in \cite{Roughening}. Then the bound for the logarithm in \eqref{eq:mixing} contains an additional factor, which is of the order of the surface area of $D$, measured in units of the square of the margin. So the bound is small only if the margin is large enough, depending on the size of the box.

\begin{proposition}[Thin margins]\label{prop:thinmargin}
Let $s\ge1$ and $m=\ceil{sR}$. Let $Q\subset\Z^3$ be a box with side lengths $l_1,l_2,l_3$, and let $D$ be the box of all points with distance at most $m$ from $Q$. For every nonempty event $\cF$ that depends only on the edges in $E(Q)$ and all partitions $\xi,\xi'$ of $\partial D$
\begin{equation}\label{eq:thinmargin}
  \Bigl|\log\frac{\phi_D^\xi(\cF)}{\phi_D^{\xi'}(\cF)}\Bigr|\le C\,e^{-cs}\,\sum_{i<j}\Bigl(1+\frac{l_i}m\Bigr)\Bigl(1+\frac{l_j}m\Bigr).
\end{equation}
Let $\cW$ be one of the half-spaces $\{x_3\le h\}$ and $\{x_3\ge h'\}$, or the union of both with $h<h'$, and suppose that each of them meets $Q$. The same bound holds if all vertices in $D\cap\cW$ are identified to one vertex $\mathsf w$, and $\xi,\xi'$ are partitions of $(\partial D\setminus\cW)\cup\{\mathsf w\}$; here $\cF$ depends only on the edges in $E(Q)$ that have at least one endpoint outside $\cW$.
\end{proposition}

If the vertices in $D\cap\cW$ are not identified but only wired, then the edges between them are independent of all other edges, and each of them is open with probability $p$. So in this case the bound also holds for events $\cF$ that depend on all edges in $E(Q)$: we condition on the edges between vertices of $\cW$.

\paragraph{Plan}
The proof has two parts. In \cref{sec:goodcells} we prove a weak version of \cref{thm:mixing}: the total variation distance tends to zero as $L\to\infty$, if $\beta$ is close enough to $\beta_c$, depending on $L$. Here we start from \cref{thm:giant}. In a large box with free boundary conditions let $\cC_*$ be the cluster that contains the largest number of points of a given cube in the middle of the box; if there are several, we choose one by a rule that depends only on the edges. We show that the spins in the inner part of the box behave as in the plus phase if $\cC_*$ has the sign plus, and this sign is independent of the edges. In the second part (\cref{sec:twocopies}) we amplify this estimate. We consider two independent copies of the model, with free and with wired boundary conditions, and auxiliary open edges of two types: one type joins vertices at which the two spin configurations agree, the other one vertices at which they are opposite. We declare places to be regular if certain local events occur. At a regular place each copy has a dominating cluster, and the product of the signs of these two clusters determines which of the two types of paths can cross this place. This product is constant on connected sets of regular places. The probability of irregular places is small, whatever the states of the edges outside a neighbourhood of these places are. It follows that, except on an event that is exponentially unlikely even if we condition on $\cF$ for one of the copies, paths of the two types cannot both cross the shell between $Q$ and $\partial D$. On the complementary event a change of signs exchanges the roles of the two copies in $Q$, and so the contributions to the difference of the two probabilities in \eqref{eq:mixing} cancel. The copies themselves are independent, and we do not claim that they agree in $Q$.

This gives \eqref{eq:mixing} for free and wired boundary conditions. For an arbitrary partition $\xi$ we consider the density of the law of the edges in $E(Q)$ under $\phi_D^\xi$ with respect to their law under $\phi_D^{\free}$. By \cref{lem:densitymonotone} it is smallest if all these edges are closed, and largest if all of them are open. In these two cases it can be estimated by \ref{F-mon} and the comparison of free and wired boundary conditions, and bounds for the density imply \eqref{eq:mixing} for all events $\cF$. The proof of \cref{prop:longpaths} uses only those local events that concern the clusters of a single copy.

\subsection{Weak mixing}
\label{sec:goodcells}

In this subsection we use the conventions of \cref{sec:freebox}: we consider large integers $L$ and $K$, and $\beta$ is so close to $\beta_c$ that $R$ is larger than any given function of these numbers. We write $o_K(1)$ for quantities that tend to zero as $K\to\infty$, uniformly for $\beta_c<\beta\le\beta_1(K)$.

\paragraph{Cuts}
We often use that the boundary of a connected set with connected complement is connected in a suitable sense. A \emph{cycle} in a graph is a closed walk; we count the number of times that it uses an edge only modulo two, and add cycles modulo two.

\begin{lemma}[Cuts]\label{lem:cuts}
Let $\mathbb G$ be a connected graph, and let $\mathfrak S$ be a family of cycles such that every cycle in $\mathbb G$ is a finite sum modulo two of members of $\mathfrak S$. Let $\cD$ be a set of vertices such that $\cD$ and its complement are connected and nonempty, and let $\partial\cD$ be the set of edges with exactly one endpoint in $\cD$. Then $\partial\cD$ cannot be divided into two nonempty sets $\partial_1,\partial_2$ such that no member of $\mathfrak S$ uses edges of both sets.
\end{lemma}

\begin{proof}
Every cycle uses edges of $\partial\cD$ an even number of times. In the situation that we want to exclude every member of $\mathfrak S$ therefore uses edges of $\partial_1$ an even number of times, and then the same is true for every cycle. But we can join an edge of $\partial_1$ and an edge of $\partial_2$ to a cycle with a path in $\cD$ and a path in the complement of $\cD$. This cycle uses $\partial_1$ exactly once, a contradiction.
\end{proof}

In $\Z^d$ and in boxes of $\Z^d$ we can take for $\mathfrak S$ the unit squares. Then the lemma says that $\partial\cD$ is connected if two edges are called adjacent when they lie in a common unit square. The endpoints in $\cD$ of two adjacent edges of $\partial\cD$ are equal or neighbours in the maximum norm, and the same is true for the endpoints outside $\cD$.

\paragraph{Large components}
We need a deterministic statement about sets of good points in a box or in a shell. Let $\mathbb G$ be one of the graphs
\[
  B(N_2)\qquad\text{or}\qquad B(N_2)\setminus B(N_1-1),\quad1\le N_1<N_2,
\]
with integers $N_1,N_2$ and with the nearest-neighbour edges of $\Z^3$. Let $N_*=N_2$ in the first case and $N_*=\min(N_1,N_2-N_1)$ in the second case, and suppose $N_*\ge1000$. Recall that a set is $\star$-connected if it is connected with respect to the neighbours in the maximum norm.

\begin{lemma}\label{lem:components}
Let $1\le\vartheta\le N_*/100$, and let $\mathbb B\subset\mathbb G$ be a set of \emph{bad} points such that every $\star$-connected subset of $\mathbb B$ has diameter less than $\vartheta$. Then there is a connected component $\cU$ of $\mathbb G\setminus\mathbb B$ such that every connected component of $\mathbb G\setminus\cU$ is contained in the smallest box that contains some $\star$-connected component of $\mathbb B$. In particular every path in $\mathbb G$ with diameter at least $\vartheta$ meets $\cU$.
\end{lemma}

\begin{proof}
Consider the square $[-N_2,N_2]^2\times\{0\}$ in the first case and $[-N_2,N_2]^2\times\{N_1\}$ in the second case. It is contained in $\mathbb G$. By planar duality it contains a path of points in $\mathbb G\setminus\mathbb B$ that joins two opposite sides, because there is no $\star$-connected set of bad points that crosses the square in the other direction. Let $\cU$ be the connected component of $\mathbb G\setminus\mathbb B$ that contains this path. Let $\cD$ be a connected component of $\mathbb G\setminus\cU$. Then $\mathbb G\setminus\cD$ is connected, since all other
components of $\mathbb G\setminus\cU$ are connected to $\cU$.

The unit cubes with vertices in $\mathbb G$ form a cubical complex, which is a solid cube in the first case and a solid cube without a smaller open cube around its centre in the second case. In both cases it is simply connected. So every cycle in $\mathbb G$ is a sum modulo two of unit squares, and \cref{lem:cuts} can be applied.

The endpoint in $\cD$ of an edge of $\partial\cD$ is bad, because the other endpoint belongs to $\cU$. For two edges in the same unit square these endpoints are equal or $\star$-neighbours. So by \cref{lem:cuts} all these endpoints belong to the same $\star$-connected component of $\mathbb B$. Let $\mathbb K$ be the smallest box that contains it. The diameter of $\mathbb K$ is equal to the diameter of this component, and so it is smaller than $\vartheta$.

We claim that $\mathbb G\setminus\mathbb K$ is connected. Let $x\in\mathbb G\setminus\mathbb K$. Then some coordinate $x_i$ of $x$ does not belong to the corresponding side of $\mathbb K$. We keep this coordinate fixed, and we increase the absolute value of another coordinate step by step until it is equal to $N_2$. On this way $\abs\cdot$ does not decrease. So we stay in $\mathbb G\setminus\mathbb K$, and we reach $\partial B(N_2)\setminus\mathbb K$. This set is connected, because it is the surface of a large cube from which
at most the points in a small box have been removed. This proves the claim.

Suppose that $\cD$ is not contained in $\mathbb K$. The set $\mathbb G\setminus\mathbb K$ also contains points of $\cU$, because the diameter of $\cU$ is at least $2N_2$. So there is a path in $\mathbb G\setminus\mathbb K$ from $\cD$ to $\cU$. It
contains an edge of $\partial\cD$, whose endpoint in $\cD$ is not in $\mathbb K$, a contradiction.
\end{proof}

\paragraph{Cells}
Let $\Lambda=B(6Lr)$, and let $V_i=Kri+\{0,\dots,Kr-1\}^3$, $i\in\Z^3$, be cubes of side length $Kr$, which we call \emph{cells}. We consider the cells with $i\in B(N)$, where $N=\floor{5L/K}-2$. They are contained in $B(5Lr)$. We say that a vertex $y$ has a \emph{long arm} if it is joined to $\partial B(y,\floor{Kr/10})$ by an open path, and for a set $V$ let $\mathsf n(V)$ be the number of vertices in $V$ with a long arm.

\begin{lemma}\label{lem:longarms}
Given all edges that have an endpoint outside the box of all points with distance at most $Kr$ from $V_i$, we have $\mathsf n(V_i)\le1.01M\abs{V_i}$ with conditional probability at least $1-o_K(1)$, whatever these edges are.
\end{lemma}

\begin{proof}
Let $B$ be this box. By \ref{F-mon} it is enough to consider $\omega^1$ with law $\phi^{\wired}_B$. We couple it with $\omega\le\omega^1$ with law $\phi$; see \eqref{eq:sandwich}. Let $N_i$ be the number of vertices in $V_i$ that belong to the infinite cluster of $\omega$. Then $\mathsf n(V_i)\ge N_i$ for the configuration $\omega^1$. By \cref{lem:mplus} $\E\,\mathsf n(V_i)\le(1+o_K(1))M\abs{V_i}$, whereas $\E N_i=M\abs{V_i}$. So $\mathsf n(V_i)-N_i\le0.005M\abs{V_i}$ with probability $1-o_K(1)$ by Markov's inequality, and
$N_i\le1.005M\abs{V_i}$ with probability $1-o_K(1)$ by \eqref{eq:varN}.
\end{proof}

Let $L\ge10K$, and let $\mathbb B_i$ be the box of all points with distance at most $10Kr$ from $V_i$. For $i\in B(N)$ it is contained in $\Lambda$. We say that the cell $V_i$ is \emph{good} if $\mathsf n(V_j)\le1.01M\abs{V_j}$ for all $j$ with $\abs{i-j}\le2$, and if there is a cluster $\cC_i$ of the open edges in $\mathbb B_i$ with $\abs{\cC_i\cap V_j}\ge0.99M\abs{V_j}$ for all these $j$. By \cref{thm:giant}, with $K$ in place of $L$, and by \cref{lem:longarms} the conditional probability that $V_i$ is not good, given the edges outside $\mathbb B_i$, is $o_K(1)$. The indices $i$ can be divided into a bounded number
of classes such that the boxes $\mathbb B_i$ with indices in the same class are disjoint. So for all different indices $i_1,\dots,i_m\in B(N)$ and all partitions $\xi$ of $\partial\Lambda$
\begin{equation}\label{eq:badcells}
  \phi_\Lambda^\xi(V_{i_1},\dots,V_{i_m}\text{ are not good})\le p_K^m,\qquad p_K=o_K(1).
\end{equation}

If $V_i$ and $V_{i'}$ are good cells with $\abs{i-i'}=1$, then $\cC_i$ and $\cC_{i'}$ intersect. Indeed, all their vertices in $V_i$ have long arms, because these clusters also have vertices in cells at distance at least $Kr$ from $V_i$. If they were disjoint, we would have $\mathsf n(V_i)\ge1.98M\abs{V_i}$. Therefore, if $\cU$ is a connected set of good cells, then there is one cluster of the configuration in $\Lambda$ that contains $\cC_i$ for all $i\in\cU$.

\begin{lemma}\label{lem:bulk}
Let $\eps\in(0,1)$ and $c_0,C_0>0$. If $K$ is large enough, there are $c,C>0$ such that the following holds for all partitions $\xi$ and all sufficiently large $L$. Let $J$ be a set of $n\ge c_0L$ blocks in $B(4Lr)$ such that every cube of side length $sr$, $s\ge1$, meets at most $C_0s$ of them. With $\phi_\Lambda^\xi$-probability at least $1-Ce^{-cL}$ there is a connected set $\cU\subset B(N)$ of indices of good cells which contains at least $99\%$ of the elements of $B(N)$, and such that at least $(1-\eps)n$ of the blocks in $J$ belong to cells with indices in $\cU$.
\end{lemma}

\begin{proof}
Let $\mathbb B$ be the random set of the indices $i\in B(N)$ for which $V_i$ is not good. The number of $\star$-connected sets with $m$ elements that contain a given point is at most $26^{2m}$, because a walk from this point around a spanning tree of the set visits all its points in $2(m-1)$ steps. By \eqref{eq:badcells} the probability that there is a $\star$-connected subset of $\mathbb B$ with diameter at least $N/100$ is at most $CN^3\sum_{m\ge N/100}(26^2p_K)^m\le Ce^{-cN}$, if $K$ is large. Suppose that there is no such set, and let $\cU$ be the set in \cref{lem:components} for $\mathbb G=B(N)$ and $\vartheta=N/100$. For a $\star$-connected component $\cB$ of $\mathbb B$ let $w(\cB)$ be the number of blocks of $J$ in the cells
whose indices lie in the smallest box that contains $\cB$. So the number of blocks in $J$ that do not belong to cells in $\cU$ is at most $\Sigma=\sum_\cB w(\cB)$.

If $\cB$ has $m$ elements, then $w(\cB)\le C_1Km$. Let $t=1/(C_1K)$. We expand the product of the factors $1+(e^{tw(\cB)}-1)$ over the components. By \eqref{eq:badcells}
\[
  \E e^{t\Sigma}\le\exp\Bigl(\sum_{\cB}p_K^{\abs\cB}\bigl(e^{tw(\cB)}-1\bigr)\Bigr)\le\exp\Bigl(t\sum_\cB(e\,p_K)^{\abs\cB}w(\cB)\Bigr),
\]
where the sums are over all $\star$-connected sets $\cB\subset B(N)$, and where we used $e^x-1\le xe^x$. We write $w(\cB)$ as a sum over blocks of $J$. For a given block there are at most $Cm^3\,26^{2m}$ sets $\cB$ with $m$ elements such that the block is counted in $w(\cB)$. So the exponent is at most $tn\sum_mCm^3(26^2ep_K)^m\le\frac12\eps tn$ if $K$ is large. Hence $\PP(\Sigma\ge\eps n)\le e^{-\eps tn/2}\le e^{-cL}$.

For the number of cells we argue in the same way with $w'(\cB)$, the number of points in the smallest box that contains $\cB$. It is at most $m(2N+1)^2$, and with $t'=(2N+1)^{-2}$ we get $\PP(\sum_\cB w'(\cB)\ge\frac1{100}(2N+1)^3)\le e^{-cN}$.
\end{proof}

\paragraph{Tests in a free box}
Let $V_0$ be the union of all blocks that are contained in $B(\frac92Lr)$, and let
\begin{equation}\label{eq:Ztilt}
  Z=\frac1{M\abs{V_0}}\sum_{x\in V_0}\sigma_x,\qquad H_L=\log^3(2+L).
\end{equation}
Let $\E_0$ and $\E_1$ be the expectations for the Ising models on $\Lambda=B(6Lr)$ with free and with plus boundary conditions, and let $\nu_0$ and $\nu_1$ be the laws with densities proportional to $e^{H_LZ}$ with respect to them. So $\nu_0$ and $\nu_1$ are Ising models with a field whose parameter is at most $CH_LL^{-3}$. By \cref{lem:mplus} and \ref{I-GHS} $\E_1Z=1+O(L^{-\infty})$ and $\Var_1Z\le CL^{-3}$; here $\Var_1$ is the variance under $\E_1$, and the bound remains true if a nonnegative field is added. Therefore
\begin{equation}\label{eq:Zmoment}
  \log\E_0e^{bZ}\le\log\E_1e^{bZ}\le b\,(1+O(L^{-\infty}))+Cb^2L^{-3}\qquad(b\ge0).
\end{equation}

\begin{lemma}\label{lem:freetests}
Let $c_0,C_0>0$. There is $c>0$ such that for large $L$ the following holds. Let $x_1,\dots,x_n\in B(\frac72Lr)$, $n\ge c_0L$, be points with mutual distances at least $30r$, such that every cube with side length $sr$, $s\ge1$, contains at most $C_0s$ of them. Let $\gamma_i$ be a probability on $B(x_i,r)$ with $G(\gamma_i,\gamma_i)\le C_0M^2$, and $X=M^{-1}\sum_i\sigma(\gamma_i)$. Then
\begin{equation}\label{eq:freetests}
  \log\nu_0(e^{-uX})\le-\tfrac12un\qquad\text{for}\quad0\le u\le\frac{cH_L}n .
\end{equation}
\end{lemma}

\begin{proof}
Let $\eps=\frac1{40}$. We show first that under $\phi_\Lambda^{\free}$, apart from an event with probability at most $Ce^{-cL}$, there is one cluster $\cG$ with
\[
  \sum_{i=1}^n\gamma_i(\cG)\ge(1-2\eps)\,nM\qquad\text{and}\qquad\abs{\cG\cap V_0}\ge cM\abs{V_0};
\]
see \eqref{eq:giantmass}. For the infinite cluster on the lattice the mean of this sum is $nM$, because a given vertex belongs to it with probability $M$. All spins on $\cG$ are equal. Their common sign occurs in $X$ with a coefficient of at least $(1-2\eps)n$ and in $Z$ with a coefficient of at least $c$. The tilt by $e^{H_LZ}$ makes this sign positive with high probability.

\step{Local events} For every $y\in B(4Lr)$ we construct an increasing event, with indicator function $I_y$, that depends only on the edges in $B(y,20Kr)$ and has conditional probability at least $(1-o_K(1))M$ given all other edges. Let $V^1$ and $V^2$ be two cubes of side length $Kr$ at distance $3Kr$ from each other, in the middle of a box $B_0$ of radius $10Kr$. By \cref{thm:giant}, with $K$ in place of $L$, we have with $\phi_{B_0}^{\free}$-probability $1-o_K(1)$ a cluster that contains at least $(1-o_K(1))M\abs{V^j}$ vertices of $V^j$ for $j=1,2$. So there is $y_0\in V^1$ such that
\[
  \phi_{B_0}^{\free}\bigl(\text{the cluster of }y_0\text{ has at least }0.99M\abs{V^j}\text{ vertices in }V^j,\ j=1,2\bigr)\ge(1-o_K(1))M .
\]
For $y\in B(4Lr)$ let $I_y$ be the indicator function of the same event, translated by $y-y_0$. We denote the translates of $V^1,V^2$ by $V^1_y,V^2_y$. By \ref{F-mon} the lower bound holds given all edges outside the translate of $B_0$.

\step{Truncated masses} Let $Z_i=M^{-1}\sum_y\gamma_i(y)I_y$. Given the edges outside $B(x_i,21Kr)$, the conditional mean of $Z_i$ is at least $1-o_K(1)$, and its conditional second moment is at most a constant that does not depend on $K$. For the second statement note that $I_y=1$ implies that $y$ is joined to $\partial B(x_i,3r)$. By \ref{F-mon} we may replace the law in $B(x_i,3r)$ by $\phi_{B(x_i,3r)}^{\wired}$. The conditional expectation of $\sigma(\gamma_i)$ given the edges, in the Edwards--Sokal coupling with plus boundary conditions, is $\sum_y\gamma_i(y)\ind{y\conn\partial B(x_i,3r)}$. So by
Jensen's inequality the second moment of $Z_i$ is at most $M^{-2}$ times the second moment of $\sigma(\gamma_i)$ in the box $B(x_i,3r)$ with plus boundary conditions. This is at most $C$ by \ref{I-DSS}, \cref{prop:onearm} and the assumption on the energy.

Hence we can choose first $D_1$ and then $K$ such that the conditional mean of $\min(Z_i,D_1)$ is at least $1-\frac\eps2$. We divide the points $x_i$ into a number of classes that depends only on $K$, such that the boxes $B(x_i,21Kr)$ are disjoint within each class. Iterating the conditional exponential moments in each class and using H\"older's inequality for the different classes we obtain
\begin{equation}\label{eq:sumZi}
  \phi_\Lambda^{\free}\Bigl(\sum_i\min(Z_i,D_1)<(1-\eps)n\Bigr)\le Ce^{-cL}.
\end{equation}

\step{One cluster} We apply \cref{lem:bulk} to the blocks that contain the points $x_i$, with $\eps/D_1$ in place of $\eps$; if necessary, we enlarge $K$. Let $\cG$ be the cluster that contains $\cC_j$ for all $j\in\cU$. Let $x_i$ be a point in a cell $V_j$ with $j\in\cU$, and let $y\in B(x_i,r)$ with $I_y=1$. Then $y\in\cG$. Indeed, the cube $V_y^1$ is covered by at most eight cells $V_{j'}$ with $\abs{j'-j}\le2$. In each of them at most $(1.01-0.99)M(Kr)^3$ vertices with a long arm do not belong to $\cC_j\subset\cG$. The cluster of $y$ contains at least
$0.99M(Kr)^3$ vertices of $V_y^1$, and they all have long arms, because the cluster also has vertices in $V_y^2$. Since $8\cdot0.02<0.99$, it intersects $\cG$.

Together with \eqref{eq:sumZi} we get, apart from an event with probability at most $Ce^{-cL}$,
\begin{equation}\label{eq:giantmass}
  \frac1M\sum_i\gamma_i(\cG)\ge\sum_i\min(Z_i,D_1)-D_1\cdot\frac\eps{D_1}n\ge(1-2\eps)n\quad\text{and}\quad\abs{\cG\cap V_0}\ge c_1M\abs{V_0}
\end{equation}
with a numerical constant $c_1>0$; the second statement holds because $\cU$ contains $99\%$ of the cells. Let $\cE$ be the event that there is a cluster $\cG$ with \eqref{eq:giantmass}.

\step{The sign of the cluster} For a cluster $\cC$ let $a_\cC=\abs{\cC\cap V_0}/(M\abs{V_0})$ and $b_\cC=M^{-1}\sum_i\gamma_i(\cC)$. Let $v=c_1H_L/n$. In the Edwards--Sokal coupling for free boundary conditions the signs of the clusters are fair and independent. So the conditional expectation of $e^{H_LZ\pm vX}$ given the edges is $\prod_\cC\cosh(H_La_\cC\pm vb_\cC)$. For $s,t\ge0$ we have $\cosh(s-t)\le\cosh(s+t)$ and
\[
  \frac{\cosh(s-t)}{\cosh(s+t)}\le\frac{e^{s-t}+e^{t-s}}{e^{s+t}}=e^{-2t}+e^{-2s} .
\]
On $\cE$ we use this for $\cG$ with $s=H_La_\cG\ge vn$ and $t=vb_\cG\ge(1-2\eps)vn$. This gives
\[
  \E_0\bigl[\indic\cE e^{H_LZ-vX}\bigr]\le2e^{-2(1-2\eps)vn}\,\E_0e^{H_LZ+vX}.
\]
On the complement of $\cE$ we use $\cosh(s-t)^2\le\cosh(s+t)^2\le\cosh(2s+2t)$ and the Cauchy--Schwarz inequality:
\[
  \E_0\bigl[\indic{\cE^c}e^{H_LZ-vX}\bigr]\le Ce^{-cL}\bigl(\E_0e^{2(H_LZ+vX)}\bigr)^{1/2}.
\]
By \ref{I-FKG} we may replace $\E_0$ by $\E_1$ in the exponential moments on the right side. By \cref{lem:mplus} and \ref{I-GHS}, \eqref{eq:Tdecay} and the assumptions on $x_i$ and $\gamma_i$ we have $\E_1X\le n(1+O(L^{-\infty}))$, and for plus boundary conditions the variance of $X$ is at most $Cn$, also if a nonnegative field is added. Together with \eqref{eq:Zmoment} and the Cauchy--Schwarz inequality this gives
\[
  \E_1e^{j(H_LZ+vX)}\le\exp\bigl(j(H_L+vn)+O(L^{-\infty})+C(H_L^2L^{-3}+v^2n)\bigr)\le Ce^{j(H_L+vn)}\qquad(j=1,2).
\]
On the other hand, by \cref{thm:giant} there is with probability at least $\frac12$ a cluster with $a_\cC\ge1-L^{-a_*}$. So $\E_0e^{H_LZ}\ge\frac12\cosh(H_L(1-L^{-a_*}))\ge ce^{H_L}$. Altogether
\[
  \nu_0(e^{-vX})=\frac{\E_0e^{H_LZ-vX}}{\E_0e^{H_LZ}}\le Ce^{vn}\bigl(e^{-2(1-2\eps)vn}+e^{-cL}\bigr)\le e^{-vn/2}
\]
for large $L$, since $1-4\eps=\frac9{10}$ and $vn=c_1H_L\to\infty$. The function $u\mapsto\log\nu_0(e^{-uX})$ is convex and vanishes at zero. So \eqref{eq:freetests} holds for $0\le u\le v$.
\end{proof}

\paragraph{Free and wired boxes}
For a set $E'$ of edges let $\omega_{E'}=(\omega_e)_{e\in E'}$, and let $\norm{\mu-\mu'}_{E'}$ be the total variation distance of the laws of $\omega_{E'}$ under $\mu$ and $\mu'$.

\begin{lemma}\label{lem:densitymonotone}
Let $D$ be a finite graph, $\xi$ a partition of a set of vertices and $E'\subset E(D)$. The density of the law of $\omega_{E'}$ under $\phi_D^\xi$ with respect to its law under $\phi_D^{\free}$ is a nondecreasing function of $\omega_{E'}$. If $\xi'$ is coarser than $\xi$, then $\norm{\phi_D^\xi-\phi_D^{\free}}_{E'}\le\norm{\phi_D^{\xi'}-\phi_D^{\free}}_{E'}$.
\end{lemma}

\begin{proof}
The density of $\phi_D^\xi$ with respect to $\phi_D^{\free}$ is proportional to $2^{k^\xi(\omega)-k^{\free}(\omega)}$, where $k^{\free}(\omega)-k^\xi(\omega)$ is the number of mergers that are needed to identify the classes of $\xi$ if the clusters of $\omega$ are given. This number does not increase if edges are opened. So the density is a nondecreasing function $g$ of $\omega$. The density for $\omega_{E'}$ at $\tau$ is proportional to the conditional expectation of $g$ given $\omega_{E'}=\tau$. This is nondecreasing in $\tau$ by \ref{F-mon} and \ref{F-markov}. Let $\cE$ be the event
that this density is larger than one. It is increasing, and $\norm{\phi_D^\xi-\phi_D^{\free}}_{E'}=\phi_D^\xi(\cE)-\phi_D^{\free}(\cE)\le\phi_D^{\xi'}(\cE)-\phi_D^{\free}(\cE)$.
\end{proof}

\begin{proposition}[Weak mixing]\label{prop:weakmixing}
Let $\Lambda=B(6Lr)$ and $A=B(2Lr)$. Then
\begin{equation}\label{eq:weakmixing}
  \lim_{L\to\infty}\ \limsup_{\beta\downarrow\beta_c}\ \sup_{\xi,\xi'}\ \bigl\lVert\phi_\Lambda^\xi-\phi_\Lambda^{\xi'}\bigr\rVert_{E(A)}=0 .
\end{equation}
The same is true for $\Lambda=B(b_1Lr)$ and $A=B(b_2Lr)$ with arbitrary fixed numbers $b_1>b_2>0$.
\end{proposition}

\begin{proof}
We consider the radii $6Lr$ and $2Lr$. In the general case one chooses the radii that occur here and in the tests above in the same order between $b_2Lr$ and $b_1Lr$.

\step{Covariances under $\nu_0$} Let $\varrho>0$ be a fixed number that is small enough for \cref{lem:auxiliary,lem:distantpins}. Let $U=B(z,\varrho r)$ and $V=B(z',\varrho r)$ with $z,z'\in B(\frac{13}4Lr)$ and $\abs{z-z'}\ge c_0Lr$. We claim
\begin{equation}\label{eq:covnu}
  \frac1{M^2\abs U\abs V}\sum_{x\in U,\,y\in V}\Cov_{\nu_0}(\sigma_x,\sigma_y)\le Ce^{-cH_L}.
\end{equation}
Let $F$ be the graph $\Lambda$ with the auxiliary vertices $a$ and $b$ for the boxes $U$ and $V$. The field of $\nu_0$ satisfies the condition in \cref{lem:auxiliary}. We apply \cref{lem:manytests} with $l=\floor{c_0L/10}$, where we may assume $c_0\le1$. Apart from a mass of $Ce^{-cL}$ there are $n=\floor{cl}$ points $x_i\in B(z,lr)\subset B(\frac72Lr)$ and probabilities $\gamma_i$ on $\cC\cap B(x_i,r)$ with the properties that are needed in \cref{lem:freetests}. We take $\lambda_\cC=\frac u{2M}\sum_i\gamma_i$ with $u=cH_L/n$, and $\lambda_\cC=0$ for the exceptional sets $\cC$. By \eqref{eq:auxiliary},
\eqref{eq:clustertest}, \eqref{eq:auxspins} and \eqref{eq:freetests} the left side of \eqref{eq:covnu} is at most $Ce^{-cL}+C\max\nu_0(e^{-uX})^{1/2}\le Ce^{-cH_L}$.

\step{The spins in $A$ under $\nu_0$ and $\nu_1$} Let $S=\partial B(3Lr)$. The density of the law of $\sr{A}$ under $\nu_1$ with respect to the law under $\nu_0$ is nondecreasing; this follows as in \cref{lem:density}. So its maximum is $\nu_1(A^+)/\nu_0(A^+)$. By \ref{I-FKG} $\nu_1(A^+)\le\nu_1(A^+\mid S^+)=\nu_0(A^+\mid S^+)$. We cover $A$ by at most $CL^3$ boxes $U_i$ of radius $\varrho r$, and $S$ by at most $CL^2$ such boxes $V_j$. By \cref{lem:pins}, \eqref{eq:distantpins} and \eqref{eq:covnu}
\[
  \log\frac{\nu_0(A^+\cap S^+)}{\nu_0(A^+)\,\nu_0(S^+)}\le\sum_{i,j}\log\frac{\nu_0(U_i^+\cap V_j^+)}{\nu_0(U_i^+)\,\nu_0(V_j^+)}\le CL^5e^{-cH_L}=o(1).
\]
Hence the total variation distance of the two laws of $\sr{A}$ is $o(1)$. In the Edwards--Sokal coupling the edges in $E(A)$ are obtained from $\sr{A}$ in the same way for both measures. So the same is true for the laws of $(\sr{A},\omega_{E(A)})$.

\step{Removing the tilt} Under $\E_1$ we have $\E_1e^{H_L(Z-1)}\ge e^{H_L(\E_1Z-1)}\ge1$ and $\E_1e^{2H_L(Z-1)}\le1+o(1)$ by \eqref{eq:Zmoment}. So $e^{H_L(Z-1)}\to1$ in $L^2$, and the total variation distance of $\nu_1$ and of the model with plus boundary conditions tends to zero.

For free boundary conditions let $\cC_*$ be the cluster for which $\abs{\cC\cap V_0}$ is largest, where ties are broken by a rule that depends only on the edges. Let $\epsilon_*$ be its sign. Given the edges, $\epsilon_*$ is a fair sign that is independent of the other signs. By \cref{thm:giant}
\[
  \E_0[Z\epsilon_*]=\E_0\frac{\abs{\cC_*\cap V_0}}{M\abs{V_0}}\ge1-CL^{-a_*},\qquad\E_0Z^2\le\E_1Z^2\le1+CL^{-3}+O(L^{-\infty}).
\]
Hence $\E_0(Z-\epsilon_*)^2\le CL^{-a_*}$ if $a_*\le1$. Since $\abs{e^s-e^t}\le\abs{s-t}(e^s+e^t)$, the Cauchy--Schwarz inequality and \eqref{eq:Zmoment} give
\[
  \E_0\bigl|e^{H_L(Z-1)}-e^{H_L(\epsilon_*-1)}\bigr|\le CH_LL^{-a_*/2}=o(1),
\]
and $e^{H_L(\epsilon_*-1)}$ differs from $\ind{\epsilon_*=1}$ at most by $e^{-2H_L}$. Since this indicator function has the mean $\frac12$, the normalising constant $\E_0e^{H_L(Z-1)}$ tends to $\frac12$. So the joint law of spins and edges under $\nu_0$ has total variation distance $o(1)$ from the law under free boundary conditions given $\epsilon_*=1$. Combining this with Step~2 we have proved: the laws of $(\sr{A},\omega_{E(A)})$
\begin{equation}\label{eq:jointclose}
  \text{with free boundary conditions given }\epsilon_*=1,\text{ and with plus boundary conditions}
\end{equation}
have total variation distance $o(1)$. Since $\epsilon_*$ is independent of the edges, $\norm{\phi_\Lambda^{\free}-\phi_\Lambda^{\wired}}_{E(A)}=o(1)$. For arbitrary partitions we use \cref{lem:densitymonotone} and the triangle inequality.
\end{proof}

\begin{corollary}[Uniqueness of long paths]\label{cor:uniquepaths}
Let $\alpha>0$, $\Lambda=B(6Lr)$ and $A=B(2Lr)$. The probability under $\phi_\Lambda^\xi$ that there are two open paths in $A$ with diameter at least $\alpha Lr$ that are not joined by an open path in $\Lambda$ tends to zero, uniformly in $\xi$, in the limit of \eqref{eq:weakmixing}. The same is true for other fixed ratios of the radii.
\end{corollary}

\begin{proof}
Let $\cB$ be this event. With plus boundary conditions an open path in $A$ with negative spins belongs to a cluster that does not meet $\partial\Lambda$. By \cref{lem:wiredexploration}, \eqref{eq:finitecluster} and a covering of $A$ by $CL^3$ boxes the probability that there is such a path with diameter at least $\alpha Lr$ is $o(1)$. By \eqref{eq:jointclose} the same is true with free boundary conditions, given $\epsilon_*=1$. If $\cB$ occurs, at least one of the two paths does not belong to $\cC_*$. We select such a path by a rule that depends only on the edges. Given the edges and $\epsilon_*$, its sign
is negative with probability $\frac12$. So $\phi_\Lambda^{\free}(\cB)=o(1)$.

Now let $\xi$ be arbitrary. Given $\omega_{E(A)}$, the set of long paths in $A$ is fixed, and $\cB$ is a decreasing event for the other edges. Given $\omega_{E(A)}$, the law of these edges under $\phi_\Lambda^\xi$ is stochastically larger than under $\phi_\Lambda^{\free}$. Therefore $\phi_\Lambda^\xi(\cB)\le\phi_\Lambda^{\free}(\cB)+\norm{\phi_\Lambda^\xi-\phi_\Lambda^{\free}}_{E(A)}=o(1)$.
\end{proof}

\subsection{Two copies}
\label{sec:twocopies}

We now come to the amplification. Let $D$ be a finite graph with couplings $J_e\ge0$ and without field. Let $X$ and $Y$ be two independent Ising models on $D$. Each of them has free or plus boundary conditions; that is, there may be a set of vertices that are pinned plus for $X$, and another one for $Y$. But the graph and the couplings are the same for $X$ and for $Y$. We also consider the case $D=\Z^3$, where all couplings are equal to $\beta$ and $X$ and $Y$ are independent with law $\pip$. As in \cref{lem:halfsums} let
\[
  U=\tfrac12(X+Y),\qquad V=\tfrac12(X-Y).
\]
Given $(X,Y)$, we choose the following random edges, independently of each other.
\begin{enumerate}[label=(E\arabic*),ref=(E\arabic*),leftmargin=3.2em]
\item\label{E-ord} \emph{Ordinary} open edges $\omega^X$ and $\omega^Y$: every edge $e=\{x,y\}$ with $X_x=X_y$ is open in $\omega^X$ with probability $1-e^{-2J_e}$, and $\omega^Y$ is obtained from $Y$ in the same way.
\item\label{E-double} \emph{$U$-open} and \emph{$V$-open} edges: every edge $e=\{x,y\}$ with $U_x=U_y\ne0$ is $U$-open with probability $1-e^{-4J_e}$, and every edge with $V_x=V_y\neq0$ is $V$-open with probability $1-e^{-4J_e}$.
\end{enumerate}
So $\omega^X$ and $\omega^Y$ are independent random-cluster configurations on $D$. For the edges of a homogeneous box that have at least one endpoint in its interior the two probabilities are $1-e^{-2\beta}$ and $1-e^{-4\beta}$.

\paragraph{The signs in a finite graph}
Let $D$ be finite. By \cref{lem:halfsums}, given the set $\{U\ne0\}$, the signs of $U$ and of $V$ on this set and on its complement are independent Ising models with the couplings $2J_e$. So by \ref{F-ES}, given this set and the $U$-open and $V$-open edges, the signs of the different $U$-clusters and $V$-clusters are independent and fair, except for clusters that contain a vertex which is
pinned for $X$ or for $Y$; the sign of such a cluster is fixed.

We shall use this rule only in finite graphs. In infinite volume it is false: for two independent copies with law $\pip$ it would imply that $\E U_0=0$, but $\E U_0=M>0$. For $D=\Z^3$ we use the edges in \ref{E-ord} and \ref{E-double}, and of the signs we only use what \cref{lem:fkinfinite}\ref{fki:spins} says about the ordinary clusters: the infinite clusters of $\omega^X$ and $\omega^Y$ have the sign plus, and given $(\omega^X,\omega^Y)$ the signs of the finite clusters are independent and fair.

The rule would not be true either if $X$ and $Y$ were defined on two graphs that arise from $D$ by different identifications of vertices, because then there are further relations between the signs. So we do not use this construction for general partitions $\xi$ of the boundary. In the proof of \cref{thm:mixing} they will be treated with the help of \cref{lem:densitymonotone}, after the free and the wired boundary conditions have been compared.

\begin{lemma}[Opposite signs in the plus phase]\label{lem:noVpath}
Let $X$ and $Y$ be independent with law $\pip$, and let $P=B(z,\varrho r)$ and $Q=B(z',\varrho r)$ with a small fixed $\varrho$ and $\abs{z-z'}=lr$, where $l$ is larger than a constant. Then
\begin{equation}\label{eq:noVpath}
  \PP(P\text{ and }Q\text{ are joined by a path of }V\text{-open edges})\le C\exp\Bigl(-\frac{cl}{\log^5(2+l)}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\Psi(l)$ denote the right side of \eqref{eq:noVpath}; its constants may change.

\step{Arbitrary signs} We claim that for all signs $\epsilon,\epsilon'\in\{+,-\}$
\begin{equation}\label{eq:arbitrarysigns}
  \Bigl|\frac{\pip(P^\epsilon\cap Q^{\epsilon'})}{\pip(P^\epsilon)\,\pip(Q^{\epsilon'})}-1\Bigr|\le\Psi(l).
\end{equation}
Let $P_2=B(z,2\varrho r)$ and $Q_2=B(z',2\varrho r)$. Let $f=\pip(P^\epsilon\mid\sr{\partial P_2})/\pip(P^\epsilon)$, and let $g$ be the corresponding function of $\sr{\partial Q_2}$ for $Q^{\epsilon'}$. The left side of \eqref{eq:arbitrarysigns} is $\abs{\Cov(f,g)}$. By \cref{cor:K1} $f$ and $g$ are bounded, and by \ref{I-FKG} each of them is monotone. Let $\cE_1$ and $\cE_2$ be nonempty increasing events that depend on $\sr{P_2}$ and $\sr{Q_2}$. Both have positive probability, and
\begin{align*}
  0\le\pip(\cE_1\cap\cE_2)-\pip(\cE_1)\pip(\cE_2)&\le\pip(\cE_1\mid\cE_2)-\pip(\cE_1)\\
  &\le\pip(\cE_1\mid Q_2^+)-\pip(\cE_1)\le\frac{\pip(P_2^+\mid Q_2^+)}{\pip(P_2^+)}-1,
\end{align*}
because the density of the law of $\sr{P_2}$ given $Q_2^+$ with respect to its law under $\pip$ is nondecreasing. By \eqref{eq:distantpins} and \eqref{eq:Tdecay} the right side is at most $\Psi(l)$. If one of the events is empty, the covariance of their indicator functions is zero. Writing $f$ and $g$ as integrals of the indicator functions of $\{f>s\}$ and $\{g>t\}$, we obtain \eqref{eq:arbitrarysigns}.

\step{Association} We first consider two copies in a large finite box with plus boundary conditions, and denote the corresponding law of one copy by $\nu$. Let $\cS=\{V\neq0\}$. By \cref{lem:halfsums} the law of $\cS$ satisfies the FKG lattice condition. For a set $S$ of vertices let $\pi_S$ and $\phi_S$ be the Ising model and the random-cluster model on the graph restricted to $S$, with coupling $2\beta$ and without field. Let $\mathsf q(S)=\pi_S(P^+\cap Q^+)$ if $P\cup Q\subset S$, and $\mathsf q(S)=0$ otherwise, and let $\mathsf p(S)$ be the $\phi_S$-probability that $P\cap S$ and $Q\cap S$ are
joined by an open path. Both functions are nondecreasing in $S$, by \ref{I-GKS} and \ref{F-mon}. By \eqref{eq:signratio}, for $P\cup Q\subset S$,
\[
  1-\frac{\pi_S(P^+\cap Q^-)}{\pi_S(P^+\cap Q^+)}=\phi_S^{P\cup Q}(P\conn Q)\ge\mathsf p(S).
\]
Hence
\[
  1-\frac{\PP(V=1\text{ on }P,\ V=-1\text{ on }Q)}{\PP(V=1\text{ on }P\cup Q)}\ge\frac{\E[\mathsf q(\cS)\,\mathsf p(\cS)]}{\E\,\mathsf q(\cS)}\ge\E\,\mathsf p(\cS),
\]
and the right side is the probability that $P$ and $Q$ are joined by a path of $V$-open edges in the box, because given $\cS$ the $V$-open edges have the law $\phi_\cS$. This is the finite-volume counterpart of the probability in \eqref{eq:noVpath}. On the left side $V=1$ means $X=1$ and $Y=-1$. So by independence the quotient is equal to
\[
  \frac{\nu(P^+\cap Q^-)\,\nu(P^-\cap Q^+)}{\nu(P^+\cap Q^+)\,\nu(P^-\cap Q^-)} .
\]
By \eqref{eq:arbitrarysigns} its limit, as the box tends to $\Z^3$, is at least $1-C\Psi(l)$. Now consider only paths in a fixed finite region. In the box the probability that such a path of $V$-open edges joins $P$ to $Q$ is at most one minus the quotient, and it converges to the corresponding probability for two copies with law $\pip$. So the latter is at most $C\Psi(l)$. Finally we let the region tend to $\Z^3$.
\end{proof}

\paragraph{Regular points}
Let $K$ be a large integer and $k=Kr$. For $z\in k\Z^3$ we consider the following conditions.
\begin{enumerate}[label=(R\arabic*),ref=(R\arabic*),leftmargin=3.2em]
\item\label{R-path} In $\omega^X$ and in $\omega^Y$ there is an open path in $B(z,2k)$ from $B(z,k/4)$ to $\partial B(z,2k)$. We choose such paths $\Gamma_z^X$ and $\Gamma_z^Y$ by a fixed rule that depends only on the edges of $\omega^X$ and $\omega^Y$ in $B(z,2k)$, respectively.
\item\label{R-unique} In each of the configurations $\omega^X$ and $\omega^Y$ any two open paths in $B(z,4k)$ with diameter at least $k$ are joined by an open path in $B(z,12k)$.
\item\label{R-double} Let $\chi_z\in\{-1,1\}$ be the product of the sign of $X$ on $\Gamma_z^X$ and of the sign of $Y$ on $\Gamma^Y_z$. If there is a path of $U$-open edges in $B(z,3k)$ from $B(z,k)$ to $\partial B(z,3k)$, then $\chi_z=1$. If there is such a path of $V$-open edges, then $\chi_z=-1$.
\end{enumerate}
A point $z$ is \emph{regular} if these conditions are satisfied. The idea behind \ref{R-double} is that the two long ordinary paths determine whether $X$ and $Y$ have locally the same dominant sign; if they have, then no path of $V$-open edges leads from $B(z,k)$ to $\partial B(z,3k)$ in $B(z,3k)$.

\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{reg:neigh} If $z$ and $z'$ are regular and $\norm{z-z'}_2=k$, then $\chi_z=\chi_{z'}$. Indeed, $\Gamma_z^X$ and $\Gamma_{z'}^X$ are contained in $B(z,4k)$ and have diameter at least $k$. By \ref{R-unique} they belong to the same cluster of $\omega^X$, and the same is true for $Y$.
\item\label{reg:flip} Whether $z$ is regular depends only on the spins and the random edges in $B(z,12k)$. Suppose that in this box all spins of $X$ are replaced by $-X$. We keep the ordinary open edges $\omega^X$ and $\omega^Y$ and the set of all edges that are $U$-open or $V$-open, and we read off the type of every edge in this set from the new spins. Since $(U,V)$ is replaced by $(-V,-U)$, the $U$-open edges become $V$-open edges and conversely, and $\chi_z$ changes its sign. So $z$ is regular before the change if and only if it is regular afterwards. This change also respects the conditional law of the edges given the spins. Indeed, for an edge $e=\{x,y\}$ in the box the equalities $X_x=X_y$ and $Y_x=Y_y$ are not affected. By \ref{E-double} the edge can be $U$-open or $V$-open only if both of them hold, and then the probability is $1-e^{-4J_e}$ for both types. We get the same conclusions if the spins of $Y$ are replaced by $-Y$; then $(U,V)$ is replaced by $(V,U)$.
\end{enumerate}

\begin{lemma}\label{lem:regularplus}
Let $X$ and $Y$ be independent with law $\pip$. Then every point $z$ is regular with probability $1-o_K(1)$.
\end{lemma}

\begin{proof}
By \eqref{eq:varN} the infinite clusters of $\omega^X$ and $\omega^Y$ meet $B(z,k/4)$ with probability at least $1-CK^{-3}$. Then \ref{R-path} holds. By \cref{cor:uniquepaths} \ref{R-unique} holds with probability $1-o_K(1)$. If both events occur, then the parts of the infinite clusters in $B(z,2k)$ contain paths from $B(z,k/4)$ to $\partial B(z,2k)$, which are joined to $\Gamma_z^X$ and $\Gamma_z^Y$. So $X=1$ on $\Gamma_z^X$ and $Y=1$ on $\Gamma_z^Y$, and $\chi_z=1$. Hence \ref{R-double} can only fail if a path of $V$-open edges joins $B(z,k)$ to $\partial B(z,3k)$. We cover these sets by $CK^3$ and $CK^2$ boxes of
radius $\varrho r$ and use \eqref{eq:noVpath}.
\end{proof}

\paragraph{Arbitrary boundary conditions}
Let $M_1=100k$. We define a function $f_z$ of the states of the edges with both endpoints in $B(z,M_1)$ in $\omega^X$ and in $\omega^Y$; here we suppose that all these edges are nearest-neighbour edges with coupling $\beta$. If in one of the two configurations there are two different clusters of the open edges in $B(z,M_1)$ that meet both $B(z,12k)$ and $\partial B(z,M_1)$, then $f_z=1$. Otherwise we give all clusters of $\omega^X$ and $\omega^Y$ in $B(z,M_1)$ independent fair signs, choose $U$-open and $V$-open edges in $B(z,3k)$ with the corresponding spins, and let $f_z$ be the probability that $z$ is not regular. Note that the conditions \ref{R-path} and \ref{R-unique} are determined by $\omega^X$ and $\omega^Y$. So $f_z=1$ if one of them is violated.

\begin{lemma}\label{lem:irregular}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{irr:product} Let $D$, $X$ and $Y$ be as above, where $D$ is finite. Let $z_1,\dots,z_m$ be points such that $D$ is homogeneous in the boxes $B(z_i,M_1+1)$, the boxes $B(z_i,M_1)$ are disjoint, and none of the vertices in $B(z_i,M_1-1)$ is pinned for $X$ or for $Y$. Then
\[
  \PP(z_1,\dots,z_m\text{ are not regular}\mid\omega^X,\omega^Y)\le\prod_if_{z_i}.
\]
\item\label{irr:small} Let $(\omega^X,\omega^Y)$ have the law $\phi^\xi_{B(z,2M_1)}\otimes\phi^{\xi'}_{B(z,2M_1)}$ with arbitrary partitions $\xi,\xi'$ of $\partial B(z,2M_1)$. Then $\sup_{\xi,\xi'}\E f_z=o_K(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \ref{irr:product} we fix, in addition to $\omega^X$ and $\omega^Y$, the signs of all clusters that are not contained in one of the sets $B(z_i,M_1-1)$. These are the clusters that meet one of the spheres $\partial B(z_i,M_1)$ and the clusters outside the boxes; in particular all clusters with a pinned vertex are among them. The remaining clusters lie inside the boxes and do not touch the spheres. By \ref{F-ES} their signs are independent and fair.

If $f_{z_i}=1$, we estimate the conditional probability that $z_i$ is not regular by one. Let $f_{z_i}<1$. Then in each of the two configurations at most one of the clusters of the open edges in $B(z_i,M_1)$ that meet $B(z_i,12k)$ reaches $\partial B(z_i,M_1)$. The other ones are contained in $B(z_i,M_1-1)$, so they are clusters of the whole configuration, and their signs have not been fixed. So at most one sign per configuration that matters in $B(z_i,12k)$ has been fixed. By \ref{reg:flip} the conditional probability that $z_i$ is not regular does not depend on these at most two signs: if we flip $X$ in $B(z_i,12k)$, the fixed
sign changes, and the law of the other ones remains the same. So this probability is equal to $f_{z_i}$, where all signs are chosen at random. For different $i$ the events are conditionally independent, because they depend on different clusters and on $U$-open and $V$-open edges in disjoint boxes. Taking the mean over the signs that have been fixed we get the claim.

For \ref{irr:small} let first $\omega^X$ and $\omega^Y$ be independent with law $\phi$, obtained from two independent copies $X$ and $Y$ with law $\pip$. Two different clusters in $B(z,M_1)$ that meet $B(z,12k)$ and $\partial B(z,M_1)$ contain two paths in $B(z,24k)$ with diameter at least $12k$ that are not joined in $B(z,72k)$. By \cref{cor:uniquepaths} this has probability $o_K(1)$. If there are no such clusters, then $f_z$ is the conditional probability, given $\omega^X$ and $\omega^Y$, that $z$ is not regular. This is shown as in \ref{irr:product}: the clusters that are contained in $B(z,M_1-1)$ are finite, and by \cref{lem:fkinfinite}\ref{fki:spins} their signs are independent and fair, given the other signs. So $\E f_z\le o_K(1)+\PP(z\text{ is not regular})=o_K(1)$ by \cref{lem:regularplus}. By \cref{prop:weakmixing} the laws of the edges in $B(z,M_1)$ under $\phi$ and under $\phi_{B(z,2M_1)}^\xi$ have total variation distance $o_K(1)$, uniformly in $\xi$. Since $0\le f_z\le1$, the claim follows.
\end{proof}

\paragraph{The choice of $K$}
Let $\eta_1>0$ be a small numerical constant; $\eta_1=26^{-4}$ is sufficient. The points $z\in k\Z^3$ can be divided into a bounded number $N_0$ of classes such that the boxes $B(z,3M_1)$ are disjoint for points in the same class. By \cref{lem:irregular} we can fix $K$ and then decrease $\beta_0$ such that for $\beta_c<\beta\le\beta_0$ the expectation of $f_z$ is at most $\eta_1^{N_0}$, uniformly in $\xi$ and $\xi'$. From now on $K$ and $\beta_0$ are fixed, and all estimates are uniform in $\beta\in(\beta_c,\beta_0]$. Let $D$, $X$ and $Y$ be as above, where $D$ is finite, and let $z_1,\dots,z_m\in
k\Z^3$ be different points such that $D$ is homogeneous in the boxes $B(z_i,3M_1)$ and no vertex in these boxes is pinned for $X$ or for $Y$. Let $\cF$ be an event with positive probability that depends only on the ordinary edges which do not have both endpoints in one of these boxes. Then
\begin{equation}\label{eq:irregular}
  \PP(z_1,\dots,z_m\text{ are not regular}\mid\cF)\le\eta_1^m .
\end{equation}
To see this let $I$ be a set of at least $m/N_0$ indices such that the points $z_i$, $i\in I$, belong to the same class. By \cref{lem:irregular}\ref{irr:product} the probability that $\cF$ occurs and that all points are not regular is at most $\E[\indic\cF\prod_{i\in I}f_{z_i}]$. All edges in $B(z_i,2M_1)$ are nearest-neighbour edges with coupling $\beta$. Let $i\in I$, and let the states of all ordinary edges be given that do not have both endpoints in $B(z_i,2M_1)$. They determine whether $\cF$ occurs, and the numbers $f_{z_j}$ for $j\in I\setminus\{i\}$. By \ref{F-markov} the ordinary edges in $B(z_i,2M_1)$ have a conditional law as in \cref{lem:irregular}\ref{irr:small}. Hence
\[
  \E\Bigl[\indic\cF\prod_{j\in I}f_{z_j}\Bigr]\le\eta_1^{N_0}\,\E\Bigl[\indic\cF\prod_{j\in I\setminus\{i\}}f_{z_j}\Bigr].
\]
We use this successively for all $i\in I$ and divide by $\PP(\cF)$.

\begin{proof}[Proof of \cref{prop:longpaths}]
For bounded $L$ the statements are true if $C$ is large. So let $L$ be large. We may assume $z=0$. Let $\omega^X$ have the law $\phi^\xi_{B((1+\eta)s)}$. We use only the conditions \ref{R-path} and \ref{R-unique} for $\omega^X$, and call a point of $k\Z^3$ that satisfies them good. We consider the points $z\in k\Z^3$ in
$B((1+\frac\eta2)s)$. If $L$ is large, the boxes $B(z,3M_1)$ around these points are contained in $B((1+\eta)s)$. Let $\omega^Y$ be an independent configuration with the same law. If $z$ is not good, then $f_z=1$, whatever $\omega^Y$ is. So the probability that given points $z_1,\dots,z_m$ are not good is at most the expectation of $\prod_if_{z_i}$, and by the argument after \eqref{eq:irregular} it is at most $\eta_1^m$; for this argument the partition $\xi$ may be arbitrary, because it only concerns the ordinary edges. After a scaling by $k$ the points under consideration
form a box $B(N)$ with $N=\floor{(1+\frac\eta2)s/k}\ge cL$. Let $0<\eps_0<\min(\frac\alpha2,\frac a4,\frac\eta{10},\frac1{100})$. We proceed as in the proof of \cref{lem:bulk}, but with $\vartheta=\eps_0s/k$ in \cref{lem:components}; for large $L$ this number lies between $1$ and $N/100$. We see that with probability at least $1-Ce^{-cL}$ there is a connected set $\cU$ of good points that meets every path of points in this box with diameter at least $k\vartheta=\eps_0s$.

By \ref{R-unique} all paths $\Gamma_z^X$, $z\in\cU$, belong to the same cluster in $B((1+\eta)s)$. Let $\gamma$ be an open path in $B(s)$ with diameter at least $\alpha s$. We assign to every vertex of $\gamma$ a nearest point of $k\Z^3$: every coordinate is rounded to the nearest multiple of $k$, and if there are two of them, we take the smaller one. Two neighbouring vertices differ in one coordinate only. So the points that belong to successive vertices of $\gamma$ are equal or neighbours in $k\Z^3$. We obtain a path of points, and its diameter is at least $\alpha s-k\ge\eps_0s$ for large $L$. So there is $z\in\cU$ such that $\gamma$ contains a vertex $v\in B(z,k)$. Since $\gamma$ has a large diameter, we can follow it from $v$, in one of the two directions, until it reaches the distance $k$ from $v$ for the first time. So it contains a path in $B(z,4k)$ with diameter at least $k$. By \ref{R-unique} $\gamma$ is joined to $\Gamma_z^X$. This proves
\ref{lp:unique}.

For \ref{lp:cross} consider the points $(jk,0,0)$ with $0\le jk\le\frac a2s$, and those with $(b+\frac\eta4)s\le jk\le(1+\frac\eta2)s$. For large $L$ both sets are paths of points with diameter at least $\eps_0s$, since $b\le1$. So there are $z_1,z_2\in\cU$ with $\abs{z_1}\le\frac a2s$ and $\abs{z_2}\ge(b+\frac\eta4)s$. The paths $\Gamma^X_{z_1}$ and $\Gamma^X_{z_2}$ belong to the same cluster, the first one contains a point of $B(as)$, and the second one a point outside $B(bs)$. So there is an open path from $B(as)$ to the complement of $B(bs)$. We stop it at its first visit to $\partial B(bs)$ and omit the part before the last visit to $B(as)$. What remains has the desired property.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-mixing}
\caption{The proof of \cref{thm:mixing}. With high probability the regular points of the lattice $k\Z^3$ in the shell (grey) around $Q$ contain a connected set that surrounds $Q$. On this set $\chi_z$ is constant. If a path of $U$-open edges crosses the shell, this constant is $1$. Then no path of $V$-open edges can cross the shell.}
\label{fig:mixing}
\end{figure}

\begin{proof}[Proof of \cref{thm:mixing}]
We treat arbitrary radii $b_1LR$ and $b_2LR$ with $b_1>b_2>0$ at once; so $D=B(b_1LR)$ and $Q=B(b_2LR)$, and the first statement is the case $b_1=6$, $b_2=2$. All constants may depend on $b_1$ and $b_2$. First let $L$ be larger than a constant.

\step{Free and wired boundary conditions} Let $X$ have plus and $Y$ free boundary conditions on $D$, and let $\cF_X$ and $\cF_Y$ be the events that $\omega^X$ and $\omega^Y$, respectively, belong to $\cF$. Let $\cD_2$ be the event that $Q$ is joined to $\partial D$ by a path of $U$-open edges and also by a path of $V$-open edges. We claim
\begin{equation}\label{eq:D2bound}
  \PP(\cD_2\mid\cF_X)\le Ce^{-cL},\qquad\PP(\cD_2\mid\cF_Y)\le Ce^{-cL}.
\end{equation}
We divide the gap between the two radii into three equal parts: consider the points of $k\Z^3$ in the shell $\{N_1k\le\abs z\le N_2k\}$ with
\[
  N_1=\ceil{\tfrac13(b_1+2b_2)\,LR/k},\qquad N_2=\floor{\tfrac13(2b_1+b_2)\,LR/k}.
\]
If $L$ is large, the boxes $B(z,3M_1)$ around these points are contained in the interior of $D$ and do not meet $Q$. In particular they contain no pinned vertices, and $\cF_X$ and $\cF_Y$ depend only on edges outside these boxes; both events have positive probability, because $\cF$ is not empty. Moreover $N_*=\min(N_1,N_2-N_1)\ge cL$. As in the proof of \cref{lem:bulk}, \eqref{eq:irregular} shows that, given $\cF_X$ or $\cF_Y$, with probability at least $1-Ce^{-cL}$ all $\star$-connected sets of irregular points in the shell have diameter less than $N_*k/100$. Then let $\cU$ be the connected set of regular points in \cref{lem:components}, applied to the shell after a scaling by $k$. By \ref{reg:neigh} $\chi_z$ has the same value for all $z\in\cU$. A path of
$U$-open edges from $Q$ to $\partial D$ crosses the shell. As in the previous proof it contains a vertex in $B(z,k)$ for some $z\in\cU$, and it leaves $B(z,3k)$. So $\chi_z=1$ by \ref{R-double}. In the same way a path of $V$-open edges from $Q$ to $\partial D$ would imply $\chi_{z'}=-1$ for some $z'\in\cU$. So $\cD_2$ cannot occur, and \eqref{eq:D2bound} is proved; see \cref{fig:mixing}.

For $\sigma\in\{-1,1\}^Q$ let $f(\sigma)$ be the probability that $\omega_{E(Q)}\in\cF$ if $\omega$ is obtained from $\sigma$ as in \ref{E-ord}. Then $f(-\sigma)=f(\sigma)$, and $\phi_D^{\wired}(\cF)=\E f(X)$ and $\phi_D^{\free}(\cF)=\E f(Y)$. We fix the set $\{U\neq0\}$ and the $U$-open and $V$-open edges. Since $X=1$ on $\partial D$, the variables $U$ and $V$ are nonnegative there. So the clusters that meet $\partial D$ have positive signs, and the other ones have independent fair signs.

Suppose that $\cD_2$ does not occur. If no $V$-cluster that meets $Q$ reaches $\partial D$, we change the signs of all $V$-clusters that meet $Q$. This preserves the conditional law, and it replaces $(X,Y)=(U+V,U-V)$ by $(Y,X)$ on $Q$. Otherwise no $U$-cluster that meets $Q$ reaches $\partial D$. Then we change the signs of all $U$-clusters that meet $Q$, and $(X,Y)$ is replaced by $(-Y,-X)$ on $Q$. Which case occurs depends only on the fixed data. In both cases $f(X)-f(Y)$ changes its sign. So the expectation of $(f(X)-f(Y))\indic{\cD_2^c}$ is zero. Given $(X,Y)$, the ordinary edges are
independent of the $U$-open and $V$-open edges. Hence by \eqref{eq:D2bound}
\begin{align*}
  \abs{\phi_D^{\wired}(\cF)-\phi_D^{\free}(\cF)}&\le\E\bigl[(f(X)+f(Y))\indic{\cD_2}\bigr]=\PP(\cF_X\cap\cD_2)+\PP(\cF_Y\cap\cD_2)\\
  &\le Ce^{-cL}\bigl(\phi_D^{\wired}(\cF)+\phi_D^{\free}(\cF)\bigr).
\end{align*}
This proves \eqref{eq:mixing} for free and wired boundary conditions.

\step{Arbitrary partitions} By \cref{lem:densitymonotone} the density of the law of $\omega_{E(Q)}$ under $\phi_D^\xi$ with respect to the law under $\phi_D^{\free}$ is smallest if all edges in $E(Q)$ are closed, and largest if all of them are open. The event that they are all closed is decreasing, and the event that they are all open is increasing. So by \ref{F-mon} the density lies between the quotients $\phi_D^{\wired}(\cdot)/\phi_D^{\free}(\cdot)$ for these two events. By Step~1 both are equal to $1+O(e^{-cL})$. Hence $\phi_D^\xi(\cF)/\phi_D^{\free}(\cF)=1+O(e^{-cL})$ for every event $\cF$ as in the theorem, and \eqref{eq:mixing} follows for all pairs of partitions.

\step{Bounded $L$} Let $L$ be bounded. If $R$ is bounded as well, then $D$ has a bounded number of edges. By \ref{F-markov} every configuration of edges has then a probability that is bounded from below by a positive constant, and \eqref{eq:mixing} is true if $C$ is large. So we may assume that $(b_1-b_2)R$ is larger than a constant. Given the partition $\xi$, consider the Ising model on the graph that arises from $D$ if the classes of $\xi$ are identified, and the corresponding coupling of spins and edges. Given the spins on $\partial D$, the
law of $\sr{Q}$ is the same as in the original box $D$, which is a subgraph of $\Z^3$. So we can apply \cref{cor:K1} to this box, to $Q$ and to $\partial D$: the conditional probabilities of a configuration $\sr{Q}$ for two different configurations on $\partial D$ differ at most by a constant factor. For every partition $\xi$ the law of $\sr{Q}$ is a mixture of these conditional laws, where only those configurations on $\partial D$ occur that are constant on the classes of $\xi$. Hence the laws of $\sr{Q}$ for
different partitions are comparable, and therefore also the laws of $\omega_{E(Q)}$.
\end{proof}

\subsection{Exponential decay, the infinite cluster and thin margins}
\label{sec:expdecayproof}

\begin{proof}[Proof of \cref{prop:expdecay}]
We may assume that $L$ is large. In \ref{ed:T} and \ref{ed:pins} bounded values of $L$ are covered by \eqref{eq:Tdecay} and \cref{cor:K1}.

\step{Finite clusters} Let $s_j=2^jLR$. By \cref{prop:longpaths}, apart from an event with probability at most $\sum_jCe^{-c2^jL}\le Ce^{-cL}$, the following is true for all $j\ge0$: there is an open path $\Gamma_j$ in $B(4s_j)$ from $B(s_j)$ to $\partial B(4s_j)$, and any two open paths in $B(4s_j)$ with diameter at least $\frac12s_j$ belong to the same cluster. Suppose that a cluster meets $B(R)$ and $\partial B(LR)$. It contains a path in $B(s_0)$ with diameter at least $\floor{LR}-R\ge\frac12s_0$. So it contains $\Gamma_0$. For every $j$ the part of $\Gamma_{j+1}$ in $B(4s_j)$ contains a path with diameter at least
$\floor{4s_j}-\floor{2s_j}\ge\frac12s_j$, and so $\Gamma_j$ and $\Gamma_{j+1}$ belong to the same cluster. Hence the cluster is infinite. This proves the first statement in \ref{ed:cluster}. The second one follows from \cref{lem:wiredexploration}.

\step{The influence of a distant set} Let $P\subset B(z,A_0R)$ be nonempty, $\mathbb S=B(z,\ceil{(A_0+1)R})$ and $S=\partial\mathbb S$, and let $Q$ be a finite set with distance at least $LR$ from $P$, where $L\ge L_0(A_0)$. We claim that for every increasing event $\cE$ that depends only on the spins in $\mathbb S$
\begin{equation}\label{eq:distantinfluence}
  0\le\pip(\cE\mid Q^+)-\pip(\cE)\le C_{A_0}e^{-cL}.
\end{equation}
Let $\Lambda_1=B(z,\frac L2R)$ and $\Lambda_2=B(z,\frac L4R)$, and let $\nu$ be the Ising model on $\Lambda_1$ with plus boundary conditions. By \ref{I-FKG} $\pip(\cE)\le\pip(\cE\mid Q^+)\le\nu(\cE)$. So it is enough to compare the laws of $\sr{\mathbb S}$ under $\pip$ and $\nu$. By \cref{thm:mixing} we can couple $\omega$ with law $\phi$ and $\omega^1$ with law $\phi_{\Lambda_1}^{\wired}$ such that they agree in $\Lambda_2$ with probability at least $1-Ce^{-cL}$. We give the vertices of the infinite cluster of $\omega$, and those of the clusters of $\omega^1$ that meet $\partial\Lambda_1$, the sign $+1$. The other clusters get independent fair
signs, where we take the same sign for clusters that are contained in the interior of $\Lambda_2$ and occur in both configurations. By \ref{ed:cluster}, apart from an event with probability at most $C_{A_0}e^{-cL}$, every cluster that meets $\mathbb S$ and $\partial\Lambda_2$ is infinite in the case of $\omega$, and meets $\partial\Lambda_1$ in the case of $\omega^1$. So the two spin configurations on $\mathbb S$ agree with probability at least $1-C_{A_0}e^{-cL}$.

\step{Conclusion} By \ref{I-FKG} and \cref{cor:K1} the function $f(\sr{S})=\pip(P^+\mid\sr{S})/\pip(P^+)$ is nondecreasing and bounded by a constant. By \eqref{eq:distantinfluence}
\[
  0\le\frac{\pip(P^+\mid Q^+)}{\pip(P^+)}-1=\int_0^\infty\bigl(\pip(f>t\mid Q^+)-\pip(f>t)\bigr)dt\le C_{A_0}e^{-cL}.
\]
This is \eqref{eq:pinsdecay}. By \cref{lem:pins}\ref{pins:field} the interaction does not increase if nonnegative fields are added.

For \ref{ed:T} let $S_0=\partial B(0,R)$ and $S_x=\partial B(x,R)$, and let $f$ and $g$ be the conditional means of $\sigma_0$ given $\sr{S_0}$ and of $\sigma_x$ given $\sr{S_x}$. They are nondecreasing functions with modulus at most $CM$, and $T(x)=\Cov(f,g)$. For nonempty increasing events $\cE_1$ and $\cE_2$ that depend on $\sr{S_0}$ and $\sr{S_x}$, respectively, the covariance of their indicator functions is at most $\pip(\cE_1\mid\cE_2)-\pip(\cE_1)\le\pip(\cE_1\mid S_x^+)-\pip(\cE_1)$; if one of them is empty, it is zero. We use \eqref{eq:distantinfluence} with $z=0$, $P=\{0\}$, $A_0=1$ and $Q=S_x$; note that $S_0\subset\mathbb S=B(0,2R)$. Integration over the levels of $f$ and $g$ gives $T(x)\le
CM^2e^{-c\abs x/R}$.
\end{proof}

\paragraph{Avoiding the infinite cluster}
For the proof of \cref{prop:avoid} we use that the layers of the model form a Markov chain whose spectral gap is at least $c/R$, uniformly in the size of the layers. Let $\mathbb V\subset\Z^2$ be a finite square, and consider the Ising model on $\mathbb V\times\Z$, where all spins outside are fixed to $+1$. As in the proof of \cref{lem:cylinder}, the configurations $\sigma_t$ in the layers $\mathbb V\times\{t\}$, $t\in\Z$, form a stationary reversible Markov chain. Its stationary law is $w^2$, where $w$ is the normalised eigenvector of the transfer matrix. Let $\mathsf T$ be the transition operator on $L^2(w^2)$ and $\Pi$ the projection
onto the constants.

\begin{lemma}\label{lem:gap}
There is $c>0$, which does not depend on $\mathbb V$, such that $\norm{\mathsf T^m-\Pi}\le e^{-cm/R}$ for all $m\ge1$.
\end{lemma}

\begin{proof}
Let $f$ be a real function on $\{-1,1\}^{\mathbb V}$. Let $a_y$ be half of the maximal change of $f$ if the spin at $y$ is changed, and let $\mathsf B(\xi)=\sum_ya_y\xi_y$. The functions $\mathsf B+f$ and $\mathsf B-f$ are nondecreasing. So by \ref{I-FKG} the covariances of $(\mathsf B\pm f)(\sigma_0)$ and $(\mathsf B\pm f)(\sigma_m)$ are nonnegative for all four choices of the signs. Adding these inequalities for equal and for opposite signs we get $\abs{\Cov(f(\sigma_0),f(\sigma_m))}\le\Cov(\mathsf B(\sigma_0),\mathsf B(\sigma_m))$. By \ref{I-GHS} the covariances of the spins are at most $T(x-y)$. So by
\cref{prop:expdecay}\ref{ed:T} the right side is at most $C_fe^{-cm/R}$ for $m\ge R$. If $f$ has mean zero and $m$ is even, the left side is the $m$-th moment of the spectral measure of $f$ with respect to the self-adjoint operator $\mathsf T$. Letting $m\to\infty$ we see that this measure is supported in $\{\abs\lambda\le e^{-c/R}\}$.
\end{proof}

\begin{lemma}\label{lem:bands}
For all $K_2\ge1$ and $m_0>0$ there is $c>0$ with the following property. Let $f_1,\dots,f_q$ be random variables such that $f_j$ is a function of the spins in the layers $t\in[s_j,s_j']$ and of random variables that are independent of everything else and are used only for $f_j$. Suppose that $s_{j+1}-s_j'\ge2R$, $\abs{f_j}\le K_2$ and $\E f_j\ge m_0$. Then $\PP(f_1+\dots+f_q\le0)\le e^{-cq}$.
\end{lemma}

\begin{proof}
For $t\in(0,1]$ let $\mathsf T_j$ be the operator on $L^2(w^2)$ with $\mathsf T_jg(\xi)=\E[e^{-tf_j}g(\sigma_{s_j'})\mid\sigma_{s_j}=\xi]$. It differs from $\mathsf T^{s_j'-s_j}$ in norm at most by $e^{K_2t}-1\le C_{K_2}t$. Let $\mathsf S_j=\mathsf T^R\mathsf T_j\mathsf T^R$. Since $\mathsf T1=1$,
\[
  \E\,e^{-t(f_1+\dots+f_q)}=\bigl(1,\ \mathsf S_1\,\mathsf T^{g_1}\,\mathsf S_2\,\mathsf T^{g_2}\cdots\mathsf S_q1\bigr),\qquad g_j=s_{j+1}-s_j'-2R\ge0 .
\]
We decompose $L^2(w^2)$ into the constants and their orthogonal complement. By \cref{lem:gap} the norms of the four blocks of $\mathsf S_j$ are at most the entries of the matrix
\[
  \begin{pmatrix}1-tm_0+Ct^2&Ct\\Ct&e^{-2c}+Ct\end{pmatrix},\qquad C=C_{K_2}.
\]
If $t$ is small enough, depending on $K_2$ and $m_0$, its largest eigenvalue is at most $1-\frac12tm_0$. So $\norm{\mathsf S_j}\le1-\frac12tm_0$, and $\PP(\sum f_j\le0)\le\E e^{-t\sum f_j}\le(1-\frac12tm_0)^q$.
\end{proof}

\begin{proof}[Proof of \cref{prop:avoid}]
Let the projection of $S$ to the third axis contain $l+1$ successive integers. For each of these integers $j$ we choose $x_j\in S$ with third coordinate $j$.

\step{Long arms} For a vertex $x$ let $\cA_x$ be the event that $x$ is joined to $\partial B(x,\floor{c_*R/10})$. We claim
\begin{equation}\label{eq:twoarms}
  \PP(\cA_x\cap\cA_y)\le CM\sqrt{a_s},\qquad s=\min(\abs{x-y},R),
\end{equation}
for the random-cluster model on any box that contains the boxes of radius $2R$ around $x$ and $y$, with any boundary condition. By \ref{F-mon} and \cref{prop:onearm} $\PP(\cA_x)\le CM$. This proves the claim for bounded $s$. If $s\ge cR$ with a small constant $c\le c_*/20$, let $u=\floor{cR/4}$. The boxes $B(x,u)$ and $B(y,u)$ are disjoint, and $\cA_x\cap\cA_y$ implies that $x$ is joined to $\partial B(x,u)$ and $y$ to $\partial B(y,u)$. By \ref{F-markov}, \ref{F-mon} and \cref{prop:onearm} the conditional probability of each of these two events, given all edges outside the corresponding box, is at most $CM$. So the probability is at most $CM^2$. Let $C\le s\le cR$. Then $x$ is joined to $\partial B(x,\floor{s/4})$, $y$ is joined to $\partial B(y,\floor{s/4})$, and $\partial B(x,2s)$ is joined to $\partial B(x,\floor{c_*R/10})$. These events depend on disjoint
sets of edges; for the third one consider the part of a path after its last visit to $B(x,2s)$. By \ref{F-markov} and \cref{prop:onearm}, given the edges outside $B(x,2s)$, the first two events have conditional probability at most $(C\sqrt{a_s})^2$. By \ref{F-mon}, \eqref{eq:signratio} and \eqref{eq:separated}, if $c$ is small enough, the probability of the third event is at most $C\sqrt{a_R/a_s}$. The product is at most $CM\sqrt{a_s}$.

\step{Blocks of layers} Consider the model on $\mathbb V\times\Z$ with plus spins outside, together with the edges of the Edwards--Sokal coupling, where $\mathbb V$ is large. For a set $I$ of $R$ successive integers let
\[
  \mathsf v_I=\frac1{RM}\sum_{j\in I}\sigma_{x_j}\ind{\cA_{x_j}} .
\]
A cluster that does not touch the outside has a fair sign, and a vertex that is joined to the outside satisfies $\cA_x$. So the expectation of $\sigma_x\ind{\cA_x}$ is the probability that $x$ is joined to the outside, which is the magnetisation at $x$ and at least $M$. Hence $\E\mathsf v_I\ge1$. By \ref{F-markov} the bound \eqref{eq:twoarms} is also true for this model. Since $\abs{x_i-x_j}\ge\abs{i-j}$, \eqref{eq:twoarms} and \eqref{eq:apowers} give
\[
  \E\,\mathsf v_I^2\le\frac1{R^2M^2}\Bigl(CRM+CRM\sum_{j=1}^R\sqrt{a_j}\Bigr)\le\frac C{RM}+\frac{C\sqrt{a_R}}{RM}\sum_{j=1}^R\Bigl(\frac Rj\Bigr)^{b_+/2}\le C,
\]
because $b_+<2$ and $RM\ge cR\sqrt{a_R}\ge c$. So we can fix $K_2$ such that the variable $f_I=\max(-K_2,\min(K_2,\mathsf v_I))$ has mean at least $\frac12$.

\step{Changing the signs} Let $l$ be larger than a multiple of $R$. We choose $q\ge cl/R$ sets $I$ whose mutual distances are at least $5R$. Given the spins, the open edges are determined by independent random variables. So \cref{lem:bands} can be applied to the variables $f_I$, and $\PP(\sum_If_I\le0)\le e^{-cl/R}$. Let $\cN$ be the event that $S$ is not joined to the outside. If $\cN$ occurs, we may change the signs of all clusters that meet $S$. This preserves the law, and it changes the sign of all variables $f_I$. Therefore $\PP(\cN)\le2\,\PP(\sum_If_I\le0)\le2e^{-cl/R}$. We let
$\mathbb V\uparrow\Z^2$. As in the proof of \cref{lem:fkinfinite} the probability of $\cN$ converges to $\phi(S\nconn\infty)$. So
\begin{equation}\label{eq:avoid2}
  \phi(S\nconn\infty)\le2e^{-cl/R}\qquad\text{for }l\ge CR .
\end{equation}

\step{All values of $l$} Let $l\ge1$, and let $S_1,\dots,S_m$ be the translates of $S$ by $(l+1)e_3,2(l+1)e_3,\dots,m(l+1)e_3$. The projection of their union contains $m(l+1)$ successive integers. By \ref{F-FKG} and \eqref{eq:avoid2}
\[
  \phi(S\nconn\infty)^m\le\phi(S_1\cup\dots\cup S_m\nconn\infty)\le2e^{-c(ml-1)/R}
\]
for large $m$. We take the $m$-th root and let $m\to\infty$.
\end{proof}

\begin{proof}[Proof of \cref{prop:thinmargin}]
The idea is to pin a surface $S$ in the middle of the margin. Given that the spins on $S$ are plus, the law in $Q$ does not depend on $\xi$. By Bayes' formula it is enough to estimate how much the probability of $S^+$ depends on the states of the edges in $Q$. For this purpose we pin $S$ piece by piece.

Let $c_0$ be a small numerical constant. Let $S$ be the inner boundary of the box of all points with distance at most $\floor{m/2}$ from $Q$. For a partition $\xi$ of $\partial D$ let $D_\xi$ be the graph in which the classes of $\xi$ are identified. We consider Ising models without field on three graphs: on $D_\xi$, on the graph $D_\xi^-$ that arises if the edges in $E(Q)$ are deleted, and on the graph $D_\xi^+$ that arises if $Q$ is identified to one vertex. By \ref{I-GKS} the probability of $S^+$ is smallest on $D_\xi^-$ and largest on $D_\xi^+$. We show
\begin{equation}\label{eq:Spieces}
  \log\frac{\pi_{D_\xi^+}(S^+)}{\pi_{D_\xi^-}(S^+)}\le C\,\mathsf J\,e^{-cs},\qquad\mathsf J=\sum_{i<j}\Bigl(1+\frac{l_i}m\Bigr)\Bigl(1+\frac{l_j}m\Bigr).
\end{equation}

\step{Boxes with proportional margins} Let $V\subset\mathbb W$ be concentric boxes with radii $v$ and $2v$, where $v$ is between $c_0m$ and $m/16$. Let $\pi^0_{\mathbb W}$ be the free Ising model on $\mathbb W$, let $\pi^1_{\mathbb W}$ be the model in which $\partial\mathbb W$ is identified to one vertex, and let $\pi^+_{\mathbb W}$ be the model in which $\partial\mathbb W$ is pinned plus. We claim that for all nonempty sets $U\subseteq V$
\begin{equation}\label{eq:Uwired}
  1\le\frac{\pi^1_{\mathbb W}(U^+)}{\pi^0_{\mathbb W}(U^+)}\le\exp(Ce^{-cs}).
\end{equation}
Let $U^\circ$ be the event that all spins in $U$ are equal. In a model without field $\pi(U^+)=\frac12\pi(U^\circ)$. Conditioning on $U^\circ$ is the same as identifying $U$. So by \ref{I-GKS} the conditional probability of $V^\circ$ given $U^\circ$ is at least as large for $\pi^1_{\mathbb W}$ as for $\pi^0_{\mathbb W}$. Hence the quotient in \eqref{eq:Uwired} is at most $\pi_{\mathbb W}^1(V^\circ)/\pi^0_{\mathbb W}(V^\circ)$. In the Edwards--Sokal coupling the probability that all edges in $E(V)$ are open is $\pi(V^\circ)(1-e^{-2\beta})^{\abs{E(V)}}$. So the last quotient is equal to
the corresponding quotient for the event that all edges in $E(V)$ are open, and \eqref{eq:mixing} with $b_1=2c_0$, $b_2=c_0$ and $L=v/(c_0R)\ge s$ gives \eqref{eq:Uwired}.

Now let $P,U\subseteq V$, where $P$ is connected and $\diam P\ge c_0m$. By \eqref{eq:signratio} and \cref{prop:avoid}
\[
  \frac{\pi^+_{\mathbb W}(P^-)}{\pi^+_{\mathbb W}(P^+)}=\phi_{\mathbb W}^{P\cup\partial\mathbb W}(P\nconn\partial\mathbb W)\le\phi(P\nconn\infty)\le Ce^{-cs},
\]
because $\phi_{\mathbb W}^{P\cup\partial\mathbb W}$ dominates the restriction of $\phi$ to $\mathbb W$. By symmetry $2\pi^1_{\mathbb W}(U^+\cap P^+)\ge\pi^+_{\mathbb W}(U^+\cap P^+)$ and $2\pi^1_{\mathbb W}(P^+)=\pi^+_{\mathbb W}(P^+)+\pi^+_{\mathbb W}(P^-)$. So $\pi^+_{\mathbb W}(U^+\mid P^+)\le(1+Ce^{-cs})\,\pi^1_{\mathbb W}(U^+\mid P^+)$. Applying \eqref{eq:Uwired} to $U\cup P$ and to $P$ we obtain
\begin{equation}\label{eq:UgivenP}
  \frac{\pi^+_{\mathbb W}(U^+\mid P^+)}{\pi^0_{\mathbb W}(U^+\mid P^+)}\le\exp(Ce^{-cs}).
\end{equation}

\step{Pinning the surface} We divide $S$ into at most $C\mathsf J$ connected pieces with diameters between $c_0m$ and $4c_0m$, where the pieces may overlap, and order them such that every piece $U$ except for the first one touches an earlier piece $P$. If $c_0$ is small, there is a box $\mathbb W$ as in Step~1, whose inner box contains $U\cup P$, and which does not meet $Q$ and $\partial D$. Let $T$ be the union of the pieces before $U$. By \ref{I-FKG} the conditional probability of $U^+$ given $T^+$ on the graph $D_\xi^+$ is at most $\pi_{\mathbb W}^+(U^+\mid(T\cap\mathbb W)^+)$. By \ref{I-GKS} on $D_\xi^-$
it is at least $\pi^0_{\mathbb W}(U^+\mid(T\cap\mathbb W)^+)$. By \ref{I-GHS} the quotient
\[
  \frac{\pi_{\mathbb W}^+(U^+\mid(T\cap\mathbb W)^+)}{\pi^0_{\mathbb W}(U^+\mid(T\cap\mathbb W)^+)}
\]
does not decrease if all pins except for those on $P$ are removed, both in the numerator and in the denominator. Indeed the logarithm of this quotient is an integral of the differences of the magnetisations in $U$ under the two boundary conditions, and these differences do not increase if common nonnegative fields are added. So by \eqref{eq:UgivenP} the quotient is at most $\exp(Ce^{-cs})$. For the first piece we use \eqref{eq:Uwired} instead; here the models are symmetric. Multiplying all quotients we get \eqref{eq:Spieces}.

\step{Conclusion} Let $\omega$ have the law $\phi_D^\xi$, and let $\sigma$ be the spins on $D_\xi$ in the Edwards--Sokal coupling. Given $\omega$, the probability of $S^+$ is $2^{-k_S(\omega)}$, where $k_S(\omega)$ is the number of clusters that meet $S$, with the identifications of $\xi$. This is a nondecreasing function of $\omega$. So by \ref{F-mon} and \ref{F-markov} the conditional probability of $S^+$ given $\omega_{E(Q)}$ is smallest if all edges in $E(Q)$ are closed, and largest if they are all open. In these two cases it is equal to $\pi_{D_\xi^-}(S^+)$ and $\pi_{D_\xi^+}(S^+)$. Hence by
\eqref{eq:Spieces} the quotient of $\PP(S^+\mid\omega_{E(Q)}\in\cF)$ and $\PP(S^+)$ lies between $\exp(-C\mathsf Je^{-cs})$ and $\exp(C\mathsf Je^{-cs})$. By Bayes' formula the same is true for $\PP(\omega_{E(Q)}\in\cF\mid S^+)/\phi_D^\xi(\cF)$. But given $S^+$ the law of $\omega_{E(Q)}$ does not depend on $\xi$. This proves \eqref{eq:thinmargin}.

\step{Wired half-spaces} Now let $\cW$ be as in the second part of the proposition. We use the same argument with $(S\setminus\cW)\cup\{\mathsf w\}$ in place of $S$. In each of the three models the spin of $\mathsf w$ is plus with probability $\frac12$. So we pin $\mathsf w$ first. Since the half-spaces meet $Q$, the pieces of $S\setminus\cW$ can be ordered such that every piece $U$ touches an earlier piece or $\cW$. In the second case we take for $P$ a connected subset of $\cW$ near $U$ with diameter at least $c_0m$. In the box $\mathbb W$ all vertices of $\cW$ are pinned plus, both in the
numerator and in the denominator. These are common pins, and they can be removed as before, except for those on $P$. So every piece gives a factor at most $\exp(Ce^{-cs})$, and the conclusion is the same.
\end{proof}

%% file: sections/11-proofs.tex
\section{Proofs of the main results}
\label{sec:proofs}

In this section we deduce the theorems of \cref{sec:model} from the results of \crefrange{sec:twopoint}{sec:mixing}, and then the corollaries from the theorems. In both parts we use the tools of \cref{sec:tools}. For the corollaries we also need the bound \eqref{eq:alimit}, the reflection positivity \eqref{eq:RP}, \cref{lem:countcrossings,lem:cuts}, and the mean-field bound for the magnetisation \cite{ABF,DCT}. As before we may assume that $R(\beta)$ is larger than any constant that we need, because $R(\beta)\to\infty$ as $\beta\downarrow\beta_c$. The number $\beta_0$ is the smallest one of the finitely many numbers that occur in these results and in the proofs below.

\subsection{The theorems and the correlation length}
\label{sec:proofbelow}

\begin{proof}[Proof of \cref{thm:below}]
\ref{be:two} The comparison of $G(x)$ with $a_{\abs x}$, the relation $a_R\asymp M^2$ and the limit of $R(\beta)$ are parts of \cref{prop:twopoint}. The estimate \eqref{eq:powers} is \cref{prop:strict}.

\ref{be:arm} The probability in question is the number $m_s^+$ of \cref{prop:onearm}, which also gives the upper bound for $s\le R$. Let $s\ge1$ be an integer, let $x=(2s+1)e_1$ and $n\ge3s+1$. If an open path in $B(n)$ joins $0$ to $x$, then there is an open path in $B(s)$ from $0$ to $\partial B(s)$, and an open path in $B(x,s)$ from $x$ to $\partial B(x,s)$. The boxes $B(s)$ and $B(x,s)$ are disjoint. By \ref{F-markov} and \ref{F-mon} the conditional probability of the first event, given all edges that do not have both endpoints in $B(s)$, is at most $m_s^+$. The second event depends only on these given edges, and by the same argument its probability is at most $m_s^+$. So $G_{B(n)}(0,x)\le(m_s^+)^2$ by \eqref{eq:ES}. As $n\to\infty$ the left side tends to $G(x)$ by \ref{O-raoufi}. By \eqref{eq:Ga} and \eqref{eq:apower} $G(x)\ge ca_{2s+1}\ge c'a_s$. Hence $m_s^+\ge c\sqrt{a_s}$.

For $s\ge R$ we have $M\le m_s^+\le m_R^+\le CM$, because $m_s^+$ is nonincreasing in $s$ with the limit $M$, and by \cref{prop:onearm}.

\ref{be:sets} If $L\le c_*R$, this is \cref{prop:separated}\ref{sep:prop}. Let $c_*R<L\le R/\kappa$. Then $\diam P\le\kappa^{-2}R$ and $\dist(P,Q)\ge\kappa c_*R$. So we can use \cref{cor:K1} with $A=\kappa^{-2}$, $\rho=\kappa c_*$ and the events $\{\sr{P}=\eta\}$ and $\{\sr{Q}=\zeta\}$.

\ref{be:free} The graph $V$ is homogeneous in $B(v,C_*u)$ in the sense of \cref{def:homogeneous}, and it has a vertex outside $B(v,C_*u-1)$. So \eqref{eq:freebox} is a special case of \eqref{eq:localG}.
\end{proof}

\begin{proof}[Proof of \cref{thm:mainmixing,thm:longpaths,thm:thin}]
\Cref{thm:mainmixing} consists of \cref{thm:mixing} and of the first part of \cref{prop:thinmargin} with $s=L$. \Cref{thm:longpaths}\ref{ml:cross} and \ref{ml:unique} are \cref{prop:longpaths}, and the parts \ref{ml:T} and \ref{ml:finite} are contained in \cref{prop:expdecay}\ref{ed:T} and \ref{ed:cluster}. \Cref{thm:thin} is the special case of \cref{prop:thin} in which $D=V$ and all couplings are equal to $\beta$.
\end{proof}

\paragraph{The critical model}
After \cref{thm:below} we claimed that the corresponding statements are true for the critical model on all scales. More precisely, let $\beta=\beta_c$, define $G$ and $a_s$ as before, and put $R=\infty$. Then \ref{be:two}, \ref{be:arm}, \ref{be:sets} and \ref{be:free} remain true with the same constants, except for the relation $a_R\asymp M^2$, the statement about the limit of $R(\beta)$, and the statement for $s\ge R$ in \ref{be:arm}. To see this note that for a fixed $x$ the function $\beta\mapsto G(x)$ is the limit of a nonincreasing sequence of continuous and nondecreasing functions, namely the correlations $\av{\sigma_0\sigma_x\mid\partial B(n)^+}_{B(n)}$. So it is continuous from the right, and $G(x)$ and $a_s$ at $\beta_c$ are the limits of the corresponding numbers as $\beta\downarrow\beta_c$. Since $R(\beta)\to\infty$, every fixed scale is admissible if $\beta$ is close enough to $\beta_c$. In \ref{be:arm} and \ref{be:free} the finite-volume quantities are continuous in $\beta$. In \ref{be:sets} the couplings lie in $[0,\beta_c]\subset[0,\beta]$ for every $\beta>\beta_c$, so nothing has to be shown.

\paragraph{The correlation length}
We begin with a spectral representation, which is used for the lattice and for slabs.

\begin{lemma}\label{lem:spectral}
Let $\beta>\beta_c$. There is a finite measure $\nu$ on $[0,1]$ with $T(ke_1)=\int\lambda^k\,\nu(d\lambda)$ for all $k\ge0$. For all $\beta>0$ and $n\ge1$ the same is true, with another measure, for $\av{\sigma_0\sigma_{ke_1}}_{S_n}$ in place of $T(ke_1)$.
\end{lemma}

\begin{proof}
We apply \eqref{eq:RP} for the reflections $x_1\mapsto-x_1$ and $x_1\mapsto1-x_1$ to functions $f$ that are supported on finitely many points $je_1$, with $j\ge0$ in the first case and $j\ge1$ in the second one. This gives
\[
  \sum_{j,k\ge0}\zeta_j\bar\zeta_k\,T((j+k)e_1)\ge0\qquad\text{and}\qquad\sum_{j,k\ge0}\zeta_j\bar\zeta_k\,T((j+k+1)e_1)\ge0
\]
for all finite complex sequences $(\zeta_j)$. So the first statement follows from \cref{lem:hankel}. For the slab we use the boxes $[-N,N]^2\times[-n,n]$ and $[1-N,N]\times[-N,N]\times[-n,n]$ with free boundary conditions. Each of them is invariant under one of the two reflections, and the proof of \eqref{eq:RP} applies to these boxes as well, with $\sigma_x$ in place of $\sigma_x-M$. Then we let $N\to\infty$. The limit is invariant under translations by $e_1$, and we get the same two inequalities for $\av{\sigma_0\sigma_{ke_1}}_{S_n}$ in place of $T(ke_1)$.
\end{proof}

Let $u_k$ be one of the two sequences in \cref{lem:spectral}, and suppose that $u_k>0$ for some $k\ge1$. Let $\lambda_*>0$ be the largest number in the support of the measure. Then $u_k^{1/k}\to\lambda_*$, and $u_{k'}\le\lambda_*^{k'-k}u_k$ for $k\le k'$. So the limit in the definition of the correlation length exists, and it satisfies
\begin{equation}\label{eq:expratio}
  -\lim_{j\to\infty}\frac1j\log u_j=-\log\lambda_*\le\frac1{k'-k}\log\frac{u_k}{u_{k'}}\qquad(0\le k<k',\ u_{k'}>0).
\end{equation}

\begin{proof}[Proof of \cref{cor:length}\ref{le:length}--\ref{le:power}]
\step{A lower bound for $T$} There is $\kappa\in(0,1)$ such that
\begin{equation}\label{eq:Tlower}
  T(x)\ge c\,a_{\abs x}\qquad(1\le\abs x\le\kappa R).
\end{equation}
Indeed $G(x)\ge c_2a_{\abs x}$ with a constant $c_2>0$ by \cref{thm:below}\ref{be:two}. Let $1\le s\le\kappa R$. By \eqref{eq:alimit} and \eqref{eq:powers} $8M^2\le a_R\le C(s/R)^{1+\eps}a_s\le C\kappa^{1+\eps}a_s$. If $\kappa$ is small enough, it follows that $M^2\le\frac12c_2a_s$.

\step{The correlation length} By \eqref{eq:Tlower} we have $T(e_1)>0$. So the limit exists, and $\ell(\beta)^{-1}\ge c/R$ by \cref{thm:longpaths}\ref{ml:T}. For the other direction let $k=\floor{\kappa R/2}$. By \eqref{eq:Tlower} and \eqref{eq:powers}
\[
  \frac{T(ke_1)}{T(2ke_1)}\le C\,\frac{G(ke_1)}{a_{2k}}\le C\,\frac{a_k}{a_{2k}}\le C .
\]
So \eqref{eq:expratio} with $k'=2k$ gives $\ell(\beta)^{-1}\le C/k\le C/R$.

\step{The susceptibility} By \cref{thm:longpaths}\ref{ml:T}, $T\le G$ and $a_R\asymp M^2$ the sum is at most
\[
  R^3a_R+CM^2\sum_{\abs x>R}e^{-c\abs x/R}\le CM^2R^3 .
\]
By \eqref{eq:Tlower} and $a_s\ge8M^2$ the sum over $1\le\abs x\le\kappa R$ is at least $cM^2R^3$.

\step{Powers of $\beta-\beta_c$} We have $1\le a_1\le27$. So \eqref{eq:powers} with $s=1$ and $t=R$ and $a_R\asymp M^2$ give
\begin{equation}\label{eq:MR}
  c\,R^{-3/2+\eps}\le M^2\le C\,R^{-1-\eps} .
\end{equation}
By the mean-field bound \cite{ABF,DCT} $M(\beta)^2\ge1-\beta_c^2/\beta^2\ge c(\beta-\beta_c)$. This implies the upper bound for $R$. In the next two steps we prove the first inequality in \ref{le:power}, that is, $(\beta-\beta_c)M^2R^3\ge c$. The lower bound for $R$ and the bound for $M$ follow from it. Indeed $M^2R^3\le CR^{2-\eps}$ by \eqref{eq:MR}, so $R\ge c(\beta-\beta_c)^{-1/(2-\eps)}$, and then \eqref{eq:MR} gives $M^2\le CR^{-1-\eps}\le C(\beta-\beta_c)^{(1+\eps)/(2-\eps)}$. By \ref{le:chi} and the upper bound for $R$ the inequality $M^2R^3\le CR^{2-\eps}$ also gives the upper bound for the susceptibility that is stated after the corollary.

\step{The magnetisation in a box} From now on $\beta$ is fixed, and $R$, $M$, $G$ and $a_s$ refer to $\beta$. For $\beta_c\le\theta\le\beta$ and integers $s\ge1$ let $m_s(\theta)$ and $a_s(\theta)$ be the numbers $m_s^+$ and $a_s$ at the inverse temperature $\theta$. We have seen after the proof of the theorems that \cref{thm:below}\ref{be:arm} and \eqref{eq:powers} are true at $\beta_c$ on all scales, and that the two-point function is nondecreasing in the inverse temperature. So for every integer $K\ge1$
\[
  m_{KR}(\beta_c)^2\le C\,a_{KR}(\beta_c)\le CK^{-1-\eps}a_R(\beta_c)\le CK^{-1-\eps}a_R(\beta)\le C_2K^{-1-\eps}M^2 ,
\]
where the last inequality holds by the definition of $R$, and $C_2$ depends neither on $K$ nor on $\beta$. We choose an integer $K\ge2$ with $C_2K^{-1-\eps}\le\frac14$ and put $s=KR$. So $m_s(\beta_c)\le\frac12M$. On the other hand $m_s(\beta)\ge M$, because $m_s^+$ is nonincreasing in $s$ and converges to $M$. Hence
\[
  \tfrac12M\le m_s(\beta)-m_s(\beta_c)=\int_{\beta_c}^{\beta}m_s'(\theta)\,d\theta .
\]
Therefore it is sufficient to show that $m_s'(\theta)\le CM^3R^3$ for $\beta_c\le\theta\le\beta$, because then $\frac12M\le C(\beta-\beta_c)M^3R^3$. The number $K$ does not depend on $\beta$, so in the next step constants may depend on $K$.

\step{The derivative} Let $\av\cdot_\theta$ and $\Cov_\theta$ be the mean and the covariance in the Ising model on $B(s)$ at the inverse temperature $\theta$ with $\partial B(s)$ pinned plus. Then $m_s(\theta)=\av{\sigma_0}_\theta$, and $m_s'(\theta)$ is the sum of $\Cov_\theta(\sigma_0,\sigma_v\sigma_w)$ over all edges $\{v,w\}$ of $B(s)$. We claim that
\[
  \Cov_\theta(\sigma_0,\sigma_v\sigma_w)\le\av{\sigma_v}_\theta\Cov_\theta(\sigma_0,\sigma_w)+\av{\sigma_w}_\theta\Cov_\theta(\sigma_0,\sigma_v)\qquad(v,w\in B(s)).
\]
If we replace the pins by a field $h\ge0$ on $B(s)$, then the left side minus the right side is the derivative of the covariance of $\sigma_0$ and $\sigma_v$ with respect to $h_w$, also if $v$ or $w$ is the origin. By \ref{I-GHS} it is at most zero. Now let $h=0$ outside $\partial B(s)$, and let $h$ tend to infinity on $\partial B(s)$. This proves the claim. Since $\Cov_\theta(\sigma_0,\sigma_w)=0$ for $w\in\partial B(s)$, summation over the edges gives
\[
  m_s'(\theta)\le\sum_{\abs w<s}\Cov_\theta(\sigma_0,\sigma_w)\sum_v\av{\sigma_v}_\theta ,
\]
where the second sum extends over the six neighbours $v$ of $w$.

Let $\abs w<s$. By \ref{I-GHS} the covariance of $\sigma_0$ and $\sigma_w$ does not decrease if the pins are removed, and then it is the correlation of the two spins in the box $B(s)$ with free boundary conditions at the inverse temperature $\theta\le\beta$. By \ref{I-GKS} this is at most $G(w)$. Now let $v$ be a neighbour of $w$, and let $j=s-\abs w$ and $d=s-\abs v$. If $d\ge1$, then $B(v,d)\subset B(s)$. By \ref{I-GKS} the mean of $\sigma_v$ does not decrease if $\partial B(v,d)$ is pinned plus as well and the inverse temperature is raised to $\beta$, and then it is equal to $m_d(\beta)$ by the Markov property. So \cref{thm:below}\ref{be:arm}, \eqref{eq:powers} and $a_R\asymp M^2$ give
\[
  \av{\sigma_v}_\theta\le CM\max\Bigl(1,\Bigl(\frac Rd\Bigr)^{3/4}\Bigr)\le CM\max\Bigl(1,\Bigl(\frac Rj\Bigr)^{3/4}\Bigr),
\]
because $d\ge1$ and $d\ge j-1$ imply $d\ge j/2$. If $d=0$, then $j=1$, and the last bound is also true, since $\av{\sigma_v}_\theta=1\le CMR^{3/4}$ by \eqref{eq:MR}. Hence
\[
  m_s'(\theta)\le CM\sum_{\abs w<s}G(w)\max\Bigl(1,\Bigl(\frac R{s-\abs w}\Bigr)^{3/4}\Bigr).
\]
We have $\sum_{\abs w\le R}G(w)=R^3a_R\le CM^2R^3$, and $G(w)\le CM^2$ for $\abs w\ge R$ by \cref{thm:longpaths}\ref{ml:T}. For $\abs w\le s/2$ we have $s-\abs w\ge s/2\ge R$, and the maximum is one. So these points contribute at most $CM\cdot M^2R^3$. For the other points $\abs w>s/2\ge R$ and hence $G(w)\le CM^2$, and for every $j$ there are at most $CR^2$ of them with $s-\abs w=j$. So they contribute at most
\[
  CM\cdot M^2R^2\sum_{j=1}^s\max\Bigl(1,\Bigl(\frac Rj\Bigr)^{3/4}\Bigr)\le CM^3R^3 ,
\]
because the sum over $j$ is at most $s+4R$. This proves the bound for $m_s'(\theta)$.
\end{proof}

Part \ref{le:mono} will be deduced from \cref{cor:slabs} in \cref{sec:goodpoints}.

\subsection{Slabs and surface tension}
\label{sec:goodpoints}

\paragraph{Good points}
Let $s\ge100$ be an integer. For $v\in\Z^3$ let $\cG_v(s)$ be the event that the following is true:
\begin{enumerate}[label=(G\arabic*),ref=(G\arabic*),leftmargin=3.2em]
\item\label{G-path} there is an open path in $B(v,s/2)$ from $B(v,s/8)$ to $\partial B(v,s/2)$;
\item\label{G-unique} any two open paths in $B(v,s)$ with diameter at least $s/4$ are joined by an open path in $B(v,3s/2)$.
\end{enumerate}
This event depends only on the edges in $E(B(v,3s/2))$. Let $q(\beta,s)$ be the largest value of $\phi_{B(3s/2)}^\xi(\cG_0(s)^{\mathsf c})$ for all partitions $\xi$. We fix the number $\eps_0=150^{-13^3}$. By \cref{thm:longpaths}, with $a=\frac18$, $b=\frac12$, $\alpha=\frac14$ and $\eta=\frac12$, there are an integer $L_0\ge100$ and $\beta_0>\beta_c$ such that
\begin{equation}\label{eq:qsmall}
  q(\beta,L_0R(\beta))\le\tfrac12\eps_0\qquad(\beta_c<\beta\le\beta_0).
\end{equation}

Let $s$ be given, let $h=\ceil{s/4}$, and let $v_i=hi$ for $i\in\Z^3$. We call $i$ \emph{good} if $\cG_{v_i}(s)$ occurs, and otherwise \emph{bad}. If $i$ is good, let $\Gamma_i$ be a path as in \ref{G-path}, chosen by a fixed rule.

\begin{lemma}\label{lem:good}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{go:join} If $i$ and $i'$ are neighbours and both are good, then $\Gamma_i$ and $\Gamma_{i'}$ are joined by an open path in $B(v_i,3s/2)$.
\item\label{go:prob} Suppose that $q(\beta,s)\le\eps_0$. Let $D$ be a box, and let $I$ be a finite set of indices with $B(v_i,3s/2)\subset D$ for all $i\in I$. Then for every partition $\xi$ of $\partial D$ the probability under $\phi_D^\xi$ that all elements of $I$ are bad is at most $150^{-\abs I}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{go:join} Both paths lie in $B(v_i,s)$, because $\frac s2+h\le s$, and their diameters are at least $\frac s2-\frac s8-2\ge\frac s4$. So the claim follows from \ref{G-unique}.

\ref{go:prob} If $\abs{i-i'}\ge13$, then $\abs{v_i-v_{i'}}\ge13h>3s$, and the boxes $B(v_i,3s/2)$ and $B(v_{i'},3s/2)$ are disjoint. There is a set $I'\subset I$ with at least $13^{-3}\abs I$ elements whose coordinates agree modulo $13$. We consider the elements of $I'$ one after the other. By \ref{F-markov} the conditional probability that such an element is bad, given all edges outside the corresponding box, is at most $\eps_0$. So the probability is at most $\eps_0^{\abs I/13^3}=150^{-\abs I}$.
\end{proof}

The number of $\star$-connected sets with $m$ elements that contain a given point is at most $(8e)^m\le22^m$ in $\Z^2$ and at most $(26e)^m\le74^m$ in $\Z^3$. To see this let $\Delta=8$ or $\Delta=26$ be the number of $\star$-neighbours of a point. We explore such a set from the given point by a fixed rule: in each step we ask whether a certain $\star$-neighbour of a point that has already been found belongs to the set, for every candidate only once. We number the questions in the order in which they are asked. There are at most $\Delta m$ of them, exactly $m-1$ have a positive answer, and the numbers of these $m-1$ questions determine the set. So there are at most $\binom{\Delta m}{m-1}\le(\Delta m)^{m-1}/(m-1)!\le(e\Delta)^m$ such sets.

\paragraph{Slabs}
Let $D_N$ be the box $[-N,N]^2\times[-n,n]$, intersected with $\Z^3$, and let $Q_N$ be the set of all points on the lateral sides of this box. By \ref{I-GKS} $M_n(\beta)$ is nondecreasing in $\beta$.

\begin{proof}[Proof of \cref{cor:slabs}]
\step{Thin slabs} First let $\beta_c<\beta\le\beta_0$ and $n\le\delta_0R(\beta)$, where $\delta_0$ is the constant in \cref{thm:thin} for $b=1$. We apply this theorem to $V=D_N$ with $w=n$ and the plane $\{x_3=0\}$. It gives
\[
  G_{D_N}[\{0\},Q_N]\le Ce^{-cN/n},\qquad\av{\sigma_x\sigma_y}_{D_N}\le Ce^{-c\abs{x-y}/n} .
\]
The first number is the magnetisation at the origin in the definition of $M_n(\beta)$. We let $N\to\infty$ and obtain $M_n(\beta)=0$ and $\ell_n(\beta)\le Cn$. For the lower bound suppose in addition that $n\ge2C_*$ and $n\le c_*C_*R(\beta)$ with the constants in \cref{thm:below}\ref{be:free}. Let $k=\floor{n/(2C_*)}$. For $N\ge n$ we have $B(n)\subset D_N$, and \eqref{eq:freebox} with $u=n/C_*$ gives
\begin{equation}\label{eq:slabratio}
  \frac{\av{\sigma_0\sigma_{ke_1}}_{D_N}}{\av{\sigma_0\sigma_{2ke_1}}_{D_N}}\le C\,\frac{a_k}{a_{2k}}\le C .
\end{equation}
We let $N\to\infty$ and use \eqref{eq:expratio}. So $\ell_n(\beta)^{-1}\le C/k\le C/n$. This proves \ref{sl:dis} for $\beta>\beta_c$ with a constant $C_1$. For $\beta=\beta_c$ we note that the three estimates for the box $D_N$ are true for all $\beta>\beta_c$ that are sufficiently close to $\beta_c$, and that their left sides are continuous in $\beta$. So the bounds are also true for $\beta=\beta_c$.

\step{Thick slabs} Let $\beta>0$, and suppose that there is an integer $s\ge100$ with $q(\beta,s)\le\eps_0$ and $3s/2\le n$. We claim that $M_n(\beta)>0$. Let $\phi'$ be the limit of the measures $\phi_{D_N}^{\free}$ as $N\to\infty$. It exists by \ref{F-mon}. Consider the indices $i\in\Z^2\times\{0\}$; then $B(v_i,3s/2)\subset S_n$. Let $K\ge1$ be an integer. If no path of good indices in $\{i\in\Z^2\times\{0\}:\abs i\le K\}$ leads from $0$ to a point with $\abs i=K$, then the origin is bad, or it is surrounded by a $\star$-connected set of bad indices, by \cref{lem:cuts}. In both cases there are $j\ge0$ and a $\star$-connected set of bad indices that contains $je_1$ and has at least $j+1$ elements; note that a set which surrounds the origin contains points $je_1$ and $-j'e_1$ with $j,j'\ge1$. By \cref{lem:good}\ref{go:prob}, which we apply to the boxes $D_N$ with large $N$, the probability of this event under $\phi'$ is at most
\[
  \sum_{j\ge0}\ \sum_{m\ge j+1}22^m\,150^{-m}<\tfrac12 .
\]
We let $K\to\infty$. So with probability at least $\frac12$ the origin belongs to an infinite connected set of good indices, and then $B(s)$ meets an infinite open cluster by \cref{lem:good}\ref{go:join}. Hence there is $v\in B(s)\cap S_n$ with $\phi'(v\conn\infty)>0$, and by \ref{F-FKG} $\phi'(0\conn\infty)\ge\phi'(0\conn v)\,\phi'(v\conn\infty)>0$. On the other hand, the magnetisation at the origin in $D_N$ with plus spins on $Q_N$ is the probability that $0$ is joined to $Q_N$ in the random-cluster model on $D_N$ in which $Q_N$ is wired. This model dominates the restriction of $\phi'$ to $D_N$. So $M_n(\beta)\ge\phi'(0\conn\infty)>0$.

\step{Part \ref{sl:ord}} Let $c_1=1/(2L_0)$ and $s=L_0R(\beta)$. If $R(\beta)\le c_1n$, then $3s/2\le n$, and $q(\beta,s)\le\eps_0$ by \eqref{eq:qsmall}. So $M_n(\beta)>0$ by Step~2.

\step{The critical point} Let $n_0\ge\max(2C_*,R(\beta_0)/c_1)$ and $n\ge n_0$. Then $M_n(\beta_0)>0$ by Step~3, and $M_n(\beta)=0$ if $\beta>\beta_c$ is sufficiently close to $\beta_c$, by Step~1 and because $R(\beta)\to\infty$. So $\beta_*=\beta_c(n)$ satisfies $\beta_c<\beta_*\le\beta_0$.

Suppose that $R(\beta_*)<c_1n$, and let $s=L_0R(\beta_*)$. Then $q(\beta_*,s)\le\frac12\eps_0$. For fixed $s$ the number $q(\beta,s)$ is the maximum of finitely many continuous functions of $\beta$. So there is $\beta<\beta_*$ with $q(\beta,s)\le\eps_0$, and Step~2 shows that $M_n(\beta)>0$. This contradicts the definition of $\beta_*$. Hence $R(\beta_*)\ge c_1n$.

For $\beta_*<\beta\le\beta_0$ we have $M_n(\beta)>0$, and so $R(\beta)<C_1n$ by \ref{sl:dis}. If $\beta_*=\beta_0$, then $M_n(\beta_*)>0$, and we get $R(\beta_*)<C_1n$ in the same way. Otherwise we choose a sequence $\beta_j\downarrow\beta_*$ on which the integer $R(\beta_j)$ is equal to a constant $t<C_1n$. By \ref{I-GKS} $G(x)$ and $M$ are limits of nonincreasing sequences of continuous and nondecreasing functions of $\beta$. So they are continuous from the right. Therefore the inequality $a_t\le1000M^2$ for the parameters $\beta_j$ remains true for $\beta_*$, and $R(\beta_*)\le t<C_1n$. So $c_1n\le R(\beta_*)\le C_1n$. From \cref{cor:length}\ref{le:power} we get $c(\beta_*-\beta_c)^{-1/(2-\eps)}\le C_1n$ and $c_1n\le C(\beta_*-\beta_c)^{-1/(1+\eps)}$. This gives the last statement in \ref{sl:crit}.
\end{proof}

\begin{proof}[Proof of \cref{cor:length}\ref{le:mono}]
Let $\beta_c<\beta\le\beta'\le\beta_0$ and $n=\max(n_0,\ceil{R(\beta)/c_1})$. Then $M_n(\beta)>0$ by \cref{cor:slabs}\ref{sl:ord}, and hence $M_n(\beta')>0$. By \cref{cor:slabs}\ref{sl:dis} $R(\beta')<C_1n\le CR(\beta)$.
\end{proof}

\paragraph{Surface tension}
\label{sec:tensionproof}Let $\cS_N$ be the event that no open path in $B(N)$ joins the lower half $\{x\in\partial B(N):x_3\le0\}$ of the boundary to the upper half $\{x\in\partial B(N):x_3\ge1\}$. This event concerns real open paths in the graph $B(N)$; connections through the wiring of $\partial B(N)$ do not count. We use \eqref{eq:signratio} for $D=B(N)$ and for the two halves of the boundary in place of $P$ and $Q$. Since the two events $Q^+$ and $Q^-$ have the same probability, it says that
\begin{equation}\label{eq:ZS}
  \frac{Z_N^\pm}{Z_N^+}=\phi_{B(N)}^{\wired}(\cS_N).
\end{equation}

\begin{proof}[Proof of \cref{cor:tension}]
\step{The boundary} The $8N$ edges between $(x,0)$ and $(x,1)$ with $x\in\Z^2$ and $\abs x=N$ join the two halves of the boundary, so they are closed on $\cS_N$. Their endpoints are wired. Hence under $\phi_{B(N)}^{\wired}$ these edges are independent, and each of them is closed with probability $1-p=e^{-2\beta}$. So $\phi_{B(N)}^{\wired}(\cS_N)\le e^{-16\beta N}$, and \eqref{eq:ZS} gives
\[
  \tau_N\ge\frac{16\beta N}{(2N+1)^2}\ge\frac cN\qquad(N\ge1).
\]

\step{Lower bound} Let $s=L_0R$, and let $h$, $v_i$ and the good indices be defined as above. Let $N\ge C_3s$ with a large constant $C_3$. The event $\cS_N$ is decreasing. So by \ref{F-markov} and \ref{F-mon} $\phi_{B(N)}^{\wired}(\cS_N)\le\phi_{B(4N)}^{\free}(\cS_N)$. Let $\mathbb K$ be the set of all $i\in\Z^3$ with $\abs{i_1},\abs{i_2}\le k$ and $\abs{i_3}\le k'$, where
\[
  k=\floor{(N-3s/2)/h},\qquad k'=\ceil{(N+s)/h}.
\]
Then $B(v_i,3s/2)\subset B(4N)$ for $i\in\mathbb K$. Suppose that there is a path of good indices in $\mathbb K$ from the lowest to the highest layer of $\mathbb K$. By \cref{lem:good}\ref{go:join} there is an open path from a height below $-N$ to a height above $N$, whose points have horizontal distance at most $hk+3s/2\le N$ from the vertical axis. The part of this path between its last visit to the height $-N$ before the first visit to the height $N$ and this first visit lies in $B(N)$, and it joins the two halves of the boundary. So $\cS_N$ does not occur.

Now suppose that there is no such path of good indices. We claim that there is a $\star$-connected set of bad indices in $\mathbb K$ that meets every vertical line of $\mathbb K$. Add to $\mathbb K$ one layer $\mathbb K_-$ below and one layer $\mathbb K_+$ above. Let $\cA$ be the set of all points of the larger box that can be reached from $\mathbb K_-$ by paths whose points belong to $\mathbb K_-$ or are good indices in $\mathbb K$. By assumption $\cA$ contains no point of the highest layer of $\mathbb K$. Let $\cA'$ be the union of $\cA$ and of all components of its complement that do not contain $\mathbb K_+$. Then $\cA'$ and its complement are connected. An edge with exactly one endpoint in $\cA'$ has this endpoint in $\cA$, and the other endpoint is a bad index in $\mathbb K$. By \cref{lem:cuts}, applied to the unit squares, these edges are connected with respect to common unit squares. So their endpoints outside $\cA'$ form a $\star$-connected set of bad indices. Since every vertical line leads from $\mathbb K_-\subset\cA'$ to $\mathbb K_+$, it contains such an edge. This proves the claim.

The set has at least $(2k+1)^2$ elements, and one of them is $je_3$ with $\abs j\le k'$. So \cref{lem:good}\ref{go:prob} gives
\[
  \phi_{B(4N)}^{\free}(\cS_N)\le\sum_{\abs j\le k'}\ \sum_{m\ge(2k+1)^2}74^m\,150^{-m}\le2(2k'+1)\,2^{-(2k+1)^2}.
\]
Since $k\ge cN/s$ and $k'\le CN/s$, the right side is at most $\exp(-c(N/s)^2)$ if $C_3$ is large. By \eqref{eq:ZS} $\tau_N\ge c/s^2\ge c/R^2$ for $N\ge C_3s$. If $N<C_3s=C_3L_0R$, then $R^{-2}\le R^{-1}\le C_3L_0/N$. Together with Step~1 this gives the lower bound in \eqref{eq:tension} for all $N\ge1$.

\step{Upper bound} By the first part of \eqref{eq:countcrossings}, with $P=B(v,t)$, $Q=\partial B(v,2t)$, $s=t$, $A=2$ and $\rho=1$, there is a constant $\kappa>0$ with
\begin{equation}\label{eq:noarm}
  \phi_{B(v,2t)}^\xi\bigl(B(v,t)\nconn\partial B(v,2t)\bigr)\ge\kappa
\end{equation}
for all $v\in\Z^3$, all integers $1\le t\le R$ and every partition $\xi$.

We cover the square $\{(x,0):\abs x\le N\}$, except for a margin of bounded width, by boxes whose size is of the order of their distance from the boundary of the cube, but at most $R$. For $x\in\Z^2$ with $\abs x\le N$ let $d(x)=N-\abs x$. Let $\cA_1$ be the event that the edge between $(x,0)$ and $(x,1)$ is closed for all $x$ with $d(x)<4$. There are at most $CN$ of these edges, and each of them is closed with conditional probability at least $1-p$, given all other edges. For $j\ge0$ let $t_j=2^j$, and let $J$ be the largest $j$ with $t_j\le R$. Let $\cU_j=\{x:4t_j\le d(x)<8t_j\}$ for $0\le j<J$ and $\cU_J=\{x:d(x)\ge4t_J\}$. So every $x$ with $d(x)\ge4$ belongs to one of these sets. Let $\cV_j$ be a maximal subset of $\cU_j$ whose points have mutual distances larger than $t_j$. Then every point of $\cU_j$ has distance at most $t_j$ from $\cV_j$. The squares with radius $t_j/2$ around the points of $\cV_j$ are disjoint. For $j<J$ they are contained in a ring of width $5t_j$ along the boundary of a square with side length at most $2N$. So
\[
  \abs{\cV_j}\le\frac{CN}{t_j}\quad(j<J),\qquad\abs{\cV_J}\le C\Bigl(\frac N{t_J}\Bigr)^2\le C\Bigl(\frac NR\Bigr)^2 .
\]
Let $\cA_2$ be the event that for all $j\le J$ and all $v=(x,0)$ with $x\in\cV_j$ no open path in $B(v,2t_j)$ joins $B(v,t_j)$ to $\partial B(v,2t_j)$. The boxes $B(v,2t_j)$ do not meet $\partial B(N)$, because $d(x)\ge4t_j$. All these events are decreasing. By \eqref{eq:noarm}, \ref{F-markov} and \ref{F-FKG}
\[
  \phi_{B(N)}^{\wired}(\cA_1\cap\cA_2)\ge\exp\Bigl(-CN-C\sum_{j<J}\frac N{2^j}-C\Bigl(\frac NR\Bigr)^2\Bigr)\ge\exp\Bigl(-CN-C\Bigl(\frac NR\Bigr)^2\Bigr).
\]
Suppose that $\cA_1\cap\cA_2$ occurs, and that an open path in $B(N)$ joins the two halves of the boundary. It contains an edge between $(x,0)$ and $(x,1)$ for some $x$, and $d(x)\ge4$ because of $\cA_1$. So $(x,0)$ lies in a box $B(v,t_j)$ with $v$ as above, and the path leaves $B(v,2t_j)$ on its way from $(x,0)$ to the boundary. This contradicts $\cA_2$. Hence $\cA_1\cap\cA_2\subset\cS_N$. We take logarithms, divide by $(2N+1)^2$ and obtain $\tau_N\le C(R^{-2}+N^{-1})$ from \eqref{eq:ZS}.
\end{proof}

%% file: near-critical.bbl
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\small
\setlength{\itemsep}{0.35ex plus 0.15ex}

\bibitem{AizenmanPhi4}
M.~Aizenman. Geometric analysis of $\varphi^4$ fields and Ising models. Parts I and II. \emph{Comm. Math. Phys.} \textbf{86} (1982), 1--48.

\bibitem{ABF}
M.~Aizenman, D.~J. Barsky and R.~Fern\'andez. The phase transition in a general class of Ising-type models is sharp. \emph{J. Stat. Phys.} \textbf{47} (1987), 343--374.

\bibitem{AD}
M.~Aizenman and H.~Duminil-Copin. Marginal triviality of the scaling limits of critical 4D Ising and $\phi_4^4$ models. \emph{Ann. of Math.} (2) \textbf{194} (2021), 163--235.

\bibitem{ADCS}
M.~Aizenman, H.~Duminil-Copin and V.~Sidoravicius. Random currents and continuity of Ising model's spontaneous magnetization. \emph{Comm. Math. Phys.} \textbf{334} (2015), 719--742.

\bibitem{Alexander}
K.~S. Alexander. On weak mixing in lattice models. \emph{Probab. Theory Related Fields} \textbf{110} (1998), 441--471.

\bibitem{BodineauSlab}
T.~Bodineau. Slab percolation for the Ising model. \emph{Probab. Theory Related Fields} \textbf{132} (2005), 83--118.

\bibitem{BurtonKeane}
R.~M. Burton and M.~Keane. Density and uniqueness in percolation. \emph{Comm. Math. Phys.} \textbf{121} (1989), 501--505.

\bibitem{Roughening}
Z.~Cai. Roughening transition for the three-dimensional Ising model. Preprint, Hexagon (2027).

\bibitem{CLMX}
C.-M. Chang, R.~Liu, W.-J. Ma and F.~Xu. From the 3D lattice Ising model to the Ising CFT. I. A non-Gaussian interacting quantum field theory. Preprint, Hexagon 2612.02172v1 (2026).

\bibitem{Demin}
D.~Demin. Slab thresholds and correlation lengths for the Ising model in dimension three and above. Preprint, Zenodo, \href{https://doi.org/10.5281/zenodo.25154316}{doi:10.5281/zenodo.25154316} (2026).

\bibitem{DSS}
J.~Ding, J.~Song and R.~Sun. A new correlation inequality for Ising models with external fields. \emph{Probab. Theory Related Fields} \textbf{186} (2023), 477--492.

\bibitem{DCGP}
H.~Duminil-Copin, C.~Garban and G.~Pete. The near-critical planar FK--Ising model. \emph{Comm. Math. Phys.} \textbf{326} (2014), 1--35.

\bibitem{DGR}
H.~Duminil-Copin, S.~Goswami and A.~Raoufi. Exponential decay of truncated correlations for the Ising model in any dimension for all but the critical temperature. \emph{Comm. Math. Phys.} \textbf{374} (2020), 891--921.

\bibitem{DCM}
H.~Duminil-Copin and I.~Manolescu. Planar random-cluster model: scaling relations. \emph{Forum Math. Pi} \textbf{10} (2022), e23.

\bibitem{DCT}
H.~Duminil-Copin and V.~Tassion. A new proof of the sharpness of the phase transition for Bernoulli percolation and the Ising model. \emph{Comm. Math. Phys.} \textbf{343} (2016), 725--745.

\bibitem{ES}
R.~G. Edwards and A.~D. Sokal. Generalization of the Fortuin--Kasteleyn--Swendsen--Wang representation and Monte Carlo algorithm. \emph{Phys. Rev. D} \textbf{38} (1988), 2009--2012.

\bibitem{FisherBarber}
M.~E. Fisher and M.~N. Barber. Scaling theory for finite-size effects in the critical region. \emph{Phys. Rev. Lett.} \textbf{28} (1972), 1516--1519.

\bibitem{FKG}
C.~M. Fortuin, P.~W. Kasteleyn and J.~Ginibre. Correlation inequalities on some partially ordered sets. \emph{Comm. Math. Phys.} \textbf{22} (1971), 89--103.

\bibitem{GoelThermal}
D.~Goel. Thermal critical exponents and hyperscaling proved for 3D Ising magnets. Preprint, Hexagon 2612.03280v1 (2026).

\bibitem{GoelMag}
D.~Goel. The spontaneous magnetization of the 3D Ising model vanishes with exponent $\Delta/(3-E)$. Preprint, Hexagon 2612.04098v2 (2026).

\bibitem{GoelScaling}
D.~Goel. 3D Ising critical exponents match across the phase transition, as Widom and Kadanoff predicted. Preprint, Hexagon 2612.04100v2 (2026).

\bibitem{GoelQFT}
D.~Goel. Ordered 3D Ising magnets become a gapped quantum field theory made only of particles. Preprint, Hexagon 2612.13139v1 (2026).

\bibitem{Griffiths}
R.~B. Griffiths. Correlations in Ising ferromagnets. I. \emph{J. Math. Phys.} \textbf{8} (1967), 478--483.

\bibitem{GHS}
R.~B. Griffiths, C.~A. Hurst and S.~Sherman. Concavity of magnetization of an Ising ferromagnet in a positive external field. \emph{J. Math. Phys.} \textbf{11} (1970), 790--795.

\bibitem{GrimmettRC}
G.~Grimmett. \emph{The Random-Cluster Model}. Grundlehren der mathematischen Wissenschaften 333. Springer, Berlin, 2006.

\bibitem{HuangCFT}
T.~C. Huang (contributor). Construction of the three-dimensional Ising conformal field theory. Preprint, Hexagon 2612.02399v2 (2026).

\bibitem{KellySherman}
D.~G. Kelly and S.~Sherman. General Griffiths' inequalities on correlations in Ising ferromagnets. \emph{J. Math. Phys.} \textbf{9} (1968), 466--484.

\bibitem{Kesten}
H.~Kesten. Scaling relations for 2D-percolation. \emph{Comm. Math. Phys.} \textbf{109} (1987), 109--156.

\bibitem{LiMeiXia}
X.~Li, W.~Mei and A.~Xia. Scaling relations for the three-dimensional Ising model. Preprint, arXiv:2612.27027v2 (2026).

\bibitem{LupuWerner}
T.~Lupu and W.~Werner. A note on Ising random currents, Ising--FK, loop-soups and the Gaussian free field. \emph{Electron. Commun. Probab.} \textbf{21} (2016), Paper No.~13, 1--7.

\bibitem{MMS}
A.~Messager and S.~Miracle-Sol\'e. Correlation functions and boundary conditions in the Ising ferromagnet. \emph{J. Stat. Phys.} \textbf{17} (1977), 245--262.

\bibitem{Newman}
C.~M. Newman. Gaussian correlation inequalities for ferromagnets. \emph{Z. Wahrsch. Verw. Gebiete} \textbf{33} (1975), 75--93.

\bibitem{Pisztora}
A.~Pisztora. Surface order large deviations for Ising, Potts and percolation models. \emph{Probab. Theory Related Fields} \textbf{104} (1996), 427--466.

\bibitem{Raoufi}
A.~Raoufi. Translation-invariant Gibbs states of the Ising model: general setting. \emph{Ann. Probab.} \textbf{48} (2020), 760--777.

\bibitem{Widom}
B.~Widom. Surface tension and molecular correlations near the critical point. \emph{J. Chem. Phys.} \textbf{43} (1965), 3892--3897.

\bibitem{XuFilms}
S.~Xu. Finite-distance mass estimates and film stability in the three-dimensional Ising model. Preprint, Zenodo, \href{https://doi.org/10.5281/zenodo.25585990}{doi:10.5281/zenodo.25585990} (2026).

\bibitem{XuBlock}
S.~Xu. A finite-block criterion and conditional crossover bounds for the three-dimensional random-field Ising model. Preprint, Zenodo, \href{https://doi.org/10.5281/zenodo.25646135}{doi:10.5281/zenodo.25646135} (2026).

\bibitem{XuWeak}
S.~Xu. Weak random fields in the three-dimensional Ising model near criticality. Preprint, version 2, Zenodo, \href{https://doi.org/10.5281/zenodo.25646328}{doi:10.5281/zenodo.25646328} (2026).

\bibitem{XuLength}
S.~Xu. The ordered-phase correlation length at the thermal scale in the three-dimensional Ising model. Preprint, version 2, Zenodo, \href{https://doi.org/10.5281/zenodo.25646201}{doi:10.5281/zenodo.25646201} (2026).

\bibitem{XuSlabs}
S.~Xu. Thermal response, slab shifts and free-box susceptibility in Ising models. Preprint, Zenodo, \href{https://doi.org/10.5281/zenodo.25677955}{doi:10.5281/zenodo.25677955} (2026).

\end{thebibliography}
